\documentclass[10pt,reqno]{amsart}
\usepackage[a4paper,textwidth=6.4in,textheight=9.85in,centering,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs,enumitem,xcolor,listings,indentfirst,microtype}
\definecolor{inkblue}{RGB}{0,0,255}
\colorlet{INKBLUE}{inkblue}
\definecolor{inkred}{RGB}{255,0,0}
\usepackage[unicode,colorlinks=true,linkcolor=inkblue,citecolor=inkred,urlcolor=inkblue,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Strongly positive bases in rank three]{Strongly positive bases for skew-symmetrizable quantum cluster algebras of rank three}
\author[Qiyue Tang]{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\textcolor{blue}{tangqy24@mails.tsinghua.edu.cn}}}
\date{December 20, 2026}
\hypersetup{pdftitle={Strongly positive bases for skew-symmetrizable quantum cluster algebras of rank three},pdfauthor={Qiyue Tang}}
\begin{document}
\begin{abstract}
We construct a strongly positive basis of the ordinary quantum cluster algebra
of every skew-symmetrizable seed of rank three with invertible frozen variables.
\end{abstract}
\maketitle
{\small\tableofcontents}

\section{Introduction}\label{sec:intro}

Let \(v\) be an indeterminate and \(\mathbb N=\mathbb Z_{\ge0}\).
We consider quantum cluster algebras of geometric type. Their rank is
the number of mutable indices. A cluster monomial is based and may
have arbitrary integer exponents at the frozen indices.

\begin{theorem}\label{main}
Let \(\mathcal A\) be a skew-symmetrizable quantum cluster algebra of
geometric type and rank three with invertible frozen variables and any
integral compatible form. There is a
\(\mathbb Z[v^{\pm1}]\)-basis \(\mathcal B\) of \(\mathcal A\) with the
following properties.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item Every element of \(\mathcal B\) is bar-invariant.
\item With the auxiliary choices fixed on the labelled pattern,
the same basis is obtained from every initial seed.
\item The basis contains every cluster monomial.
\item For \(X,Y\in\mathcal B\) there is a finite expansion
\[
 XY=\sum_{Z\in\mathcal B} c_{X,Y}^Z Z,\qquad
 c_{X,Y}^Z\in\mathbb N[v^{\pm1}].
\]
\end{enumerate}
\end{theorem}

Here \(\mathcal A\) is generated by the cluster variables and the
frozen units. The last two properties imply that every basis element
is Laurent positive in every cluster (Lemma~\ref{setup:clear}).

\subsection{Background}
Fomin and Zelevinsky introduced cluster algebras in connection with
total positivity and dual canonical bases \cite[Section 1]{FZ}.
Their Laurent phenomenon puts all cluster variables in each cluster
torus. A separate question concerns products. In a single cluster,
a product of variables is already a cluster monomial up to normalization.
What elements must be added to these monomials to expand products
of variables from different clusters?

Fomin and Zelevinsky conjectured the linear independence of cluster
monomials \cite[Conjecture 4.16]{FZsurvey}, \cite[Conjecture 7.2]{FZIV}.
Williams \cite[Conjecture 2.32]{W} records the classical strong
positivity conjecture, which asks for a basis containing these
monomials and having nonnegative structure constants. Such a basis
would give both linear independence and Laurent positivity.

In coefficient-free rank two, Sherman and Zelevinsky
\cite[Theorem 2.3]{SZ} proved that in finite and affine types the
indecomposable positive elements form a basis. The positive elements
are precisely its nonzero nonnegative integral combinations. Closure
under products then gives positive multiplication. Lee, Li and
Zelevinsky \cite{LLZ} constructed the greedy basis in all rank-two
types by selecting a family of indecomposable positive elements.

Berenstein and Zelevinsky introduced quantum seeds in \cite{BZ}.
For acyclic seeds they later constructed a triangular basis by
correcting the standard monomials to obtain bar-invariant elements.
They proved independence of the acyclic seed and of the compatible
linear order \cite[Theorem 1.6]{BZT}. For acyclic quivers with
the level-one \(z\)-pattern, Kimura and Qin
\cite[Theorem 3.3.7 and Corollary 3.3.9]{KQ} used graded quiver
varieties to construct a basis containing all cluster monomials with
nonnegative multiplication coefficients.

In coefficient-free quantum rank two, Lee, Li, Rupel and Zelevinsky
\cite[Section 5]{LLRZ} formulated the four properties of a strongly
positive basis. Their quantum greedy basis has the first three
properties. For \(b=2,c=3\), the coefficient \(e(2,1)\) of the greedy
element \(X[3,4]\) is \(v^2-1+v^{-2}\) in their notation
\cite[Section 3]{LLRZ}. Hence this basis cannot have positive
multiplication. For a strongly positive basis in this rank-two
setting, \cite[Theorem 4.1]{TangPointed} gives a unique member
pointed at each integer pair, and \cite[Theorem 1.2]{TangGreedy}
gives nonnegative expansions in the quantum greedy basis. Here the
rank-two labels must also record the powers of all frozen variables.

Gross, Hacking, Keel and Kontsevich \cite{GHKK} constructed theta
functions by means of scattering diagrams. For skew-symmetric data
Davison and Mandel \cite[Theorems 1.1 and 1.2]{DM} proved positivity
of the quantum theta functions and their multiplication. The finite
ones form a basis of a middle algebra between the ordinary and upper
algebras. For skew-symmetrizable seeds \cite{TangTheta} studies finite
quantum theta functions and positivity of the highest coefficients
of their structure constants. Fei and Liu \cite[Theorem 2.8]{FL} construct a
common crystal lattice for seeds admitting a reddening sequence and
show that the integral bar-invariant lifts of its distinguished
residues form the common triangular basis of the quantum upper
cluster algebra after inversion of the frozen variables.

Another construction starts from simple modules over quiver Hecke
algebras. Their composition multiplicities give positive multiplication.
Kashiwara, Kim, Oh and Park developed the localization of these
categories and the theory of Laurent families
\cite{KKOPI,KKOPII,KKOP}. For symmetrizable Cartan data Qin
\cite[Theorem 6.1]{Qin} proved monoidal categorification for quantum
unipotent subgroups. We apply his result to an auxiliary reduced
word. The change of compatible form and frozen lattice in
Section~\ref{sec:acy} gives a strongly positive basis for every
mutation-acyclic pattern of finite rank.

For rank three, Lee, Li and Schiffler \cite{LLS} determined the Newton
polytopes of cluster variables. Akagi \cite{Ak} characterized the
mutation-cyclic case in terms of the Markov constant and the edge
lengths. Akagi and Chen \cite{AC} studied the geometry of the
corresponding \(G\)-fans. The results of \cite{TangA,TangR} give
quantum Laurent positivity in the mutation-acyclic case and in rank
three, respectively. The problem here is to obtain positive
multiplication in a basis of the ordinary algebra.

\subsection{The cyclic case}
Fix two mutation directions. Each component of the resulting subgraph
of the mutation tree is a line \(\ell\) on which the third variable
\(x\) stays fixed. Freezing \(x\) and allowing \(x^{-1}\) on this line gives a rank-two algebra. Choose a
strongly positive basis on each such line by Theorem~\ref{acy:theorem}.
We keep the global cluster monomials and the local basis elements
which are not local cluster monomials but occur in the expansion of
some word in the global generators. We call the latter elements
\emph{witnessed}.

The three-chart argument of \cite{TangR}, with all frozen exponents
retained, transports local expansions between lines. These expansions
give coordinate functionals. A descent on leading exponents shows that
a signed remainder with all coordinates zero vanishes. This constructs
a basis with positive multiplication for an intermediate algebra
\(\mathcal A\subseteq\mathcal H\subseteq\mathcal U\)
(Proposition~\ref{glue:algebra}).

It remains to extract each witnessed element from words in the generators.
For instance, a coefficient \(1+v^2\) in a word cannot be inverted over
\(\mathbb Z[v^{\pm1}]\). We seek a product with a unique contribution
to a prescribed exponent, including its frozen coordinates. When the
contributing terms have unit coefficients, the resulting coefficient
is a power of \(v\), so the element can be extracted after subtraction
of the remaining terms.

The Markov constant \(C\) is at most four. For \(C<4\) choose a chart
minimizing the sum of squared edge lengths on the line. The parameter
\(\chi\) of Section~\ref{sec:notation} measures the change of the opposite
edge when we mutate \(x\). The three proofs of the extraction property
\textup{(E)} use the following orders.
\[
\begin{array}{lll}
\text{Range}&\text{Reduction}&\text{Conclusion}\\ \hline
C=4&\text{highest Laurent row at an affine line}
  &\text{Section~\ref{sec:critical}}\\
C<4,\ \chi\ge2&\text{total pole order, then squared entry distances}
  &\text{Theorem~\ref{full:theorem}}\\
C<4,\ 1<\chi<2&\text{central pole order, then noncentral factor count}
  &\text{Theorem~\ref{thin:theorem}}
\end{array}
\]
In the middle row we sum the squared distances from the minimum
to the entry charts of the first neighbours. In both ranges with
\(C<4\), Proposition~\ref{cost:line} computes the least
power of \(x\) needed on the line. We use this calculation to treat
terms away from the sum of the corner labels. For the sum itself we
use products of lower order and elimination in adjacent charts.
Appendix~\ref{sec:cert} gives the finite calculations.

\section{Conventions}\label{sec:setup}
Write \(R_0=\mathbb Z[v^{\pm1}]\) and \(R_+=\mathbb N[v^{\pm1}]\).
We use geometric-type quantum seeds in the sense of \cite{BZ}.
There are \(n\) mutable indices and \(r\) frozen indices.
The integral exchange matrix \(\widetilde B\) has \(n+r\) rows
and \(n\) columns, with the mutable rows first. Its top square block
is the principal part \(B=(b_{ij})\). Write \(E_i\) for the
\(i\)-th column of \(\widetilde B\).
A compatible form is an integral skew-symmetric
matrix \(\Lambda\) satisfying
\[
 \widetilde B^t\Lambda=(D,0),\qquad
 D=\operatorname{diag}(\delta_1,\ldots,\delta_n),\qquad \delta_i>0 .
\]
In particular the columns are independent and \(DB\) is skew-symmetric.
A chart consists of a seed and its based torus. The latter has basis \(M(a)\), \(a\in\mathbb Z^{n+r}\), with
\[
 M(a)M(b)=v^{\Lambda(a,b)}M(a+b),\qquad
 \overline{v^jM(a)}=v^{-j}M(a).
\]
The bar is an additive anti-involution. The variables are \(M(e_i)\),
where \(e_i\) are the unit vectors. The support of a Laurent polynomial
is the set of exponents with nonzero coefficients in this basis.
A Laurent polynomial is positive if its coefficients belong to \(R_+\).

For a scalar \(a\) put \([a]_+=\max(a,0)\), and apply this notation
entrywise to vectors and matrices. Mutation at a mutable \(k\)
fixes all other variables and replaces the \(k\)-th by
\[
 M(-e_k+[E_k]_+)+M(-e_k+[-E_k]_+).
\]
For \(\varepsilon=\pm1\), let \(E,F\) be the identity matrices of sizes
\(n+r,n\) with column \(k\) of \(E\) and row \(k\) of \(F\) replaced by
\(-e_k+[-\varepsilon E_k]_+\) and
\(-e_k^t+[\varepsilon B_{k,\bullet}]_+\), respectively.
The new matrices are \(E\widetilde B F,E^t\Lambda E\), independent
of the sign. These rules identify the charts inside a common skew field
and preserve the bar \cite[Propositions 4.7, 4.9, 4.10 and 6.2]{BZ}.
A cluster pattern is the resulting collection on
the \(n\)-regular tree with edges labelled by mutation directions.
A chart is acyclic if the directed graph \(i\to j\) for \(b_{ij}>0\)
has no directed cycle. A pattern is mutation-acyclic if it has such a
chart, and mutation-cyclic otherwise.

The ordinary quantum cluster algebra \(\mathcal A\) is the \(R_0\)-algebra
generated by the mutable variables of all charts and the original frozen
variables with their inverses. The upper algebra \(\mathcal U\) is the
intersection of the chart tori over \(R_0\). By \cite[Corollary 5.2]{BZ}
we have \(\mathcal A\subseteq\mathcal U\). A cluster monomial (CM)
means \(M(a)\) in any chart with \(a_i\ge0\) at mutable indices.
A word is an ordered product of the generators just described.
We call an element ordinary if it belongs to \(\mathcal A\).

\begin{definition}\label{setup:basis}
A strongly positive basis is an \(R_0\)-basis fixed elementwise by bar
and unchanged on rerooting the pattern, containing all CMs and having
all multiplication coefficients in \(R_+\). Auxiliary choices are made
once for the pattern. We use the same terminology for an intermediate
algebra contained in \(\mathcal U\) with the same CMs.
\end{definition}

\begin{lemma}\label{setup:clear}
Every member of a strongly positive basis is Laurent positive in every
chart. Multiplication by an invertible frozen monomial permutes the
basis up to powers of \(v\).
\end{lemma}
\begin{proof}
Right multiplication by a sufficiently large CM clears all negative
mutable exponents in a fixed chart. The resulting monomials are
distinct basis members, and their coefficients differ from the
Laurent coefficients only by powers of \(v\). Positivity of the
product gives the first assertion, as in \cite[Section 5]{LLRZ}.

Multiplication by a frozen monomial and its inverse gives mutually
inverse matrices over \(R_+\). Apply them successively to any basis
member. Each nonzero summand must contribute to the original member,
and \(1\) is indecomposable under addition in \(R_+\). There is thus
one summand with coefficient a unit of \(R_+\), on either side.
\end{proof}

When exponents agree on all mutable indices, a single frozen translation
and a power of \(v\) match their based monomials. Explicitly, to change
\(v^aM(A)\) into \(v^bM(B)\) multiply on the left by
\[
 v^{b-a-\Lambda(B-A,A)}M(B-A).
\]
For an entire collection of terms whose differences lie in the exchange
column lattice the same phase works, by compatibility. Throughout the
proof, suppressing the original frozen coordinates in a numerical
inequality leaves them in the underlying torus. A unit coefficient in
a positive expansion means \(v^j\), \(j\in\mathbb Z\).

\section{Acyclic seeds}\label{sec:acy}

\begin{theorem}\label{acy:theorem}
Let a quantum cluster pattern of finite mutable rank have an acyclic seed.
For any integral compatible form and invertible frozen variables, its
ordinary algebra has a strongly positive basis over \(R_0\).
\end{theorem}

\subsection{A seed from a reduced word}
Fix an acyclic chart. Order its mutable indices so that \(b_{ij}\le0\)
for \(i<j\), and let \(U\) be unit upper triangular with entries \(b_{ij}\)
above the diagonal. On each connected component, temporarily restricting
the matrices to that component, take the Cartan matrix
\[
 A^\sharp=(a^\sharp_{ij})=\begin{pmatrix}2I-|B|&-2I\\-2I&2I\end{pmatrix},
 \qquad D^\sharp=\operatorname{diag}(D,D).
\]
Here \(|B|\) is entrywise and \(D^\sharp A^\sharp\) is symmetric.
Call the two lists of simple roots \(I_1,I_2\), each in the chosen
order. The simple reflections act by
\(s_i(\alpha_j)=\alpha_j-a^\sharp_{ij}\alpha_i\).
The word \(I_1 I_2 I_1\) is reduced. Indeed the length
criterion asks that each prefix applied to the next simple root give
a positive root. Up to the end of \(I_2\) the next colour is new,
so its coefficient stays one. A real root with a positive coefficient is positive. For a letter in the last block, the
preceding reflections in that block first give a nonzero vector
\(a\ge0\) on \(I_1\) by the same argument. The middle block gives
\((a,2a)\). In applying the first block from right to left, the
reflection at \(i\) replaces the as yet unchanged \(a_i\) by
\(3a_i+\sum_{j\ne i}|b_{ij}|a'_j\), with \(a'_j\) the current
coordinates. All remain nonnegative.

Use the seed of \cite[(2.7)]{Qin} with all letters positive.
The last occurrences are frozen. Its extended matrix is
\begin{equation}\label{acy:source}
 E=\begin{pmatrix}B\\2I\\-U\end{pmatrix}.
\end{equation}
Indeed, in the column at the first \(i\), earlier and later letters
\(j\) of the first block give \(a^\sharp_{ji}\) and
\(-a^\sharp_{ji}\), respectively. The intervening second block
contributes \(2e_i\). In the final block the next \(i\) contributes
\(-1\), letters \(j<i\) contribute \(-a^\sharp_{ji}\), and the
remaining entries vanish.

We use Qin's categorification theorem
\cite[Sections 5.2 and 6, in particular the proof of Theorem 6.1]{Qin}.
For this reduced word there is an integral form \(L\) with
\(E^tL=(D',0)\), \(D'\) positive diagonal, in the convention
\(M(a)M(b)=(q^{1/2})^{L(a,b)}M(a+b)\).
After inverting the frozen variables the ordinary algebra has a
bar-invariant basis \(\{B_g\}\) over \(\mathbb Z[q^{\pm1/2}]\),
indexed by the full exponent lattice, containing every CM, with
positive multiplication. In the initial chart it is pointed, i.e.
\begin{equation}\label{acy:point}
 B_g=M(g)+\sum_{0\ne u\in\mathbb N^{n}} b_{g,u} M(g+Eu)
\end{equation}
with finite support, here taking \(n\) to be the size of the component.
Indeed the localized basis \(S'\) in that proof consists of normalized
simple classes with frozen factors. Composition multiplicities give
nonnegative coefficients and normalization shifts their powers of
\(q^{1/2}\). Qin obtains all localized CMs in \(S'\) and pointedness
in the sense of \cite[Definitions 2.1, 2.4 and 2.5]{Qin}, giving
\eqref{acy:point} with our column convention.

\subsection{Changing the form and the frozen variables}
\begin{proof}[Proof of Theorem~\ref{acy:theorem}]
On a connected component \(a\), both \(D_a\) and \(D'_a\) skew-symmetrize
\(B_a\) on the left. Their diagonal ratios agree across each nonzero
edge, so \(D_a=r_aD'_a\) for some positive rational \(r_a\), also
for an isolated vertex. Choose a positive integer \(h\) with every
\(hr_a\) integral. Work over \(S=\mathbb Z[t^{\pm1}]\), putting
\(q_a^{1/2}=t^{hr_a}\) in each component and \(v=t^h\) in the target.
These extensions of Laurent rings are free, with bases given by
residue classes of powers. Take the tensor product of the component
algebras. The initial tori have disjoint coordinates and mutations
act within one component. The exchange matrix is \eqref{acy:source}
for the full \(B\), the product basis satisfies \eqref{acy:point},
and the new compatibility diagonal is \(hD\). Indeed the products
have distinct leading exponents in \eqref{acy:point}, and the
component generators generate the total algebra.

Write \(E_t=\binom{B}{C}\) for the target matrix with \(m\) frozen rows.
Adjoin \(m\) central Laurent variables to the source and extend the
basis by their Laurent monomials. Write \(E_s=\binom E0\) and
\(L_s\) for the resulting matrix and form, with powers taken in \(t\).
Define
\[
 P(a,b,c,d)=(a,-CU^{-1}c+d),\qquad
 \Delta=hP^t\Lambda P-L_s .
\]
With \(n\) again the total mutable rank, the first three blocks have length \(n\), the last length \(m\).
The map is integral since \(U\) is unitriangular. It takes the frozen
lattice onto the target frozen lattice and \(PE_s=E_t\). Thus
\(E_s^tP^t\Lambda P=E_t^t\Lambda P=(D,0)\) and \(E_s^t\Delta=0\). Grade the source torus by
\(G=\mathbb Z^{3n+m}/E_s\mathbb Z^n\). Each basis member is homogeneous
by \eqref{acy:point}, and \(\Delta\) induces a skew form on \(G\).

For homogeneous elements set
\(Z*W=t^{\Delta(\deg Z,\deg W)}ZW\).
Bilinearity gives associativity, skew-symmetry preserves bar, and
each structure constant changes by a power of \(t\). The new initial
form is \(hP^t\Lambda P\).

In a chart with exchange matrix \(F\) and degree map \(T\), let
\(C_k(F)\) replace column \(k\) of the identity by
\(a_+=-e_k+[F_{\bullet k}]_+\), and put
\(a_-=-e_k+[-F_{\bullet k}]_+\).
Initially \(TF=0\), so \(Ta_+=Ta_-\). The exchange multiplied on
the right by the old variable is homogeneous. The new variable is
Laurent by \cite[Corollary 5.2]{BZ}, hence homogeneous of degree
\(Ta_+\) by cancellation of the homogeneous old variable. The degree
map becomes \(TC_k(F)\), which kills the new matrix since
\(C_k(F)^2=I\). By the same conjugation rule the extra form in each
chart is \(T^t\Delta T\).

The extra phase of a product cancels the change in its based
normalization. In particular for the current form \(L\) before twisting
and the exchanged variable \(Z'\) we have
\[
 Z'*M(e_k)=\sum_{\pm} t^{(L+T^t\Delta T)(a_\pm,e_k)}M(a_\pm+e_k).
\]
Both monomials on the right have nonnegative mutable exponents.
Induction and right cancellation therefore identify all based CMs
before and after twisting. Since words change only by units, the
twisted algebra is the ordinary algebra for the new form.

The homomorphism of initial tori
\(\varphi(M_s(a))=M_t(Pa)\), with \(M_s,M_t\) the respective
based monomials after twisting, restricts to the ordinary source
algebra by the Laurent phenomenon. At corresponding charts \(u\)
with matrices \(F_s,F_t\), start with \(P_u=P\) at the root and set
\[
 P_{\mu_k u}=C_k(F_t)P_u C_k(F_s).
\]
The right factors in matrix mutation agree. Thus \(P_u F_s=F_t\)
and \(L_s=P_u^t L_t P_u\) persist, writing \(L_s,L_t\) here for the
current forms after twisting. The frozen restriction is constant
and the induced map modulo frozen coordinates is the identity.

Suppose \(\varphi\) takes based CMs to those prescribed by \(P_u\).
Write \(a_\pm^s,a_\pm^t\) for the exchange exponents on the two
sides. Then \(P_u a_\pm^s=a_\pm^t+f\) with the same frozen vector \(f\),
since the difference of the two exponents is the exchange column.
For \(b=P_ue_k\), the exchange multiplied by the old variable gives
\[
 \varphi(Z'_s) M_t(b)
 =\sum_{\pm}t^{L_t(a_\pm^t+f,b)}M_t(a_\pm^t+f+b)
 =\left(\sum_{\pm} M_t(a_\pm^t+f)\right)M_t(b).
\]
Cancel \(M_t(b)\) in the target field. Since
\(L_t(f,a_\pm^t)=L'_t(f,e_k)\), the sum is \(M'_t(e_k+f)\),
as prescribed by \(P_{\mu_k u}e_k=e_k+f\). The pullback identity
extends this to all based CMs. Every target CM lifts by surjectivity
on the frozen lattice, so \(\varphi\) maps onto the ordinary target algebra.

If \(a\in\ker P\), then \(M_s(a)\) is a central frozen unit.
By Lemma~\ref{setup:clear} its multiplication permutes the twisted
basis up to powers of \(t\). Comparing leading terms in
\eqref{acy:point} gives \(M_s(a)B_g=B_{g+a}\).
Thus the images are indexed by \(Pg\). Their supports lie in
\(Pg+E_t\mathbb N^n\), with coefficient one at \(Pg\), since
\(E_t\) is injective. They are independent. In a finite relation
choose a leading exponent \(b\) for which no other leading exponent
belongs to \(b-E_t\mathbb N^n\). Such an exponent exists by
injectivity, and its coefficient receives only one contribution.
The images therefore form a bar-invariant basis containing the CMs,
with positive multiplication by grouping equal images.

For descent to \(R_0=\mathbb Z[t^{\pm h}]\), pick any image
basis member \(Z\). Some word contains \(Z\) in its expansion,
since words span. Let \(t^j\) occur in its coefficient. The word
is Laurent over \(R_0\), and all terms in the expansion are
Laurent positive by Lemma~\ref{setup:clear}. At the leading
exponent of \(Z\) its coefficient one forces \(h\mid j\).
At each other exponent, the same absence of cancellation puts
every power of \(t\) in \(Z\) in the zero residue class modulo \(h\).
Projecting a word expression for \(Z\) onto this class puts \(Z\)
in the original ordinary algebra. Projecting the basis expansions
of words and products gives spanning and positive multiplication
over \(R_0\). Independence descends from \(S\). The chosen acyclic
chart remains fixed on rerooting.
\end{proof}

\section{Two-colour lines}\label{sec:line}

Fix a mutation-cyclic pattern of rank three. Deleting one colour
from the tree gives components called \emph{lines}. On each line
$\ell$ freeze and invert the fixed variable $x$ (the \emph{spectator})
and omit its exchange column. The rank-two seed remains compatible
and is acyclic. Fix a strongly positive basis $T_\ell$ of its
algebra $\mathcal A_\ell$ by Theorem~\ref{acy:theorem}.
Call the local CMs \emph{real} and the other members \emph{virtual}.
A real member is \emph{primitive} if its spectator power in its
monomial chart is zero. Original frozen exponents are unrestricted.

\subsection{Edge lengths and degrees}
In a chart on $\ell$, order the active variables $U,V$ so that the
principal matrix in the order $U,V,x$ is
\begin{equation}\label{line:B}
 B=\begin{pmatrix}0&b&-g\\-c&0&f\\ R&-T&0\end{pmatrix},
 \qquad bfR=cgT .
\end{equation}
All six parameters are positive integers. The last equality follows
from $\delta_1 b=\delta_2 c$, $\delta_1 g=\delta_3 R$ and
$\delta_2 f=\delta_3 T$. Put
\[
 n=bc,\qquad X=gR,\qquad P=fT,\qquad C=n+X+P-bfR.
\]
We call $C$ the Markov constant, as in \cite{Ak}.
Write $p_{ij}=\sqrt{|b_{ij}b_{ji}|}$ for an edge length and
$z_i=p_{jk}$ for the length opposite $i$, where $i,j,k$ are
distinct.

\begin{lemma}\label{line:numeric}
The pattern has a positive integral grading on the mutable variables
with all original frozen degrees zero. After rescaling at the given
chart its degrees are
\[
  (w_U,w_V,w_x)=(T/b,R/c,1).
\]
All edge lengths are at least $2$. The integer $C$ is independent
of the chart and $C\le4$. A chart minimizing the sum of the three
squared lengths has $2z_i\le z_jz_k$ for each $i$. At such a chart
$C=4$ precisely when the lengths are $2,s,s$ for some $s\ge2$.
If $C<4$ then all squared lengths are at least $5$ everywhere.
A chart minimizing the same sum on $\ell$ satisfies
\[
 bR\ge 2T,\qquad cT\ge 2R .
\]
\end{lemma}

\begin{proof}
By $|b_{ji}|=\sqrt{\delta_i/\delta_j}\,p_{ij}$, mutation at $i$
replaces $z_i$ by $z'_i=z_jz_k-z_i$ and fixes $z_j,z_k$.
Indeed the opposite edge reverses to preserve the cycle. This
substitution preserves $z_i^2-z_iz_jz_k$ and hence
$C=\sum_i z_i^2-z_1z_2z_3$, where $nXP=(bfR)^2$.
Set $w_i=\gamma\sqrt{\delta_i}\,z_i$ for a common $\gamma>0$.
The two exchange terms in the numerator have degree
$|b_{ji}|w_j=|b_{ki}|w_k=\gamma\sqrt{\delta_i}\,z_jz_k$.
Hence $w'_i=\gamma\sqrt{\delta_i}\,z'_i$. With $w_x=1$ the first
two columns give $cw_V=R$ and $bw_U=T$. Clearing denominators
once gives integral degrees throughout by the exchange rule.

With active edge length $p$ fixed, the other lengths on a line
are successive terms of a positive two-sided sequence
$y_{r+1}=p y_r-y_{r-1}$. For $p\le2$ the differences are
nonincreasing. A positive difference forces negative terms to
the left and a negative one does so to the right. Thus $p\le2$
forces a constant sequence and $p=2$.

The sums of squares are positive integers, so minima exist.
At a minimum $z'_i\ge z_i$ for each allowed move. On a line
these inequalities are $bR/T=\sqrt{nX/P}\ge2$ and
$cT/R=\sqrt{nP/X}\ge2$.
Order the three lengths at a global minimum as $a\le d\le e$.
Since $d\le e\le ad/2$, the quadratic $e^2-ade$ is nonincreasing
on this interval. Therefore
\[
 C\le a^2+(2-a)d^2\le a^2(3-a)\le4.
\]
Equality requires $a=2$ and then $e=d$. Conversely any chart
with a length $2$ has $C=4+(e-d)^2$ for the other lengths $d,e$,
which proves the remaining assertions.
\end{proof}

We call the line affine if $n=4$ and hyperbolic if $n>4$.
Write $u\le z$ for the two roots determined by
\begin{equation}\label{line:roots}
 u+z=c,\qquad uz=c/b .
\end{equation}
In every chart in the order \eqref{line:B} we have
\begin{equation}\label{line:ratio}
 u\le R/T\le z .
\end{equation}
Indeed \((g/R)(R-Tu)(R-Tz)=X+P-bfR=C-n\le0\).
For $n>4$ the inequality is strict. The discriminant
$n(n-4)/b^2$ is nonsquare since $(n-3)^2<n(n-4)<(n-2)^2$,
so both roots are irrational.

\subsection{Extremal weights}\label{line:weight}
Take the minimum or maximum of a real weight $\xi$ on the full
support of a nonzero Laurent polynomial. Extremal parts multiply
since the torus is a domain. For rationally independent coordinates
the unique extremal exponent is called the initial exponent.
The torus is an iterated skew Laurent extension of $R_0$,
hence a noetherian Ore domain.
For a right fraction take the difference of initial exponents
of numerator and denominator. Passing to a common right denominator
shows independence of the presentation and preserves a strict
comparison of extremal weights.

Under mutation at $i$ transport the weight by
\begin{equation}\label{line:weightchange}
 \xi'_i=-\xi_i+\operatorname{ext}\{\xi[E_i]_+,\xi[-E_i]_+\},
 \qquad \xi'_j=\xi_j\quad(j\ne i),
\end{equation}
with the same extremum throughout. For rationally independent
coordinates the two values differ. The selected vector
$-e_i+[\pm E_i]_+$ replaces column $i$ of the identity matrix.
The resulting matrix of initial exponents has determinant $-1$,
so rational independence persists. Distinct monomials have
distinct initial exponents after this change. They cannot cancel
at the extremum, so the same matrix transports initial exponents
of Laurent sums and, by taking differences, of fractions.

For an element Laurent at both ends of a path the extremal values
agree after transport for every weight by continuity of
\eqref{line:weightchange} and of extrema on finite supports. Homogeneity is preserved since the minimum and
maximum transports of the degree vector coincide.

When the original frozen weights are zero, put $r_i=\xi_i/w_i$
for the mutable indices. If $r_*$ is the chosen extremum of the
other two ratios, the common degree $w_i+w_i'$ of the exchange
terms gives
\begin{equation}\label{line:ratiochange}
 r_i'=r_*+(w_i/w_i')(r_*-r_i).
\end{equation}
If the last changed ratio is the unique maximum, the next
reduced step creates a strictly larger maximum under maximum
transport. The analogous rule holds for minima. Under minimum
transport the coordinate functional $e_x^*$ is constant along $\ell$.
Write $\nu_x$ for the minimum $x$-exponent and put $\nu_x(0)=+\infty$.

\subsection{Corners and rows}
The $j$-th $Z$-row consists of the terms of $Z$-exponent $j$.
\begin{lemma}\label{line:row}
Let $Z,Z'$ be exchanged variables, and $\mathcal T$ the quantum
Laurent ring over $R_0$ in the unchanged variables. Suppose $F$ is
Laurent in both charts. If $F=\sum_r C_r(Z')^r$ with
$C_r\in\mathcal T$, then its row of $Z$-degree $-r$ is precisely
$C_r(Z')^r$. In particular, for $r>0$ this row factors over
$\mathcal T$ with the full exchange power on the right.
\end{lemma}
\begin{proof}
Move $Z'$ to the right, introducing only powers of $v$.
Write $Z'=B_*Z^{-1}$ with $0\ne B_*\in\mathcal T$. Conjugation
by $Z$ preserves $\mathcal T$ and its division ring, so over
that ring $(Z')^r=B_r Z^{-r}$ with $B_r\ne0$ for all $r$.
Thus distinct rows stay separate. For $r>0$ the ordered product
$B_r=\prod_{j=0}^{r-1}(Z^{-j}B_*Z^j)$ belongs to $\mathcal T$.
\end{proof}

A \emph{corner} is a term attaining both minimum active exponents.
Write its exponent as $h=(-a,-d,k;\phi)$, where $\phi$ records
the original frozen coordinates. Call $(a,d,k;\phi)$ its \emph{label}
and $k$ its \emph{height}.

For $0\le j\le m$ the symmetric Gaussian coefficient
\(\genfrac{[}{]}{0pt}{}{m}{j}_s\) is the sum of $s^{N_{01}-N_{10}}$
over binary words of length $m$ with $j$ ones. Here $N_{ab}$ counts
pairs of positions in strictly increasing order carrying $a,b$.
Reversal gives symmetry under $s\mapsto s^{-1}$, and placing
all zeros first gives the largest exponent $j(m-j)$.

\begin{proposition}\label{line:corners}
Each member of $T_\ell$ is Laurent positive and has a unique
corner of coefficient $1$. The corner map is a bijection to the
full exponent lattice. The member of corner $h$ has support in
\begin{equation}\label{line:rectangle}
 h-qE_1+pE_2,\qquad p,q\in\mathbb Z,\quad
 0\le q\le [a]_+,\quad 0\le p\le [d]_+ .
\end{equation}
On $p=0$ and $q=0$ the respective coefficients are
\(\genfrac{[}{]}{0pt}{}{[a]_+}{q}_{v^{\delta_1}}\) and
\(\genfrac{[}{]}{0pt}{}{[d]_+}{p}_{v^{\delta_2}}\). The Laurent intersection of
the chart and its two neighbours on the line equals
$\mathcal A_\ell$.
\end{proposition}

\begin{proof}
By Lemma~\ref{setup:clear} all line basis elements are Laurent
positive. For $a,d>0$, let $U',V'$ denote the single mutations.
Their exchange exponents are $h_1,h_1-E_1$ and $h_2,h_2+E_2$, where
\[
 h_1=-e_1+[E_1]_+,\qquad h_2=-e_2+[-E_2]_+ .
\]
The second coordinate of $h_1$ and the first of $h_2$ vanish.
Multiply $(U')^a(V')^d$ by a local frozen unit and a power of $v$
so the term at $h$ has coefficient one. Compatibility gives
\[
 \Lambda(h_1,-E_1)=-\delta_1,\quad \Lambda(h_2,E_2)=\delta_2,\quad
 \Lambda(h_1,E_2)=\Lambda(E_1,h_2)=0 .
\]
Hence each power contributes a symmetric Gaussian coefficient by
the word formula. The frozen translation pairs trivially with the
columns, leaving only the cross term $\Lambda(-E_1,E_2)=-\delta_1 b$.
The normalized product has coefficient
\begin{equation}\label{line:standard}
 v^{-\delta_1 b pq}
 \genfrac{[}{]}{0pt}{}{a}{q}_{v^{\delta_1}}\genfrac{[}{]}{0pt}{}{d}{p}_{v^{\delta_2}}
\end{equation}
at \eqref{line:rectangle}. In its positive basis expansion exactly
one member $S_h$ contributes to the coefficient $1$ at $h$.
The two coefficients multiplying to $1$ are powers of $v$,
hence both $1$ by bar invariance of $S_h$. Positivity confines
the support of $S_h$ to the rectangle.

By Lemma~\ref{line:row}, the lowest $U$-row is $C(U')^a$.
Its $V$-degrees lie in $[-d,ca-d]$ and those of $(U')^a$
have extrema $0,ca$. Additivity forces $C$ to have constant
$V$-degree $-d$. At the lower endpoint both the row and $(U')^a$
have just one full term with unit coefficient. Hence $C$ is a
monomial up to phase. Its exponent pairs trivially with $E_1$
by its zero $U$-degree, so normalization at $h$ gives the entire
Gaussian row. The other row follows by interchanging $U,V$.

For $a>0\ge d$ or $d>0\ge a$ use the normalized CMs
$(U')^a V^{-d}$ or $U^{-a}(V')^d$ with the requisite frozen
translation. The extra variables pair trivially with the exchange
column. For $a,d\le0$ take $M(h)$.

In the three-chart intersection, eliminate each term with
$a,d>0$ by subtracting its coefficient times $S_h$, in decreasing
order of $a+d$. This terminates since \eqref{line:rectangle}
introduces only finitely many new such terms of smaller $a+d$.
The remaining negative $U$-rows and negative $V$-rows are disjoint.
In each $C(U')^a$ the minimum $V$-degree of $C$ is nonnegative
because that of $(U')^a$ is zero. Thus the row is a sum of CMs
of the $U'$ chart. The $V'$ chart treats the other negative rows,
leaving CMs of the initial chart. These CMs are among the chosen
members. Hence the latter span the intersection, which contains
$\mathcal A_\ell$ by the Laurent phenomenon. Independence in
$T_\ell$ gives exhaustion and equality.
\end{proof}

Both columns have degree zero, so every member is homogeneous.
Local frozen units translate corners and permute the members up
to phase by Lemma~\ref{setup:clear}.

\begin{lemma}\label{line:sum}
Fix an ordered tuple of members of $T_\ell$ with full corner
exponents $h_i$. In the $T_\ell$-expansion of their product
each output corner has exponent $\sum_i h_i-qE_1+pE_2$
for unique $p,q\in\mathbb N$. The member with corner $\sum_i h_i$
has coefficient $v^{\sum_{i<j}\Lambda(h_i,h_j)}$.
\end{lemma}
\begin{proof}
Positivity puts each output corner in the product support.
The shifts in \eqref{line:rectangle} add, and the active coordinates
determine both indices. Zero total shift requires the unique full
corner of each factor, giving the stated phase. In the basis expansion
both the shift to an output corner and the shift within that member
have nonnegative indices. Thus only the member with corner
$\sum_i h_i$ contributes there, with corner coefficient one.
\end{proof}

\subsection{The real cones}

\begin{lemma}\label{line:fan}
A label is virtual precisely when
\begin{equation}\label{line:virtual}
 a,d>0,\qquad ua\le d\le za ,
\end{equation}
or equivalently when $a,d>0$ and
$\delta_1 a^2+\delta_2 d^2-\delta_1 b ad\le0$.
For a primitive CM the corner height is $\max(0,Ra,Td)$.
Its lowest $x$-row has $x$-degree zero and consists of one based
monomial of coefficient $1$. The active part of this monomial is
\begin{equation}\label{line:bottom}
 \begin{cases}
 (-a,-d)& a,d\le0,\\
 (-a,ca-d)& a>0,\ d<ua,\\
 (bd-a,-d)& d>0,\ d>za .
 \end{cases}
\end{equation}
Distinct primitive CMs have distinct full lowest monomials.
\end{lemma}

\begin{proof}
Give $U,V$ positive weights and all other variables weight zero.
By \eqref{line:rectangle} the unique minimum is the corner.
On the half-line starting with $U$, the first exchange selects
the $x^R$ term. Thereafter a negative weight on the latest
variable selects the term containing it, which has no explicit
$x$ factor. The successive pairs $(a,d)$ for the new variables
therefore start with $(1,0),(b,1)$ and continue by multiplying
the latest pair alternately by $c,b$ and subtracting its predecessor.

To check negativity inductively, multiply the coordinates by
$\sqrt{\delta_1},\sqrt{\delta_2}$ and divide each pair by
$\sqrt{\delta_i}$ for the colour $i$ just changed. Since
$\delta_1 b=\delta_2 c$, the scaled pairs are $(s_{j+1},s_j)$,
$j\ge0$, where
\[
 s_0=0,\quad s_1=1,\quad s_{j+2}=\sqrt n\,s_{j+1}-s_j .
\]
As $\sqrt n\ge2$, we have $s_{j+1}>s_j\ge0$, giving negative
weight at every step. The opposite half-line gives $(s_j,s_{j+1})$.
For $\lambda\ge1$ with $\lambda+\lambda^{-1}=\sqrt n$ we have
$s_j=j$ if $\lambda=1$ and
$s_j=(\lambda^j-\lambda^{-j})/(\lambda-\lambda^{-1})$ otherwise.
Thus $s_j/s_{j+1}$ increases strictly to $\lambda^{-1}$. The
unscaled slopes approach $\sqrt{c/b}/\lambda=u$ from below
and $\sqrt{c/b}\,\lambda=z$ from above.

Consecutive unscaled pairs have determinant of absolute value one
by the recursion. They belong to a common chart, so their CM
labels fill the lattice sector between them by corner addition.
The initial chart and its neighbours supply all $a\le0$ or $d\le0$,
and frozen translations give every $k,\phi$. This accounts for
all line charts, leaving precisely \eqref{line:virtual} by the
corner bijection. Expanding $\delta_2(d-ua)(d-za)$ gives the
quadratic criterion.

On the first half-line the corner heights start with $R,bR$ and
follow the same recursion as $a$, hence equal $Ra$. On the other
they equal $Td$. Adding within each chart gives $\max(0,Ra,Td)$
by \eqref{line:ratio}, also for the initial chart and its neighbours.

Transport of $e_x^*$ gives $\nu_x=0$ for primitive CMs. In each
exchange along the line exactly one numerator term has $x$-degree
zero. Starting from the initial variables, take the degree-zero
part of the exchange relation. Dividing its single numerator
term by the old variable's lowest monomial gives one monomial
up to phase for the new variable. The same holds for based
products, with coefficient one by bar invariance. In the lower and upper cones
the respective endpoints $(q,p)=(a,0),(0,d)$ have this degree,
giving \eqref{line:bottom}. Its three cases have disjoint sign
patterns, namely both coordinates nonnegative, $(-,+)$ and $(+,-)$.
Each map is injective, and undoing the column shift recovers the
original frozen coordinates.
\end{proof}

In a signed sum $F$ of distinct real members the least spectator
power survives by \eqref{line:bottom} after factoring it out.
Thus $\nu_x(F)\ge0$ implies that every summand is a global CM.

\subsection{Virtual support and degrees}
\begin{lemma}\label{line:triangle}
Every support point of a virtual member $F$ in
\eqref{line:rectangle} satisfies
\begin{align}
 c q(a-q)+b p(d-p)-bc pq&\ge0,\label{line:gauss}\\
 q/a+p/d&\le1.\label{line:tri}
\end{align}
For $w_x=1$ we have $\deg F\ge\nu_x(F)=k-\max(Ra,Td)$.
If $\nu_x(F)>0$, the weighted spectator exponent of every term
with nonnegative mutable exponents exceeds the sum of the other
two weighted exponents in every chart of $\ell$.
\end{lemma}

\begin{proof}
At a support point the Laurent coefficient is nonzero, bar
symmetric and bounded coefficientwise by \eqref{line:standard}.
The largest $v$-degree in that expression must therefore satisfy
\[
 \delta_1q(a-q)+\delta_2p(d-p)-\delta_1 b pq\ge0 .
\]
This is \eqref{line:gauss} after scaling. The quadratic criterion
of Lemma~\ref{line:fan} gives $ca/d+bd/a\le bc$.
A violation of \eqref{line:tri} requires $pq>0$ and implies
$a-q<ap/d$ and $d-p<dq/a$. Substituting both strict inequalities
in \eqref{line:gauss} gives a contradiction. The spectator
coordinate is $k-Rq-Tp$, whose minimum on the triangle is attained
at an axis endpoint. Both endpoints occur.

Normalize $w_x=1$. With $A=bp-a$ and $D=cq-d$ the actual
active exponents, \eqref{line:gauss} becomes
\[
 ad\ge AD+(a+A)^2/b+(d+D)^2/c .
\]
For $A,D\ge0$, dropping the quadratic terms in $A,D$ and
dividing by $ad$ gives
\[
 1\ge\frac{a+2A}{bd}+\frac{d+2D}{ca}
 \ge\frac{w_U(a+2A)+w_V(d+2D)}{\max(Td,Ra)}
\]
by $w_U=T/b$ and $w_V=R/c$. The same bound at $A=D=0$
holds for every virtual label by the quadratic criterion.
Hence $\deg F=k-w_Ua-w_Vd\ge k-\max(Td,Ra)$. When $k>\max(Td,Ra)$,
the full bound gives $\deg F>2(w_UA+w_VD)$ as required.
\end{proof}

\subsection{Transport between lines}
A positive sum means a finite sum with coefficients in $R_+$.

\begin{proposition}\label{line:transfer}
Every global CM is a positive sum of real members on every line.
Every virtual member of $T_\ell$ with $\nu_x>0$ is Laurent
positive in every chart and a positive sum of real members on
every other line.
\end{proposition}

\begin{proof}
Write $W[i]$ for the neighbour of $W$ in direction $i$.
Suppose that $F$ is Laurent positive in $W,W[i],W[j]$ and
that its terms in $W[i]$ satisfy
\begin{equation}\label{line:rowtest}
 h_i>0\ \Longrightarrow\ h_j\ge0 .
\end{equation}
By Lemma~\ref{line:row}, the negative $i$-rows in $W$ are
the positive $i$-powers in $W[i]$. By \eqref{line:rowtest}
these give CMs on the $i,j$ line with nonnegative $j$-exponents
in $W$. Thus every negative $j$-row in $W$ is untouched and
has nonnegative minimum $i$-degree. Factoring it in $W[j]$
preserves this minimum in the coefficient since the exchange
power has minimum zero. Positivity in $W[j]$ gives another
positive sum of line CMs. All remaining terms are CMs in $W$.

Let $S$ be a monomial chart of a global CM $F$ or any chart of
$\ell$ for a virtual $F$ as stated. A global CM is real on the
three lines through $S$. For a virtual member take either other
line through $S$, of colours $x,i$. Replace its negative $i$-rows
in $S$ by the positive $i$-powers in $S[i]$. Since $\nu_x>0$
in both charts, these and the remaining terms in $S$ are real
on the new line. Hence $F$ is Laurent positive on all three
lines by Proposition~\ref{line:corners}.

On any $i,j$ line missing $S$ let $W$ be its closest chart to $S$.
The path to $W[i]$ ends in $K,i$ with $K\notin\{i,j\}$.
Let $l$ be its first colour. At $S$ the weight $-e_l^*$ has
nonpositive maximum on a global CM and also on a virtual $F$
when $l=x$. For a virtual $F$ with $l\ne x$ use $-e_l^*-M_0e_x^*$.
Since $\nu_x>0$ and the support is finite, some $M_0\ge0$ makes
the maximum nonpositive.
The first mutation gives weight $1$, since one unchanged mutable
weight is zero and the other nonpositive. By \eqref{line:ratiochange}
the changed ratios form strictly increasing positive maxima.
Thus in $W[i]$ we have $r_i>r_K>r_j$ and $r_K>0$.

Whenever the three Laurent expansions are available, subtract
$r_K$ times the degree vector in $W[i]$. The maximum stays
nonpositive by homogeneity and $\deg F\ge0$, which follows for
virtual members from Lemma~\ref{line:triangle}. The new weights
have signs $+,0,-$ on $i,K,j$ and vanish on original frozen
variables, proving \eqref{line:rowtest}.

Induct on distance from $S$. Paths using at most two colours
are settled. In any other path the longest terminal segment
using just two colours $i,j$ has length at least two. It starts
at the closest chart $W$ of its line. Thus $W,W[i],W[j]$ are
strictly closer than the target. Their Laurent positivity gives
a positive CM sum on the terminal line by the row test, hence
Laurent positivity at the target. The test now applies on every
line missing $S$.
\end{proof}

\begin{lemma}\label{line:negative}
In a chart outside $\ell$ every term of a virtual member as in
Proposition~\ref{line:transfer} has a negative mutable exponent.
A global CM is either a monomial of the given chart or has this
same property. On a line, a local CM is either a monomial of the
given chart or has a negative active exponent in each term.
\end{lemma}

\begin{proof}
For a virtual member start at the closest chart of $\ell$ to
the target. The first mutation changes $x$. For a CM start at a
monomial chart, skipping steps that change only variables of
exponent zero. If the path ends there the CM is still a monomial.

In either remaining case give the first variable to be changed
weight one and all others weight zero. The minimum is positive
by $\nu_x>0$ or the chosen CM exponent. The first step replaces
one by $-1$ and subsequent steps give strictly decreasing negative
minima of the ratios by \eqref{line:ratiochange}. All final
mutable weights are nonpositive, so positive minimum forces a
negative exponent in each term. On a line the spectator weight
stays zero, forcing a negative active exponent.
\end{proof}

Thus in a signed sum of real members the coefficient of any
monomial with nonnegative active exponents reads off its real
coordinate. Call each real member in a variable's line expansion
a \emph{block}. If a reduced path leaves the line at its first
step, every block of the variable born at its last step has
strictly negative spectator power. Indeed the return path to
any chart of the line first changes this variable. By
Lemma~\ref{line:negative} each term there has a negative mutable
exponent. A block with nonnegative spectator power would contribute
an all-nonnegative mutable term in its monomial chart by positivity.

\section{Gluing the line bases}\label{sec:glue}

Write \([S]_\ell\) for the coordinate functional of \(S\in T_\ell\)
on \(\mathcal A_\ell\). By Proposition~\ref{line:transfer} and positive
multiplication, every word has a positive expansion in \(T_\ell\).
Let \(\mathcal D_\ell\) consist of the \emph{witnessed} virtual members,
those with \([S]_\ell W\ne0\) for some word \(W\). Put
\begin{equation}\label{glue:set}
 \mathcal B=\{\text{global CMs}\}\ \cup\ \bigcup_\ell\mathcal D_\ell .
\end{equation}

\subsection{Denominators and projected supports}
The Newton polytope of a Laurent polynomial is the convex hull of
its support. Use any chart \((U,V,x)\) of \eqref{line:B} with \(n>4\).
For a variable \(Y\) introduced at the last step of a nonempty
reduced path from it, let \((A,D,N)\) be the negatives of the
minimum exponents of \(U,V,x\). On \(\mathbb R^3\) put
\[
 H(y,y')=y^t\operatorname{diag}(\delta_i)(2I+|B|)y',
 \qquad Q_0(y)=H(y,y)/2 .
\]
The component \(\mathcal C\) of \(Q_0>0\) containing \(e_1\) is convex
and contains \(e_2,e_3\). Indeed scaling the coordinate vectors by
\(1/\sqrt{\delta_i}\) gives diagonal entries \(2\), off-diagonal
entries \(p_{ij}\) and determinant \(2(4-C)\ge0\).
The first two coordinates span an indefinite plane since \(n>4\),
so there is exactly one positive eigenvalue. Modulo the radical the
component is \(y_0>\|\mathbf y\|\) in suitable coordinates.
Two positive-norm vectors are in the same component precisely when
their pairing is positive.

\begin{lemma}\label{glue:gram}
The denominator coordinates are nonnegative, and the first colour
mutated has strictly positive coordinate. Reverse the signs of the
other two coordinates to obtain \(\mathbf d\). If \(Y\) has colour
\(i\), then \(\mathbf d\in\mathcal C\) and \(Q_0(\mathbf d)=\delta_i\).
When \(x\) changes first,
\[
 \frac{Q_0(-A,-D,N)}{\delta_3}
 =N^2-(RA+TD)N+\frac{T}{f}(D+uA)(D+zA)
\]
and
\[
 G:=gN-bD>2A,\qquad F:=fN-cA>2D,\qquad 2N>RA+TD .
\]
\end{lemma}
\begin{proof}
For each coordinate weight the first changed colour has minimum
ratio just after the first step, negative for its own coordinate
and zero for the others. By \eqref{line:ratiochange} each subsequent
minimum is attained at the latest colour and never increases. This
gives the asserted signs. Reverse the same two signs in all denominator
columns \(\mathbf d_i\). Immediately after the first step these columns
are \(e_i\). If \(r\) changed last and \(i\) changes next, the exchange
term involving \(r\) realizes all three minima, so
\(\mathbf d'_i=|b_{ri}|\mathbf d_r-\mathbf d_i\).

Their Gram matrix is \(\operatorname{diag}(\delta_i)(2I+|B_{\rm old}|)\),
where \(B_{\rm old}=(b_{ij})\) is the matrix just before the latest
mutation. Indeed this holds at the first step. The incident absolute
entries at \(r\) are unchanged, so the update preserves
\(H(\mathbf d_i,\mathbf d_r)=\delta_r|b_{ri}|\) and the norm
\(H(\mathbf d_i,\mathbf d_i)=2\delta_i\). The remaining pairing becomes
\(\delta_i(|b_{ir}||b_{rj}|-|b_{ij}|)\), as required by cyclic mutation.
Positive pairing with \(\mathbf d_r\) keeps the new column in \(\mathcal C\).
For \((-A,-D,N)\) expand the norm using \(\delta_1/\delta_3=R/g\),
\(\delta_2/\delta_3=T/f\) and \eqref{line:roots}. The three inequalities
are \(H(e_j,\mathbf d)/\delta_j>0\) in order.
\end{proof}

\begin{lemma}\label{glue:polygon}
When \(x\) changes first, the projection of the Newton polytope of
\(Y\) to the mutable coordinates is the convex hull of
\begin{equation}\label{entry:eq9}
 \begin{array}{ll}
 P_1=(-A,fN-D,-N), & P_2=(-A,F-D,RA-N),\\
 P_3=(gN-A,-D,-N), & P_4=(G-A,-D,TD-N).
 \end{array}
\end{equation}
Each distinct listed point lifts to exactly one exponent in the full
support, with coefficient one.
\end{lemma}
\begin{proof}
Specialize \(v=1\), then the original frozen variables to one.
Laurent positivity (Proposition~\ref{line:transfer} and
Lemma~\ref{setup:clear}) preserves the projected support. The exchange
relations multiplied by the old variables give the coefficient-free
recursion, since each old variable is nonzero at positive inputs.
The same recursion results from the classical pattern with principal
coefficients at this chart by setting those coefficients to one.
By \cite[Theorem 5.1, \textup{(SC$'$), (NC$'$)}]{LLS} each vertex
coefficient of the classical polynomial in the mutable variables is
a single coefficient monomial. Thus the specialization preserves
the hull and its denominator vector, and gives coefficient one at
each vertex. Each such coefficient counts all full quantum terms
over that vertex with multiplicity. Hence there is a unique lift
with coefficient \(v^j\), and bar invariance gives \(j=0\).

Write \(B_U,B_V,B_x\) for the principal columns. In the order
\(P_4,P_3,P_1,P_2\) the componentwise minimum is \((-A,-D,-N)\)
and the edge vectors are
\[
 D B_V,\quad N B_x,\quad A B_U,\quad
 (G,-F,TD-RA)=(G/b)B_V+(F/c)B_U .
\]
The order \((V,x,U)\) satisfies \cite[Lemma 3.11(1a)]{LLS}
since \(b_{Vx}=f>0,\ b_{xU}=R>0\). In the basis \(B_V,B_U\),
\(B_x=-(g/b)B_V-(f/c)B_U\) lies in the open negative quadrant
and the closing vector in the open positive quadrant by
Lemma~\ref{glue:gram}. This is the circular order of
\cite[Lemmas 3.6 and 3.11]{LLS}, proving the hull formula.
If \(A,D>0\) consecutive edges are nonparallel. Vanishing of one
or both gives a triangle or a segment, respectively, so every
distinct listed point is a vertex.
\end{proof}

\subsection{A strict weight bound}
Take a minimum chart on the line, with variables \(U,V,x\) and
parameters \(b,c,g,f,R,T\) as in \eqref{line:B}. Use \(w_x=1\). All weights in
this subsection vanish on the original frozen lattice. Write
\(\min_\theta F\) for the minimum weight on the Laurent support of \(F\).
Suppose \(n=bc>4\). Using the roots in \eqref{line:roots}, put
\[
 u<z,\qquad
 \alpha=\frac{z(R-Tu)}{z-u},\quad \beta=\frac{Tz-R}{z-u}.
\]
Then \(R=\alpha+u\beta,\ T=\alpha/z+\beta\). The inequalities
\(bR\ge 2T,\ cT\ge 2R\) give \(0<u\beta\le\alpha\le z\beta\).
Indeed \((z-u)(\alpha-u\beta)=c(R-2T/b)\) and
\((z-u)(z\beta-\alpha)=z(cT-2R)\), with positivity of
\(\alpha,\beta\) from \eqref{line:ratio}. Hence
\(b\alpha-T=\alpha/u-\beta\ge0\) and \(c\beta-R=z\beta-\alpha\ge0\). Put
\[
 \theta=(\alpha,\beta,1),\qquad
 B_*=\frac{gu\alpha\beta}{R}
     =\frac{f\alpha\beta}{Tz}=\frac{n-C}{n-4}\ge1 .
\]
Indeed \(gu/R=f/(Tz)\), and
\((R-Tu)(Tz-R)=cRT-R^2-cT^2/b\),
\((z-u)^2=c(n-4)/b\). Substitution gives the formula for \(B_*\).

\begin{lemma}\label{glue:bound}
For \(Y\) as in Lemma~\ref{glue:gram} at this minimum chart,
\(\min_\theta Y>(B_*-1)N\).
\end{lemma}
\begin{proof}
For \((\xi,\eta,r)\in\mathcal C\) put
\(L=\alpha(\xi+\eta/z)\) and \(M=\beta(u\xi+\eta)\). Since
\(L+M=R\xi+T\eta\) and \(\alpha\beta/(zB_*)=T/f\), we have
\begin{equation}\label{glue:quadratic}
 Q_0(\xi,\eta,y)/\delta_3=y^2+(L+M)y+LM/B_* .
\end{equation}
This is positive for \(y\ge r\) by addition of nonnegative
multiples of \(e_3\). At \(y=-L/B_*\) its value is
\((1-B_*)L^2/B_*^2\le0\), and likewise for \(M\). Thus
\(B_*r+L>0\) and \(B_*r+M>0\).

If \(V\) changes first, \(x\) has minimum initial ratio for \(\theta\)
by \(b\alpha\ge T,\ c\beta\ge R\). The new weight
\(\min(b\alpha,T)-\beta=T-\beta=\alpha/z\) has minimum ratio by \eqref{line:ratiochange}.
The column recursion of Lemma~\ref{glue:gram} therefore gives
\[
 \mathbf d=(-A,D,-N),\qquad
 \min_\theta Y=\alpha(D/z-A)-N=L-N>(B_*-1)N .
\]
Here the weight row immediately after the first step is
\((\alpha,\alpha/z,1)\). For a first change of \(U\), interchange
\(U,V\), \(b,c\), \(g,f\), \(R,T\), \(\alpha,\beta\) and replace
\((u,z)\) by \((1/z,1/u)\). The recursion uses only absolute entries.

If \(x\) changes first, take \((\xi,\eta,r)=(-A,-D,N)\).
The weights of \(P_1-P_2,P_3-P_4\) in \eqref{entry:eq9} are
\((c\beta-R)A,(b\alpha-T)D\ge0\), respectively. Hence
\begin{equation}\label{glue:two}
 \min_\theta Y=
 \min\big\{(g\alpha-1)N-\alpha(A+D/u),\
           (f\beta-1)N-\beta(zA+D)\big\}.
\end{equation}
Subtracting \((B_*-1)N\) gives the two positive quantities
\[
 (g\alpha/B_*-1)(B_*N+M),\qquad
 (f\beta/B_*-1)(B_*N+L),
\]
since \(g\alpha/B_*=R/(u\beta)>1\) and
\(f\beta/B_*=Tz/\alpha>1\).
\end{proof}

\begin{corollary}\label{glue:spectator}
Every witnessed virtual member has positive degree and strictly
positive spectator order.
\end{corollary}
\begin{proof}
A frozen word has only a real coordinate. Thus a witnessing word
has positive degree, inherited by every summand by homogeneity.
Positivity puts the entire support of the member in that of the word.
For \(n>4\) every mutable variable has positive minimum \(\theta\)-weight
by definition or Lemma~\ref{glue:bound}. At the corner \((-a,-d,k;\phi)\)
we obtain \(k>\alpha a+\beta d\ge\max(Ra,Td)\), using \(ua\le d\le za\).
For \(n=4\), \(R/T=c/2\) and \(d=ca/2\) give
\((T/b)a+(R/c)d=Ra=Td\), so positive degree gives the same strict
bound. Now apply Lemma~\ref{line:triangle}.
\end{proof}

\subsection{Coordinate functionals}

Proposition~\ref{line:transfer} and Corollary~\ref{glue:spectator}
give Laurent positivity of \(\mathcal B\) in every chart. A witnessed
member expands positively in real members on every other line.
On the intersection of the line algebras put \(d_S=[S]_\ell\)
for \(S\in\mathcal D_\ell\). For a global CM \(S\) fix a monomial
chart. If any mutable exponent times its degree exceeds the sum of
the other two weighted exponents, choose the line through this chart
with that spectator. Otherwise choose any line through it. Again
put \(d_S=[S]_\ell\) for this designated line \(\ell\).

\begin{lemma}\label{glue:delta}
For \(S,S'\in\mathcal B\) we have \(d_S(S')=\delta_{S,S'}\).
\end{lemma}
\begin{proof}
For virtual \(S\) this follows from transfer and independence in
\(T_\ell\). In particular all sets in \eqref{glue:set} are disjoint.
Let \(S\) be a global CM with designated chart \(t\) and line \(\ell\).
If \(S'\) is virtual on \(\ell\), use independence there. Otherwise
\(S'\) expands in real members on \(\ell\), so \(d_S(S')\) reads off
the Laurent coefficient of \(S\) at \(t\). Lemma~\ref{line:negative}
gives the result for global CMs and for virtual members on lines
missing \(t\). For a virtual member on another line through \(t\),
occurrence of \(S\) would force its spectator to dominate strictly by
Lemma~\ref{line:triangle}, making that line the designated \(\ell\).
\end{proof}

\subsection{Signed sums of real members}

Take minima for a generic weight, i.e. one with rationally
independent coordinates. Distinct real members on one line have
distinct initial exponents. Indeed transport to a chart where one
is a monomial. The other is either a different monomial or has a
negative active coordinate in every term by Lemma~\ref{line:negative}.
Transport is invertible on exponents, so even in a nonzero signed
sum just one real member supplies the initial exponent.

Write \(E=\widetilde B\) at the current chart and
\(y=\lambda E\) for the transported weight \(\lambda\) on its
columns. Take active colours \(i,j\) in the order \(b_{ij}>0\).
For an initial exponent \(r\) of a real member, the following
three sign patterns determine its corner \(\xi\) by
\eqref{line:rectangle}. The third column gives the pair of signs
of \(r_i,r_j\) to be tested below.
\[
\begin{array}{c|c|c}
 (\operatorname{sgn} y_i,\operatorname{sgn} y_j)
  &\xi &\text{signs to test}\\ \hline
 (+,+)&r+[-r_i]_+ E_i&(-,+)\\
 (-,-)&r-[-r_j]_+ E_j&(+,-)\\
 (-,+)&r&(-,-)
\end{array}
\]
Indeed the first two minima are at the ends of the \(q\)-axis and
the \(p\)-axis respectively, and the third at the corner itself.
Put \(s_i=\sqrt{\delta_i}|r_i|\). In each row, if the signs in
the third column hold, then
\begin{equation}\label{glue:exclusion}
 s_i^2+s_j^2-p_{ij}s_i s_j>0.
\end{equation}
Indeed virtuality for \(a,d>0\) is equivalent to
\(\delta_i a^2+\delta_j d^2-\delta_i b_{ij}ad\le0\)
by Lemma~\ref{line:fan}. If \eqref{glue:exclusion} fails, the
last row therefore gives a virtual corner. In the first row
\(a=-r_i,\ d=|b_{ji}|a-r_j\), so the scaled pair is
\((s_i,p_{ij}s_i-s_j)\). This reflection preserves the quadratic
form and the second entry is positive since
\(s_j(p_{ij}s_i-s_j)\ge s_i^2>0\). The second row reflects the
first entry instead. Each case would give a virtual member.

\begin{lemma}\label{glue:signed}
Let \(F\) be homogeneous of strictly positive degree and a finite
\(R_0\)-linear combination of real members on each line. If all
its designated global CM coordinates vanish, then \(F=0\).
\end{lemma}

\begin{proof}
Suppose \(F\ne0\). Root the tree at a chart minimizing the sum
of squared lengths. Choose a generic minimum weight \(\lambda\) with
\(\lambda E>0\) at the root, possible by full column rank.
We seek a chart where the initial exponent \(r\) of \(F\) has
nonnegative mutable coordinates.

\smallskip
\noindent\emph{A common update.}
In each chart let \(y=\lambda E\) for the transported weight, and set
\[
 Y_i=y_i/\sqrt{\delta_i},\qquad
 \widehat r_i=\sqrt{\delta_i}\,r_i,\qquad
 \varepsilon_i=\operatorname{sgn}Y_i .
\]
No \(Y_i\) vanishes by genericity. For mutation at \(i\), let
\(A\) have column \(i\) equal to \(-e_i+[-\varepsilon_i E_i]_+\)
and other columns unchanged from the identity. This selects the smaller
weight, so \(\lambda'=\lambda A,\ r'=Ar\) since \(A^2=I\).
Writing \(AEF^{(i)}\) for the new exchange matrix, we get
\(y'=yF^{(i)}\). Thus both \(Z=Y\) and \(Z=\widehat r\) satisfy
\[
 Z'_i=-Z_i,\qquad
 Z'_j=Z_j+\begin{cases}
 p_{ij}Z_i&\varepsilon_i b_{ij}>0,\\
 0&\varepsilon_i b_{ij}<0
 \end{cases}\quad(j\ne i),
\]
since \(\sqrt{\delta_i/\delta_j}|b_{ij}|
=\sqrt{\delta_j/\delta_i}|b_{ji}|=p_{ij}\).

After a step let \(K\) be the latest colour, \(\sigma=\varepsilon_K\),
and choose \(S\) by \(\operatorname{sgn}b_{KS}=\sigma\), leaving \(T\).
Put \(a=p_{KS},\ b'=p_{KT},\ c'=p_{ST}\) and
\(\zeta(d)=(d+\sqrt{d^2-4})/2\) for \(d\ge2\). We claim
\[
 \varepsilon_S=-\sigma,\qquad |Y_S|>\zeta(a)|Y_K|.
\]
Call the state I if \(\varepsilon_T=-\sigma\), II otherwise. The first
step gives I and \(|Y_S|>a|Y_K|\) since all root signs are positive.
Given the claim, for \(Z=(u_0,v_0,w_0)\) in order \(K,S,T\), the
update above gives the following transitions.
\[
\begin{array}{c|c|c|c|c}
\text{step}&\text{new order}&\text{new coordinates}&
  \text{incident lengths}&\text{state}\\ \hline
S&(S,K,T)&(-v_0,u_0+av_0,w_0)&a,c'&\text{same}\\
T\ \text{in I}&(T,S,K)&(-w_0,v_0+c'w_0,u_0)&c',b'&\text{II}\\
T\ \text{in II}&(T,K,S)&(-w_0,u_0+b'w_0,v_0)&b',c'&\text{II}
\end{array}
\]
Indeed for \(Y\) in the first row,
\(a|Y_S|-|Y_K|>\zeta(a)|Y_S|\) by \(a=\zeta(a)+1/\zeta(a)\).
In the other rows the two summands of the second coordinate have
the same sign. This proves the claim and the state transitions by
induction.

Now take \(Z=\widehat r\). In I, \(S,T\) have common column sign
\(-\sigma\) and \(\operatorname{sgn}b_{ST}=\sigma\).
For \(v_0\ge0,\ w_0=-r_0<0\), the first two rows of the sign
table and \eqref{glue:exclusion} give
\begin{equation}\label{glue:sides}
 v_0<r_0/\zeta(c')\quad\text{or}\quad v_0>\zeta(c')r_0 ,
\end{equation}
the first alternative being automatic for \(v_0=0\).
In II, ordering \(S,T\) by their positive edge gives signs \((-,+)\).
For \(v_0=-s,\ w_0=-t\) with \(s,t>0\), the last row yields
\(t<s/\zeta(c')\) or \(t>s\zeta(c')\).

\smallskip
\noindent\emph{From the root to state II.}
At any chart the degree is a positive multiple of the dot product
of the scaled coordinates with the three opposite lengths, by
Lemma~\ref{line:numeric}. If a root coordinate is negative, choose
an oriented edge \(i\to j\) with \(b_{ij}>0\) on which the
coordinates are \((-r_0,s)\), \(r_0>0,\ s\ge0\). Such an edge
exists by positive degree. Put \(A_1=p_{ij}, B_1=p_{jk}, C_1=p_{ki}\)
for the remaining index \(k\). The first row of the sign table gives
\(s<r_0/\zeta(A_1)\) or \(s>\zeta(A_1)r_0\).

In the latter case mutate \(i\), giving \((r_0,s-A_1r_0)\)
on the two colours, now \(K,S\). When the second coordinate is
still negative its magnitude \(r_1=A_1r_0-s\) satisfies
\(0<r_1<r_0/\zeta(A_1)\). Thus the positive coordinate is
greater than \(\zeta(A_1)r_1\). Repeating the step at \(S\)
preserves I, leaves the third coordinate fixed, and reduces the
square of the negative magnitude strictly as long as it is present.
This square is a positive integer. Eventually the two coordinates
are nonnegative. If necessary we are then in I with
\((u_0,v_0,-r_0)\), \(u_0,v_0\ge0,\ r_0>0\), reusing \(r_0\)
for the remaining negative magnitude.

In the former case the third coordinate must be nonnegative.
Otherwise positive degree gives \(C_1s>B_1r_0\), whereas root
minimality gives \(B_1/C_1\ge2/A_1\ge1/\zeta(A_1)\).
Use the provisional order \((K,S,T)=(k,j,i)\). The coordinates
are \((u_0,s,-r_0)\) with \(u_0\ge0\). For the next step at
\(S=j\) the root update is exactly the \(S\)-row above, entering
I, and \(ac'\ge2b'\) by root minimality.

In I we have \(ac'\ge2b'\) along these paths. Just after the
first mutation \(c'\ge ab'/2\), whence the assertion since
\(a\ge2\). At a change of \(S\) the pair \((b',c')\) becomes
\((c',ac'-b')\), preserving the inequality since
\(a(ac'-b')\ge a^2c'/2\ge2c'\). We now reach II
with coordinates satisfying
\begin{equation}\label{glue:region}
 (m,x_0,y_0)_{K,S,T},\qquad m>0,\qquad
 x_0>-m/\zeta(a),\qquad y_0>-m/\zeta(b').
\end{equation}
Indeed, starting at \((u_0,v_0,-r_0)\) as above, we have
\(c'u_0+b'v_0>ar_0\). If \(v_0>\zeta(c')r_0\), changing
\(T\) gives \((r_0,v_0-c'r_0,u_0)\) as required, using
\(\zeta(c')+\zeta(c')^{-1}=c'\).
Otherwise \(v_0<r_0/\zeta(c')\) by \eqref{glue:sides}. This
also covers the provisional root order. Change \(S\) to obtain
\((-v_0,u_0+av_0,-r_0)\) in I with new opposite length
\(c''=ac'-b'\) at the first colour. Since
\[
 \zeta(c'')\ge c''/2\ge ac'/4\ge c'/a,\qquad
 c'(u_0+av_0)>ar_0+c''v_0,
\]
we have \(u_0+av_0>r_0/\zeta(c'')\). Applying
\eqref{glue:sides} again yields \(u_0+av_0>\zeta(c'')r_0\).
Now change \(T\), giving \((r_0,u_0+av_0-c''r_0,-v_0)\)
with incident lengths \(c'',c'\). Both strict bounds in
\eqref{glue:region} follow.

\smallskip
\noindent\emph{Descent in II.}
Choose a negative coordinate of largest magnitude \(s\) among the
last two in \eqref{glue:region}, if any. Let \(d\) be its edge
length to \(K\) and let \(w\) be the other coordinate.
The exclusion in II gives \(w>-s/\zeta(c')\), also true if \(w\ge0\).
Mutating the chosen colour gives \((s,m-ds,w)\) with incident
lengths \(d,c'\). As \(s<m/\zeta(d)\), we have
\(m-ds>-s/\zeta(d)\). This preserves \eqref{glue:region} and
strictly decreases the positive integer \(m^2\), so the descent stops.

In the resulting chart \(r\), including its frozen coordinates, defines
a global CM \(S\). Its initial exponent agrees with that of \(F\),
hence still agrees in the chart fixed for \(d_S\). Only one real
member of the designated line can supply this initial exponent.
It must be \(S\), contradicting \(d_S(F)=0\).
\end{proof}

\subsection{The algebra of witnessed members}

\begin{proposition}\label{glue:algebra}
The set \(\mathcal B\) is a strongly positive basis of an algebra
\[
 \mathcal A\ \subseteq\
 \mathcal H=\bigoplus_{S\in\mathcal B} R_0 S\
 \subseteq\ \mathcal U .
\]
Each word \(W\) in the generators of \(\mathcal A\) has a finite positive
expansion in \(\mathcal B\) with coefficients \(d_S(W)\).
\end{proposition}

\begin{proof}
Independence follows from Lemma~\ref{glue:delta}. Let \(F\) be
homogeneous of positive degree with positive expansions on all lines
in which every virtual summand is witnessed. If \(d_S(F)\ne0\),
positivity gives support inclusion for \(S\) in \(F\) on the
designated line. Transporting maximum weights by
\eqref{line:weightchange} yields \(\max_\xi S\le\max_\xi F\) for
every weight \(\xi\) in any fixed chart. Thus all such \(S\) are
supported on the finitely many lattice points of the Newton polytope
of \(F\). They are independent over \(\mathbb Q(v)\) by clearing
denominators, so there are finitely many.

By transfer and Lemma~\ref{glue:delta},
\(F-\sum_S d_S(F)S\) has only real summands on each line and
all its designated CM coordinates vanish. It is homogeneous of
the same degree by support inclusion. Lemma~\ref{glue:signed}
gives zero. This applies to every word of positive degree, and
words of degree zero are frozen monomials up to phase.

For \(S_1,S_2\in\mathcal B\), choose words \(W_i\) containing \(S_i\)
in their expansions, using a defining product for a global CM.
Each \(S\in\mathcal B\) expands positively on every line. By positive
multiplication there, \(W_1W_2\) witnesses every virtual summand of
\(S_1S_2\). The same argument therefore gives a positive expansion
of \(S_1S_2\), the degree-zero case again being a frozen product.
This proves both inclusions and closure. Bar invariance comes from
the line bases. With these fixed, \eqref{glue:set} is unchanged
on rerooting.
\end{proof}

Consequently \(\mathcal A=\mathcal H\) holds precisely when, with the
spectator power and all frozen indices retained, we have
\[
 \textup{(E)}\qquad
 S\in\mathcal D_\ell\quad\Longrightarrow\quad S\in\mathcal A
 \qquad\text{for every line }\ell .
\]

\section{The case of invariant four}\label{sec:critical}

Let \(C=4\). At a chart minimizing the sum of squared lengths
choose a line \(\ell_0\) with \(bc=4\) by Lemma~\ref{line:numeric}.
The other two lengths are constant and equal along this line.
Writing \(b/2=e/h\) in lowest terms, \(bR=2T,\ cT=2R\) give
\(T/R=g/f=e/h\), so for positive integers \(s,t\)
\[
 b=2e/h,\quad c=2h/e,\quad R=hs,\quad T=es,\quad
 g=et,\quad f=ht,\qquad (e,h)\in\{(1,1),(2,1),(1,2)\}.
\]
Put \(m=Rg=Tf=ehst\ge4,\ k=m/s\), and denote corner height by \(K\).
Give \(U,V,x\) degrees \(hs/2,es/2,1\) and second degrees
\(0,0,1\) modulo \(s\), with both degrees zero on original frozen
variables. Denote the first degree by \(D\). Both rows kill the
exchange columns. Under mutation a degree row \(d\) becomes \(dE\),
which kills \(E\widetilde B F\) in the notation of Section~\ref{sec:setup}.
Indeed the right side of the exchange multiplied by the old variable
is homogeneous. Decompose the new variable by degree in the initial
torus. Cancellation of the homogeneous old variable proves homogeneity
also modulo \(s\), and \(E^2=I\) gives the claim. Thus by induction
the degrees agree across charts, and Proposition~\ref{line:corners}
gives homogeneity of local members for both gradings.

\subsection{Two adjacent charts}
Index the charts on the line by \((U_i,U_{i+1},x)\), where \(U_0=U\)
and \(U_1=V\). Let \(O_i\) be the variable obtained by mutating \(x\) at
this chart. The \(x^0\) term of \(U_i\) is a single based monomial.
Its first two exponents are
\[
 v_{2j}=(1-2j,cj),\qquad v_{2j+1}=(-bj,1+2j)\quad (j\in\mathbb Z).
\]
Indeed the terms free of \(x\) give \(v_{2j}+v_{2j+2}=c v_{2j+1}\)
and \(v_{2j-1}+v_{2j+1}=b v_{2j}\), with the two initial unit vectors.
Set \(n(a,d)=ha+ed\). On \(v_i=(a,d)\) the value of \(n\) alternates
between \(h\) and \(e\), and \(ed/n(a,d)=i\). Consecutive vectors have
determinant one. Thus each lattice point of \(n>0\) occurs as the
lowest pair of exactly one primitive CM up to original frozen translation.
The origin corresponds to the unit. Restoring the frozen indices gives
distinct complete exponents, as in Lemma~\ref{line:fan}.

In \(S=(U,V,O_0)\) call the row of highest \(O_0\)-exponent the
leading row. For \(Y\ne0\) Laurent in both charts this exponent
is \(p(Y)=-\nu_x(Y)\) by Lemma~\ref{line:row}. The second grading on
\(S\) has weights \(0,0,-1\), so the \(O_0\)-exponents of a homogeneous
element are congruent modulo \(s\).

\begin{lemma}\label{crit:unit}
A word in generators omitting \(x\) has a single monomial in its leading
row, with coefficient a power of \(v\). In particular, the mutable part of
the leading exponent of \(O_i\) in \(S\) is \((-iet,iht,1)\).
\end{lemma}
\begin{proof}
The exchange for \(xO_i\) uses powers \(g,f\) of \(U_i,U_{i+1}\)
for even \(i\), and \(f,g\) for odd \(i\), by \(cg-f=f,\ bf-g=g\)
in the mutation rule.
Substituting \(v_i,v_{i+1}\), the lowest \(x\)-row of \(O_i\)
has two terms with unit coefficients and active exponents
\[
 (-iet,iht)+(g,0),\qquad (-iet,iht)+(0,f).
\]
By Lemma~\ref{line:row} this row is \(B_i O_0\) with \(B_i\)
Laurent in the unchanged variables. Its \(U\)-width equals that of
\(O_0\), so additivity of extrema gives \(B_i\) a single \(U\)-degree.
The minimum \(U\)-parts of \(B_i O_0\) and \(O_0\) are each a single
full monomial with unit coefficient. Dividing them shows that \(B_i\)
is such a monomial, proving the assertion for \(O_i\).

Each \(U_i\) has a single lowest term of \(x\)-degree zero, unchanged
in \(S\). On leaving the line the ratio of \(x\)-order to degree
becomes uniquely smallest at the latest variable, and remains so by
\eqref{line:ratiochange}. Hence just one exchange term contributes
to the highest \(O_0\)-row at the next step. Dividing it by the
leading monomial of the old variable proves the assertion inductively
for all generators other than \(x\), and multiplication gives the result.
\end{proof}

\subsection{The affine threshold}
A virtual label on \(\ell_0\) has the form \((er,hr,K;\phi)\), \(r\ge1\).
Its degree and spectator order both equal \(K-ehsr\). Put
\[
 \tau=\begin{cases}s-2& k=1,\\ s& k\ge2.\end{cases}
\]
\begin{proposition}\label{crit:threshold}
A virtual member on \(\ell_0\) is ordinary precisely when \(D\ge\tau\).
Every word witnessing it has degree at least \(\tau\).
\end{proposition}
\begin{proof}
For \(D=s\) take the product
\[
\begin{array}{c|ccc}
(e,h)&(1,1)&(2,1)&(1,2)\\ \hline
 &U_0U_{r+2}&U_0U_{2r+2}&U_1U_{-2r-1}.
\end{array}
\]
Both factors have degree \(s/2\), and the sum of their active labels
is \((er,hr)\). Indeed the denominator pairs start at
\((-1,0),(0,-1)\). The alternating recurrence in Lemma~\ref{line:fan}
gives \((i-1,i-2)\) for \(i\ge2\) in the first case, and
\((2j-1,j-1),(4j,2j-1)\) at \(2j,2j+1\) for \(j\ge1\) in the second.
The third follows by \(i\mapsto1-i\) and exchange of colours.
The sum label has unit coefficient, and all other virtual outputs
have smaller \(r\) by the corner shifts. Positivity and
\(\nu_x(U_i)=0\) make every real output a global CM. Subtract these
and the smaller virtual members by induction, then divide by the unit.
Frozen translations and multiplication by \(x\) give every \(D\ge s\).

If \(k=1\) then \(e=h=t=1,\ m=s\). Compare the words
\(F_j=O_0O_{j+2}\) and \(G_j=O_1O_{j+1}\) for \(j\ge0\). Their leading
terms \(v^a M_S(A),v^b M_S(B)\) have identical mutable exponents by
Lemma~\ref{crit:unit}. Subtract
\(v^{a-b-\Lambda_S(A-B,B)}M_S(A-B)G_j\) from \(F_j\).
The resulting order is at least \(s-2\) by the second grading.
Up to original frozen factors and powers of \(v\), the two terms of
\(O_i\) are \(x^{-1}U_i,x^{-1}U_{i+1}\). The second labels of
\(U_0,U_1,U_i\) for \(i\ge2\) are respectively \(0,-1,i-2\).
Thus \(x^{-2}U_0U_{j+3}\) has sum label pair \((j+1,j+1)\).
The other three choices in \(F_j\) have second label at most \(j\),
and all choices in \(G_j\) have second label at most
\(\max(-1,0)+\max(j-1,j)=j\), including \(j=0\).
Frozen translation leaves this pair unchanged. Corrections subtract
\((2p,2q)\) with \(p,q\ge0,\ p+q>0\), so the stated virtual label
retains its unique unit coefficient. Every other virtual label on
the ray has smaller parameter. All virtual members occurring in the
difference have order equal to their degree \(s-2\).
Its real part therefore has order at least \(s-2\), hence is ordinary
by Lemma~\ref{line:fan} and the observation following it. Induction
from \(j=0\) and translation by frozen units and nonnegative powers
of \(x\) give all \(D\ge s-2\).

Conversely every mutable variable other than \(x\) has degree
at least \(\tau/2\). Indeed the \(U_i\) have degrees at least \(s/2\)
and the \(O_i\) have degree \((m-2)/2\), both at least \(\tau/2\).
For \(m=4\) all lengths stay constant. For \(m>4\) the first step off
\(\ell_0\) makes \(m-2>\sqrt m\) the unique largest length. Each
subsequent reduced step replaces a smaller length \(a\) by one at
least \(2M-a>M\), where \(M\) is the current maximum. Degrees for
a fixed colour are proportional to opposite lengths by
Lemma~\ref{line:numeric}. Hence a word of degree below \(\tau\)
contains at most one mutable letter other than \(x\). Its expansion
is real by Proposition~\ref{line:transfer}, since \(x\) only translates
local exponents. Projecting to the given degree proves necessity.
\end{proof}

\subsection{The other lines}
If \(m=4\) every line is affine, so Proposition~\ref{crit:threshold}
applies to each. Suppose now \(m>4\). Define
\[
 \rho=\frac{m-\sqrt{m(m-4)}}2,\qquad \alpha=\rho/s,\qquad
 2D_*(p)=(m-2)p-s\lfloor\alpha p\rfloor\quad(p\in\mathbb Z_{>0}).
\]
Here \(1<\rho<2\), and \(\alpha\) is irrational since
\((m-3)^2<m(m-4)<(m-2)^2\).
If the opposite lengths are \(z_i=2\cosh t_i\), \(t_i\ge0\), the
invariant equation interchanges the two possibilities
\(t_i=t_j+t_l,|t_j-t_l|\) under mutation at \(i\). Indeed the
two roots of \(Z^2-z_jz_lZ+z_j^2+z_l^2-4\) are
\(2\cosh(t_j+t_l)\) and \(2\cosh(t_j-t_l)\), by the addition
formulas, and their sum is \(z_jz_l\).
The weights \(H_i=\sqrt{\delta_i}\exp(-t_i)\), with frozen weight zero,
therefore obey the minimum exchange rule. Indeed for \(t_j\ge t_l\)
\[
 \min(z_l e^{-t_j},z_j e^{-t_l})=e^{-t_j-t_l}+e^{-t_j+t_l},
 \qquad |b_{ji}|=\sqrt{\delta_i/\delta_j}\,z_l.
\]
All monomials in a generator word containing a mutable letter have
strictly positive weight. In \(S\) the three parameters are
\(y,y,2y\) with \(2\cosh y=\sqrt m\). Thus
\(H/\sqrt{\delta_3}=(hs\rho/m,es\rho/m,\rho^2/m)\).
For a term with mutable exponent \((a,d,p)\) and \(p>0\) this gives
\[
 n(a,d)>-\alpha p,\qquad 2D=sn(a,d)+(m-2)p,\qquad D\ge D_*(p).
\]
For \(p>s\) one has \(2D_*(p)-2D_*(p-s)\ge s(m-4)>0\),
since the two floors differ by at most two.

For each \(p>0\) there is a CM \(Z_p\) with a single leading term of
pole order \(p\) and degree \(D_*(p)\). To see this, choose the active
variable of degree \(s/2\) in \(S\) and alternate it with \(O_0\).
The absolute exchange entries in the column of this variable and the
column of \(O_0\), restricted to that pair, are respectively \(s,k\).
They remain so along the alternating path.
By the strict choice of term in Lemma~\ref{crit:unit}, the pairs
\((n,p)\) of leading exponents obey
\[
 A_0=(1,0),\quad B_1=(0,1),\quad
 A_j=sB_j-A_{j-1},\qquad B_{j+1}=kA_j-B_j.
\]
In \(A_0,B_1,A_1,B_2,\ldots\) consecutive determinants are one.
The second coordinates start at \(0,1,s,m-1\) and increase
within each parity by the two-step recurrence with polynomial \(T^2-(m-2)T+1\). The linear form \(n+\alpha p\)
takes values \((\rho-1)^j(1,\alpha)\) on \((A_j,B_{j+1})\),
by induction from \(\rho^2=m(\rho-1)\). Thus the ratios \(n/p\)
decrease to \(-\alpha\), since \(0<\rho-1<1\). The point
\((-\lfloor\alpha p\rfloor,p)\) has larger ratio, so it is a
nonnegative integral combination of two adjacent columns. Their
variables belong to one chart and give \(Z_p\).

Let \(W\) witness a virtual member \(Y\) on a different line. By Proposition~\ref{line:transfer} the member \(Y\) has only real
coordinates on \(\ell_0\). Its coefficient in the expansion of \(W\)
in Proposition~\ref{glue:algebra} is nonzero. Each summand is Laurent
positive in \(S\), so the support of \(Y\) there lies in that of \(W\).
The two degrees agree with those of \(W\). For \(p(Y)\le0\), the
observation following Lemma~\ref{line:fan} gives ordinariness. Otherwise \(D\ge D_*(p(Y))\).
We remove the positive rows of \(Y\) using homogeneous ordinary words.

If the current top exponent is \(p>0\) and \(D>D_*(p)\), subtract the
leading exponent of \(Z_p\) from any exponent in that row. The resulting
pair has \(n=2(D-D_*(p))/s>0\), so a primitive CM on \(\ell_0\) realizes
it. Multiply \(Z_p\) by this CM and translate by the required original
frozen unit and phase. Its unique leading term matches the specified
monomial. Subtract the whole current coefficient times this product.
After the row has been removed, the next positive exponent is at most
\(p-s\), where the strict inequality for degrees still holds.

Equality \(D=D_*(p)\) can arise only at the first row. The witnessing
word cannot have a higher exponent, by the congruence of exponents
and the strict increase of \(D_*\) at steps of \(s\). Hence \(p(W)=p\).
When \(W\) omits \(x\), its leading row consists of a single term
with unit coefficient by Lemma~\ref{crit:unit}. By support inclusion
this is the only possible exponent in the leading row of \(Y\).
We subtract the corresponding scalar multiple of \(W\).
If \(W\) contains \(r>0\) copies of \(x\), their deletion gives
degree \(D-r\) and pole order \(p+r\). Hence the new leading pair
has \(n=-\lfloor\alpha p\rfloor-rk\). Positivity of the transported
weight gives
\[
 1>\alpha p-\lfloor\alpha p\rfloor>r(k-\alpha)
   =rk(1-\rho/m)>3rk/5 .
\]
Thus \(r=k=1\) and \(\alpha=(1-\sqrt{1-4/m})/2<1/3\).
The fractional part of \(\alpha p\) exceeds \(1-\alpha>2\alpha\),
so \(p\ge3\) and \(\lfloor\alpha(p-1)\rfloor=\lfloor\alpha p\rfloor\).
Hence \(D_*(p-1)+(m-2)/2=D_*(p)\). Since \(e=h=t=1\), the leading
pair \((a_0,d_0)\) of \(Z_{p-1}\) and the desired pair \((a,d)\)
satisfy \(a_0+d_0=a+d\). The unique leading term of
\(O_{a_0-a}Z_{p-1}\) therefore has pair \((a,d)\).
As before, match each full exponent by frozen translation and phase.
Both degrees are read from the matched exponent, so each cleared row
leaves only smaller exponents in the same residue class.

The final remainder has nonnegative order. Every virtual member
occurring in it comes from one of the subtracted words and is ordinary by
Proposition~\ref{crit:threshold}. Each such member has positive order. After removing
these members the real part is ordinary by the distinct lowest
monomials on \(\ell_0\). This proves \textup{(E)} for \(C=4\).

\section{Line minima for \texorpdfstring{\(C<4\)}{C less than four}}\label{sec:notation}
Henceforth \(C<4\), so \(C\le3\) and \(n,X,P\ge5\) by Lemma~\ref{line:numeric}.
Fix a line \(\ell\) and a chart \(C_0=(U,V,x)\) minimizing the sum
of squared lengths on it. Index the charts by signed distance from
\(C_0\), positive towards mutation of \(V\), negative towards
mutation of \(U\). Mutation of \(x\) at \(C_j\) gives the chart \(S_j\)
and the \emph{first neighbour} \(O_j\). Call the last variable \(Y\)
introduced by a reduced path leaving \(\ell\) at \(C_j\) an
\emph{outside variable} with \emph{entry chart} \(C_j\). Its entry
is positive, central or negative according as \(j>0,j=0\) or \(j<0\).
Fix such a path for each \(Y\). The weight \((0,0,1)\) stays constant
on \(\ell\), becomes \((0,0,-1)\) on leaving it and gives each
subsequent new variable negative weight by \eqref{line:ratiochange}.
Thus \(N=-\nu_x(Y)>0\) throughout \(\ell\).

Use \eqref{line:B}, writing \(\doteq\) to omit original frozen
monomials and powers of \(v\) in each summand. Thus
\[
 UU'\doteq V^c+x^R,\qquad VV'\doteq U^b+x^T,\qquad
 xO_0\doteq U^g+V^f .
\]
For numerical subscripts \(y>4\), put
\[
 \chi=\frac{bfR}{n}=\frac{gT}{b}=\frac{fR}{c},\qquad
 \nu_y=\frac{1+\sqrt{1-4/y}}2,\qquad \epsilon_y=1-\nu_y.
\]
By \(bfR=cgT\) we have \(XP=n\chi^2\) and
\(n(\chi-1)=X+P-C>0\). Line minimality gives
\(X/\chi=bR/T\ge2\) and \(P/\chi=cT/R\ge2\).
Mutation at \(x\) replaces \(\sqrt n\) by
\(\sqrt{XP}-\sqrt n=(\chi-1)\sqrt n\), at least \(\sqrt n\)
precisely for \(\chi\ge2\).

Set
\[
 \begin{gathered}
 u=c\epsilon_n,\qquad z=c\nu_n,\qquad \rho=z/u,\qquad
 w=\frac{R-Tu}{z-u},\qquad \beta=T-w,\qquad\alpha=zw,\qquad t=\beta/w,\\
 \mu=\frac{4-C}{n-4},\qquad B_*=1+\mu,\qquad
 J=\min_{y\in\{R,T\}}\left(y+\frac{w\beta(z-u)}{y}\right).
 \end{gathered}
\]
The slopes \(u,z\) of \eqref{line:roots} satisfy
\(\rho=bz-1\) and \(n=\rho+2+\rho^{-1}\).
By the calculation preceding Lemma~\ref{glue:bound},
\[
 R=zw+u\beta,\qquad T=w+\beta,\qquad fw\beta/T=B_*.
\]
These identities and \(w,\beta>0\) hold at every chart of \(\ell\).
At \(C_0\) the bounds \(2/b\le R/T\le c/2\) give \(1\le t\le\rho\).

For a label \((a,d,k;\phi)\) put
\[
 \begin{aligned}
 L&=d-ua,& M&=za-d,&m&=k-\alpha a-\beta d,\\
 r_R&=k-Ra=m+\beta L,&r_T&=k-Td=m+wM .
 \end{aligned}
\]
Call \(r_R,r_T\) the first and second face values. Here \(M\)
without an argument denotes the linear form. The \emph{margin} \(m\)
is the weight of the corner for \(\theta=(\alpha,\beta,1)\), with
original frozen weights zero. By Lemmas~\ref{line:fan} and
\ref{line:triangle}, translating primitive CMs by spectator powers,
\[
 \nu_x=k-\max(0,Ra,Td)=\min(k,r_R,r_T).
\]
Call the label \emph{effective} when \(\nu_x\ge0\). In the virtual
sector \(L,M>0\) since \(u,z\) are irrational, so \(m\ge0\) implies
\(\nu_x>0\). Each block of \(Y\) contributes its corner to the support
of \(Y\) by Proposition~\ref{line:transfer}, hence has \(m>\mu N\)
by Lemma~\ref{glue:bound}.

The \emph{mirror} interchanges the active colours. Its substitutions are
\[
\begin{array}{c|c|c|c|c}
 (U,V,j)&(b,c,g,f,R,T)&(u,z)&(w,\beta,\alpha,t)&(a,d,L,M,r_R,r_T)\\ \hline
 (V,U,-j)&(c,b,f,g,T,R)&(1/z,1/u)&(u\beta,\alpha,\beta,\rho/t)&
 (d,a,M/z,L/u,r_T,r_R).
\end{array}
\]
The mirror fixes \(x,k,\phi\). Substituting in \(R=zw+u\beta\)
and \(T=w+\beta\) gives the table and preserves
\(w\beta(z-u),J,m,\rho,\mu\). After the interchange, negate all
exchange columns, including the frozen rows, to restore \eqref{line:B}.
Thus \(-qE_1+pE_2\) becomes \(-pE'_1+qE'_2\) in the new columns.
In quantum identities we negate the form and reverse products by
passing to the opposite algebra. For supports we may also permute
factors by Lemma~\ref{cost:support} below.

\section{Supports at the entry chart}\label{sec:entry}

At any chart \((H,W,x)\) on \(\ell\) use the parameters there in
the orientation of \eqref{line:B}. Normalize the symmetrizer by
\(d_i=\delta_i/\delta_3\), so \(d_H=R/g,\ d_W=T/f,\ d_x=1\).
As \((w/T)(\beta/T)=B_*/P>1/P\) and \(w+\beta=T\),
both \(w/T,\beta/T\) belong to \((\epsilon_P,\nu_P)\).
Also \(ug<f<zg\) since \(u<R/T<z\) and \(f/g=uzT/R\).

\subsection{Denominator vectors}

Let \(Y\) have entry chart \((H,W,x)\) and denominator vector
\((A,D,N)\) there. Put
\begin{equation}\label{entry:eq1}
 Q(A,D,N)=N^2-(RA+TD)N+(T/f)(D+uA)(D+zA).
\end{equation}

\begin{lemma}\label{entry:den}
If $Y$ has colour $i$, then $A,D\ge0$, $N>0$, and
\begin{align}
 Q(A,D,N)&=d_i,\qquad 2N>RA+TD, \label{entry:eq2}\\
 G:=gN-bD&>2A,\qquad F:=fN-cA>2D,\label{entry:eq3}\\
 D+zA&<f\beta N/T,\qquad D+uA<f\epsilon_P N.\label{entry:eq4}
\end{align}
If the path has length at least two, then $A+D\ge1$. A coordinate $A$ or $D$ is positive precisely when the
corresponding colour occurs on the path.
\end{lemma}

\begin{proof}
Lemma~\ref{glue:gram} gives the signs and
\eqref{entry:eq2}--\eqref{entry:eq3}. Divide the denominator vector
of each colour \(i\) by \(\sqrt{d_i}\), obtaining \(s_i\). Just after
the first mutation \(s_x=e_x\) dominates \(s_i=-e_i/\sqrt{d_i}\)
for \(i=H,W\) componentwise. If \(l\) changed last and \(k\) changes
next, the column recurrence in that lemma gives
\[
 s'_k=p_{lk}s_l-s_k\ge(p_{lk}-1)s_l\ge s_l
\]
by induction, since \(p_{lk}\ge\sqrt5\). Thus each coordinate of
the latest vector vanishes until its own colour changes, then
remains positive.

Put \(\xi=RA,\ \eta=TD\). Expanding \eqref{entry:eq1} gives
\begin{equation}\label{entry:binary}
\begin{aligned}
 4Q&=(2N-\xi-\eta)^2-\mathcal D(\xi,\eta),\\
 \mathcal D(\xi,\eta)&=(1-4/X)\xi^2+2(1-2/\chi)\xi\eta+(1-4/P)\eta^2 .
\end{aligned}
\end{equation}
The determinant \(4(4-C)/(XP)>0\) makes \(\mathcal D\) positive
definite. Thus \eqref{entry:eq2} gives
\(2N>\xi+\eta+\sqrt{\mathcal D(\xi,\eta)}\).

Put \(l_0=D+uA\le h_0=D+zA\). Since
\(\beta l_0+wh_0=RA+TD\) and \(w\beta=B_*T/f\),
\begin{equation}\label{entry:factor}
 (\beta l_0-B_*N)(wh_0-B_*N)=B_*(Q+\mu N^2)>0 .
\end{equation}
Both factors are negative by \eqref{entry:eq2}. Thus
\(h_0<f\beta N/T\) and \(l_0<fwN/T\). The coefficient
\(Tl_0/f-wN\) of \(h_0\) in \(Q\) is negative, so setting \(h_0=l_0\)
gives
\[
 0<Q\le (T/f)(l_0-f\epsilon_P N)(l_0-f\nu_P N).
\]
As \(w/T<\nu_P\), this forces \(l_0<f\epsilon_P N\).
\end{proof}

For \(y=X,P\) put \(a_y=1/\nu_y\) and
\(\kappa_y=(1+(1-2/\chi)/\sqrt{1-4/y})/2\).
Positive definiteness gives \(0<\kappa_y<1\). We shall use
\begin{equation}\label{entry:tangent}
 N>\nu_X\xi+\kappa_X\eta,\qquad
 N>\nu_P\eta+\kappa_P\xi,\qquad
 \frac{\kappa_y}{\nu_y}=\frac{1-a_y/\chi}{1-2a_y/y}.
\end{equation}
Indeed Cauchy--Schwarz applied to \(\mathcal D\) and the first
coordinate vector gives
\(\sqrt{\mathcal D(\xi,\eta)}\ge
 \sqrt{1-4/X}\,\xi+(1-2/\chi)\eta/\sqrt{1-4/X}\).
Use \eqref{entry:binary} and \(2N>\xi+\eta\), then interchange the
axes. The identity follows from \(1-2a_y/y=2\nu_y-1\).

\subsection{Bounds in the extended lattice}

\begin{proposition}\label{entry:columns}
The projected exponent $(-A,fN-D,-N)$ has a unique lift $P_*$ in
the support of $Y$, with coefficient one. Every exponent is of the form
\begin{equation}\label{entry:eq5}
 \begin{gathered}
 P_*+\widetilde B(p,-q,-s)^t,\qquad p,q,s\in\mathbb Z,\qquad
 0\le s\le N,\\
 0\le q\le f\epsilon_P s,\qquad
 0\le p\le g\epsilon_X(N-s).
 \end{gathered}
\end{equation}
Writing $E_x$ for the full column of $x$, the exponent $P_*-N E_x$
is the unique lift of
$(gN-A,-D,-N)$ and also has coefficient one.
\end{proposition}

\begin{proof}
For a minimum weight \(\lambda\) on the full lattice set
\(y_i=\lambda E_i\). Matrix mutation and \eqref{line:weightchange} give
\[
 y'_k=-y_k,\qquad y'_j=y_j+[\operatorname{sgn}(y_k)b_{kj}]_+y_k
 \quad(j\ne k).
\]
Full column rank of \(\widetilde B\) allows arbitrary \(y_i\).
Take \(y_x=-1,\ y_H>0,\ y_W<T\nu_P\). The first exchange selects
\(W^f\) with its frozen factor, giving column weights
\((y_H,y_W-T,1)\) in order \(H,W,x\).

Write \(\zeta_i=y_i/\sqrt{d_i}\) in each chart. With \(l\) the
latest colour, for each \(k\ne l\) we have
\[
 \operatorname{sgn}\zeta_k=-\operatorname{sgn}b_{lk},\qquad
 \zeta_l\zeta_k<0\ \Longrightarrow\
 |\zeta_l|\le r|\zeta_k|,\qquad
 r+r^{-1}=\sqrt{|b_{lk}b_{kl}|},\quad r>1 .
\]
Initially only \(W\) needs the ratio bound, given by
\(T(1-\nu_P)=\sqrt{T/f}/r\). The sign condition selects the term
involving \(l\) at mutation of \(k\). The third weight stays fixed
while \(\zeta'_l=\zeta_l+(r+r^{-1})\zeta_k\) has the sign of
\(\zeta_k\) and magnitude at least \(|\zeta_k|/r\).
Thus \(\zeta'_k=-\zeta_k\) has the sign of the third weight. Since
the cycle reverses, this proves both conditions inductively.

Each selected term has a unique minimizing monomial by induction.
In the exchange product its initial form is the product of the
initial forms of the old and new variables. Dividing by the old
monomial therefore gives a single new monomial. Its projection is
\((-A,fN-D,-N)\), since this linear function of the denominator
vector gives \(e_H,e_W,(0,f,-1)\) after the first step and follows
the same recurrence. Lemma~\ref{glue:polygon} identifies the full
exponent \(P_*\) and its coefficient. The mirror selects the other
endpoint. The difference of full exponents starts at \(-E_x\)
for the new variable and zero for the others, then follows the
recurrence of \(N\), giving \(-NE_x\).

Freeze the unused colours and grade the initial torus by the
quotient of its exponent lattice by the span of the remaining exchange columns. If the
degree map \(D_0\) kills these columns, the exchange numerator is
homogeneous. So is the new variable, since multiplication by the
old one is injective and shifts all degrees equally. The induced
map \(D_0E\) kills the mutated columns \(E\widetilde B F\) since
\(E^2=I\) in Section~\ref{sec:setup}. Thus support differences are
integral combinations of used columns. In \eqref{entry:eq5} the
difference from \(P_*\) satisfies
\[
 p y_H-q y_W+s\ge0\qquad(y_H>0,\ y_W<T\nu_P).
\]
The two unbounded directions give \(p,q\ge0\), and the boundary
point \((0,T\nu_P)\) gives \(s\ge T\nu_P q\), or \(q\le f\epsilon_P s\).
The mirror changes \((p,q,s)\) to \((q,p,N-s)\), giving the remaining
bounds.
\end{proof}

\subsection{The three coordinate faces}

For a projected exponent \((i,j,k)\) put \(I=i+A,\ J_0=j+D\).
At the four vertices in \eqref{entry:eq9} the pairs \((I,J_0)\)
are \((0,fN),(0,F),(gN,0),(G,0)\). Hence throughout the polygon
\(k+N=\chi(N-I/g-J_0/f)\) and
\begin{equation}\label{entry:eq7}
 I/G+J_0/F\ge1 .
\end{equation}

\begin{proposition}\label{entry:faces}
Each of the rows \(i=-A\), \(j=-D\), \(k=-N\) is a based monomial times
the corresponding exchange power, up to a unit. In the positive real
expansion on the line, the blocks meeting the first and second faces,
respectively, are unique and have unit coefficients. Up to shifts by original frozen factors and normalization they are
\[
 x^{-N}(H')^A W^{F-D},\qquad x^{-N}H^{G-A}(W')^D ,
\]
where the primes denote the two single mutations.
\end{proposition}

\begin{proof}
By Lemma~\ref{line:row} each row is a Laurent coefficient in
the unchanged variables times the exchanged variable to power
\(A,D,N\), respectively. Measure width in \(W,H,H\), respectively.
The polygon \eqref{entry:eq9} bounds these widths by \(cA,bD,gN\),
exactly the widths of the powers. Widths add, so each Laurent
coefficient has width zero. At the upper endpoint the power
contributes one monomial with unit coefficient, and the row has
a single lift of coefficient one by Lemma~\ref{glue:polygon}.
Hence the Laurent coefficient is a monomial times a unit. This
also covers \(A=0\) or \(D=0\).

Any block meeting \(i=-A\) is Laurent after mutation of \(H\).
Its row has width at least \(cA\) by the same factorization and
at most \(cA\) by positivity. It therefore contains both endpoints.
The unit coefficient at \(P_1\) forces a single such block with unit
coefficient. Its active minima occur together by
Proposition~\ref{line:corners}, so its corner lies over
\(P_2=(-A,F-D,RA-N)\). As \(F-D>0\), the first displayed CM has
this corner after a unique original frozen translation. Corner
uniqueness identifies the block, and the mirror gives the other face.
\end{proof}

In \eqref{entry:eq5}, \(i=-A\) precisely for \(s=0\), and \(j=-D\)
precisely for \(s=N\). Indeed
\[
 \frac{\chi-1}{\chi^2}=\frac1X+\frac1P-\frac C{XP}>\frac1P ,
\]
so \(1/\chi<\nu_P\) and \(g/(bf)=\chi/P>1/(P\nu_P)=\epsilon_P\).
Thus \(i+A=gs-bq\ge(g-bf\epsilon_P)s>0\) for \(s>0\), whereas
\(s=0\) forces \(q=0\). Apply the mirror for the second equivalence.
For a variable beyond its first neighbour, \(\max(RA,TD)\ge N\).
Indeed let \(O\) replace \(x\) at the entry chart. By Lemma~\ref{line:row}
the \(O\)-coordinate of the denominator of \(Y\) in \((H,W,O)\) is the largest
old \(x\)-exponent, namely \(\max(RA,TD)-N\) by \eqref{entry:eq9}.
It is nonnegative by Lemma~\ref{entry:den} on the remaining path
with its first colour placed last.

\subsection{Recentring a noncentral variable}

Take an arbitrary base chart \((U,V,x)\), indexing the line from
it. Put \(W_0=U\) and let \(W_1=V',W_2,\ldots\) be the successive
new variables in the positive direction. After reversing columns
and form as in Section~\ref{sec:notation}, order the charts as
\(C_j=(W_{j-1},W_j,x)\) for \(j\ge1\). Mutation at \(V\), then
mutation at the first colour and interchange of the pair at each
step, give
\[
 \begin{aligned}
 (b_1,c_1,g_1,f_1,R_1,T_1)&=(b,c,bf-g,f,cT-R,T),\\
 (b_{j+1},c_{j+1},g_{j+1},f_{j+1})&=(c_j,b_j,c_jg_j-f_j,g_j),\\
 (R_{j+1},T_{j+1})&=(b_jR_j-T_j,R_j).
 \end{aligned}
\]
Suppose \(Y\) has entry \(C_j\), \(j\ge1\), with denominator
vectors \((A,D,N)\) there and \((a,d,N)\) at the base. Its unique
block on the first face at \(C_j\) has unit coefficient and equals,
by Proposition~\ref{entry:faces},
\begin{equation}\label{entry:eq10}
 E_Y=x^{-N} W_{j+1}^{A} W_j^{f_jN-D-c_jA}
\end{equation}
up to the required original frozen powers and normalization.
Let $\mathbf d_i=(a_i,d_i)$ be the first two denominator coordinates
of $W_i$ in the base chart. Then
\begin{equation}\label{entry:eq11}
 \begin{gathered}
 \mathbf d_0=(-1,0),\quad\mathbf d_1=(0,1),\quad
 \mathbf d_{j+1}=c_j\mathbf d_j-\mathbf d_{j-1},\\
 (a,d)=(f_jN-D)\mathbf d_j-A\mathbf d_{j-1}.
 \end{gathered}
\end{equation}
The latest term in the denominator recurrence gives the first
line. The second holds for \(W_{j-1},W_j\) and for the first
neighbour at \(C_j\), whose base pair is \(f_j\mathbf d_j\).
Subsequent exchanges select the latest term in both charts,
proving the formula by linearity. This is also the pair of \(E_Y\),
since \(A\mathbf d_{j+1}+(f_jN-D-c_jA)\mathbf d_j\) gives the
same expression. For \(i\ge1\), \(a_i\ge0\) by Lemma~\ref{glue:gram}
and \(d_i-za_i>0\) since the differences start at \(1,u\) and
multiply by \(1/\rho\) every two steps by \eqref{entry:eq11}.
Thus \(a\ge0,\ d>za\), as \(f_jN-D-c_jA>0\). Lemma~\ref{line:fan}
gives \(E_Y\) the label \((a,d,Td-N)\) up to frozen coordinates.

Apply Lemma~\ref{glue:polygon} in the order $(x,U,V)$, in which
the first mutated colour on the whole path is last. The parameters
are $(R,g,T,b,f,c)$ and the denominators $(N,a,d)$.
In the original order the four projected vertices are
\begin{equation}\label{entry:eq12}
 \begin{aligned}
 Q_1&=(bd-a,-d,-N),& Q_2&=(bd-gN-a,fN-d,-N),\\
 Q_3&=(-a,-d,Td-N),& Q_4&=(-a,ca-d,Td-N-Ra).
 \end{aligned}
\end{equation}
Thus \(Q_3\) is the projection of the corner of \(E_Y\).

For this section write \(h=d-za=-M\). Then \(L=d-ua\),
\(m=wh-N\) and \(V_0=Td-Ra=\beta L+wh\). In the rotated order,
\eqref{entry:eq1}--\eqref{entry:eq2} give, after scaling the norm
by \(T/f\),
\begin{equation}\label{entry:eq13}
 Q_+=N^2-V_0N+(T/f)Lh>0,\qquad 2d>ca+fN.
\end{equation}
Identity \eqref{entry:factor} now reads
\[
 (\beta L-B_*N)(wh-B_*N)=B_*(Q_++\mu N^2)>0 .
\]
Both factors are positive, since otherwise \(L+h<f(w+\beta)N/T=fN\)
contradicts \eqref{entry:eq13}. Hence \(h>f\beta N/T\) and
\(L>fwN/T\). The coefficient \(TL/f-wN\) of \(h\) is positive and
\(h\le L\), so again
\[
 0<Q_+\le (T/f)(L-f\epsilon_P N)(L-f\nu_P N).
\]
Since \(w/T>\epsilon_P\) and \(wh>B_*N\), we obtain
\begin{equation}\label{entry:eq14}
 L>f\nu_P N,\qquad h> f\beta N/T,\qquad m>\mu N.
\end{equation}

If $j\ge2$, use $(V',U,x)$ as base chart. Its parameters are
$(c,b,f,bf-g,T,cT-R)$ and its smaller and larger roots are $1/z,1/u$.
The active denominators of $Y$ become $(ca-d,a)$. Indeed the map
$(a,d)\mapsto(ca-d,a)$ sends $\mathbf d_1,\mathbf d_2$ to
$(-1,0),(0,1)$ and respects the subsequent linear recurrences in
\eqref{entry:eq11}. Thus the new $L$ is
$a-(ca-d)/z=L/z$. Formula \eqref{entry:eq14} gives
\begin{equation}\label{entry:eq15}
 L>z(bf-g)\nu_{(bf-g)(cT-R)}N.
\end{equation}
When $bf\ge2g$, equivalently $cT\ge2R$, the right side is at least
$(1+\rho) f\nu_P N/2$, since
$(bf-g)(cT-R)\ge nP/4>P$ and $bz=1+\rho$.

\subsection{Weights of the entire variable}

Write \(\lambda(Y)\) for the minimum of a weight \(\lambda\)
on \(Y\). The weights \((z,1,0),(u,1,0)\) at \((U,V,O_0)\), zero
on original frozen variables, become \(\sigma=(z,1,f)\) and
\(\tau=(u,1,ug)\) at the base since \(ug<f<zg\).
For a positive entry,
\begin{equation}\label{entry:eq16}
 \begin{aligned}
 \sigma(Y)&=\min\{\rho L-zgN,(f\beta-1)L+fm\},\\
 \tau(Y)&=h/\rho-ugN .
 \end{aligned}
\end{equation}
Indeed the $\sigma$-weights of $Q_1-Q_2$ and $Q_3-Q_4$ in
\eqref{entry:eq12} are $(zg-f)N$ and $(fR-c)a$, both nonnegative.
The weights of $Q_2,Q_4$ are the two quantities in the minimum.
Under $\tau$ the other three vertices have weights exceeding or
equal to that of $Q_1$ by
\[
 (f-ug)N,\qquad u(gT-b)d,\qquad u(gT-b)d+(c-uX)a,
\]
respectively. For the last difference use $d\ge za$ and
$u(gT-b)z+c-uX=ug(Tz-R)>0$.

For a negative entry let \(E_Y\) denote the mirror block, with
label \((a,d,Ra-N)\), \(a,d\ge0,\ L<0\) and \(m=-\beta L-N\).
In terms of the exchanged weights \(\sigma=z\tau'\) and
\(\tau=u\sigma'\). Hence \eqref{entry:eq14} and \eqref{entry:eq16}
give
\begin{equation}\label{entry:eq17}
 \begin{aligned}
 \sigma(Y)&=-L-fN,\quad
 \tau(Y)=\min\{M-fN,(g\alpha-1)M/\rho+ugm\},\\
 M&>\nu_X zgN,\qquad -L>B_*N/\beta .
 \end{aligned}
\end{equation}
At a line minimum \(1\le t\le\rho\). With \(\Phi=(R,T,2)\), a
positive entry satisfies
\begin{equation}\label{entry:eq18}
 \theta(Y)=m>\mu N,\qquad \Phi(Y)=V_0-2N>N,\qquad Td-N-Ra>2N.
\end{equation}
The exchanged assertions hold for a negative entry.
To prove the $\Phi$ formula, subtract its value at $Q_3$ from those at
$Q_1,Q_2,Q_4$. The differences are
\[
 (bR-2T)d,\quad (bR-2T)d+(P-X)N,\quad (cT-2R)a .
\]
For the middle one use $d>fN/2$ and
$(bR-2T)f/2+P-X=g(cT-2R)/2$. Thus $\Phi(Y)=V_0-2N$.
Put \(y=\beta/T\in[1/2,\nu_P)\). By \eqref{entry:eq14},
\[
 V_0=\beta L+wh>P y(1+\nu_P-y)N
 \ge \tfrac52(\tfrac12+\nu_5)N>3N,
\]
since \(1+\nu_P-2y>0\) and \(P\ge5\). Finally the first mutation
changes \(V\), so the proof of Lemma~\ref{glue:bound} gives
\(\theta(Y)=\alpha(d/z-a)-N=wh-N=m\).

\subsection{The other blocks}

\begin{proposition}\label{entry:other}
At a line minimum every block of a noncentral outside variable $Y$
other than $E_Y$ has minimum $\theta$-weight at least $J-1$ if $Y$
is beyond its first neighbour. The same holds for first neighbours
when $J\le B_*\rho$, in particular when $n\ge10$.
\end{proposition}

\begin{proof}
It suffices to consider a positive entry. Put
\[
 \Delta=\sqrt{n(n-4)}=\rho-1/\rho,\qquad Z=B_*(\rho-1).
\]
Using $z-u=\Delta/b$ and $bfR=cgT$ gives
$J=\min\{R+B_*\Delta/(cg),T+B_*\Delta/(bf)\}$.
Transport \(\theta\) to \(C_j\), writing \((h_j,w_j,1)\) for its
coordinates and \(u_j,z_j\) for the roots there. Then
\[
 \begin{gathered}
 h_1=\alpha,\quad w_1=w,\quad h_j=z_jw_j,\qquad
 h_{j+1}=w_j,\quad w_{j+1}=u_jw_j,\\
 D_j^0=R_j-c_jw_j\ge0,\qquad
 E_j^0=T_j-b_jh_j,\qquad E_1^0\le0,\quad E_{j+1}^0=D_j^0 .
 \end{gathered}
\]
For $j=1$ use $b\alpha\ge T$, $T-\beta=w$ and
$R_1=cT-R=z\beta+uw$. Inductively put $q_j=w_j/T_j$. Then
\[
 R_j/T_j=z_j(1-q_j)+u_jq_j,\qquad
 q_{j+1}=\frac{u_jq_j}{z_j(1-q_j)+u_jq_j}\le q_j\le\tfrac12 .
\]
Indeed the first relation gives $R_j-c_jw_j=z_jT_j(1-2q_j)\ge0$,
so the next exchanged weight is $c_jw_j-h_j=u_jw_j$. The parameter
recurrences and $u_{j+1}=1/z_j,\ z_{j+1}=1/u_j$ give the first
relation at $j+1$.

By \eqref{entry:eq5} the increment in weight from $P_*$ is
\[
 pD_j^0+qE_j^0+sZ,\qquad
 g_jh_j-f_jw_j=(bf-g)\alpha-fw=Z.
\]
Indeed at \(j+1\) the last expression is
\((c_jg_j-f_j)w_j-g_j u_jw_j=g_jh_j-f_jw_j\), and at \(j=1\)
use \(bz=\rho+1,\ zg/f=(\rho+t)/(1+t)\) and \(fw\beta/T=B_*\).
The value at \(P_*\) is \(w_j(f_jN-D-z_jA)-N=m\). For the last
equality, \(W_i\) has weight \(w(d_i-za_i)\), since both sides
start at \(\alpha,w\) and satisfy \eqref{entry:eq11} by
\(c_jw_j\le R_j\). Thus \eqref{entry:eq10} gives \(E_Y\) weight
\(m\), attained at \(P_*\) by choosing the \(W_j^{c_j}\) terms.

Every other block misses \(s=0\) by Proposition~\ref{entry:faces},
and positivity puts its support in that of \(Y\), so \(s\ge1\).
Only \(E_1^0=w(t-\rho)\) can be negative. By \eqref{entry:eq5}
the loss as a fraction of \(sZ\) is at most
\[
 \frac{w(\rho-t)f\epsilon_P}{B_*(\rho-1)}
 =\epsilon_P\frac{(1+t)(\rho-t)}{t(\rho-1)}\le2\epsilon_P.
\]
If \(T=1\), then \(f\ge5\) and
\(J-1\le B_*\Delta/(bf)\le Z(1+1/\rho)/5<Z/\sqrt5\).
The increment suffices since \(1-2\epsilon_P\ge1/\sqrt5\).
For \(T\ge2\) the increment is at least \(Z\). Indeed \(s=1\)
forces \(q=0\) by \(q\le1/(T\nu_P)<1\). For \(s\ge2,\ P\ge6\)
use \(2\sqrt{1-4/P}>1\). For \(P=5\) we have \(f=1\), so \(s=2\)
still forces \(q=0\), and \(s\ge3\) gives \(s/\sqrt5>1\).
Transport preserves the minimum, so \(m>\mu N\) proves the claim
when \(J\le B_*\rho=Z+1+\mu\).

Set \(d_*=\min(f,g)\). In the bound on \(J\) from \(T\), use
\(d_*\le f\) for the first term and \(d_*\le g\) for the second.
Since \(P/B_*=t+2+1/t\) and \(zg/f=(\rho+t)/(1+t)\),
\[
 \frac{d_* J}{B_*}
 \le t+2+1/t+\frac{(\rho-1)(\rho+t)}{\rho(1+t)}.
\]
The mirror sends \(t\) to \(\rho/t\), so for this comparison
we may take \(1\le t\le\sqrt\rho\). The right side is a linear
function plus positive multiples of \(1/t,1/(1+t)\). By convexity
its maximum occurs at an endpoint, with values
\(4+(\rho-1/\rho)/2,\ 2+2\sqrt\rho\).
The first is at most \(\rho\) for \(n=\rho+2+1/\rho\ge10\), the
second for \(\sqrt\rho\ge1+\sqrt3\), also true for \(n\ge10\).
Both are at most \(2\rho\) already for
\(\rho\ge(3+\sqrt5)/2\). It remains to treat \(5\le n\le9,\ d_*=1\).

For the numerical comparison alone interchange colours to make $f=1$.
Line minimality gives $b\ge2g$ and $cg\ge2$. Since $cg$ and $b/g$
are at least two with product $n$, their sum is at most $2+n/2$.
Hence
\[
 B_*=\chi(n-cg-b/g)/(n-4)\ge\chi/2.
\]
If $c=1$ then $g\ge2$ and $R=\chi$, whence
$(J-Z)/B_*\le 2+\Delta/2-(n-4+\Delta)/2=4-n/2$.
Only $n=5$ can exceed one, forcing $g=2$. If $c,g\ge2$, then
$2cg\le n\le9$ gives $c=g=2$ and $n=8$, so
$(J-Z)/B_*\le4+\Delta/4-(n-4+\Delta)/2=2-\sqrt2<1$.
Otherwise $c\ge2$ and $g=1$, leaving the unordered pairs
$\{2,3\},\{2,4\},\{3,3\}$ for $b,c$. Substituting
$bfR=cgT$ and $B_*>1$ gives the following possibilities, up to
interchange, with $k$ a positive integer.
\[
 \begin{array}{c|c|c|c|c}
 (b,c,g,f)&(R,T)& B_*&(J-Z)/B_*& k\text{ at least}\\ \hline
 (5,1,2,1)&(2k,5k)&k&3/2&2\\
 (2,3,1,1)&(3k,2k)&k/2&3&3\\
 (2,4,1,1)&(2k,k)&k/4&2&5\\
 (3,3,1,1)&(k,k)&k/5&(5-\sqrt5)/2&6
 \end{array}
\]

Beyond the first neighbour \(A+D\ge1\). At entry,
\eqref{entry:eq4} and its mirror give \(D<N/(T_j\nu_{P_j})\)
and \(A<N/(R_j\nu_{X_j})\). Since \(\nu_5>18/25\),
\[
 N>(18/25)\min(R_j,T_j)\ge(18/25)\min(R,T).
\]
Indeed $R_1\ge R$, $b_1R_1\ge2T_1$ and
$R_{j+1}=b_jR_j-T_j\ge T_j$. Moreover
$b_{j+1}R_{j+1}=nR_j-c_jT_j\ge nR_j/2>2T_{j+1}$.
For the four rows the resulting lower bounds on $m$, using
$m>(B_*-1)N$, are
\[
 \tfrac{36}{25}(k-1)k,\quad \tfrac{18}{25}(k-2)k,\quad
 \tfrac9{50}(k-4)k,\quad \tfrac{18}{125}(k-5)k.
\]
Subtract \(J-Z-1\) using the table. Each quadratic increases
from its first allowed integer. The first and fourth are positive
there, the second from \(k=4\), the third from \(k=6\).
Using \(m>(B_*-1)N\) again leaves only row two with \(k=3,N\le6\)
and row three with \(k=5,N\le5\). In the table's orientation
\(C_{-1}\) and \(C_2\) have unordered pairs \((R_j,T_j)\) equal
to \((12,9)\) in row two and \((15,10)\) in row three.
Since \((18/25)9>6\) and \((18/25)10>5\), these entries and all
farther ones are excluded.

At the first positive entry $(R_1,T_1)$ is $(9,6)$ or $(10,5)$.
The two strict axis bounds give $A=0,D=1$ and respectively
$N\ge5$ or $N\ge4$. Since $f_1=1$ and $w=3$ or $5/2$, the value
$m=w(N-1)-N$ is at least $7$ or $7/2$, exceeding $J-Z-1=7/2$
or $3/2$, respectively. Adding $Z$ proves the assertion in every
remaining case.
\end{proof}

\section{The unlocalized line algebra and corrections}\label{sec:cost}

Return to the minimum chart \(C_0\). Let \(\mathcal A_\ell^+\) be
generated by the variables on \(\ell\), including \(x\), and the
original frozen units. Put \(\Gamma=T_\ell\cap\mathcal A_\ell^+\)
and \(h=z-u\), so \(\rho=z/u=bz-1\) and \(bu=1+1/\rho\).

\subsection{Corners of products}

For a product in \(T_\ell\) write \((a,d,k;\phi)\) for the sum
of the input labels. By Lemma~\ref{line:sum} this label occurs
with unit coefficient and the output labels have the form
\begin{equation}\label{cost:shift}
 (a-bp,d-cq,k-Tp-Rq),\qquad p,q\in\mathbb N,
\end{equation}
with frozen displacement given by \(-qE_1+pE_2\).
We call an output with \(p+q>0\) a \emph{nonzero correction}.

For a virtual output with \(p=0\), one has
\begin{equation}\label{cost:axis}
 q\le\sum_i[-a_i]_+ ,
\end{equation}
where \(a_i\) are the first input labels. Indeed the row of smallest \(U\)-exponent in the product starts at \(V\)-exponent \(-d\) and has width \(c\sum_i[a_i]_+\) by the two complete exchange rows of Section~\ref{sec:line}.
The virtual output contributes from \(-d+cq\) to \(-d+cq+ca\) in that row.
Both endpoints occur with positive coefficients, proving \eqref{cost:axis}.
For \(q=0\) the mirror bound is \(p\le\sum_i[-d_i]_+\).

\subsection{The integral cost}

\begin{proposition}\label{cost:line}
The set \(\Gamma\) is an \(R_0\)-basis of \(\mathcal A_\ell^+\) with multiplication coefficients in \(R_+\).
Its real members are precisely the effective ones.
A virtual member with label \((a,d,k)\) belongs to \(\Gamma\) if and only if there exist integers \(i,j\) with
\begin{equation}\label{cost:witness}
 zi+j\ge za,\qquad ui+j\ge d,\qquad Ri+Tj\le k .
\end{equation}
If such integers exist, they can be chosen nonnegative.
\end{proposition}

We call such a pair a \emph{witness}, \(Ri+Tj\) its cost and
\(zi+j-za,ui+j-d\) its slacks.

\begin{proof}
The mirror switches \(i,j\) and exchanges the first two slacks,
dividing the second by \(u\) and the first by \(z\). For a virtual
label \(0<ua<d<za\).
If \(i<0\), add \((2,-c)\) repeatedly while \(i\) is negative.
The cost does not increase since \(2R\le cT\), and the first left side increases by \(h\).
While the new first coordinate is nonpositive, the first inequality implies the second.
At a step from \(-1\) to \(1\), the old \(j\) satisfies \(j\ge z(a+1)>c\), and \(u+j-c\ge za>d\).
If \(j<0\) we use the mirror operation, which adds \((-b,2)\) in
the original coordinates. Both coordinates cannot be negative.
The operation in either direction leaves the other coordinate
positive when the changed coordinate first becomes nonnegative.

Let \(\mathcal G\) comprise the effective real members and the virtual members satisfying \eqref{cost:witness}.
The three types of primitive real labels and their respective witnesses are
\[
\begin{array}{c|c|c}
\text{conditions}& k &(i,j)\\ \hline
 a,d\le0&0&(0,0)\\
 a\ge0,\ d\le ua& Ra&(a,0)\\
 d\ge0,\ d\ge za&Td&(0,d).
\end{array}
\]
Indeed Lemma~\ref{line:fan} gives the indicated heights and
\(\nu_x=0\) on primitive CMs. Every generator of \(\mathcal A_\ell^+\)
has nonnegative order, so the same holds on nonzero elements.
Thus multiplying a primitive CM by \(x^j\) gives a member of
\(\mathcal A_\ell^+\) precisely for \(j\ge0\), the effectivity condition.

Choose nonnegative witnesses for the inputs in any product of members of \(\mathcal G\), using the displayed choices for real members.
Write
\[
 \sigma=zi+j-za,\qquad \tau=ui+j-d
\]
for the two slacks at the sum label, where \((i,j)\) is the sum of these witnesses.
By the table and positivity of both active labels for virtual inputs,
\(\sigma\ge z\sum_i[-a_i]_+\) and \(\tau\ge\sum_i[-d_i]_+\).
Consider a virtual output \eqref{cost:shift}.
The proposed witness \((i-q,j-p)\) has cost reduced by exactly \(Rq+Tp\) and slacks
\begin{equation}\label{cost:slacks}
 S_1=\sigma+\rho p-zq,\qquad S_2=\tau+zq-p .
\end{equation}
If \(pq=0\), both are nonnegative by \eqref{cost:axis} and its mirror.
If \(pq>0\), their sum is
\(\sigma+\tau+(\rho-1)p\ge\rho-1\).
It suffices by symmetry to treat \(S_1<0\).
For \(b\ge2\), \(u=1/(b\nu_n)<1\), so \(\rho-1=h/u>h\).
Add \((2,-c)\) until the first slack becomes nonnegative. The changes are \(h,-h\), and the final first slack is less than \(h\), so the second stays nonnegative.

For \(b=1\), \(c\ge5\) and \(S_1+S_2\ge z-2=(c-4+h)/2\).
Take an increment \((r,s)\) with \(cr+2s=-e\), where \(e=0\) or \(1\).
Nonnegative slacks require
\[
 (e-2S_1)/h\le r\le (2S_2-e)/h .
\]
Here \(r>0\), so \(Rr+Ts=(R-cT/2)r-Te/2\le0\).
For even \(c\) take \(e=0\). The interval has length at least one.
For odd \(c\), \(r\equiv e\bmod 2\) is required.
The two intervals have the same center and nonnegative radii
\((S_1+S_2-e)/h\) whose sum is at least one.
The distances from any real number to the nearest even and odd integers sum to one.
Consequently at least one choice works.
The adjusted integers satisfy \eqref{cost:witness}, and any
negative coordinate can be removed by the first paragraph of
the proof. This proves that every virtual output is in \(\mathcal G\).

For the converse construction choose \(i,j\ge0\) satisfying \eqref{cost:witness}.
The labels
\[
 (i,d-j,Ri),\qquad (a-i,j,Tj)
\]
are primitive real labels by the second and first inequalities respectively.
The product of the corresponding CMs, multiplied by \(x^{k-Ri-Tj}\) and a suitable original frozen unit, has the prescribed sum label with unit coefficient.
Every other virtual output belongs to \(\mathcal G\) and has strictly smaller \(a+d\).
All real outputs are effective because the product has nonnegative \(x\)-order and the Laurent expansions are positive.
Induction on \(a+d\), subtracting those outputs with their actual coefficients, gives \(\mathcal G\subset\mathcal A_\ell^+\).
All its members therefore have nonnegative \(x\)-order. It follows by the same positivity that every real output in any product from \(\mathcal G\) is effective.
Thus the span of \(\mathcal G\) is a subalgebra containing the generators of \(\mathcal A_\ell^+\).
Linear independence in \(T_\ell\) gives \(\Gamma=\mathcal G\).
\end{proof}

For any pair of integers one has
\[
 Ri+Tj=\alpha a+\beta d+w\sigma+\beta\tau .
\]
In particular \(m\ge0\) on \(\Gamma\). Correction \eqref{cost:shift} increases \(m\) by \(pA_0+qB_0\), where
\begin{equation}\label{cost:gains}
 A_0=b\alpha-T=\rho w-\beta\ge0,\qquad B_0=c\beta-R=z\beta-\alpha\ge0.
\end{equation}
These signs follow from \(1\le\beta/w\le\rho\).

\begin{lemma}\label{cost:bound}
Put \(J_y=y+w\beta h/y\) for \(y=R,T\). Then \(J=\min(J_R,J_T)\le\alpha+\beta\).
Every virtual member with \(m\ge J-1\) belongs to \(\Gamma\).
\end{lemma}
\begin{proof}
Indeed \(J_R-\alpha-\beta=u\beta(1-T/R)\) and \(J_T-\alpha-\beta=w(1-R/T)\).
The intersection of the first two boundary lines in \eqref{cost:witness} has first coordinate \(i_*=(za-d)/h\), and its cost equals \(\alpha a+\beta d\).
Round \(i_*\) down or up and take the least admissible integer second coordinate.
With \(\lambda=i_*-\lfloor i_*\rfloor\), the smaller cost exceeds the intersection cost by strictly less than
\[
 T+\min\{(Tz-R)\lambda,(R-Tu)(1-\lambda)\}
 \le T+\frac{(Tz-R)(R-Tu)}{Th}=J_T .
\]
The mirror operation gives the bound \(J_R\), since \(w\beta h\) is unchanged.
The smaller integer cost is then less than \(k+1\), proving the lemma.
\end{proof}

\subsection{The correction estimate}

For each outside variable \(Y_i\), choose a block \(x^{-j_i}D_i\)
with \(D_i\) primitive, allowing the based normalization and original
frozen powers. By Lemma~\ref{line:negative} and its consequence,
positivity of the expansion and Lemma~\ref{glue:bound} give
\begin{equation}\label{cost:block}
 1\le j_i\le N_i=-\nu_x(Y_i),\qquad
 m(x^{-j_i}D_i)>\mu N_i,\qquad m(D_i)>B_* j_i .
\end{equation}

For \(\chi\ge2\) the correction estimate uses the following
alternatives for a block with negative first label and \(m<J-1\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item The label is \((-g,0,-1)\) or \((g-bf,0,-1)\).
\item The margin is \(p_s\) for \(s\ge2\), where
\[
\begin{aligned}
 p_0&=\alpha,& p_1&=g\alpha-1,\\
 p_2&=(X-1)\alpha-R,& p_3&=(X-2)g\alpha-X+1,
\end{aligned}
\qquad p_{s+2}=(X-2)p_s-p_{s-2}\quad(s\ge2).
\]
\item The label is \((-S_2,1,0)\) or \((-S_3,f,1)\), with
\(S_2=gT-b\), \(S_3=fS_2-g\).
\item The block is the mirror of \((1,1-c,0)\) at the parameters
\(T=b=1,\ c=5R/2\ge10\).
\end{enumerate}
Use the mirror list for a negative second label. Proposition~\ref{deep:list}
verifies the central list from the support bounds of Section~\ref{sec:entry}
and the numerical estimates below.
For first neighbours it follows from \(xO_0\doteq U^g+V^f\) and
\(xO_1\doteq(V')^f+U^{bf-g}\). For \(j\ge2\) both variables in
the exchange for \(xO_j\) lie in the upper real fan with nonnegative
labels. Reflect for \(j<0\). For other noncentral variables,
\eqref{entry:eq10}--\eqref{entry:eq11} and Proposition~\ref{entry:other}
leave only a block with nonnegative active labels.

For \(\chi\ge2\) we use the numerical bounds
\begin{equation}\label{cost:basic}
 \begin{gathered}
 2\le\chi\le\min(X,P)/2,\qquad (X-4)(P-4)\ge4,\\
 X/2\le X-\chi\le g\alpha<X-1,\qquad
 P/2\le P-\chi\le f\beta<P-1 .
 \end{gathered}
\end{equation}
Indeed \(X/\chi=bR/T,\ P/\chi=cT/R\), and
\(X+P-3\le XP(\chi-1)/\chi^2\le XP/4\).
For \(\lambda=1-\nu_n\) we have
\(g\alpha-X+\chi=\lambda(X-2\chi)/(1-2\lambda)\ge0\).
Use \(g\alpha(1-\alpha/R)=B_*>1\) for the strict upper bound
and reflect for \(f\beta\).

\begin{proposition}\label{cost:corrections}
In a product of outside blocks and one member of \(\Gamma\),
every virtual nonzero correction belongs to \(\Gamma\).
For \(\chi\ge2\) it suffices that the blocks satisfy the list above.
For \(1<\chi<2\) one may use any number of factors in \(\Gamma\)
and measure the shift from the sum of all input labels.
\end{proposition}

\begin{proof}
An empty block list is covered by Proposition~\ref{cost:line}.
Otherwise put \(N_*=\sum_i j_i\ge1\).
By \eqref{cost:block} and \eqref{cost:gains}, if any input has \(m\ge J-1\), all virtual outputs satisfy Lemma~\ref{cost:bound}, including the sum label.

\subsubsection{Both indices positive}

Write \(J_0=A_0+B_0\). If \(p,q\ge1\), then \(m>J_0+(B_*-1)N_*\) on the output.
It suffices to show \(J-J_0\le B_*\).
For \(b,c\ge3\) we have
\[
 h(J_0-R-T)=((b-3)z+u)R+((c-3)z+u)T>0,
\]
whereas \(J\le\alpha+\beta\le R+T\).
By symmetry the remaining cases have \(b=1,2\).
Write \(r=R/T\in[2/b,c/2]\). Since \(w/T=(r-u)/h\in[u/c,1/2]\),
\[
 J_T/T\le1+h/4,\qquad B_*/T\ge f/(bc).
\]
Also \(J_0/T\) is affine in \(r\) with slope \((b-2)z/h\).
Evaluating at \(c/2\) gives the following bounds.
For \(b=2\), \(J_0/T\ge(c+h-2)/2\), hence
\((J_T-J_0)/T\le(4-c)/2-h/4\).
This is nonpositive for \(c\ge4\), and less than \(1/6\) for \(c=3\).
For \(b=1\), \(J_0/T\ge(c+h-4)/4\), so \((J_T-J_0)/T\le(8-c)/4\).
Here \(f\ge2g\), and the last expression is at most \(f/c\) if \(c\ge7\), if \(c=6,f\ge3\), or if \(c=5,f\ge4\).
The case \(c=5,f=3\) would require \(2\le3/g\le5/2\).
For \(f=2\) we have \(g=1,\ r=c/2,\ B_*=T/2\), which suffices for \(c=6\).

For the remaining case \(b=1,c=5,f=2\), use \(5i+2j=e\) in \eqref{cost:witness} for the output label.
The conditions on \(i\) are
\[
 \left|i-\frac{za-d}{h}\right|\le\frac{e-za-d}{h},
 \qquad i\equiv e\pmod2 .
\]
Take \(e=\lceil za+d+(h+1)/2\rceil\) or one less.
The radii are nonnegative and sum to at least one, so one choice works.
The cost is strictly less than \(\alpha a+\beta d+T(h+3)/4\), and \(T(h+3)/4=J_0+B_*\).
Integrality of the cost gives \eqref{cost:witness} as before.

\subsubsection{One index positive and the negative label on the line}

By symmetry take \(p=0,q\ge1\).
Suppose \(\chi\ge2\) and every outside block has nonnegative
first label. By \eqref{cost:axis} the single member of \(\Gamma\)
has label \((-S,d,T[d]_++e)\) with \(S\ge q\), \(e\ge0\).
Group the \(D_i\) into the lower and upper real fans, putting an initial label with \(a_i=0,d_i\le0\) into the lower one.
Let \(l\) and \(v_0\) be the sums of \(j_i\) in the two groups.
The second slacks of the lower witnesses and the first slacks of the upper witnesses have sums
\[
 G=\sum_{\rm lower}(ua_i-d_i)\ge fw l/T,\qquad
 D'=\sum_{\rm upper}(d_i-za_i)\ge f\beta v_0/T ,
\]
with strict inequality for a nonempty group, by \eqref{cost:block} and the cost identity.
Sum the witnesses of the primitive factors and the line member, and subtract \((q,0)\).
By \eqref{cost:slacks} the slacks become
\[
 A=D'+z(S-q)+[d]_+,\qquad B=G+zq+[-d]_+ .
\]
We need to save a further \(N_*=l+v_0\) in cost.
It suffices to subtract a pair of integers \(s,t'\) such that
\begin{equation}\label{cost:saving}
 zs+t'\le A,\qquad us+t'\le B,\qquad Rs+Tt'\ge N_* .
\end{equation}
Alternatively, the margin of the line member is at least \(\alpha\). Since \(\alpha+B_0=z\beta\), it also suffices that
\begin{equation}\label{cost:alternative}
 1+z\beta+N_*(B_*-1)-J\ge0 .
\end{equation}

Put \(\lambda=\beta/T\), \(y=c-R/T=u+h\lambda\).
Then \(1/2\le\lambda<\nu_P\) since \(\beta\ge w\) and
\(B_*=P\lambda(1-\lambda)>1\). As \(J_T-z\beta=T(1-\lambda y)\),
for \(c\ge3\) the bound
\[
 \lambda y+f\lambda(1-\lambda)\ge\lambda(5/2-\lambda)\ge1
\]
gives \(J-z\beta\le B_*\), proving \eqref{cost:alternative}.

Let \(c\le2\). Then \(u<1/2\), since \(n\ge6\) if \(c=2\).
For \(N_*\le cT-R\) take \((s,t')=(-1,c)\).
This requires \(B\ge z\) and \(A\ge u\). The first holds since
\(q\ge1\), the second if \(S>q\) or there is an upper block,
since then \(D'>f/2\) in the latter case.
If \(S=q\) and all blocks are lower, virtuality says
\[
 d+\sum_i d_i-cq>u\left(\sum_i a_i-q\right),
\]
so \(d>G+zq\), as needed.

For \(N_*\ge cT-R+1\) the left side of
\eqref{cost:alternative} is at least
\begin{equation}\label{cost:large}
 B_*+T\{y(1-\lambda)(P\lambda-1)-1\}.
\end{equation}
For \(c=2\) we have \(h=2\sqrt{1-4/n}>1\), so
\(y=1+h(\lambda-1/2)\ge\lambda+1/2\).
If the braces in \eqref{cost:large} are negative, replace \(T\) by
its upper bound \(P\).
The resulting lower bound
\[
 P\lambda(1-\lambda)+P\{(\lambda+1/2)(1-\lambda)(P\lambda-1)-1\}
\]
is concave since the triple product has second derivative \(2+P-6P\lambda<0\).
Its endpoint values \(P(P-5)/4\) and \(P(3\nu_P/2-1)\) are nonnegative.

For \(c=1\) put \(Q=T-R\ge R\).
Using \(uz=1/b\), we get
\[
 z\beta-J_R=\beta uQ/R-R,\qquad
 B_*-fR/2=\frac{f(T-2R)(bR-2T)}{2T(b-4)}\ge0 .
\]
The left side of \eqref{cost:alternative} is at least \(B_*+Q(B_*-1)-R+\beta uQ/R\).
For \(f\ge2\) use \(B_*\ge R\).
For \(f=1\), \(R=\chi\ge2\).
If \(R\ge3\), use \(B_*\ge R/2\) and \(Q\ge R\) to get a
strict lower bound \(R(R-3)/2\ge0\).
For \(R=2\), \(T=P\ge5\) and \(b=gT/2,\ g\ge3\) since \(X\ge5\). Thus
\[
 B_*-1=\frac{(T-4)(b-T)}{T(b-4)},\qquad
 (T-1)(B_*-1)\ge\frac{(T-1)(T-4)}{3T-8}.
\]
For \(T\ge6\) the last expression is at least one, proving the bound.
For \(T=5\), \(5\mid b,\ b\ge10,\ u<1/8,\ z>7/8\).
If \(N_*\ge5\), the left side of \eqref{cost:alternative} is at least
\(-1/(b-4)+3\beta u/2>0\) since \(\beta>5/2\) and \(u>1/b\).
For \(N_*=4\) the following choices give \eqref{cost:saving}.
\begin{itemize}
\item For \(l\ge3\) take \((-3,2)\). Then \(2-3z<0\) and \(B>3w/5+z>2-3u\), using
\(3w+10u-5=(1+5u-20u^2)/(1-2u)>0\).
\item For \(1\le l\le2\) take \((0,1)\). Indeed \(A>1\) and \(B>w/5+z>1\), since \(w=(2-5u)/(1-2u)>5u\).
\item For \(l=0\) take \((2,0)\), using \(A>2,\ B\ge z>2u\).
\end{itemize}

\subsubsection{One index positive with \(1<\chi<2\)}

Still take \(p=0,\ q\ge1\). To apply Lemma~\ref{cost:bound} it suffices that one input with negative first label satisfy
\begin{equation}\label{cost:input}
 m\ge\eta,\qquad \eta=J-B_0-1 .
\end{equation}
All remaining margins are nonnegative.
By \eqref{cost:axis} at least one input has negative first label.
We verify \eqref{cost:input} for each such input. Since
\(1<\chi=fR/c=gT/b<2\), we have \(b,c\ge2\) and \(u<1\).
We claim \(J<z\beta\). With \(r=R/T<2c/5\),
\[
 \frac{z\beta-J_R}{\beta}
 =F(r):=h-1+u/r-\frac{z(r-u)}{z-r}.
\]
This decreases strictly on \((0,z)\).
For \(c\ge3\), direct substitution gives
\[
 2c(3c-5u)F(2c/5)
 =2c^2(c-3)+cu(25-8c)+u^2(10c-25)>0 .
\]
For \(c=3\) the right side is \(3u+5u^2\), and for \(c\ge4\) it exceeds \(c(2c^2-14c+25)>0\).
For \(c=2\) we have \(fR=3,\ r\le3/5\) and
\(F(3/5)=(3+17u-10u^2)/(3(7-5u))>0\).
This proves the claim. A member of \(\Gamma\) with negative first label has \(m\ge\alpha\), and the negative first labels of first neighbours have \(m\ge\alpha-1\).
Both satisfy \eqref{cost:input} since \(\alpha+B_0=z\beta\).
Section~\ref{sec:entry} treats the other noncentral blocks.

Consider a central variable with denominator \((A,D,N)\) and a block with corner exponent \((S,H,K)\), \(S\ge1\).
Since its primitive real label has height \(T[-H]_+\), we have \(K=T[-H]_+-j_i\), and hence \(m\ge\alpha S-N\).
In conjunction with \(m>(B_*-1)N\), this gives
\begin{equation}\label{cost:combined}
 m>\alpha S(1-1/B_*)\ge\alpha(1-1/B_*).
\end{equation}
Since \(w/T=(r-u)/h\le r/c\), we have \(f\beta\ge P-\chi\).
Direct expansion gives
\begin{align*}
 J_R-B_0&=2R-\beta(c-1+Tu/R),\\
 J_T-B_0&=T+R-\beta(c-R/T+u).
\end{align*}
If \(P\ge7\), use \(fR\le2c-1\) to obtain
\[
 f(J_R-B_0)\le4c-2-(P-2+1/c)(c-1)
 =(6-P)c+P-5+1/c\le1/2 .
\]
Thus \(\eta<0\).
If \(P=5,6\), compare \eqref{cost:combined} with the second bound.
Using \(B_*=fw\beta/T\) and \(\alpha=zw\) gives
\begin{align*}
 f\{\alpha(1-1/B_*)-(J_T-B_0-1)\}
 &=cf\beta(1-\chi/P)-\frac{zP}{f\beta}-P+f\\
 &>c\left(\frac{(P-\chi)^2}{P}-\frac{P}{P-\chi}\right)-P+f .
\end{align*}
The function \(y^2/P-P/y\) is increasing and convex for \(y\ge P-2\), as \((P-2)^3>P^2\).
Put \(k'=2c-fR\ge1\).
The tangent at \(P-2\), evaluated at \(y=P-2+k'/c\), gives the lower bounds
\[
 \begin{cases}
 2c/15+79k'/45-5+f,&P=5,\\
 7c/6+41k'/24-6+f,&P=6.
 \end{cases}
\]
For \(P=6\) the only negative possibility is \(c=2,f=k'=1\).
For \(P=5\), \(f\) is one or five. If \(k'\ge2\), then \(c\ge3\) and the bound is positive for \(c\ge4\).
For \(c=3,\ k'\ge2\) one would have \(\chi\le4/3\), contradicting
\(\chi(1-\chi/P)=1+(P-C)/n>1\).

It remains to treat \(f=1,T=P,R=2c-1\), with \(c=2\) if \(P=6\).
Assume \(\eta>0\) and put
\[
 \gamma=\alpha-\eta=z\beta-J+1,\qquad
 \nu=\nu_P,\qquad \kappa=\kappa_P
\]
as in \eqref{entry:tangent}.
We prove strict positivity of the weight \((\gamma,\beta,1)\) on the entire support of the central variable.
At the two vertices of \eqref{entry:eq9} with first exponent \(-A\) the weight has increased by \(\eta A\ge0\).
At the remaining vertices \((gN-bD-A,-D,PD-N)\) and \((gN-A,-D,-N)\) its values differ by \((b\gamma-P)D\), the second minus the first.
It suffices that
\begin{equation}\label{cost:tilt}
 b\gamma\ge P,\qquad \gamma(gN-bD-A)+wD-N>0 .
\end{equation}
By \eqref{entry:tangent}, \(N>\kappa RA+\nu PD\).
Put \(C'=b-w/\gamma\). We use the bounds
\begin{equation}\label{cost:tiltnumeric}
 C'\kappa R/P\ge1,\qquad
 \gamma g(1-1/(\chi\nu))+w/(P\nu)>1.
\end{equation}
In fact \(C'>0\) by the first bound. Multiplying the inequality
for \(N\) by \(C'/(P\nu)\) gives
\(C'D+A<C'N/(P\nu)\). Since \(b/P=g/\chi\), we obtain
\[
 \gamma(gN-bD-A)+wD
 >\left(\gamma g(1-1/(\chi\nu))+w/(P\nu)\right)N .
\]

Here \(w\le\chi\) and \(w>1/\nu\) since \(w(1-w/P)=B_*>1\).
The two choices in \(J\) give
\[
 \gamma\ge1-R+\beta(c-1+u(P/R-1)),\qquad
 \gamma\ge1-P+\beta(c-R/P).
\]
\begin{itemize}
\item For \(P=5,\ c\ge3\), \(2c-1\mid5g\).
If \(g=1\) this forces \(c=3,n=9,C=4\).
Thus \(g\ge2,\ b=5g/\chi\ge5\).
The second bound gives \(\gamma\ge c(3+1/c)^2/5-4\ge8/3\).
We have \(\kappa>27/100,\ C'>5-3/4,\ R\ge5\).
Using \(\chi\ge5/3,\ 18/25<\nu<3/4\), the second left side in
\eqref{cost:tiltnumeric} is greater than
\((16/3)(1-5/6)+16/45>1\).
\item For \(P=5,\ c=2\), \(C=5-g/3\le3\) gives \(g\ge6,\ b\ge20\).
The first bound yields \(\gamma\ge1-3+(5-3/2)=3/2\).
Then \(\kappa>3/25,\ C'\ge19,\ R=3\).
The second left side exceeds \(9(1-25/27)+16/45>1\).
\item For \(P=6,\ c=2\), \(C=6-g\le3\) gives \(g\ge3,\ b\ge12\).
The first bound yields \(\gamma\ge1-3+(6-3/2)=5/2\).
Then \(\kappa>1/5,\ C'>11,\ R=3\).
Since \(\nu>39/50\), the first summand alone exceeds
\((15/2)(1-100/117)>1\).
\end{itemize}
In all three cases the displayed bounds also give \(b\gamma\ge P\) and \(C'\kappa R/P\ge1\).
At the corner \((S,H,K)\) the weight just proved positive equals
\(m-\eta S\). Consequently \(m>\eta S\ge\eta\).
The estimate applies with any number of line factors from \(\Gamma\).

\subsubsection{One index positive with \(\chi\ge2\)}

It remains to verify \eqref{cost:input} for the numerical list, allowing a direct witness in one case.
Write \(I=g\alpha,\ B'=f\beta\). Since \(J\le\alpha+\beta\),
\[
 Tz-J\ge(z-1)\beta,\qquad
 m+B_0+1-J=m+1-2\alpha+(Tz-J).
\]
For \(c\ge2\) this gives \(Tz-J\ge0\).
When \(c=1\) use \(R\le T/2\), hence \(w\le R\) by \(R=zw+u\beta,\ w\le\beta,\ u+z=1\), and
\(Tz-J_R=(Tz-R)(1-w/R)\ge0\).

For (i) we have \(bf-g\ge g\), so it suffices that \(g\alpha+B_0\ge J\).
For \(g\ge2\) this follows from \(B_0=Tz-2\alpha\) and \(Tz\ge J\).
If \(g=1\) then \(c\ge2f\).
For \(bf\ge3\), \(R/T=c/(bf)\) gives
\[
 z\beta-\alpha-\beta
 =\frac{T}{h}\big((c-1)z-(2z-1)R/T\big)
 \ge\frac{T}{3h}\big((c-3)z+c\big)>0.
\]
For \(bf=2\) we have \(w=\beta=T/2\), so \(z\beta-J_T=T(c-4)/4\).
The only exception is \(b=2,c=3,f=g=1\).

In this exception \(R=3T/2\), \(T\) is even and \(T\ge6\).
Choose witnesses for the primitive blocks and the line member and subtract \((q,0)\).
The sum of the new slacks \(A,B\) is at least \(z+(N_*-1)/2\).
Indeed \eqref{cost:slacks} leaves the sum unchanged, the block \(x^{-1}U\) contributes \(z\) before the subtraction, and \(m(D_i)>B_*j_i=Tj_i/4\) means that each remaining primitive block contributes more than \(j_i/2\).
To save \(N_*\) as in \eqref{cost:saving}, take
\(e=\lceil2N_*/T\rceil\le(N_*+1)/2\). On the level \(3s+2t'=a\)
the required conditions for \(a=e,e+1\) are
\[
 (a-2B)/h\le s\le(2A-a)/h,\qquad s\equiv a\pmod2.
\]
Indeed the saving is \(Ta/2\). The intervals have the same centre.
Since \(A+B-e\ge z-1=(h+1)/2\), their radii
\((A+B-a)/h\) are nonnegative and sum to at least one.
The even and odd distance argument of Proposition~\ref{cost:line}
therefore supplies the integers.

For (ii), \(p_2-p_0=(X-2)\alpha-R>0\) and \(p_3-p_1=(X-3)I-X+2>0\).
The recurrence with \(X-2\ge3\) makes the odd and even subsequences increasing.
For the second term,
\[
 p_2+B_0+1-J\ge (X-3)\alpha-R+1\ge1 .
\]
For the third,
\[
 p_3+B_0+1-J\ge (X-2-2/g)I-X+2+(Tz-J).
\]
If \(X\ge6\) or \(g\ge2\) the lower bound \(I\ge X/2\) suffices.
If \(X=5,\ g=1\), then \(P\ge8,\ c\ge2f\), giving
\[
 Tz-J\ge(z-1)\beta\ge(\nu_n-1/c)P>1/2 .
\]
Here we used \(\beta\ge T/2,\ f\le c/2\) and \(\nu_n>7/10\).

For the first label in (iii),
\(S_2=b(\chi-1)\ge b\) and
\[
 m+B_0+1-J\ge (S_2-2)\alpha+(z-2)\beta+1 .
\]
If \(c\ge3,\ S_2\ge2\), use \(z>2\).
If \(c=2\), use \(b\ge3,\ z-2=-u,\ \alpha\ge u\beta\).
If \(S_2=1\), then \(b=1,\ c\ge5,\ gT=2\).
Using \(J_T\) gives the lower bound
\(1-T+(c-1-R/T)\beta\ge1-T/4>0\).
If \(c=1\), use \(Tz-J\ge0\) and \(\beta=T-\alpha/z\) to get the lower bound
\[
 (S_2-2+1/z)\alpha-T+1\ge 1+(\chi-2)T-T/b
\]
by \(\alpha\ge T/b\).
Here \(\chi=fR\) is an integer. If it is two, \(R\le2\) and \(X\ge5\) imply \(g\ge3\), so \(T/b=2/g\le1\).
Otherwise \(\chi\ge3\) suffices.

For the second label in (iii), \(S_3=g(P(1-1/\chi)-1)>g\).
If \(c,g\ge2\), use \(Tz-J\ge0,\ B'<P-1\) to obtain
\[
 m+B_0+1-J>(P/2-2)I-P+3
 \ge ((X-4)(P-4)-4)/4\ge0 .
\]
If \(c=1\), then \(g\ge2\), and \(\beta=T-\alpha/z,\ z<1\) give
\begin{align*}
 m+B_0+1-J&\ge(P/2-1-1/g)I-P+2\\
 &\ge ((X-4)(P-4)-4)/4+X(1-1/g)/2-1>0 .
\end{align*}
In fact \(S_3-2+f/z\ge g(P/2-1)-1\).
If \(g=1\), then \(c\ge2f,\ S_3\ge2\).
For \(c\ge3\) we have \(z\ge f+1\). For \(c=3\) use \(z>2\), for \(c=4\) use \(n\ge8\), and for \(c\ge5\) use \(u<7/5\).
Thus \((S_3-2)\alpha+(z-1-f)\beta+2\) is positive and bounds \(m+B_0+1-J\) from below.
For \(c=2\) one has \(f=1,\ \chi=X/2,\ P=bX/2\ge15/2\), so \(S_3\ge4\). The same bound is at least \(2\alpha-u\beta+2>0\).

For (iv), before reflection the label \((1,1-c,0)\) supplies a negative second label.
The corresponding increase in \(m\) is at least \(A_0=b\alpha-T\), giving
\[
 m+A_0=(c-1)\beta-1\ge\alpha+\beta-1,
\]
because \((c-2)\beta\ge(c-2)/2\ge2c/5=R\ge\alpha\).
This proves \eqref{cost:input} in the reflected coordinates.
Interchanging the two directions covers \(q=0,\ p\ge1\) and completes the proof of Proposition~\ref{cost:corrections}.
\end{proof}

\subsection{Tracking a summand}\label{cost:paths}

\begin{lemma}\label{cost:support}
In an ordered product of positive sums in \(T_\ell\), the set of
members with nonzero coefficient is invariant under permutation of
the factors. It is the union of the outputs obtained by choosing a
member at each step of any fixed parenthesization. The indices
\((p,q)\) in \eqref{cost:shift} add along these choices.
\end{lemma}
\begin{proof}
At \(v=1\) each nonzero coefficient in \(R_+\) remains nonzero and the
product becomes commutative. The specialized members remain independent.
Indeed, in any finite relation choose a full corner minimizing the sum
of its two active exponents. The corners are distinct, and every other
term of a member has strictly larger sum than its own corner by
\eqref{line:rectangle}. Thus the chosen coefficient cannot cancel.
This proves invariance. The union assertion follows from positivity
and additivity from \eqref{cost:shift}.
\end{proof}

In Proposition~\ref{cost:corrections} suppose a member \(H\) occurs
after multiplying some chosen blocks and all line factors.
Multiply \(H\) by the remaining outside variables. A virtual output
with a nonzero correction relative to \(H\) and the newly selected
blocks belongs to \(\Gamma\), since concatenating the choices adds
nonnegative indices to this nonzero pair. For \(\chi\ge2\) first
expand all line factors in \(\Gamma\) and fix one output \(\gamma\).
Here we count shifts starting from \(\gamma\) and the chosen blocks.

\section{First neighbours and elimination of rows}\label{sec:stars}

\begin{theorem}\label{stars:theorem}
Let \(\gamma\in\Gamma\). Every virtual member occurring in the
\(T_\ell\)-expansion of a product of \(\gamma\) and finitely many
first neighbours \(O_{j_1},\ldots,O_{j_N}\), \(j_i\in\mathbb Z\), in any order,
belongs to \(\mathcal A\).
\end{theorem}

\subsection{The two blocks of a first neighbour}
At \(C_0\) use \(W_i\) from \eqref{entry:eq11} and put \(m_i=b\)
for odd \(i\), \(m_i=c\) for even \(i\). The third column gives
\begin{equation}\label{stars:exchange}
 q_0=g,\quad q_1=f,\quad q_{i+1}=m_iq_i-q_{i-1},\qquad
 xO_j\doteq W_j^{q_j}+W_{j-1}^{q_{j+1}}\quad(j\ge1).
\end{equation}
Indeed mutation reverses the entry in the mutated row and changes
the opposite magnitude to \(m_iq_i-q_{i-1}\). After division by \(x\)
call the two terms the \emph{outer} and \emph{inner} blocks,
respectively. At zero the blocks are \(x^{-1}U^g,x^{-1}V^f\), with
the convention on frozen factors of Section~\ref{sec:notation}.

The minimum conditions give \(q_2=bf-g\ge g\) and
\(q_3=cq_2-f\ge(n/2-1)f>f\).
The recurrence \(q_{i+4}=(n-2)q_{i+2}-q_i\) therefore yields
\(q_{j+1}\ge q_{j-1}\). The inner block of \(O_j\) occurs in
\[
                     O_{j-1}W_{j-1}^{q_{j+1}-q_{j-1}}
\]
up to a frozen translation. At \(j=1\) use the \(U^g\) term of \(xO_0\).
For \(j<0\) apply the mirror substitution of Section~\ref{sec:notation}.

For the label \((a_i,d_i,Td_i)\) of \(W_i\) set
\[
 \ell_i=d_i-ua_i,\quad \eta_i=d_i-za_i,\qquad
 L_i=q_i\ell_i,\quad H_i=q_i\eta_i .
\]
By \eqref{entry:eq11}, \((\ell_0,\ell_1)=(u,1)\),
\((\eta_0,\eta_1)=(z,1)\), and both sequences satisfy
\(y_{i+1}=m_{i+1}y_i-y_{i-1}\). Since \(bz=1+\rho\) and
\(c=u(1+\rho)\), substitution for the two parities gives
\[
 \ell_{i+2}=\rho\ell_i,\qquad \eta_{i+2}=\eta_i/\rho,\qquad
 m_i\ell_{i+1}=(1+\rho)\ell_i .
\]
Hence \(L_{i+1}-L_i=\rho(L_i-L_{i-1})\) by \eqref{stars:exchange}.
Put \(r=zg/f=(\rho+t)/(1+t)\), using \(g/f=bR/(cT)\) and
\(R=zw+u\beta\). Summing from \(L_0=fr/\rho,\ L_1=f\) gives,
for the outer block \((A_j,D_j,TD_j-1)\) with \((A_j,D_j)=q_j(a_j,d_j)\),
\begin{equation}\label{stars:LH}
 L_j=D_j-uA_j=f\frac{1+t\rho^{j-1}}{1+t},\qquad
 H_j=D_j-zA_j=\rho^{1-j}L_j=f\frac{t+\rho^{1-j}}{1+t}.
\end{equation}
For \(j\ge1\) its margin \(wH_j-1\) exceeds \(B_*-1\), as
\(fwt/(1+t)=B_*\). Also
\begin{equation}\label{stars:margin}
 TD_j-RA_j=\beta L_j+wH_j
 =\frac{fw}{1+t}(t^2\rho^{j-1}+2t+\rho^{1-j})\ge P .
\end{equation}
The value at \(1\) is \(fT\), and the parenthesis increases by
\((\rho-1)(t^2\rho^{j-1}-\rho^{-j})>0\) since \(t\ge1\).
For \(N>0\), \eqref{cost:block} and \eqref{cost:gains} give
\(m>0\) and thus \(\nu_x>0\) for every virtual output.
Every virtual output with nonzero correction belongs to \(\Gamma\) by
Proposition~\ref{cost:corrections}. Indeed only \(x^{-1}U^g\) and
\(x^{-1}U^{bf-g}\) have negative first label, with the mirror
list for the second.

\subsection{Two weights on a neighbouring chart}
Reindex the line from any reference chart \(C_i=(U,V,x)\).
Equations \eqref{stars:exchange} and \eqref{stars:LH} hold in its
parameters, whereas \eqref{stars:margin} uses minimality.
As in \eqref{entry:eq16}, the minimum weights \((z,1,0),(u,1,0)\)
at \((U,V,O_0)\) become \(\sigma=(z,1,f)\), \(\tau=(u,1,ug)\)
at \(C_i\).

\begin{lemma}\label{stars:real}
For \(j\ge0\) one has
\begin{equation}\label{stars:W}
 \sigma(W_j)=\min\{\rho\ell_j,(f\beta-1)\ell_j+fw\eta_j\},
 \qquad \tau(W_j)=\eta_j/\rho .
\end{equation}
Both weights are positive on every line variable other than the original
frozen variables, and nonnegative on \(\Gamma\).
\end{lemma}
\begin{proof}
For \(j\ge1\) the path to \(W_j\) starts with \(V\). In the order
\((x,U,V)\), Lemma~\ref{glue:polygon} gives \eqref{entry:eq12}
with \((a,d,N)=(a_j,d_j,0)\). Here \(Q_1=Q_2\) and \(m=w\eta_j\).
Since \(a_j\ge0\) and \(d_j>za_j\), the vertex comparisons for
\eqref{entry:eq16} apply with \(N=0\), giving \eqref{stars:W}.
For \(W_0=U\) the entries of the minimum are \(z\) and
\(fR-u>z\) since \(fR=c\chi>c\), while \(\eta_0/\rho=u\).
All values are positive since \(f\beta=B_*(1+t)>1\).
The mirror weights satisfy \(\sigma=z\tau'\), \(\tau=u\sigma'\),
giving positivity on the other half-line as well. Each member of
\(\Gamma\) occurs in some word in the line generators, since they
generate \(\mathcal A_\ell^+\). Every summand inherits nonnegativity
of the two weights by Laurent positivity.
\end{proof}

\begin{lemma}\label{stars:extension}
In the reference chart let \(\omega\) be a minimum weight, zero on
the original frozen variables and nonnegative on \(x\). If
\(\omega(Y)\ge F(a_Y,d_Y)\) on every active line variable for a linear
form \(F\), the bound holds on every effective real member and on
every virtual member with \(m\ge0\) in this chart.
\end{lemma}
\begin{proof}
For real members add the bounds and use \(\omega(x)\ge0\).
For a virtual label put \(A=M/(z-u),\ B=L/(z-u)\). Then \(A,B>0\) and
\[
 (a,d,k)=A(1,u,R)+B(1,z,Tz)+(0,0,m).
\]
By Lemma~\ref{line:triangle} it suffices to test
\[
 (-a,-d,k),\qquad (bd-a,-d,k-Td),\qquad (-a,ca-d,k-Ra).
\]
For line variables with \(a,d>0\) these points occur by
Proposition~\ref{line:corners}, so their weights are at least
\(F(a,d)\). Divide by \(a\) along each half-line. The normalized
labels tend to \((1,u,R)\) and \((1,z,Tz)\) by Lemma~\ref{line:fan}.
Each inequality is linear in the label, so holds at both limits,
on their positive combinations and after adding \((0,0,m)\).
\end{proof}

\begin{corollary}\label{stars:bounds}
In any reference chart, every effective real member and every
virtual member with \(m\ge0\) satisfy
\begin{equation}\label{stars:general}
 \sigma,\tau\ge0,\qquad
 \sigma\ge\min\{\rho,f\beta-1\}L,\qquad
 \tau\ge\min\{1,(g\alpha-1)/\rho\}M.
\end{equation}
At a line minimum this gives
\begin{equation}\label{stars:split}
 \sigma,\tau\ge0,\qquad \sigma\ge tL,\qquad \tau\ge M/t .
\end{equation}
\end{corollary}
\begin{proof}
For \(W_j\) use \eqref{stars:W} and \(M=-\eta_j<0\).
On the other half-line apply the mirror with \(L'=M/z\),
\(\tau=u\sigma'\) and \(f'\beta'=g\alpha\).
Lemma~\ref{stars:extension} gives \eqref{stars:general}.
Now \(f\beta=B_*(1+t)\), \(g\alpha=B_*(1+\rho/t)\),
and at a minimum \(1\le t\le\rho\).
\end{proof}

\begin{lemma}\label{stars:opposite}
At any reference chart the product of two first neighbours lying on
opposite sides of the chart has both weights strictly positive.
At a line minimum, if the outer block of a noncentral first neighbour
has virtual sum label with \(\gamma\in\Gamma\), then both weights of
the product of that first neighbour with \(\gamma\) are strictly positive.
\end{lemma}
\begin{proof}
For \(j\ge1\), \eqref{entry:eq16} with \(N=1\) gives
\begin{align}
 \sigma(O_j)&=\min\{\rho L_j-zg,\ (f\beta-1)L_j+f(wH_j-1)\},
 \label{stars:oneweight}\\
 \tau(O_j)&=H_j/\rho-ug . \label{stars:otherweight}
\end{align}
By \eqref{stars:LH}, \(L_j\ge f\) and \(wH_j>B_*>1\).
The two entries of the minimum are at least
\(f(\rho-r)=ft(\rho-1)/(1+t)\) and greater than \(ft\),
respectively. As \(\rho>2\) for \(n\ge5\),
\[
 \sigma(O_j)>\frac{ft}{1+t},\qquad
 \sigma(O_{-k})=z\tau'(O'_k)>
 \frac{zgt'}{\rho(1+t')}-f=-\frac{ft}{1+t}
 \quad (k\ge1,\ t'=\rho/t).
\]
Add these bounds and reflect to obtain the first assertion.
At a minimum, virtuality gives \(M(\gamma)>H_j\) for \(j>0\).
Thus \eqref{stars:split} gives \(\tau(O_j\gamma)>0\), since
\[
 (1/\rho+1/t)H_j>(1/\rho+1/t)ft/(1+t)=ug.
\]
The \(\sigma\)-bound follows from \(\sigma(\gamma)\ge0\).
Reflect for \(j<0\).
\end{proof}

\subsection{Elimination with integral coefficients}
Return to the original indexing of the line.
We use the inverse of \eqref{line:bottom}. A nonzero integral
pair \((r,s)\) occurs at \(x^0\) in a primitive CM precisely when
\(s+zr,s+ur>0\). Its active label is
\begin{equation}\label{stars:inverse}
 (a,d)=
 \begin{cases}
 (-r,-s)&r,s\ge0,\\
 (-r,-cr-s)&r<0,\\
 (-bs-r,-s)&s<0 .
 \end{cases}
\end{equation}
Indeed the lower cone condition for \(r<0\) is
\(-cr-s<-ur\), and the upper condition for \(s<0\) is
\(-s>z(-bs-r)\). These are the stronger of the two inequalities
in each case, since \(c-u=z,\ b-1/z=1/u\).
The origin gives the unit up to original frozen translation.

\begin{lemma}\label{stars:remove}
Let \(F\in\mathcal A\) have a finite \(T_\ell\)-expansion.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that at \(S_i\) each term of positive \(O_i\)-exponent
has active exponents \((r,s)=(0,0)\) or \(s+zr,s+ur>0\),
using the parameters at \(C_i\). One can subtract a finite
\(R_0\)-linear combination of \(O_i^jD\) with \(D\) primitive and
\(1\le j\le-\nu_x(F)\) to obtain an element of nonnegative \(x\)-order.
\item Suppose \(Z\in\mathcal A\) has a finite \(T_\ell\)-expansion,
and \(F-Z\) and all its virtual summands have nonnegative \(x\)-order.
If all virtual summands of \(Z\) and all but one virtual summand
\(E\) of \(F\) are ordinary, and \(E\) has unit coefficient in \(F\),
then \(E\) is ordinary.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For \(F=0\) take the empty sum. Otherwise the highest \(O_i\)-exponent is
\(j=-\nu_x(F)\) by Lemma~\ref{line:row}.
If \(j>0\), for each monomial of that row choose \(D\) by
\eqref{stars:inverse}. Its \(x^0\)-term is its entire \(O_i^0\)-row,
as positive powers of \(x\) give negative powers of \(O_i\).
Thus \(O_i^jD\) has the desired leading monomial up to an original
frozen translation and a unit. Match the frozen coordinates and
multiply by the current coefficient divided by this unit.
Lemma~\ref{stars:real} gives both strict weight inequalities on
\(O_i^jD\) unless \(D\) has only original frozen factors, in which case there
are no further terms. Subtracting these products therefore preserves
the hypothesis and removes the highest row. Iterate until no positive
row remains.

(ii) If \(E\) occurs in \(Z\), it is ordinary. Otherwise it retains its
unit coefficient in \(F-Z\). The real part of \(F-Z\) has nonnegative
\(x\)-order after the virtual terms are removed. Its summands are
global CMs by the signed sum observation after Lemma~\ref{line:fan}.
Subtract this real part and the other virtual terms from \(F-Z\),
then divide by the unit.
\end{proof}

\subsection{Proof for arbitrary products}
\begin{proof}[Proof of Theorem~\ref{stars:theorem}]
We compare occurrences by Lemma~\ref{cost:support}. Original frozen
translations preserve ordinariness and permute the basis up to units.
Virtual outputs from nonzero corrections lie in \(\Gamma\).
If a virtual member remains to be proved ordinary and only one
choice of blocks gives its sum label, its coefficient is a unit.
Indeed the blocks have unit coefficients by \eqref{stars:exchange},
and their full corners contribute a unit by Lemma~\ref{line:sum}.

First consider \(O_0\gamma\), where \(\gamma\) has label \((a,d,K)\).
If \(\gamma\) is real and has a positive extra power of \(x\), the
two terms of \(O_0x\) reduce the question to closure of \(\Gamma\).
For an initial primitive CM both sum labels are real.
For a lower primitive CM, \(a>0,\ d<ua,\ K=Ra\), only the
\(U^g\) term can yield a virtual sum label and then \(a>g\).
In this case \((a-g,d-f,R(a-g))\) is lower primitive since
\(d-f<ua-f<u(a-g)\).
Write \(\eta\) for its member. From
\(xO_{-1}\doteq (U')^g+V^{cg-f}\) the sum labels of \(O_{-1}\eta\) are
\((a,d-f,Ra-1)\) and \((a-g,d-cg,R(a-g)-1)\), both lower real.
Thus its virtual outputs are nonzero corrections in \(\Gamma\).

In \(S_0\) let \(B_1\) be the left coefficient of \(O_0\) in
\(O_{-1}\). By Lemma~\ref{line:row} the lowest \(x\)-row of
\(xO_{-1}\) equals \((xB_1x^{-1})(xO_0)\). Its active exponents
\((-g,cg),(0,cg-f)\) are those of \(xO_0\) translated by \((-g,cg-f)\).
Additivity of both widths forces \(B_1\) to have one active pair,
and the single full term of unit coefficient at either endpoint
makes \(B_1\) itself a monomial times a unit.
The active exponent in the highest row of \(O_{-1}\eta\) is
\[
 (-g,cg-f)+(-(a-g),c(a-g)-(d-f))=(-a,ca-d).
\]
This agrees with \(O_0\gamma\). Match the original frozen
coordinates and the unit. Since both products have just one positive
row, their difference has nonnegative \(x\)-order.
Lemma~\ref{stars:remove}(ii) now applies with the adjusted \(O_{-1}\eta\)
as \(Z\). Reflect for an upper primitive CM.

For virtual \(\gamma\) use induction on \(K\). In this case
\(\nu_x(\gamma)>0\), so \(\nu_x(O_0\gamma)\ge0\). If at most one
sum label is virtual, use Lemma~\ref{stars:remove}(ii) with \(Z=0\).

Suppose both sum labels are virtual. Then \(a>g,\ d>f\), and we may
assume \(X\ge P\) by interchange. Take \(\eta\) of label
\((a-g,d-f,K-P)\). Its face values increase by \(X-P,0\)
from those of \(\gamma\), and \(K>Td>P\), so \(\nu_x(\eta)>0\).
If real it belongs to \(\Gamma\). If virtual, a witness \((i,j)\)
for \(\gamma\) gives \((i,j-f)\) for \(\eta\), since the first slack
increases by \(zg-f>0\), the second is unchanged and the cost drops
by \(P\). Thus \(\eta\in\Gamma\).
The outer block of \(O_1\) has label \((0,f,P-1)\) and gives with
\(\eta\) the label \((a-g,d,K-1)\) sought from the \(U^g\) term
of \(O_0\gamma\). The inner block times \(\eta\) occurs in
\(O_0(U^{bf-2g}\eta)\), since \(bf-2g\ge0\). Each component in parentheses lies in
\(\Gamma\) and has height at most \(K-P\), since corrections only
decrease height. By induction all virtual outputs from that block are
ordinary. Now \(\nu_x(O_1\eta)\ge0\), so apply the unit argument first
to \(O_1\eta\), and then to \(O_0\gamma\).

\medskip\noindent\emph{Products of first neighbours.}
Proceed by lexicographic induction on
\[
                      (N,\ \textstyle\sum_{i=1}^N j_i^2).
\]
The cases \(N=0\) and \(N=1,j_1=0\) are settled. Replace any
noncentral inner block by \eqref{stars:exchange} and multiply the
extra line power into \(\gamma\) in \(\Gamma\). The second index
decreases by \(2|j|-1\) at position \(j\), so only sum labels
using the outer blocks at noncentral positions remain.

If all positions are central and both blocks are used, pair one
of each with \(\gamma\). For the final sum to be virtual the pair
label \((a-g,d-f,K-2)\) must have \(a>g,\ d>f\), since subsequent
blocks only decrease these coordinates. Thus \(K-2\ge Ra-2>0\)
and the face values increase by \(X-2,P-2\), so the pair is
effective. If virtual, take a witness for \(\gamma\) from
Proposition~\ref{cost:line} and subtract \((1,0)\) when \(R\ge2\),
or \((0,1)\) when \(T\ge2\). The slacks increase by
\((z(g-1),f-u)\) or \((zg-1,f-1)\), respectively. If \(R=T=1\),
then \(g,f\ge5,\ u<1<z\) by \(u<R/T<z\), and subtracting \((1,1)\)
changes the slacks by \(z(g-1)-1,f-1-u\), both positive.
Proposition~\ref{cost:line} allows signed witnesses, so the resulting
member lies in \(\Gamma\) and \(N\) drops by two.

For mixed positions, fix a noncentral one, say \(j>0\) by interchange.
When \(j=1\), its outer block and the \(V^f\) block of \(O_0\) have
sum label \((0,0,P-2)\), so again two factors can be removed.
When \(j\ge2\), the outer block and the \(U^g\) block of \(O_0\) can
be replaced by the two outer blocks of \(O_{j-1}O_1\) together with a
primitive upper CM of label
\[
 (A_j-A_{j-1}-g,\ D_j-D_{j-1}-f,\ T(D_j-D_{j-1}-f)).
\]
Indeed, by \eqref{stars:LH},
\[
 A_j-A_{j-1}=\frac f h
   \big((\rho-r)\rho^{j-2}+(r-1)\rho^{1-j}\big).
\]
This increases from \(bf-g\ge g\), since \(\rho-r=t(r-1)\) and
\(t\ge1\). The second label minus \(z\) times the first is
\((zg-f)(1-\rho^{1-j})>0\). Multiply the additional CM into
\(\gamma\) and take the sum label in \(\Gamma\). The second
index drops by \(j^2-(j-1)^2-1=2j-2\).
Thus in a mixed product any one noncentral position rules out
at least one of the two blocks at each central position.
This leaves at most one choice. In an all-central product we
treat the two constant choices separately.

Group the selected blocks by which face is positive before
division by \(x\). That face is at least five by \eqref{stars:margin}
and \(X,P\ge5\), and the other is zero.
If a group of size \(s\) satisfies \(5(s-1)\ge N\), remove one
factor from it, preferably a central one. In the remaining sum
label, including \(\gamma\) and all remaining divisions by \(x\),
the corresponding face is at least \(5(s-1)-(N-1)\ge1\).
The other increases by one from the virtual target. The height
also increases by one if the removed factor is central. Otherwise
the \(s-1\) remaining factors in this group are noncentral and
their primitive heights are at least five, so the height is
again at least \(5(s-1)-(N-1)\).
Thus the member \(H\) of the remaining label has \(\nu_x(H)\ge1\).
It is ordinary by effectivity if real, and by induction if virtual.

Multiply \(H\) by the removed first neighbour. Changing its block
gives a settled choice, mixed in the all-central case. Every nonzero
correction remains nonzero after adjoining the sum-label path to
\(H\), because the nonnegative shift indices add. Hence every other virtual member is ordinary. The product
has nonnegative \(x\)-order, so Lemma~\ref{stars:remove}(ii) with
\(Z=0\) extracts the target.

If \(N\ge3\), a group of size at least \(\lceil N/2\rceil\) suffices,
as does a group of size two when \(N=2\). The remaining possibilities
each have at most one choice to consider.
\begin{enumerate}
\item For a single noncentral position, use \(S_0\).
Lemma~\ref{stars:opposite} gives both strict inequalities for the
whole product. Removal uses only \(O_0D\).
\item For two noncentral positions on opposite sides, the same lemma
at \(S_0\) applies, and removal uses \(O_0^jD\) with \(j\le2\).
\item For a central position and one at \(j>0\), if \(j=1\) the only
remaining choice is in a single group. Otherwise use \(S_1\), where
the two positions are on opposite sides. The removing products
\(O_1^kD\) have indices at most \((2,2)<(2,j^2)\).
\end{enumerate}
In each case \(\gamma\) contributes nonnegative weights, and the
exponent bound follows from \(\nu_x\ge-N\). All products used for
removal therefore have ordinary virtual members by induction.
The two assertions of Lemma~\ref{stars:remove} finish the proof.
\end{proof}

\section{Transverse cluster monomials}\label{sec:trans}

At any chart \((U,V,x)\) of \(\ell\), let \(\ell^\perp\) be the line
with spectator \(U\) and active variables \(V,x\).
Here the cost of a word is the sum of the pole orders of its outside
variables relative to \(\ell\). Variables on \(\ell\), including \(x\),
have cost zero. Put \(\nu=\nu_P,\ \epsilon=\epsilon_P\),
so \(\nu+\epsilon=1,\ \nu\epsilon=1/P\).

\begin{lemma}\label{trans:fan}
For a nonzero integral pair \((r,s)\) satisfying
\begin{equation}\label{trans:cone}
                 s+T\nu r>0,\qquad s+T\epsilon r>0
\end{equation}
there is a unique primitive CM on \(\ell^\perp\), up to original frozen
translation, whose lowest \(U\)-row has active exponent pair \((r,s)\).
That row consists of one monomial of \(U\)-exponent zero with unit
coefficient. In \(T_\ell\) the CM has a block of label \((0,-r,s)\)
with unit coefficient. Its cost is
\begin{equation}\label{trans:price}
                       \max(0,-s,-Tr-s).
\end{equation}
The origin is realized by the unit.
\end{lemma}

\begin{proof}
On \(\ell^\perp\), substitute \((f,T,T\epsilon,T\nu)\) for
\((b,c,u,z)\) in \eqref{stars:inverse}. The cone conditions become
\eqref{trans:cone}, and Lemma~\ref{line:fan} gives the unique CM and
its single lowest term. Its second label is \(\max(-s,-Tr-s)\).

By Proposition~\ref{line:transfer} its expansion on \(\ell\) is a
positive sum of real members. Laurent positivity and the lowest
row just computed give nonnegative \(U\)-order on each member.
Every member attaining zero contributes its full
corner to that row by \eqref{line:rectangle}. The unique unit term
there forces one such member with label \((0,-r,s)\) and unit
coefficient. Up to normalization and frozen translation it is
\(V^rx^s\) for \(r\ge0\), and \((V')^{-r}x^{s+Tr}\) for \(r<0\).

If the transverse CM contains \(x\), its other active factor is
\(V\) or \(V'\), so the cost is zero and \(\nu_x\ge0\).
Otherwise all factors have nonpositive order. Indeed \(V,V'\)
have order zero and both rays beyond them leave \(\ell\) by
mutating \(x\). By additivity the cost is therefore
\(\max(0,-\nu_x)\) in both cases. Since \(-\nu_x\) is the second
transverse label, this gives \eqref{trans:price}.
\end{proof}

\begin{corollary}\label{trans:discount}
Let \(S,e,h_0\) be positive integers. If
\[
 T\nu e+T\epsilon S>h_0,\qquad T\epsilon e+T\nu S>h_0,
\]
the label \((0,e-S,Te-h_0)\) is realized by a block in a word of
cost \(\max(0,h_0-Te,h_0-TS)<h_0\).
If \(p,d\) are positive integers and \(d>f\nu p\), there is a word
of cost \(p\) realizing \((0,d,Td-p)\) whose outside variables all
enter at the chart obtained by mutating \(V\).
\end{corollary}
\begin{proof}
Substitute \((S-e,Te-h_0)\) in the lemma, using the unit if this pair
is zero. For the second assertion use \((-d,Td-p)\). The stronger
inequality is \(T\epsilon d>p\), equivalent to \(d>f\nu p\).
Since \(r<0\) and \(s<-Tr\), the CM is on the side beyond \(V'\)
and has cost \(p\). This half-line leaves \(\ell\) by mutating
\(x\) at \((U,V',x)\), so every outside factor has that entry chart.
\end{proof}

The formulas apply at any entry chart. The block is moved back to
\(C_0\) as a complete CM on \(\ell\). For example, beyond \(C_1\) the
next variable \(W_2\) satisfies
\(UW_2\doteq(V')^c+x^{cT-R}\) and has label \((1,c,Tc)\).
Thus a selected block \(W_2^a x^{-p}\) has label
\((a,ca,Tca-p)\) at \(C_0\). The costs do not change because
\(\nu_x\) is independent of the chart on \(\ell\).
By Lemma~\ref{cost:support}, any sum label of selected blocks occurs in
the replacement word. Thus ordinariness of its virtual members
gives ordinariness of the selected virtual member.

\section{Central variables at a fully minimal chart}\label{sec:deep}

Throughout Sections~\ref{sec:deep}--\ref{sec:full} suppose \(\chi\ge2\),
so no mutation shortens an edge at \(C_0\). We consider products of
outside variables and one \(\gamma\in\Gamma\). A central variable has
\emph{depth} \(s\) if its path from \(C_0\) has length \(s\), including
the first mutation at \(x\).
\subsection{The list of blocks}
Write \(i,j,k\) for the directions \(U,V,x\) in a mutation word.
The blocks of \(O_0\) have labels
\[
 D_U=(-g,0,-1),\qquad D_V=(0,-f,-1).
\]
Call a block a \(U\)-end if \(r_T<0\), and a \(V\)-end if \(r_R<0\).

\begin{proposition}\label{deep:list}
Let a central variable of depth \(s\ge2\) have denominator \((A,D,N)\).
Take its path to start with \(k,i\), interchanging \(U,V\) if necessary.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If both active colours have been used, every virtual sum label
involving a block of this variable belongs to \(\Gamma\).
\item If only \(i\) was used besides \(k\), the blocks to retain are
\[
\begin{array}{c|c|c}
s& U\text{-end }P_{U,s}& V\text{-end }E_{U,s}\\ \hline
 2&(1-X,0,-R)&(1,c-fR,0)\\
 3&(g-g(X-1),0,1-X)&(g,cg-f(X-1),1)\\
 s\ge4&(A-gN,0,-N)&\text{none}.
\end{array}
\]
Each listed block has a unique full lift with unit coefficient.
All unlisted blocks in \textup{(ii)} have margin at least \(J-1\).
\end{enumerate}
In \textup{(i)} the same margin bound holds except possibly for
\((1,1-c,0)\) at \(k,i,j\) with \(T=b=1,\ g=2,\ f=5,\ c=5R/2\).
Together with their mirrors these cases verify the list preceding
Proposition~\ref{cost:corrections} for central variables.
\end{proposition}

Every virtual output involving a block of margin at least \(J-1\)
lies in \(\Gamma\) by additivity of margins at the sum label,
\eqref{cost:block}, \eqref{cost:gains} and Lemma~\ref{cost:bound}.
Here and in Section~\ref{sec:single} put
\[
 \nu=\nu_n,\quad \lambda=1-\nu,\quad h_0=\nu-\lambda,\quad
 I=g\alpha,\quad B'=f\beta,\quad v_0=\alpha/R,\quad T_0=\alpha+\beta-1.
\]
Here \(u=c\lambda,\ z=c\nu\), \(J-1\le T_0\), and \eqref{cost:basic}
applies with
\begin{equation}\label{deep:pars}
 n=XP/\chi^2,\qquad I=(\nu X-\chi)/h_0,\qquad B'=(\nu P-\chi)/h_0 .
\end{equation}
Also \(\nu B'\le P-\chi\)
since \((P-\chi)-\nu B'
=\lambda(\chi-\lambda P)/h_0\) and \(\lambda P=\chi^2/(\nu X)<\chi\).
For \(r\ge1\) this yields
\begin{equation}\label{deep:r}
 B'-1-r\nu B'/\chi\ \ge\ (P-\chi)(1-r/\chi)-1
 \ \ge\ P-3-(P/2-1)r .
\end{equation}
The middle term is concave in \(\chi\), and its value at \(P/2\)
exceeds that at \(2\) by \((P/2-2)(r-1)\ge0\).
Write \(Z=B'-1-\nu B'/\chi\ge P/2-2\).

\subsection{First use of both active colours}
By \eqref{glue:two} the least weight for \(\theta=(\alpha,\beta,1)\)
is the smaller of
\begin{equation}\label{deep:ends}
 M_1=(I-1)N-\alpha A-(T\nu I/\chi)D,\qquad
 M_2=(B'-1)N-(R\nu B'/\chi)A-\beta D .
\end{equation}
Here \(\alpha/u=T\nu I/\chi\) and \(z\beta=R\nu B'/\chi\).
Put \(l=gT-b,\ l'=fR-c\). Along \(k,i,j\), Lemma~\ref{entry:den}
gives successive denominators \((0,0,1),(1,0,R),(l,1,Rl)\). Thus
\[
 N=XT(1-1/\chi),\qquad
 M_1=N[(X-1)v_0-1]-T\nu I/\chi,\qquad M_2=NZ-\beta .
\]
Replacing \(\nu\) by \(1\) in the subtraction leaves the coefficient
of \(v_0\) in \((M_1-\alpha)/T\) equal to
\(X[(X-1)(1-1/\chi)-1/\chi-1/(gT)]>0\).
Use \(v_0\ge1-\chi/X\) and minimize the concave function
\(X-\chi-X/\chi\) at \(2,X/2\). This gives
\[
 \frac{M_1-\alpha}T
 \ge (X-1)(X-\chi-X/\chi)-\frac{X-\chi}{gT}
 \ge (X-1)(X/2-2)-\frac{X-2}{gT}.
\]
For \(X\ge6\) this is at least \(3\), since \(gT\ge2\).
For \(X=5\) it is at least \(2-3/(gT)\ge1-1/T\)
(use \(T\le2\) if \(gT=2\)). Thus \(M_1>T_0\).

For \(M_2\ge T_0\), as \(\alpha<R=N/l\), it suffices that
\begin{equation}\label{deep:test}
 (N/T)(P/2-2-1/l)\ge 2\beta/T-1/T .
\end{equation}
The right side is less than \(2-3/P\), by \(B'<P-1\).
For \(P\ge8\) use \(N/T\ge5/2\).
For \(P=6,7\) one has \(X\ge6\) by \eqref{cost:basic}, so
\(l\ge2\) suffices. If \(l=1\), then \(gT=2,\ b=1,\ \chi=2\).
For \(P=7\) this gives \(T=1\), and the right side is less than
one while the left is at least \(3/2\). For \(P=6\),
\(n=3X/2,\ X\lambda=2/(3\nu)<1\), so
\[
 NZ-\alpha=R(Z-v_0)=R(4/X-\lambda)/h_0>3R/X=3T/2\ge2\beta-1
\]
using \(T\le2\).

For \(P=5\) we have \(X\ge8,\ n\ge8\), since
\(C=5+n(\chi^2/5-\chi+1)\ge5-n/4\). Thus
\(B'=5/2+(5/2-\chi)/h_0<7/2\).
When \(T=1,\ l\ge3\), the two sides of \eqref{deep:test}
are respectively at least \(2/3\) and less than \(2/5\).
When \(T=5,\ l\ge5\) the corresponding bounds are \(6/5\) and
strictly less than \(6/5\). Here \(5l/3\le gT\le2l\) excludes
\(l=4\) for \(T=5\). For \(T=5,\ l=3\) it forces \(g=1,\ \chi=5/2\),
so \eqref{deep:test} reads \(X/10\ge4/5\).
If \(l=2\), then \(g=4,\ T=1,\ \chi=2,\ n=5X/4\).
Now \(X\lambda=4/(5\nu)<1\) gives
\(NZ-\alpha=R(2Z-v_0)=(6-2X\lambda)/(4h_0)>1>2\beta-1\).
This leaves only \(P=5,\ l=1\).

\subsection{Propagation after the first change of active colour}
For each form in \eqref{deep:ends} divide its value at a variable's
denominator by \(\sqrt{d_a}\) for the colour \(a\) of the variable,
where \((d_i,d_j,d_k)=(R/g,T/f,1)\). Write \(q_s\) for the resulting
value along \(k,i,k,i,\ldots\) at depth \(s\), with \(q_0\) taken at
\(U\), and \(v_j\) for the value at \(V\) with denominator \((0,-1,0)\).
Let \(r_s\) be the edge length from the latest colour to \(j\).
Lemma~\ref{entry:den} and edge mutation give
\[
 q_{s+1}=\sqrt X q_s-q_{s-1},\qquad
 r_{s+1}=\sqrt X r_s-r_{s-1},\qquad
 r_0=\sqrt n,\quad r_1=\sqrt P .
\]
The first mutation at \(j\) after \(s\ge2\) steps gives
\(w_s=r_sq_s-v_j\).

We claim \(q_3\ge q_1>0,\ w_2\ge v_j\).
For \(M_1\) the first comparison is
\((X-3)I-X+2\ge0\) by \eqref{cost:basic}.
For \(M_2\) it is
\[
 (X-2)(B'-1)-X\nu B'/\chi
 \ge (P/2-2)X-2(P-3)\ge0
\]
by \eqref{deep:r} with \(r=X/(X-2)\) and the product bound in
\eqref{cost:basic}. For \(M_1\) the second comparison becomes
\((\chi-1)[(X-1)v_0-1]\ge2\nu v_0\),
which follows from \((X-3)v_0\ge1\). For \(M_2\) it follows from
\(NZ\ge XT(P-4)/4\ge2T>2\beta\) at \(s=2\).

Thus \(q_2\ge2q_1/\sqrt X>0\) and
\(q_3=\sqrt X q_2-q_1\ge\sqrt X q_2/2>q_2\).
Also \(r_2=\sqrt{XP}(1-1/\chi)>r_1\). The recurrences now give
strict increase of both sequences from \(s=2\), whence
\[
 w_s\ge r_sq_s/2>q_s,\qquad
 w_s\ge r_2q_2/2\ge\sqrt P q_1/2>q_1 .
\]
Hence \(w_s\ge w_2\) and \(w_s>q_{s-1}\). At each subsequent step
the newest normalized value stays largest, since the recurrence
multiplies it by at least \(\sqrt5\) and subtracts a smaller value.
In particular each return to a colour increases its unnormalized
value. As \(\sqrt{d_{\rm new}/d_{\rm last}}\,p_{\rm last,new}
=|b_{\rm last,new}|\), we have
\begin{equation}\label{deep:new}
 M_{\rm new}\ge |b_{\rm last,new}|(1-1/\sqrt5) M_{\rm last}
\end{equation}
for either form. Thus only an entry of absolute value one could
lose the bound \(T_0\).
Mutating \(k\) first creates an edge of length
\(\sqrt{XP}(1-1/\chi)\ge\sqrt{XP}/2\), strictly longer than the
two other edges. Each subsequent step replaces a nonmaximal edge
by one longer than the current maximum, since the new length is at
least \((\sqrt5-1)\) times that maximum. Thus the two absolute
entries on any given edge never decrease, their ratio being fixed.
Set \(d_0=1-1/\chi\). The two entries for \(r_2\) are \(l,l'\),
those for \(r_3\) are \(f,T\) multiplied by \(Xd_0-1\ge3/2\),
and those for \(r_4\) are \(l,l'\) multiplied by
\(X-1-1/d_0\ge2\). These are integer entries.
At the mutation at \(j\) the edge between \(i,k\) changes to
\(r_sr_{s+1}-\sqrt X\), so its entries are at least \(g,R\)
multiplied by
\[
 r_2r_3/\sqrt X-1=P d_0(Xd_0-1)-1\ge11/4.
\]
For \(s\ge3\) both incident edges \(r_s,r_{s+1}\) also have all
entries of absolute value at least two. For \(s=2\) the same holds
on both edges incident with \(k\). Changing \(k\) therefore replaces
any entry of absolute value one on \(ij\) by one of absolute value at
least \(2\cdot2-1\). Until then \(i,j\) alternate, so only the first
return to \(i\) with \(l'=1\) needs checking.

In this case \(c=1,\ \chi=2,\ fR=2,\ R\le2,\ R/N=1/n\le1/5\),
since \(l^\prime=1\) and \(l=b=n\).
Subtracting the value at depth two from the value at \(k,i,j\)
gives for \(M_1\)
\[
 (N-R)[(X-1)v_0-1]-T\nu I/2
 \ge (2XT/5)[(X-9/4)v_0-1].
\]
This is at least \(21T/10\) for \(X\ge6\). For \(X=5\),
\(v_0\ge3/5,\ T\ge4\) give at least \(13T/10\).
Both bounds are at least \(T+1\ge T_0\).
For \(M_2\) the value is \((N-R)Z-\beta\).
If \(P\ge6\) then \((N-R)Z\ge2T\) by \(N=XT/2\),
\(N-R\ge4N/5\) and \(Z\ge1\). Also
\(R+2\beta-1<R+2T-2/f-1\le2T\).
If \(P=5\), then \(R=2,\ T=5,\ X\ge8\), and
\((N-R)Z\ge9>R+2\beta-1\) since \(B'<7/2\).

\subsection{The exceptional row}
Now take \(P=5,\ l=1\). Necessarily \(T=b=1,\ g=2,\ f=5\),
\(c=5R/2\) with \(R\ge4\) even. Thus \(1<u<2,\ \beta\ge3/5\).
For the variable at \(k,i,j\) the second weight and the threshold are
\[
 m_0=(c-1)\beta-\alpha=(c+u-1)\beta-R,\qquad
 J-1=(R-u)\beta .
\]
Here \(J=J_T\) since
\(J_R-J_T=(R-T)(1-w\beta(z-u)/(RT))\) and \(w\beta(z-u)=\beta(R-Tu)<RT\).
Thus \(6m_0-5(J-1)=(10R+11u-6)\beta-6R>0\).
For \(s\ge3\), the bound \(q_3/q_2\ge\sqrt X/2\ge\sqrt2\)
and \(r_3>r_2,\ v_j>0\) give \(w_s\ge w_3>(6/5)w_2\).
For \(s=2\) the next mutation, at \(i\) or \(k\), has multiplier
at least three, since \(l'=c\) and \(Xd_0-1\ge3\). Hence
\eqref{deep:new} gives the threshold at this step. For the
continuation \(i,j\), the two successive factors in \eqref{deep:new}
give at least \(c(1-1/\sqrt5)^2>6/5\) times the value at \(k,i,j\).
Further returns increase the value at each colour, and a mutation
at \(k\) removes the unit entry as above.

For \(k,i,j\) itself the vertices \eqref{entry:eq9} are
\[
 (-1,c-1,0),\quad(-1,5R-1,-R),\quad
 (2R-2,-1,1-R),\quad(2R-1,-1,-R).
\]
The last two weights exceed \(R\), since \(\alpha\ge R/2,\ \beta<1\).
Cut the hull at \(U\)-exponent zero. Each new vertex divides a
segment from the first pair to the last pair at fraction
\(1/(2R-1)\) or \(1/(2R)\) according to its far endpoint.
Using \(m_0\) as lower bound at the start gives respective bounds
\[
 (c-1-c/(2R-1))\beta-(R-1)/(2R-1),\qquad
 (c-1-c/(2R))\beta-1/2 .
\]
They are at least \(3R/2-3/5-(5R/2-1)/(2R-1)\) and
\(3R/2-37/20\), respectively, both greater than \(R>J-1\).
This covers all nonnegative \(U\)-exponents. At exponent \(-1\)
Proposition~\ref{entry:faces} gives the unique block
\(x^{-R}U'V^{c-1}\) with label \((1,1-c,0)\), as in the mirror
of case (iv) of Section~\ref{sec:cost}.

For a virtual sum label involving this block, let \(N'\) be the
sum of the other outside pole orders. Multiply each other block by
\(x\) to its variable's pole order, making it effective by \eqref{cost:block}.
Add the integer witnesses in Proposition~\ref{cost:line} for these
real members and \(\gamma\). The target differs from their sum label
by \((1,1-c,-N')\).
If \(N'\le R/2-2\), add \((2,-2R-N')\) to the witness.
Its cost changes by \(-N'\) and the slacks increase by
\(R/2-u-N'\) and \(R/2+2u-1-N'\), both positive.
Apply Proposition~\ref{cost:line}. For \(N'\ge R/2-1\), use
\(\mu=(R-2)/(5R-8)\) and \eqref{cost:block}. The total margin
exceeds \(m_0+\mu N'\), and
\[
 m_0+\mu N'-(J-1)>
 -R/10+3/5+\frac{(R-2)^2}{2(5R-8)}
 =\frac{18R-28}{10(5R-8)}>0 .
\]
This proves \textup{(i)}.

\subsection{Alternating words in two colours}
Along \(k,i,k,i,\ldots\), write \(a=RA\), so \(D=0\). Two steps
of the denominator recurrence give
\[
 N'=(X-1)N-a,\qquad a'=XN-a .
\]
In particular
\[
\begin{array}{c|cccc}
s&2&3&4&5\\ \hline
 A&1&g&X-1&g(X-2)\\
 N&R&X-1&R(X-2)&X^2-3X+1 .
\end{array}
\]
Thus \(1\le a/N<1/\nu_X\) for \(s\ge2\), by \(a'-N'=N\)
and \eqref{entry:tangent}. In particular \(N'/N=X-1-a/N>1\).
The support polygon has vertices
\[
 L_0=(gN-A,0,-N),\quad W=(-A,fN,-N),\quad E=(-A,H,a-N),
 \qquad H=f(N-a/\chi)>0 .
\]
Their weights are
\[
 m_L=(I-1)N-v_0a,\qquad m_W\ge m_E=(B'-1)N-\nu B'a/\chi .
\]
The block at \(L_0\) is unique with unit coefficient by
Proposition~\ref{entry:faces}. The two-step matrix has trace \(X-2\)
and determinant one, so \(p_s=m_L\) satisfies the recurrence of
case (ii) preceding Proposition~\ref{cost:corrections}. Indeed
\((N,a)=(0,-R),(1,0)\) gives \(p_0=\alpha,\ p_1=I-1\), and the
table gives \(p_2,p_3\).

Suppose first \(s\ge4\). Applying \eqref{deep:r} with \(r=a/(N-1)\)
gives
\begin{equation}\label{deep:outer}
 m_E-T_0\ge(P-3)(N-1)-(P/2-1)a-\alpha+(1-1/f)B' .
\end{equation}
The right side increases weakly along either parity, since
\[
 \frac{a'-a}{N'-N}=\frac{X-2a/N}{X-2-a/N}
 \le\frac{X-2}{X-3}\le\frac{P-3}{P/2-1}.
\]
The derivative of the ratio has sign \(4-X\), and the last
inequality follows from \(X\ge8\) for \(P=5\), \(X\ge5\) otherwise.
Put \(D_*=(X-4)(P-4)-4\ge0\). At depth five \eqref{deep:outer}
is at least \(XD_*/2\) by \(\alpha\le X\). At depth four,
using \(\alpha\le R\), it is at least
\begin{equation}\label{deep:four}
 \tfrac R2(D_*+P-4)-P+3+(1-1/f)B'.
\end{equation}
If \(R=1\), then \(f\ge2\). For \(f=P\), \(B'\ge P/2\)
gives the lower bound \((D_*+1)/2\).
For \(2\le f\le P/2\) use \(B'\ge P-\chi\ge P-f\).
This gives at least \(D_*/2+2+P/2-f-P/f\ge0\), since
\(f+P/f\) is convex with equal values at the two endpoints.

For \(R\ge2\), \eqref{deep:four} is at least
\(D_*-1+(1-1/f)B'\), nonnegative unless \(D_*=0,\ f=1\).
Then \(X+P-3=XP/4\), so \(C\le3\) forces \(\chi=2\) and
\(n=XP/4\). At every even depth \(s\ge4\) retain the term
\(\lambda B'a/2\) in
\[
 m_E-T_0=B'(N-1-a/2)+\lambda B'a/2-N+1-\alpha .
\]
Here \(N\ge R(X-2)\ge6,\ a/N<7/5\), so \(N-1-a/2>0\).
Using \(B'\ge P-2\) in the other terms gives the right side of
\eqref{deep:outer}, already bounded below by \(-1\).
The retained term exceeds \(4(P-2)(X-1)/(XP)>1\), since
\(\lambda>1/n\) and \(a\ge R(X-1)\).
Thus \(m_E\ge T_0\) for all \(s\ge4\).

Except at \(L_0\), all support points have \(V\)-exponent at least one. Cutting the
triangle at one gives new vertices on \(L_0E,L_0W\). The second
weight exceeds the first by \((cI-fR)A/(fH)\ge0\), since \(I\ge\chi\).
The first weight is
\[
 \beta+(1-1/H)m_L-\frac{N-(1-v_0)a}{H}
 \ \ge\ \beta+v_0N(1-2/H).
\]
Indeed \(m_L\ge v_0N\) since
\(v_0(X-1-1/\nu_X)>1\), and \(N-(1-v_0)a\le v_0N\).
Use \(H>fN(1-1/(2\nu_X))\). For \(X\ge6\), \(N\ge3R\)
by the table, so \(fR\ge2\) gives \(H>2\). For \(X=5\), we get
\(N\ge11,\ H\ge4\) if \(R=5\), and \(N\ge3,\ H\ge2\) if \(R=1\)
since then \(f\ge2\). In the first two cases \(v_0N(1-2/H)\ge\alpha\),
and in the last it is nonnegative with \(\alpha\le1\). Thus both
cuts have weight at least \(T_0\).

For depths two and three specialize \(v\) and the original frozen
variables to one. Positivity preserves projected support and lifts
each coefficient one uniquely to a full unit term. The negative
\(U\)-row is given by Proposition~\ref{entry:faces}. The other terms
have nonnegative active exponents, hence are real blocks in the
current chart by Lemma~\ref{line:negative}.
Set \(O=(U^g+V^f)/x\). At depth two the variable is
\(Y_2=(O^R+V^{fR-c})/U\).
The negative row gives \(x^{-R}U'V^{fR-c}\), and the remaining
terms have monomials \(x^{-R}U^{gj-1}V^{f(R-j)}\), \(1\le j\le R\).
The endpoint \(j=R\) is \(P_{U,2}\).
For \(1\le j<R\) the weight minus \(T_0\) is
\[
 (j-2/g)I+(R-j-1/f)B'-R+1.
\]
For \(R=2\) use \(g\ge3\) and \((g-2)\alpha\ge1\).
For \(R\ge3\) check the two endpoints by affinity. At \(j=R-1\)
one has \(((R-1)g-2)\alpha\ge R-1\) by \(\alpha\ge R/2\)
and \(R\ge5\) if \(g=1\). At \(j=1,\ g\ge2\) use
\((R-2)B'\ge R-1\). At \(j=1,\ g=1\), we have
\(\alpha<R-1\) and \((R-2)B'\ge2(R-1)\), since \(B'\ge5/2\)
for \(R\ge6\) and \(B'\ge11/2\) for \(R=5\).

At depth three, \(N=X-1\) and \(OY_3=Y_2^g+V^{fN-cg}\). Combining
the last term of the binomial expansion with \(V^{fN-cg}\) gives
\[
 Y_3=\sum_{r=0}^{g-1}\binom gr O^{N-Rr}V^{(fR-c)r}/U^g
       +V^{fN-cg}x/U^g .
\]
The negative row is \(x^{-N}(U')^gV^{fN-cg}\). The other monomials
have the form
\[
 U^{g(j-1)}V^{f(N-j)-cr}x^{Rr-N},\qquad
 0\le r\le g-1,\quad 1\le j\le N-Rr.
\]
The pure end is \(r=0,\ j=N\). Otherwise set \(y=N-j,\ d=Rr\),
so \(1\le y\le X-2,\ 0\le d\le y\). Their weight \(m\) satisfies
\begin{align}
 m+1&=(I-1)(X-2-y)+(B'-1)y+(1-B'/\chi)d \nonumber\\
 &\ge(I-1)(X-2-y)+B'y/2, \label{deep:three}
\end{align}
since \(B'\ge\chi\ge2\).

If \(y=1\), the last two terms on the first line have sum at
least \(\beta-\mathbf1_{\{f=1\}}\). For \(f\ge2\) use
\eqref{deep:three}, and for \(f=1\) use \(R\ge2\), hence \(d=0\).
It suffices that
\((X-3)(I-1)\ge\alpha+\mathbf1_{\{f=1\}}\).
For \(X\ge6\) this follows from \(I\ge X/2\) and \(\alpha\le I\).
For \(X=5\), \(2(I-1)\ge I\), and \(g=5\) gives \(\alpha\le1\).
The remaining case \(X=5,\ g=f=1\) forces \(R=5,\ c=2,\ \chi=5/2\).
Here \(I=5/2\), and \(P\) is a multiple of five at least ten,
so \(\beta\ge15/2\). Thus
\(m+1=2+\beta\ge5+\beta/2\ge J_R\) by
\(J_R=R-T+\beta+T\alpha/R\).

For \(y\ge2,\ g\ge2\) it suffices to compare the affine lower
bound in \eqref{deep:three} with \(\alpha+\beta\) at the endpoints.
At \(y=2\) use \((X-4)(I-1)\ge\alpha\), since \(X=5\) forces \(g=5\).
At \(y=X-2\) we need \(B'((X-2)/2-1/f)\ge\alpha\).
For \(X\ge7\) use \(B'\ge5/2,\ \alpha\le X/2\), for \(X=6\)
use \(B'\ge3\), and for \(X=5\) use \(R=1,\ f\ge2\).
For \(g=1\) we have \(d=0\), so the first line of \eqref{deep:three}
is affine. At the remaining endpoint \(X-2\) it suffices that
\((X-3)(B'-1)\ge I+1\). Since \(I<X-1\), use \(B'\ge5/2\)
for \(X\ge9\), \(B'\ge11/2\) for \(X=5\), and \(B'\ge3\)
for \(6\le X\le8\). The last bound follows from \(P\ge6\)
or, for \(P=5\), from \(X=8,\ n=10,\ \chi=2\) by the square
condition \(nXP=(bfR)^2\) and \(5\le n\le XP/4\).
Finally \(H=f(X-1)-cg=g(fR-c)-f\), so the two shallow labels
are the mirrors of case (iii) preceding Proposition~\ref{cost:corrections}.
This proves Proposition~\ref{deep:list}.

\subsection{Separating the two ends}
Call \(P_{U,s}\) a pure end and \(E_{U,s}\) a shallow end.
Use \(P_{V,s},E_{V,s}\) for their mirrors.

\begin{proposition}\label{deep:compete}
Suppose a central variable other than \(O_0\) occurs.
After accounting for virtual sum labels in \(\Gamma\) and for those
occurring in products of smaller total pole order with one factor
in \(\Gamma\), at most one simultaneous choice of central blocks
can remain. All the remaining central ends have the same direction.
\end{proposition}

\begin{proof}
For uniqueness beyond \(O_0\), Proposition~\ref{deep:list}
leaves depths two and three. Put
\[
 K=fR-c,\qquad H=f(X-1)-cg,\qquad
 K\ge c,\quad H\ge f(X/2-1)>f .
\]
The two pairs of margins, pure and shallow respectively, are
\[
\begin{array}{ll}
 p_2=(X-1)\alpha-R,& o_2=K\beta-\alpha,\\
 p_3=(X-2)I-X+1,& o_3=1-I+H\beta .
\end{array}
\]
If \(o_3<T_0\), then \((H-1)\beta<I+\alpha-2\). As \(H\ge2\),
\[
 p_3-T_0>(X-3)I-2\alpha-X+4\ge(X-5)X/2-X+4 .
\]
This is positive for \(X\ge6\), and for \(X=g=5\)
the first lower bound is positive. If \(X=5,\ g=1,\ H\ge3\),
then \(\beta<I-1\), giving \(p_3-T_0>I-2>0\).
If \(X=5,\ g=1,\ H=2\) we have \(f=1,\ c=2,\ \chi=5/2\),
so \(I=\alpha=5/2,\ \beta\ge P/2\ge4\), a contradiction.

Suppose \(o_2<T_0\), so \((K-1)\beta<2\alpha-1\).
For \(K\ge3\), \(p_2-T_0>(X-3)\alpha-R+3/2\ge3/2\).
For \(K=2\), \(p_2-T_0>(X-4)\alpha-R+2\), enough for \(X\ge6\)
or \(R=1\). The case \(X=R=5\) contradicts \(fR=K+c\le4\).

For \(K=1\), \(c=1,\ fR=2,\ b=gT/2,\ \chi=2,\ R\le2<T\).
Here \(J=J_R=R+(1-d_0)\beta\), where \(d_0=Tu/R=2/(X\nu)>2/X\).
By \eqref{deep:pars}, \(g\alpha-X+2=(1-\nu)(X-4)/h_0>0\), so \(\alpha>R(1-2/X)\).
If \(o_2<J-1\), then \(d_0\beta<\alpha+R-1\), hence
\[
 p_2-J+1>(X-1)\alpha-2R+1-\tfrac{X-2}2(\alpha+R-1)
 =\tfrac X2(\alpha-R+1)-R>X/2-2R .
\]
Thus only \(R=2,\ g=3,\ X=6\) remains.
Now \(T\ge6\) is even and \(\nu>5/6\), giving
\(4/3<\alpha=2(\nu-1/3)/(2\nu-1)<3/2\) and \(\alpha/\nu<2\).
For \(T\ge10\), \(\beta=T-\alpha/\nu>8\), so \(d_0\beta>8/3>\alpha+1\).
For \(T=6\), use \(\beta<6-4/3,\ d_0>1/3\) in the first line
to get \(p_2-(J-1)>5/9\).

At \(T=8\) we have
\[
 (b,c,g,f,R,T)=(12,1,3,1,2,8),\qquad
 p_2=o_2=3+5/\sqrt6,\qquad J=2+10/\sqrt6 .
\]
Any additional outside variable contributes margin \(>\mu=1/4\),
which suffices since \(9/4>5/\sqrt6\).
Otherwise lower the line factor to the least height allowed by
\(\Gamma\) for its fixed active pair. This is \(\max(0,Ra,Td)\)
for a real pair and the least cost in \eqref{cost:witness} for a
virtual pair. Both are even, as are the height shifts \(-2,0\) of
the two ends. Either virtual sum \((a,d,k)\) has margin greater
than \(J-2\). Lemma~\ref{cost:bound} gives an even cost strictly less
than \(\alpha a+\beta d+J<k+2\), hence at most \(k\).
Restoring any extra power of \(x\) preserves the witness.

We next compare opposite directions. The pure margins satisfy
\begin{equation}\label{deep:pair}
 p_s\ge\alpha,\qquad
 \min(p_s,I-1)\ge I-1-\mathbf1_{\{R=1\}}\alpha\qquad(s\ge2).
\end{equation}
Indeed \(p_2-\alpha=(X-2)\alpha-R>0\) and
\(p_3-(I-1)=(X-3)I-X+2>0\). Also
\(p_3-\alpha\ge(X-3)I-X+1>0\).
The difference \(p_2-(I-1)=(X-g-1)\alpha-R+1\) is positive
if \(R\ge2\), since \(X-g-1\ge2\), and equals \(-\alpha\)
otherwise. The two-step recurrence proves \eqref{deep:pair}.
Consequently \(P_{U,s}\) paired with \(P_{V,s'}\) or \(D_V\)
gives margin at least \(T_0\).

For \(P_{U,s}\) or \(D_U\) paired with \(E_{U,2}\) or \(E_{U,3}\),
respectively, \eqref{deep:pair} reduces the same bound to
\begin{align*}
 (g-2-\mathbf1_{\{R=1\}})\alpha+(K-1)\beta&\ge0,\\
 1+(H-1)\beta&\ge(1+\mathbf1_{\{R=1\}})\alpha.
\end{align*}
Suppose \(g\ge2\). The first holds since \(R=1\) implies \(g\ge5\).
In the second, if \(R\ge2\) then \(X\ge6\), and the left side is
at least \(1+(X/2-2)5/2\ge X/2\ge\alpha\).
If \(R=1\), use \(f\ge2\) to get \(1+(X/2-3/2)5/2>2\alpha\).

If \(g=1\), then \(R=X\ge5,\ H=K-f\), so the second implies
the first by \(f\beta>1\). The second reads
\((H-1+u)\beta\ge R-1\). Put \(m_1=bf=P/\chi\ge2\).
Since \(B'\ge\chi(m_1-1)\) the left side is at least
\[
 [(R-1-1/f)\chi-\nu R](m_1-1).
\]
For \(m_1=2\), \(\chi=P/2\). If \(P\ge6\) the bound exceeds
\(3(R-2)-R\ge R-1\). If \(P=5\), use \(R\ge8\) and
\((5/2)(R-2)-R\ge R-1\).
For \(m_1\ge3\), use \(R\lambda>R/n=\chi/m_1\ge2/m_1\)
and \(1/f\le1\) to obtain the lower bound
\((R-4+2/m_1)(m_1-1)\). Its difference from \(R-1\) increases
in both parameters and is positive at \((6,3),(5,4)\).
The pair \((5,3)\) would give \(P=m_1\chi\le15/2\) although \(P\ge8\).

For two opposite shallow ends set \(K'=gT-b,\ H'=g(P-1)-bf\).
At equal depths the active sums are \((1-K',1-K)\) or
\((g-H',f-H)\). Both coordinates are nonpositive and the height
is nonnegative, giving an initial CM.
At depths two and three in that order the sum is \((1-H',f-K,1)\).
If \(R\ge2\) then \(K\ge fR/2\ge f\), again giving a CM.
If \(R=1\), then \(g\ge5,\ f\ge2c,\ cT\ge2\), whence
\[
 H'+1=g[T(f-c)-1]+1\ge5Tc-4\ge(2c+1)T .
\]
The last inequality uses \((3c-1)T\ge2cT\ge4\).
The margin satisfies
\[
 1+\alpha(H'-1)-c\beta>T\alpha>J_R-1,
\]
by \(\alpha\ge1/2,\ \beta<T,\ J_R=1-T+\beta+T\alpha\).
Exchange colours to reverse the order of depths.

Replace a pair giving an initial CM and \(\gamma\) by the member
of \(\Gamma\) at their sum label (Proposition~\ref{cost:line}).
An original frozen translation matches the full label. Both deleted
orders are positive, and Lemma~\ref{cost:support} preserves occurrence
of the target. Thus a surviving end beyond depth one fixes every
central direction, including the choice at \(O_0\).
\end{proof}

\section{Multiplying back one central variable}\label{sec:single}

\begin{lemma}\label{single:recover}
In a product of one or more outside variables and one \(\gamma\in\Gamma\),
choose a block with unit coefficient from each outside variable.
Let \(E\) be the virtual member at their sum label with \(\gamma\).
Suppose all virtual outputs from other choices or nonzero corrections
are ordinary. Replace \(\gamma\) and a subset of the chosen blocks
by the member \(H\) at their sum label, assuming \(H\) ordinary.
Let \(F\) be the product of \(H\) and the remaining outside variables
in any order. Then \(E\) is ordinary if \(\nu_x(F)\ge0\) or if both
minimum weights of \(F\) are positive at a common \(S_j\).
\end{lemma}
\begin{proof}
Use the full sum label for \(H\). The path to \(H\) has shift
zero, so every choice or correction in \(F\) extends to the
original product with its shift unchanged (Lemma~\ref{cost:support}).
Thus every virtual output has positive order by \eqref{cost:block}
and \eqref{cost:gains}. If \(E\) also occurs by another path, it is
ordinary by hypothesis. Otherwise the chosen corners give it unit
coefficient by \eqref{cost:shift}. Apply Lemma~\ref{stars:remove}
with \(Z=0\) in the first case. In the second case each row
correction \(O_j^a D\), with \(a>0\) and \(D\) primitive, has
virtual members of positive order by the same margin bound,
all ordinary by Theorem~\ref{stars:theorem}.
\end{proof}

\begin{proposition}\label{single:result}
Let \(H\in T_\ell\) have effective label \((a,d,k)\) and
\(m(H)\ge0\). Choose a \(V\)-end of a central variable \(Y\)
from Proposition~\ref{deep:list}, allowing \(D_V\) for \(O_0\).
For denominators \((A,D,N)\) put
\[
 K=fN-cA-D,\qquad e=TK+RA-N .
\]
If \((a+A,d-K,k+RA-N)\) is virtual, its member belongs to
\(\Gamma\) or there exists \(j\in\{0,1\}\) at which both minimum
weights of \(YH\) in \(S_j\) are positive.
\end{proposition}
\begin{proof}
For \(D_V\) and the pure \(V\)-ends, \(A=0\) and \(TD/N<1/\nu_P\).
For the shallow ends, \(D=0\) and \(\xi=RA/N\) is \(1\) or
\(X/(X-1)\) (Proposition~\ref{deep:list}). Thus \(K>0,\ RA+TD<2N\)
and the two face values are \(-N\) and \(e>2N\). Indeed \(e/N\)
is \(P-1-TD/N>P-1-7/5\) in the first case. In the two shallow
cases it is \(P(1-1/\chi)\) or
\((P(X-1-X/\chi)+1)/(X-1)\ge(5(X/2-1)+1)/(X-1)>2\).
For \(L=d-ua,\ M=za-d\) virtuality gives
\begin{equation}\label{single:virtual}
 L>K+uA=fN-zA-D .
\end{equation}

\subsection*{Weights at the two charts}
Use \(\sigma_0,\tau_0\) with weights \((z,1,0),(u,1,0)\) in
\(S_0=(U,V,O_0)\). In \(S_1=(U,V',O_1)\) take \(\sigma_1,\tau_1\)
with weights \((z,\rho,0),(u,1/\rho,0)\). Since \(z/\rho=u\)
and \(\rho u=z\), these are positive multiples of the two weights
for row elimination at \(S_1\). The four weights in \(C_0\) are
\begin{equation}\label{single:weights}
 \begin{gathered}
 (z,1,f),\quad(u,1,ug),\qquad(z,1,Q),\quad(u,h_1,f/\rho),\\
 Q=z(bf-g),\qquad h_1=\min(1,(P-1)/\rho).
 \end{gathered}
\end{equation}
For \(S_0\) this follows from \(ug/f=\chi/(\nu P)<1\)
and \(zg/f=\nu X/\chi>1\).
For \(S_1\), use \(xO_1\doteq U^{bf-g}+(V')^f\).
The differences \(Q-\rho f=f-zg<0\) and
\(u(bf-g)-f/\rho=f-ug>0\) determine the minima.
Then \(TQ=bz(P-\chi)>bz,\ bu=1+1/\rho\) give the two values on
\(V\) from \(VV'\doteq U^b+x^T\).

We need
\begin{equation}\label{single:H}
 \begin{aligned}
 \sigma_0(H)&\ge\min(\rho,B'-1)L,&
 \tau_0(H)&\ge k_0 M,\qquad k_0=\min(1,(I-1)/\rho),\\
 \sigma_1(H)&\ge\rho L,&\tau_1(H)&\ge0 .
 \end{aligned}
\end{equation}
The first two inequalities are \eqref{stars:general} at \(C_0\).
Lemma~\ref{stars:real} at \(C_1\) gives nonnegativity on all rays
for \(S_1\). More precisely,
\begin{equation}\label{single:upper}
 \sigma_1(W_j)=\rho\ell_j\qquad (j\ge0).
\end{equation}
At \(j=0\) use \(z=\rho u\). At \(C_1=(V',U,x)\) the upper rays
\(W_j,\ j\ge1\), start with \(V'\). Their labels \((ca_j-d_j,a_j)\)
give \(L'=\ell_j/z\) with roots \(1/z,1/u\), as in \eqref{entry:eq15}.
In this ordering \(\sigma_1=z\sigma'\) and
\[
 f'\beta'=(bf-g)\frac{(cT-R)/u-T}{1/u-1/z}
 =Q\beta=(1+\rho)(1-\chi/P)B'>1+\rho ,
\]
since \((1-\chi/P)B'\ge P/4\). Thus \eqref{stars:W} gives
\(\sigma_1(W_j)=z\rho L'\). On the remaining rays \(L\le0\).
All four weights in \eqref{single:weights} are positive on \(x\),
so Lemma~\ref{stars:extension} at \(C_0\) gives \eqref{single:H}.

\subsection*{The adjacent chart}
For \(\sigma_1\) on the vertices of \(Y\) in \eqref{entry:eq9},
the differences from the value at \(P_1\), taken
at \(P_4,P_3,P_2\) respectively, are
\[
 (zg-f)N+(TQ-bz)D,\qquad (zg-f)N,\qquad (RQ-c)A.
\]
All are nonnegative by \(TQ\ge bz\), \(zg>f\) and
\(RQ/c=\nu X(P/\chi-1)\ge1\). Consequently
\begin{equation}\label{single:sig}
 \sigma_1(Y)=N(zg-\rho f)-zA-D .
\end{equation}

To show \(\tau_1(Y)>0\), put \(c_*=ug-f/\rho\). We claim
\begin{equation}\label{single:cstar}
 Tc_*=(\chi-\lambda P)/\nu>1/\nu_P .
\end{equation}
Set \(\eta=1-\nu_P\) and \(\chi_*=P(\lambda+\nu\eta)<P/2\),
since \(\nu\nu_P>1/2\).
Using \(n\lambda\nu=P\eta\nu_P=1\) gives
\[
 n+n\chi_*^2/P+P-n\chi_*
 =3+\frac{\lambda+\eta-2\lambda\eta}{\nu\nu_P}>3.
\]
The polynomial on the left as a function of \(\chi_*\) is decreasing
up to \(P/2\). Its value at \(\chi\) is \(C\le3\).
Hence \(\chi>\chi_*\), which is \eqref{single:cstar}.

At \(P_4,P_3\) the coefficients of \(D\) are
\((P-1)/\rho-1-h_1,-h_1\), so the smaller weight is \(c_*N-uA-D\).
It is positive by \eqref{single:cstar}, since \(TD/N<1/\nu_P\)
if \(A=0\) and \(TuA/N=\chi\xi/(\nu X)\le5/(8\nu)<1\) otherwise.
The smaller of the values at \(P_1,P_2\) is
\[
 c_3N-a_3 A-h_1D,\qquad
 c_3=f(h_1-1/\rho),\qquad a_3=\max(u,u+ch_1-Rf/\rho).
\]
Since \(\rho h_1=\min(\rho,P-1)>2\), we have
\(Tc_3>Ph_1/2>2h_1\) and \(Rc_3>Rf/\rho=c\chi/\rho>2u\).
Moreover
\[
 Rc_3-2(u+ch_1-Rf/\rho)
   =c[h_1(\chi-2)+\chi/\rho-2\lambda]>0 .
\]
Thus \(a_3 A+h_1D<c_3N\) by \(RA+TD<2N\).

By \eqref{single:H} and \eqref{single:sig} both weights on \(YH\)
in the adjacent chart are positive if
\begin{equation}\label{single:gateA}
 L>uA+D/\rho+N(f-ug).
\end{equation}
For \(A=0\) this always holds, since the right side of
\eqref{single:virtual} minus the right side of
\eqref{single:gateA} is \((\chi N/T-D)/\nu>0\).

\subsection*{The central chart}
There remains a shallow end, so \(D=0,\ RA-N\in\{0,1\}\).
The points \(P_1,P_3\) give
\(\sigma_0(Y)=-zA,\ \tau_0(Y)=-uA\), respectively.
For the first minimum use \(zg>f,\ Rf\ge c\), and for the
second use \(ug<f,\ K>0,\ RA\ge N\).
By \eqref{cost:basic}, \((X-2)(P-4)>4\), so
\[
 zA/(fN)=\nu\xi/\chi<X/(2(X-1))<1-2/P\le1-1/B'.
\]
Also \(\xi/\chi\le5/8\), so \(zA/(fN)<\nu=\rho/(1+\rho)\).
Hence \(\min(\rho,B'-1)(fN-zA)>zA\), and \eqref{single:virtual}
and \eqref{single:H} give \(\sigma_0(YH)>0\).
For \(\tau_0(YH)>0\) it suffices that
\begin{equation}\label{single:gateB}
 M>uA/k_0 .
\end{equation}

\subsection*{The integer witness}
Suppose both tests \eqref{single:gateA} and \eqref{single:gateB}
fail. Then \(D=0\), and \eqref{single:virtual} gives
\(fN-zA<L\le uA+N(f-ug)\). Thus \(cA>ugN\), or
\(\lambda X<\xi\le X/(X-1)\). Consequently
\(X-1<1/\lambda=\nu n=n-1/\nu<n-1\), so \(n>X\).
Since \(\nu X-\chi<\nu n-2=h_0/\lambda\), we have
\(I<1/\lambda\) and \(k_0=(I-1)/\rho\).

Write \((m_1,d_1,k_1)=(a+A,d-K,k+RA-N)\) for the sum label.
Adding the two failed tests gives
\[
 (z-u)a=L+M\le uA+N(f-ug)+zA/(I-1).
\]
Hence
\begin{equation}\label{single:cap}
 \frac{Rm_1}{N}\le U_*=
 \frac{\xi\nu I/(I-1)+\chi-\lambda X}{h_0},\qquad
 \frac eN=V_*=P(1-\xi/\chi)+\xi-1 .
\end{equation}
Use \(i=m_1,\ j=d_1-\lfloor um_1\rfloor>0\) in
\eqref{cost:witness}. The slacks are \(j\) and
\(um_1-\lfloor um_1\rfloor\), and
\[
 k_1-Ri-Tj=(k-Td)+e-Rm_1+T\lfloor um_1\rfloor .
\]
This suffices if \(Rm_1\le e\), in particular if \(U_*\le V_*\).

Since \(\lambda X=\chi^2/(\nu P)\), completing the square gives
\[
 U_*\le\frac{\nu}{h_0}\left(\frac{\xi I}{I-1}+\frac P4\right).
\]
If \(X\ge40\), then \(n>X\) gives
\(\nu/h_0=(1+1/h_0)/2<26/25\). By \(I\ge X/2\),
\(\xi I/(I-1)\le(40/39)(20/19)<27/25\).
Hence \(U_*<(26/25)(27/25+P/4)<19P/39\le V_*\) for \(P\ge5\).
If \(P\ge16\), then \(nX=P(X/\chi)^2\ge4P\), so
\(n>2\sqrt P\ge8\) and \(\nu/h_0<6/5\).
For \(\chi\ge5/2\) this gives
\(U_*<(6/5)(25/12+P/4)<P/2\le V_*\), using
\(\xi\le5/4,\ I/(I-1)\le5/3\). For \(\chi<5/2\),
\(n=XP/\chi^2>64/5\) gives \(h_0>4/5\). Directly in
\eqref{single:cap}, \(U_*<(5/4)(25/12+5/2)<6\le3P/8\le V_*\).

For \(5\le X<40,\ 5\le P<16,\ X<n\le XP/4\) we use
\[
 d_1\le d_{\max}=\lfloor um_1+fN-ugN-K\rfloor,
 \qquad k-Td\ge\max\{0,wM\}
\]
by failure of \eqref{single:gateA}, effectivity and \(m(H)\ge0\).
As \(k-Td\) is integral and \(M=z(m_1-A)-K-d_1\), it suffices to
check, for \(e/R<m_1\le NU_*/R\),
\[
 Rm_1\le e+T\lfloor um_1\rfloor+
 \max\{0,\lceil w[z(m_1-A)-K-d_{\max}]\rceil\}.
\]
The function \hyperref[cert:full]{\texttt{single}} in Appendix~\ref{sec:cert} enumerates
\(D_0=\sqrt{nXP}=n\chi\) integral with
\(D_0\ge2\max(n,X,P)\) and \(n+X+P-D_0\le3\). For each
\(g\mid X,\ T\mid P\) it sets \(R=X/g,\ f=P/T\) and retains integral
\(b=D_0/(fR),\ c=D_0/(gT)\). The flag \texttt{H} is \(RA-N\),
selecting \((A,N)=(1,R)\) or \((g,X-1)\). With the flag there are
\(590\) triples, \(5748\) orientations and \(40\) candidate integers.
The loop bound and \(d_{\max}\) use upper endpoints. The floor
and ceiling on the right use lower endpoints. All forty comparisons hold.
\end{proof}

\section{Products with entries on opposite sides}\label{sec:join}

At the line minimum \(C_0\), with \(\chi\ge2\), put
\[
 \eta=cg/f=bR/T,\qquad v_0=\alpha/R,\qquad r=zg/f .
\]
Thus \(\eta,n/\eta\ge2\), \(X=\chi\eta\), \(P=nX/\eta^2\). We record
\begin{equation}\label{join:parameters}
\begin{gathered}
 n=\rho+2+1/\rho,\quad \nu_n=\rho/(\rho+1),\quad
 r=\eta\nu_n=(\rho+t)/(1+t),\\
 \tfrac12\le v_0=\rho/(\rho+t)<\nu_X,\qquad
 B_*=Xv_0(1-v_0)=Pt/(1+t)^2,\\
 \frac{v_0}{B_*}=\frac1{ug\beta}
 =\frac{\eta(\rho-1)}{X(\rho+1-\eta)},\qquad
 f\beta=B_*(1+t),\qquad g\alpha=B_*(1+\rho/t).
\end{gathered}
\end{equation}
Indeed \(R=zw+u\beta\), \(T=w+\beta\) give the ratios, and
\(B_*>1\) gives the strict upper bound on \(v_0\).

\begin{lemma}\label{join:mu}
We have \(B_*\ge\max\{\chi/2,7/6\}\).
\end{lemma}
\begin{proof}
The identity
\[
 B_*-\chi/2=\frac{\chi(\eta-2)(n/\eta-2)}{2(n-4)}
\]
gives the first bound. For \(2\le\chi\le7/3\), substitute \(n=XP/\chi^2\).
The second bound becomes
\[
 (\chi-7/6)XP-\chi^2(X+P-14/3)\ge0 .
\]
By concavity it suffices to test the endpoints. At \(7/3\) use the
identity above with \(n=9XP/49>4\) and \(\eta=3X/7,\ n/\eta=3P/7\),
both greater than two. At \(2\) we need \(5XP-24(X+P)+112\ge0\).
This polynomial increases in each argument for \(X,P\ge5\).
The minimal integral pairs with \((X-4)(P-4)\ge4\) as in
\eqref{cost:basic} are \((5,8),(8,5),(6,6)\). The values are \(0,0,4\).
\end{proof}

Consider a product of outside variables and one \(\gamma\in\Gamma\).
For each noncentral \(Y\) of entry \(j\) and pole order \(l\), select the
block \(E_Y\) of \eqref{entry:eq10} or its mirror. Its label is
\((p,d,Td-l)\) for \(j>0\) and \((p,d,Rp-l)\) for \(j<0\).
Write \(L,M,m\) for its forms and \(Q,D_+\) for the total pole
orders at negative and positive entries, respectively.

By Lemma~\ref{cost:bound} and Theorem~\ref{stars:theorem} we can
restrict to virtual sum labels of margin below \(J-1\) and products
with a variable beyond a first neighbour. A replacement of smaller cost
realizes the same complete sum label in a word of smaller total
outside pole order, allowing original frozen translations as in
Section~\ref{sec:trans}.

\subsection{Two choices of chart}
Write \(\sigma,\tau\) for the minimum weights of Section~\ref{sec:stars}
at \(S_0\).
\begin{lemma}\label{join:side}
Let \(H\) be an effective real member or a virtual member of
nonnegative margin. Take a nonempty list of outside variables
with entries all positive or all negative. If the sum of their
selected labels and the label of \(H\) is virtual, the product of the
variables and \(H\) has both weights strictly positive.
\end{lemma}
\begin{proof}
Take positive entries. By \eqref{entry:eq14} and
\eqref{entry:eq16}, \(\sigma(Y)>0\) since
\[
 \rho\nu_P>(\rho+1)/2\ge r,\qquad f\beta-1>t .
\]
Here \(\rho\ge(3+\sqrt5)/2\) and \(\nu_P\ge\nu_5\).
Moreover \(-wM=m+l>B_*l\), so
\[
 \tau(Y)-M/t=(-M)(1/\rho+1/t)-ug l>0
\]
by \(ugw=B_*(1/\rho+1/t)\). Add \eqref{stars:split} and use
\(M_{\rm sum}>0\). Interchanging the two colours exchanges the
weights up to positive factors and proves the other case.
\end{proof}

At \(C_{-1}=(U',V,x)\) negate the exchange matrix and form. Use parameters
\((b,c,g,f',R,T')\) in this order. Thus
\[
 \begin{gathered}
 f'=cg-f=(\eta-1)f,\qquad T'=bR-T=(\eta-1)T,\\
 P'=f'T'=nX(1-1/\eta)^2\ge nX/4,\quad
 r'=zg/f',\quad c_*=\rho\nu_{P'}-r' .
 \end{gathered}
\]
Denote the weights \((z,1,0),(u,1,0)\) at \(S_{-1}\) by
\(\sigma',\tau'\). Substituting \(T'\) for \(T\) gives
\(w'=\beta/\rho,\ \beta'=\rho w,\ \alpha'=u\beta,\ t'=\rho^2/t\).

For \(j\le-2\) or \(j\ge1\) the selected labels satisfy
\[
 (p',d')=(bd-p,d),\qquad L'=M/\rho,\quad M'=\rho L,\quad m'=m.
\]
Indeed \(V',U,U'\) and the next variable beyond \(U'\) have pairs
\((0,1),(-1,0),(1,0),(b,1)\), changing respectively to
\((b,1),(1,0),(-1,0),(0,1)\). The transformation respects
\eqref{entry:eq11} and addition in a CM. Use \(bu=1+1/\rho,\ bz=1+\rho\)
to obtain the forms. The sides reverse, with \(w'M'=\beta L\)
and \(\beta'L'=wM\), so the margin is unchanged.
For every \(H\) as in Lemma~\ref{join:side},
\begin{equation}\label{join:H}
 \sigma'(H)\ge0,\qquad \tau'(H)\ge0,\qquad
 \tau'(H)\ge(t/\rho)L(H).
\end{equation}
Transport both weights to \(C_0\). Their values \(f',ug\) on \(x\)
are unchanged by the \(U\)-exchange, so Lemma~\ref{stars:extension}
reduces the claim to active line variables. Both weights are
nonnegative by Lemma~\ref{stars:real}. For \(L>0\) the variable is
\(U\) or on the old positive side, so \(M'=\rho L\).
The mirror of \eqref{stars:W} gives
\[
 \tau'\ge \min\{1,(g\alpha'-1)/\rho\}M'\ge M'/t'=(t/\rho)L
\]
since \(t'\ge\rho\) and \(g\alpha'-1=B_*(1+\rho/t')-1>\rho/t'\).

For \(j\le-2\), \eqref{entry:eq14} and \eqref{entry:eq16} give
\begin{equation}\label{join:negative}
 \sigma'(Y)>c_*f'l,\qquad
 \tau'(Y)=-L-ug l>\max\{(t/\rho)L,-ug l\}.
\end{equation}
In fact \(f'\beta'-1>t'\ge\rho\), and
\(-L>B_*l/\beta=fl/(1+t)\).
Since \(ug=f(\rho+t)/(\rho(1+t))\), this last strict inequality
gives the comparison with \((t/\rho)L\).
If \(j\le-3\) we may replace \(c_*\) by
\(\rho\nu_{P'}(\rho+1)/2-r'\) by \eqref{entry:eq15}, since
\(bf'/g=n(1-1/\eta)\ge2\).
For \(j\ge1\), \eqref{entry:eq17} gives
\begin{equation}\label{join:positive}
\begin{aligned}
 \sigma'(Y)&=-L'-f'l\ge-f'l,\\
 \tau'(Y)&=\min\{\rho L-f'l,(ug\beta-1)L+ugm\}\ge(t/\rho)L .
\end{aligned}
\end{equation}
Indeed \(ug\beta-1=B_*(1+t/\rho)-1>t/\rho\).
Since \(L>f\nu_P l\), the other term only requires
\begin{equation}\label{join:positivecheck}
 \rho-(\eta-1)/\nu_P\ge t/\rho
 \quad\Longleftrightarrow\quad
 \nu_P\ge\frac{\rho^2+t}{(1+t)(\rho^2-t)}
\end{equation}
by \eqref{join:parameters}. After clearing denominators with
\(\nu_P\) replaced by \(7/10\), the difference is concave in \(t\).
At \(t=1,\rho\) the fractions are \((\rho^2+1)/(2(\rho^2-1))\)
and \(1/(\rho-1)\), decreasing from \(3/(2\sqrt5)\) and
\((\sqrt5-1)/2\), both below \(7/10\).
\subsection{A single variable on the side of larger pole order}
\begin{proposition}\label{join:opposed}
Suppose there are no central variables, \(Q\ge D_+>0\), and
there is just one variable with negative entry \(j\).
Under the restrictions above, the product has both weights strictly
positive at \(S_0\) if \(j=-1\), and at \(S_{-1}\) if \(j\le-2\).
\end{proposition}
\begin{proof}
For \(j\le-2\), \eqref{join:H}--\eqref{join:positive} give the
second weight at least \((t/\rho)L_{\rm sum}>0\).
The first is positive if \(c_* Q\ge D_+\).
For \(n\ge18\), using \(\epsilon_k<1/(k-2)\) for \(k>4\)
from \(k\nu_k=k-1/\nu_k>k-2\), we have
\begin{equation}\label{join:cap}
 c_*>\rho-2\nu_n-\rho/(5n/4-2)> n-4.8 .
\end{equation}
Indeed \(\eta/(\eta-1)\le2\),
\(\rho-2\nu_n=n-4+(\rho-1)/(\rho(\rho+1))\),
and \(\rho< n-2\) gives \(\rho/(5n/4-2)<0.8\).

Take \(j=-1\). For every positive entry,
\(-M>B_*l/w=ftl/(1+t)\). Its second weight in
\eqref{entry:eq16} therefore exceeds
\(ftl/(\rho(1+t))-ug l=-ug l\rho/(\rho+t)\).
For the negative entry, use \(M>zg\nu_XQ\) and \(m>\mu Q\)
in \eqref{entry:eq17}. Dividing by \(ug>0\) and adding
\eqref{stars:split}, we obtain \(\tau>0\) on the whole product if
\begin{equation}\label{join:tau}
 Q\min\{\rho\nu_X-f/(ug),(g\alpha-1)\nu_X+\mu\}
       > D_+\rho/(\rho+t).
\end{equation}
For \(n\ge18\), the first entry in the minimum exceeds
\(0.72\rho-(\rho+1)/2>1\). The second exceeds
\((4/3)\cdot0.72+1/6>1\) by Lemma~\ref{join:mu}.

Let the denominators of the negative variable at \(C_{-1}\)
be \((D,A,Q)\). The selected block is
\[
 (gQ-D,A,R(gQ-D)-Q),\qquad q=-L=u(gQ-D)-A ,
\]
by the reflected form of \eqref{entry:eq11}. By \eqref{entry:eq4},
\(uD+A<Q/(T'\nu_{P'})\).
Put \(\lambda=\min\{t,\rho-r/\nu_P\}>0\). By
\eqref{entry:eq16} and \eqref{stars:split}, \(\sigma\ge\lambda L\)
on all positive entries and on \(\gamma\). For the negative entry
\(\sigma=q-fQ\), so this bound requires \((1+\lambda)q\ge fQ\).
For \(\lambda=t\) use \(\beta q>B_*Q\). Otherwise
\[
 \frac{q}{fQ}>
 \frac{\eta}{\rho+1}-\frac{\eta^2}{nX(\eta-1)\nu_{P'}}
 >
 \frac{\eta}{\rho+1}\left(1-\frac{\eta}{X(\eta-1)}\right)
\]
because \(P'>n\). Hence
\[
 \frac{(1+\lambda)q}{fQ}>
 \eta\left(1-\frac{\eta}{n\nu_P}\right)
       \left(1-\frac{\eta}{X(\eta-1)}\right)
 \ge0.6\eta\left(1-\frac{\eta}{0.72n}\right)>1
 \qquad(n\ge18).
\]
The last expression is concave in \(\eta\) and exceeds one at both
\(2\) and \(n/2\). Thus \(\sigma\ge\lambda L_{\rm sum}>0\).
For smaller \(n\) see Subsection~\ref{join:finite}.
\end{proof}

\subsection{Separating the ends of a central first neighbour}
Suppose some central blocks sum to \((-S,0,-N)\), and take one
negative entry with block \((p,d,Rp-l)\). An integer \(e\ge1\)
gives a replacement of smaller cost if \(d\le u(p-e)\) and
\begin{equation}\label{join:two}
 R\nu_X e+R\epsilon_X S>l+N,\qquad
 R\epsilon_X e+R\nu_X S>l+N .
\end{equation}
Indeed \(0\le d\le u(p-e)\) gives a primitive lower CM of label
\((p-e,d,R(p-e))\), possibly the unit. The reflected
Corollary~\ref{trans:discount} realizes
\((e-S,0,Re-l-N)\) at cost \(\max(0,l+N-Re,l+N-RS)<l+N\).
The other factors stay fixed and the complete sum occurs by
Lemma~\ref{cost:support}.

\begin{lemma}\label{join:separate}
If a product contains \(O_0\) and a noncentral variable beyond a
first neighbour, there is an end of \(O_0\) such that every virtual
sum label using this end and the selected block of that variable
lies in \(\Gamma\) or has a replacement of smaller cost.
\end{lemma}
\begin{proof}
Fix such a variable \(Y\), interchanging the colours to make its
entry negative. Use \(S=g,N=1\) and \(e=\lfloor-L(Y)/u\rfloor\)
where \(L(Y)\) refers to the selected block. Then \(d\le u(p-e)\)
and \(e\ge\lfloor gv_0 l\rfloor\), by
\(-\beta L(Y)>B_*l\). We have \(gl\ge2\). Indeed if \(g=1\),
then \(R=X\ge5\) and \(T'=bR-T\ge bR/2\).
The two row entries at the negative entry chart are at least
\(\min(R,T')\) by the recurrence at the end of
Section~\ref{sec:entry}. At least one active denominator is positive, so
\eqref{entry:eq4} and its reflection give
\(l>(18/25)\min(R,T')>1\). Thus \(e\ge\lfloor gl/2\rfloor\ge gl/3\).
Consequently \(R\nu_X e\ge X\nu_X l/3>l\) and
\(R\epsilon_X S=X\epsilon_X>1\), proving the first inequality
in \eqref{join:two}.

If the second inequality holds, this replaces the \(U\)-end.
If it fails, then
\[
 l\ge X\nu_X-1+\frac{e}{g\nu_X}>
 X\nu_X-1-\frac1{g\nu_X}+\frac{v_0 l}{\nu_X}.
\]
Using \(\mu=X(v_0-\epsilon_X)(\nu_X-v_0)\), we get
\begin{equation}\label{join:loss}
 \mu l>
 \left(X\nu_X-1-\frac1{g\nu_X}\right)X\nu_X(v_0-\epsilon_X).
\end{equation}
For the \(V\)-end it suffices that \(m(Y)+(f-1)\beta\ge\alpha\)
or \(J\le\beta\), since \(J\le\alpha+\beta\) and the end contributes
\(f\beta-1\). Dividing \eqref{join:loss} by \(\alpha=Xv_0/g\) and using
\(v_0\ge1/2\) gives
\[
 \frac{m(Y)}{\alpha}>
 g(X\nu_X-1-1/\nu_X)\nu_X(2\nu_X-1).
\]
All three positive factors after \(g\) increase with \(X\).
Their product at \(5,6\) is \(2/5,(5+\sqrt3)/6\), respectively.
This suffices except for \(X=5,\ g=1\). Then \(P\ge8\)
by \eqref{cost:basic} and \(5v_0(1-v_0)\ge7/6\) gives
\(\alpha\le(5/2)(1+1/\sqrt{15})<3.15\).
For \(f\ge2\) use \((f-1)\beta\ge P/4>3\alpha/5\).
For \(f=1\), \(2\le c=\eta\le5/2\), so \(c=2,\ T=5b/2\ge10\)
by integrality and \(T=P\ge8\). Then \(\alpha=u\beta=R/2\) and
\(J\le J_R=\alpha+\beta-u\beta(T-R)/R\le\beta\).
Lemma~\ref{cost:bound} now applies.
\end{proof}

\subsection{Central pure ends with a negative face value}
Suppose now that each central block is a pure \(U\)-end
\((-S_i,0,-N_i)\), with \(S_i=gN_i-A_i\). Its entry denominators
are \((A_i,0,N_i)\), including \((0,0,1)\) for \(O_0\).
By \eqref{entry:eq4} after reflection,
\(A_i<N_i/(R\nu_X)\), so \(S_i>g\nu_XN_i\).
Put
\[
 N=\sum_i N_i>0,\qquad A_\Sigma=\sum_i A_i,\qquad
 S=\sum_i S_i=gN-A_\Sigma .
\]
Let \(H_0\) denote the sum of all noncentral selected labels and
the label of \(\gamma\).

\begin{proposition}\label{join:pure}
Under the restrictions at the start of the section, suppose
\(r_R(H_0)<0\). Then the virtual sum label belongs to \(\Gamma\),
has a replacement of smaller cost, or the entire product has both
weights strictly positive at \(S_{-1}\).
\end{proposition}
\begin{proof}
By \eqref{entry:eq18}, \(r_R(H_0)\ge 2D_+-Q\).
Moreover \(L(H_0)+uS>0\) by virtuality. Hence
\begin{equation}\label{join:strict}
 Q>2D_+,\qquad u\beta S>m(H_0)
\end{equation}
using \(m(H_0)+\beta L(H_0)<0\).

\smallskip
\noindent\emph{An entry at \(-1\).}
Take such a variable with entry denominators \((D,A,l)\). Put
\[
 h=\frac{D/\nu_n+bA}{gl}=\frac{b(uD+A)}{gl}
 <h_*=\frac{b}{gT'\nu_{P'}}=\frac{\eta}{X(\eta-1)\nu_{P'}} ,
\]
using \eqref{entry:eq4} at \(C_{-1}\).
Its selected label has \(p=gl-D,\ d=A\). Thus
\[
 e=gl-D-bA\ge gl(1-h),\qquad \frac{-L}{ugl}=1-\nu_n h .
\]
We will use
\begin{equation}\label{join:near}
 h_*<\tfrac12,\qquad
 1-\nu_n h_*-\frac{v_0}{B_*}>
              \frac{h_*-\epsilon_X}{X\nu_X^2-1}.
\end{equation}
Indeed \(e>gl/2\) gives the first inequality in \eqref{join:two}
since \(S>g\nu_X N\) and \(X\epsilon_X\nu_X=1\). Also
\(p-e=bA\) and \(bu>1\). If the second inequality fails, then
\[
 \frac{l(1-h)}{\nu_X}+R\nu_X S\le l+N<l+\frac{S}{g\nu_X},
 \qquad (X\nu_X^2-1)\frac{S}{gl}<h-\epsilon_X .
\]
But by \eqref{join:strict} and nonnegative margins,
\[
 \frac{S}{gl}>\frac{m(H_0)}{u\beta gl}
 \ge\frac{-\beta L-l}{u\beta gl}=1-\nu_n h-\frac{v_0}{B_*}.
\]
This contradicts \eqref{join:near}, proving the replacement.

For \(n\ge18\) we have \(\rho>15,\ \nu_{P'}>\max\{19/20,\nu_n\}\)
since \(P'\ge5n/4\). Thus \(h_*<40/(19X)<1/2\) and the right
side of \eqref{join:near} is less than \(21/(19X(X\nu_X-2))\),
using \(\epsilon_X>1/X\) and \(X\nu_X^2=X\nu_X-1\).
For \(5\le X\le9\), \eqref{join:parameters} gives
\[
 \nu_n h_*+\frac{v_0}{B_*}
 \le\frac1X\left(\frac{\eta}{\eta-1}+\frac{14\eta}{16-\eta}\right)
 \le\max\left\{\frac4X,\frac1{X-2}+\frac{14}{32-X}\right\}
 \le\frac{23}{27}.
\]
Here \(v_0/B_*\) is nonincreasing in \(\rho\) at fixed \(X,\eta\).
The last two bounds follow by convexity on \(2\le\eta\le X/2\)
and then on \(5\le X\le9\). Thus the left side of \eqref{join:near} is at least
\(4/27>0.137\), the right side less than \(0.137\).
For \(X\ge9\) use \(v_0/B_*=1/B_*-1/(Xv_0)<6/7-1/X\)
and \(\nu_n h_*\le2/X\). The left side exceeds
\(1/7-1/X\ge2/63\), the right side is less than \(0.022\).

\smallskip
\noindent\emph{All negative entries at \(-2\) or farther.}
For each central variable \(Y_i\),
\begin{equation}\label{join:central}
 \sigma'(Y_i)\ge uS_i-f'N_i,\qquad
 \tau'(Y_i)\ge
 \min\{zS_i-f'N_i,\ u(X-1)S_i-ugN_i\}.
\end{equation}
Indeed the weights of \(x\) are \(f',ug\) and those of \(U\)
are \(u,s\), where \(s=\min(z,u(X-1))\), by \(UU'\doteq V^c+x^R\)
and \(Rf'>c\). By \eqref{entry:eq9} with \(D=0\) it suffices
to evaluate at
\[
 (S_i,0,-N_i),\quad(-A_i,fN_i,-N_i),\quad
 (-A_i,fN_i-cA_i,RA_i-N_i).
\]
For \(\sigma'\) the second exceeds the first by
\((f-ug)N_i\), and the third exceeds or equals the second.
For \(\tau'\) the smaller of the last two values is
\((f-ug)N_i-zA_i=zS_i-f'N_i\), since
\(s+\max(0,c-uX)=z\). When \(s=z\) this is at most the
first value, and when \(s=u(X-1)\) the first value is the
second expression in the minimum in \eqref{join:central}.

The latter expression is
\[
 (ug\beta-1)uS_i+ug(\alpha S_i-N_i)>(t/\rho)uS_i ,
\]
using \(g\alpha\nu_X>1\) and \(ug\beta-1>t/\rho\). For the other expression to be
at least \((t/\rho)uS_i\), it suffices by \(S_i>g\nu_XN_i\) that
\[
 \epsilon_X\le1-\frac{\eta-1}{r(1-t/\rho^2)}
 =(1-v_0)\frac{\rho^2-2\rho-t}{\rho^2-t}.
\]
For \(n\ge18\) the fraction on the right is at least
\((\rho-3)/(\rho-1)>6/7\), and
\(\epsilon_X<1/(Xv_0)=(1-v_0)/B_*\).
Consequently \eqref{join:H}--\eqref{join:positive} give
\(\tau'\ge(t/\rho)L_{\rm sum}>0\).
By the strict first bound of \eqref{join:negative}, it remains
to show
\begin{equation}\label{join:first}
 c_*Q+uS/f'\ge N+D_+ .
\end{equation}

The margin of the central blocks exceeds
\((Xv_0\nu_X-1)N\), that of the other factors exceeds
\(\mu Q\ge1/6\). Since \(J\le R+w\beta(z-u)/R\le R+v_0 T\),
\(R\le X\), and \(T=nX/(\eta^2 f)\), we have
\begin{equation}\label{join:capN}
 N<\frac{X-7/6+v_0 T}{Xv_0\nu_X-1}
 \le\frac{X}{X\nu_X-2}\left(2-\frac7{3X}
                                   +\frac{n}{\eta^2 f}\right).
\end{equation}
The fraction decreases in \(v_0\) (derivative numerator
\(-T-X\nu_X(X-7/6)\)), so we used \(v_0=1/2\).
Since \(1/(\nu_X-2/X)\) decreases, bounding it at \(5,6,7\)
by \(3.1,2.2,1.86\) and using \(\eta\ge2\) gives
\[
\begin{array}{c|ccc}
 &X=5&X=6&X\ge7\\ \hline
 N<&4.76+0.775n/f&3.55+0.55n/f&3.72+0.465n/f .
\end{array}
\]
For \(n\ge18,\ Q\ge2\), \eqref{join:cap} and \eqref{join:strict}
give \(c_*Q-D_+>2n-10.6>4.76+0.775n\).
For \(n\ge18,\ Q=1\) we have \(D_+=0\) and the table gives
\(N<n-4\), hence \(N\le n-5<c_*\), except when \(X=5,\ f=1\).

For \(X=5,\ f=1\) we have \(2\le\eta=cg\le5/2\), hence
\(g=1,\ c=2,\ R=5,\ T=5n/4,\ f'=1\).
The single negative variable is a first neighbour by
\(l>(18/25)\min(R,T)\) for those beyond it.
At \(j\le-3\) use the improved constant in \eqref{join:negative},
greater than \(0.95\rho(\rho+1)/2-2>4.76+0.775n\)
by \(\rho>n-3\). At \(j=-2\), failure of \eqref{join:first}
implies \(N>n-4.8\), whence
\[
 S>\nu_5(n-4.8)>n/2=bf',\qquad P'=5n/4>N+1 .
\]
Here and in the small range below, when this single \(O_{-2}\)
is the only noncentral variable, \(bf'\le S,\ P'\ge N+1\)
suffice. Indeed its selected block together with the central
blocks has label
\begin{equation}\label{join:one}
 (bf'-S,\ f',\ bRf'-N-1)
\end{equation}
by \eqref{stars:exchange} on the negative side.
This is upper real with \(r_T=P'-N-1\ge0\) and
\(r_R=RS-N-1>0\) since \(RS>X\nu_X N\).
Its height is nonnegative. Thus the label represents an effective
real CM, and multiplying by \(\gamma\) in the line algebra gives
the target in \(\Gamma\).
The remaining range \(5\le n\le17\) is treated next.
\end{proof}

\subsection{The range \(5\le n\le17\)}\label{join:finite}
The function \hyperref[cert:full]{\texttt{opposing}} in Appendix~\ref{sec:cert}
checks the bounds in Propositions~\ref{join:opposed} and
\ref{join:pure} with outward rounding at denominator \(10^{24}\).
Both propositions involve at least two outside variables, one
beyond a first neighbour. By \eqref{entry:eq4}, its reflection and
the row estimates at the end of Section~\ref{sec:entry}, such a
variable has pole order greater than \((18/25)\min(R,T)\).
Put \(y=\min(R,T)\). From \eqref{cost:block} and our restriction
on the sum margin we require
\[
 \mu(1+18y/25)<J-1\le R+T-1 .
\]
Here \(J=y+w\beta(z-u)/y\), since \(w\beta(z-u)<RT\).
As \(R/T=\eta/b\) and \(T/R=n/(c\eta)\), both ratios are at most
\(n/2\), so \(\mu<(25/18)(1+n/2)\).
Lemma~\ref{join:mu} gives \(\chi\le2(1+\mu)<29\) and hence
\(X,P<255\). We enumerate
\[
 F^2=nXP,\qquad F\ge2\max(n,X,P),\qquad n+X+P-F\le3 .
\]
In fact \(F=b f R=c g T=n\chi\), so the three lower bounds on
\(F\) are precisely \(\chi,\eta,n/\eta\ge2\).
For each \(n,X,F\) recover \(P=F^2/(nX)\), requiring integrality
and \(5\le P\le255\). For \(g\mid X,\ T\mid P\) set
\(R=X/g,\ f=P/T,\ c=F/(gT),\ b=F/(fR)\) and retain integral
solutions. With the bound \(R+T-1\) there are \(2422\) oriented
sets of parameters, with \(J-1\) there are \(995\).
All \(995\) satisfy \eqref{join:near}.

\smallskip
\noindent\emph{No central variables.}
We enumerate all pairs
\[
 1\le D_+\le Q,\qquad \mu(Q+D_+)<J-1,\qquad 25Q>18y .
\]
The last bound holds even if the variable beyond a first neighbour
is on the positive side. All \(20055\) cases satisfy \eqref{join:tau}
and \(c_*Q\ge D_+\). This leaves only the first weight at \(j=-1\).
Put \(p_0=\nu_P\), except that if \(25D_+\le18y\) we put \(p_0=1\).
Then \(L\ge fp_0l\) for each positive variable, by
\eqref{entry:eq14} or, in the exceptional case, by
\eqref{stars:LH} since all positive variables are first neighbours.
If \((\rho-t)p_0\ge r\), then \(\sigma\ge tL\) on every variable
by \eqref{entry:eq16} and \((1+t)q>fQ\).

Otherwise, for the entry denominators \((D,A,Q)\) at \(C_{-1}\)
enumerate
\[
 0\le D<Q/(R\nu_X),\qquad 0\le A<Q/(T'\nu_{P'}),\qquad
 uD+A<Q/(T'\nu_{P'}).
\]
If \(D+A=0\), require \(Q=1\) by Lemma~\ref{entry:den}. With \(x_0=RD,\ y_0=T'A\),
\eqref{entry:eq1}--\eqref{entry:eq2} give
\[
 x_0+y_0<2Q,\qquad
 Q^2-Q(x_0+y_0)+x_0^2/X+y_0^2/P'+c x_0y_0/(f'R)>0 .
\]
Also \(q=u(gQ-D)-A\) must satisfy
\(\mu Q<\beta q-Q<J-1-\mu D_+\).
Each of the remaining \(533\) cases satisfies at least one of
\begin{align*}
 q-fQ+fD_+\min\{\rho p_0-r,(f\beta-1)p_0+\mu\}&>0,\\
 (1+t)q-fQ+fD_+((\rho-t)p_0-r)&\ge0 .
\end{align*}
The first tests \(\sigma>0\) directly by
\eqref{entry:eq16}--\eqref{entry:eq17}. For the second, subtract
\(tL\) from each weight. The two branches of \eqref{entry:eq16}
give lower bounds \(fl((\rho-t)p_0-r)\) and zero, respectively.
Thus for \((\rho-t)p_0<r\) the second test and \eqref{stars:split}
give \(\sigma\ge tL_{\rm sum}>0\). For \((\rho-t)p_0\ge r\)
the direct bound above applies, including equality.

\smallskip
\noindent\emph{Central pure ends.}
It remains to check the case with all negative entries at \(-2\)
or farther. We enumerate the integer values
\[
 \begin{gathered}
 1\le N\le\frac{J-1-\mu}{g\alpha\nu_X-1},\qquad
 0\le A_\Sigma<N/(R\nu_X),\qquad S=gN-A_\Sigma,\\
 Q>2D_+\ge0,\qquad
 \alpha S-N+\mu(Q+D_+)<J-1 .
 \end{gathered}
\]
These bounds follow from \eqref{join:strict} and the same margins
as in \eqref{join:capN}. If \(A_\Sigma=0\) and \(25Q\le18y\), all
variables are first neighbours, so we omit this case.
To sum the second weights in \eqref{join:central}, put
\[
 F_0(a)=\min\{zga-f',ug((X-1)a-1)\}.
\]
This function is concave on \([\nu_X,1]\). At \(a=S_i/(gN_i)\)
the coefficient of \(F_0(\nu_X)\) on its chord is
\((1-a)/(1-\nu_X)=R\nu_X A_i/N_i\). Multiplying by \(N_i\)
and summing gives
\[
 \sum_i\tau'(Y_i)\ge
 \Theta=(N-R\nu_X A_\Sigma)F_0(1)+R\nu_X A_\Sigma F_0(\nu_X).
\]
Of \(8278\) cases, all but nine pass both \eqref{join:first}
and \(\Theta\ge(t/\rho)uS\). In the nine remaining cases
\(Q=1,\ D_+=0,\ 18y\ge25\), so the only noncentral variable
is a first neighbour. All nine satisfy \(bf'\le S,\ P'\ge N+1\),
which proves the assertion at \(-2\) by \eqref{join:one}.
They also satisfy
\[
 \rho\nu_{P'}(\rho+1)/2-r'\ge N,\qquad
 \Theta\ge(t/\rho)uS\quad\text{or}\quad \Theta>ug ,
\]
where the last alternative concerns only the bound on \(\Theta\).
At \(j\le-3\) these give strict positivity by the improved first
bound of \eqref{join:negative} and respectively the first or
second lower bound for \(\tau'\) there. This completes both proofs.

\section{A shallow central block with positive entries}\label{sec:shallow}

Retain \eqref{entry:eq10} and its mirror, both blocks of \(O_0\),
and the ends in Proposition~\ref{deep:list}. At pole order \(N_i\) a
retained block is \emph{downward} if \(r_R=-N_i\), \emph{upward} if
\(r_T=-N_i\). These are respectively the \(V\)-ends and negative
entries, and the \(U\)-ends and positive entries. Fix a downward
shallow block
\begin{equation}\label{shallow:block}
 (A,-K,H),\qquad K=fN-cA,\qquad
 (A,N,H)=(1,R,0)\ \text{or}\ (g,X-1,1).
\end{equation}
The corresponding variables \(Y_2,Y_3\) arise from the paths
\(x,U\) and \(x,U,x\), and \(RA=N+H\).
\begin{proposition}\label{shallow:main}
In a product of outside variables and one \(\gamma\in\Gamma\), fix
a virtual sum label obtained from retained blocks including
\eqref{shallow:block}. Suppose all central blocks are downward and
the upward blocks have total pole order \(F>0\). Suppose either
\begin{enumerate}[label=\textup{(\roman*)}]
\item \eqref{shallow:block} is the only downward block, or
\item there is a single upward block and \(F\) exceeds the total
downward pole order.
\end{enumerate}
Assume that the virtual members occurring in all products of smaller total
pole order, or of the same total pole order with a smaller sum of
squared first-neighbour positions, are ordinary. Assume also that
the virtual members of the original product from other choices
of blocks or nonzero corrections are ordinary. Then the member with
the specified sum label is ordinary.
\end{proposition}

Write
\((p,d,Td-F)\) for the sum of the upward labels and put \(E=d-zp\).
By \eqref{entry:eq18}, \(p,d\ge0,\ Td-F-Rp>2F\).
Also \(wE-F>\mu F\), whence
\begin{equation}\label{shallow:E}
 E> f\theta F,\qquad
 \theta=\frac{\beta}{T}
 =\frac12+\frac{1/2-R/(cT)}{2\nu_n-1},\qquad
 \frac12\le\theta_0:=1-\frac{\chi}{P}\le\theta<\nu_P.
\end{equation}
Indeed \(P\theta(1-\theta)=1+\mu>1\) and \(R/(cT)=\chi/P\).
In particular \(K\ge f(N-H)/2>0\) by \(\chi\ge2\).

\subsection{Two ways to replace the selected labels}

Set \(\nu=\nu_P\). If there is an integer \(1\le l\le E\) with
\begin{equation}\label{shallow:two}
 T\nu l+T(1-\nu)K>N+F,\qquad
 T(1-\nu)l+T\nu K>N+F,
\end{equation}
Corollary~\ref{trans:discount} realizes \((0,l-K,Tl-N-F)\)
at cost \(\max(0,N+F-Tl,N+F-TK)<N+F\).
Add \((U')^A\) and the upper primitive CM of label
\((p,d-l,T(d-l))\), which exists since \(d-l\ge zp\).
As \(RA-N=H\), this gives \((p+A,d-K,Td-F+H)\).
Retain the other factors and match the frozen coordinates.
The corner product and Lemma~\ref{cost:support} give the same
occurrence after grouping the line factors, at smaller total pole order.

Alternatively, suppose an integer \(i\ge0\) satisfies
\begin{equation}\label{shallow:integer}
 T\min\big\{\lfloor E+z(i-A)\rfloor,\ K+\lfloor ui\rfloor\big\}
       \ \ge\ Ri+F-H .
\end{equation}
Subtracting the minimum in braces from \(d\) gives an integer \(j\)
such that
\[
 zi+j\ge z(p+A),\quad ui+j\ge d-K,\quad Ri+Tj\le Td-F+H.
\]
In case (i), add a witness for \(\gamma\). The resulting signed
witness for the virtual sum label gives membership in \(\Gamma\)
by Proposition~\ref{cost:line}. In case (ii) with further downward
blocks, the partial sum \((p+A,d-K,Td-F+H)\) has
\(r_R>2F-N>0\), positive height and
\(r_T\ge(R-Tu)i\ge0\). If real it is effective, and if virtual the
witness gives membership in \(\Gamma\). Replacing these factors by
that member and combining it with \(\gamma\) gives the same occurrence
in smaller total pole order.

\subsection{Upward blocks of first neighbours only}

Here case (ii) is impossible, since a single first neighbour has
pole order one. Thus there are \(F\) upward factors in case (i).
Set \(q=1/\rho<2/5\), so \(bu=1+q=1/\nu_n<7/5\).
For an outer block at \(j\ge1\), with pair \((p_j,d_j)\), write
\(E_j=d_j-zp_j,\ \Delta_j=Td_j-Rp_j\).
By \eqref{stars:LH} and \eqref{stars:margin},
\[
 E_j=f\big(\theta+(1-\theta)\rho^{1-j}\big)> f/2,\quad
 \Delta_1=P,\quad \Delta_2=(cT-R)(bf-g)\ge Rg=X.
\]
By \eqref{stars:margin} the sequence \(\Delta_j\) increases strictly.
Equality \(\Delta_2=X\) requires \(cT=2R,\ bf=2g\).
If deleting one neighbour leaves an effective sum label, its member
is ordinary by Proposition~\ref{cost:line} if real, by induction if
virtual. In the real case multiply back using Theorem~\ref{stars:theorem}.
In the virtual case the positive margin gives order at least one,
so the product with the deleted neighbour has nonnegative order and
Lemma~\ref{single:recover} applies. Deletion increases \(r_T\)
and leaves nonnegative height since \(H\ge0\), so it suffices that
\begin{equation}\label{shallow:delete}
 r_R(\gamma)+\sum_{\text{retained }j}(\Delta_j-1)\ge N .
\end{equation}
Since \(\Delta_j\ge P\ge5\), we may assume \(4(F-1)<N\). Write
\(l_i=\lceil(Ri+F-H)/T\rceil\), so \eqref{shallow:integer} says
\(l_i\le\min\{E+z(i-A),K+ui\}\).

Suppose \(F\ge2\) with at least one \(j\ge2\). Retain such a neighbour
and delete another. The retained contribution is at least \(X-1\),
enough for \(Y_3\) and for \(Y_2\) with \(g>1\).
For \(Y_2,\ g=1\), one extra unit suffices. The only case left thus
has \(F=2,\ cT=2R,\ bf=2\), with both indices at most two.
Then \(E_2=u(bf-g)=u,\ E_1=f>u\), and \(E\ge2u\).
If \(f=2\), then \(b=1,\ T\ge3,\ u>1,\ K=c(T-1)\).
Taking \(i=2\) gives \(l_i=c+1\le \min\{E+z,K+2u\}\).
If \(f=1\), then \(b=2,\ c\ge3,\ T\ge5,\ u>1/2\).
For \(i=3\) we have \(l_i=\lfloor3c/2\rfloor+1\le2c\le E+2z\)
and \(K+3u\ge3c/2+3u>l_i\).

Suppose next \(F\ge2\) and all indices equal one.
Here \(p=0,\ d=E=Ff\). For \(i=2A\) the first inequality holds since
\[
 2RA-T\lfloor zA\rfloor
 \le T\lceil uA\rceil\le P\le F(P-1)+H .
\]
Here \(A\le g\) and \(ug<f\) give \(\lceil uA\rceil\le f\). It remains to check \(TK-2RA+H\ge F\), unless a direct witness
is available. For \(Y_2\), \(R\ge5,\ F\le(R+3)/4\), and
\(TK-2R\ge(P/2-2)R\ge R/2\).
For \(Y_3\), \(X\ge6,\ F\le(X+2)/4\), so \(K\ge f(X/2-1)\ge fF\).
If \(1+F(P-1)\ge X\), the witness \((g,0)\) has cost \(X\),
first slack zero and second slack \(ug+K-Ff\ge0\).
Otherwise \(F\le(X-2)/(P-1)\), hence \(X\ge2P\), and
\[
 TK-2X+1\ge(P/2-2)X-P+1 .
\]
For \(P\ge6\) this is at least \(X-5\ge F\). For \(P=5\) it is
\(X/2-4\), enough for \(X\ge14\) or \(X=12,13\) (then \(F\le2\)
in the latter pair). For \(X=10,11\) only \(X=10,n=8\) makes
\(5nX\) square with \(5\le n\le5X/4\). Here \(\chi=5/2,\ TK=25\),
so \(TK-2X+1=6\).

For \(Y_3\) and a single first neighbour take
\[
 i_0=f(gT-b),\qquad j_0=-g(fR-c)=-(K+f).
\]
We have \(Ri_0+Tj_0=0,\ ui_0\ge ubf>f\), and
\[
 \frac{i_0+j_0/z-g}{g}
   =P(1-1/\chi)-\chi-q(\chi-1)>0 .
\]
Indeed the first two terms form a concave function on \([2,P/2]\)
with endpoint values \(P/2-2\). The expression is at least
\((1-q)P/2-2+q\), positive by \(q<2/5\) when \(P\ge6\).
For \(P=5\) one has \(3\ge C\ge n+P-nP/4\) by completing the square
in \(\chi\), hence \(n\ge8,\ q<1/3\). Thus \((i_0,j_0+d)\) is a
signed witness of cost \(Td=Td-F+H\).

\subsection{The second mutation and a single first neighbour}

For \(Y_2,\ F=1\), we have \(K=fR-c\ge c\) and
\(l_i=\lfloor iR/T\rfloor+1\). If \(2R<cT\), then \(bf>2g\),
so \(bf\ge3\) and \(u<7/(5b)<f/2\). Taking \(i=2\) gives
\(l_i\le c\le K\) and \(c<E+z\).
When \(2R=cT\) we have \(bf=2g,\ K=c(P/2-1)\).
If \(P=f=5\), then \(c\) is even, \(l_2=c+1\le K\)
and \(E>5/2>1+u\).

For \(P\ge6\) or \(P=5,\ f=g=1\), take \(i=3\), so
\(l_3=\lfloor3c/2\rfloor+1\). For \(P\ge6\), \(K\ge2c\ge l_3\).
Otherwise \(b=2,\ u>1/2,\ K=3c/2\), giving \(K+3u\ge l_3\).
Since \(E>f/2\), the first bound follows if
\(\lceil c/2\rceil+f/2\ge1+2u\).
For \(c\ge3\) use \(u<7/10\) if \(b\ge2\), and
\(c\ge5,\ f\ge2,\ u<7/5\) if \(b=1\).
For \(c\le2\) it suffices that \(bf\ge6>4bu\).
Since \(bf=2g\) is even and \(bc\ge5\), the only exception has
\(c=2,\ b=4,\ f=1,\ P\ge6\). Then \(l_4=5,\ 1/4<u=1-1/\sqrt2<1/3\),
so \(K+4u>5,\ 3z+E>5\).

The remaining family is
\begin{equation}\label{shallow:edge}
 f=1,\quad T=P=5,\quad b=2g,\quad g\ge2,\quad
 c\ge2\ \text{even},\quad R=5c/2 .
\end{equation}
At position one use \eqref{shallow:delete} if \(r_R(\gamma)\ge R\).
Otherwise write \((a,d_0,k)\) for the label of \(\gamma\) and
choose a nonnegative witness \((i_*,j_*)\). With \(s=a-i_*\)
the first inequality and \(k<R(a+1)\) give
\[
 zs\le j_* < (c/2)(s+1).
\]
Thus \(s\ge0\), and \(z>3c/4\) excludes \(s\ge2\).
For \(s=1\), \(\lceil z\rceil=c\) since \(u<7/(5b)<1\),
also impossible. Hence \(s=0\) and \(j_*\ge1\), since
\(d_0-K+1>u(a+1)\) by virtuality. Add \((2,-c)\) at zero cost.
The first slack becomes \(j_*-u>0\) and the second increases
by \(c/2-1+2u>0\).

For \(j\ge2\) in \eqref{shallow:edge} take the minimum weights
\(\sigma=(z,1,0)=\rho\tau_1,\ \tau=(u,1,0)=\sigma_1/\rho\)
at \(S_1\). Here \(t=1,\ ug=(1+q)/2,\ zg=(\rho+1)/2\).
By \eqref{single:weights}, \(\sigma(x)=1,\ \sigma(V)=4\).
The exchanges \(xO_0\doteq U^g+V\) and
\(UY_2\doteq O_0^R+V^K\) give \(\sigma(O_0)=\min(zg,4)-1\) and
\[
 \sigma(Y_2)=\min(R\sigma(O_0),4K)-z\ge2R-z>1
\]
since \(\rho+\rho^{-1}=n-2\ge6\). Lemma~\ref{stars:real} at
\(C_1\) gives nonnegative weights on \(\gamma\) and on each line
variable, so \(\sigma(O_j)\ge-1\) by \eqref{stars:exchange}.

By \eqref{single:sig} and \eqref{single:upper},
\(\tau(Y_2)=-R(1-q)/2-u,\ \tau(W_i)=\ell_i\).
Use \eqref{stars:LH}, \(\ell_{j+1}=\rho\ell_{j-1}\)
and \(\tau(x)=(1+q)/2\) in \eqref{stars:exchange} to obtain
\[
 2\tau(O_j)=\min\{1+\rho^{j-1},q+\rho^{j-1}\}-(1+q)
           =\rho^{j-1}-1 .
\]
Hence
\[
 \begin{aligned}
 2\tau(Y_2O_j)&\ge \rho-1-\tfrac52 c(1-q)-2u\\
 &=2c(g-2)+3c/2-3+(5c/2-1)q-2u>0 ,
 \end{aligned}
\]
since \(u=cq/(1+q)<cq,\ c,g\ge2\).
Apply Lemma~\ref{single:recover} with \(H=\gamma\).
\subsection{An upward variable beyond a first neighbour}

For an upward variable beyond a first neighbour use the pole bound
and parameter recurrence at the end of Proposition~\ref{entry:other}.
Starting at \(C_1\), where \(R_1=cT-R,\ T_1=T\) and
\(bR_1\ge nT/2\), this gives
\begin{equation}\label{shallow:low}
 F>\tfrac{18}{25}\min(T,cT-R)\ge .36T,\qquad fF\ge2 .
\end{equation}
The last assertion follows from \(P\ge5\).

The contribution of \eqref{shallow:block} to the margin \(m\) is
\(m_s=\beta K-\alpha A+H=T\theta(K+uA)-N\).
By Lemma~\ref{cost:bound} we need consider only
\begin{equation}\label{shallow:budget}
 \mu F<J-1-m_s\le\alpha(1+A)+\beta(1-K)-1-H\le2N .
\end{equation}
Here other downward blocks and \(\gamma\) have nonnegative margins,
\(K\ge1\), and \(\alpha<R,\ R\le N+H,\ H\le1\).
For \(\eta_0=1/\chi\) we have
\[
 TK=P[(1-\eta_0)N-\eta_0 H]\ge R .
\]
Indeed \(H\le N/4\) gives \(TK\ge3PN/8\) and \(R\le5N/4\).
Using \(J_T=T+\theta(R-Tu)\), we may bound \(J_T-1-m_s\) above
by replacing \(\theta\) by \(\theta_0\) and \(u\) by zero.
The identities \(\theta_0P(1-\eta_0)=P+1-\chi-P/\chi\),
\(\theta_0P\eta_0=P/\chi-1\le P/2-1\) and
\(\chi+P/\chi\le2+P/2\) on \([2,P/2]\) now give
\begin{align}
 \mu F &< T-1+\theta_0 R-(P/2-2)N+(P/2-1)H \label{shallow:budget2}\\
 &\le T-1-(P/2-3+2/P)N+(P/2-2/P)H .\notag
\end{align}
The second line uses \(R\le N+H,\ \theta_0\le1-2/P\).

The lower bound \(\mu\ge1/6\) follows from Lemma~\ref{join:mu}.

\subsection{Unbounded ranges}

Choose \(l=\lfloor f\theta F\rfloor\), which lies in \([1,E]\)
by \eqref{shallow:E} and \eqref{shallow:low}. Using
\(P\nu(1-\nu)=1\) we obtain
\begin{equation}\label{shallow:loss}
 T(1-\nu)l-F>-(1-\theta/\nu)F-\frac1{f\nu},\qquad
 (1-\theta/\nu)F=\frac{\mu F}{P\nu(\nu+\theta-1)} .
\end{equation}

If \(P\ge10\), the second line of \eqref{shallow:budget2},
\(H\le N/4\) and \(3P/8-3+5/(2P)\ge1\) give \(N<T-1\).
Now \(fF\ge4\), \(l\ge\lfloor fF/2\rfloor\ge .4 fF\), and \(\nu>.88\).
Hence \(T\nu l-F>(.4\cdot10\cdot.88-1)(.36T)>.9T\).
Also \(T(1-\nu)K\ge3N/(8\nu)\), which proves the first inequality
of \eqref{shallow:two}. The second has excess greater than
\[
 (3P\nu/8-1)N-\frac{2N}{P\nu(\nu-1/2)}-\frac1{f\nu}
 >(2.3-.6)N-1.14>0
\]
by \eqref{shallow:budget} and \eqref{shallow:loss}.

Suppose \(N\ge40\). For \(P\ge6\) we have
\(P/2-3+2/P\ge P/18\) (multiply by \(18P\)).
The last bound in \eqref{shallow:budget2} is then below
\(3P/2-NP/18<0\). Hence \(P=5\) and the same bound gives
\(F<36.6+.6N\) since \(\mu\ge1/6\).
If \(H=1,\ A\ge2\), substitute \(R\le(N+1)/2,\ \theta_0\le .6\)
in the first bound to get \(\mu F<T+.8-.2N<0\).
Thus \(A=1,\ R=N+H\).

Using \(TK\ge 5(N-H)/2,\ \theta\ge1/2\) and
\(.72360<\nu<.72361\) in \eqref{shallow:loss}, the second inequality
of \eqref{shallow:two} has excess greater than
\[
 (5\nu/2-1)N-5\nu/2-1/\nu-(1-1/(2\nu))F
 >.8N-3.2-.31F>0 .
\]
If the first inequality fails, use \(l>f\theta_0 F-1\) and
\(TK=5[(1-\eta_0)N-\eta_0 H]\) to get
\[
 F<\frac{\eta_0(1-\nu)}{\nu^2}N+
     \frac{\eta_0 H/\nu+T\nu}{(5-1/\eta_0)\nu-1}
 <.265N+5.36<N/2-7/2\le TK-2N-H .
\]
Here \((1-(1-\eta_0)/\nu)/((5-1/\eta_0)\nu-1)
=\eta_0(1-\nu)/\nu^2\), and \(.4\le\eta_0\le .5\).

This gives the second entry of \eqref{shallow:integer} at \(i=2\).
Since \(cT\ge2R,\ z=c-u\), the first only needs
\(T\lfloor fF/2-u\rfloor\ge F-H\).
For \(T=1\) use \(f=5,\ u<1.4\).
For \(T=5\), \eqref{shallow:low} gives \(F\ge4\) since \(cT-R\ge40\).
Then \(u=\chi/(5g\nu_n)<.7\) and \(5(\lfloor F/2\rfloor-1)\ge F\).

\subsection{A finite check by convexity}

It remains to treat \(5\le P\le9,\ 1\le N\le39\), with \(n\) still
unbounded. Choose \(T\mid P,\ H=0,1,\ A\mid(N+H)\), where \(A=1\)
if \(H=0\) and \(g=A\) if \(H=1\). Put \(R=(N+H)/A\).
The range for \(c\) is \(2R/T\le c\le fR/2\).
Using \(X=n\chi^2/P\), write
\[
 \mu_\infty=\chi-1-\chi^2/P,\qquad
 \delta=(P-2\chi)^2/P,\qquad
 \mu=\mu_\infty-\frac{\delta}{n-4}.
\]
In particular \(\mu_\infty>0\). Since \(b=cgT/(fR)\) is integral,
\(X\) is a multiple of \(fR^2/\gcd(fR,cT)\). Moreover
\[
 X\ge \max\{5,2\chi,5\chi^2/P,(P-3)\chi^2/(P\mu_\infty)\},
\]
the last bound being \(C=P-n\mu_\infty\le3\). Let \(X_0\) be the
smallest such multiple above or at this lower bound. When \(H=1\)
require \(X=N+1\) to satisfy both tests and take \(X_0=X\).
Thus \(n\ge n_0:=PX_0/\chi^2\), with equality for \(H=1\).

Since \(\theta\ge\theta_0,\ u=c/(n\nu_n)>c/n,\ TK\ge R,\ K\ge1\),
we have \(J_y-1-m_s\le B_y-D_y/n\), where
\[
 \begin{array}{ll}
 B_T=T-1+N+\theta_0(R-TK),&D_T=T\theta_0 c(1+A),\\
 B_R=R-1+N+\theta_0 T(1-K),&D_R=T\theta_0 c(T/R+A).
 \end{array}
\]
For this calculation use
\(J_R=R+\theta T(1-Tu/R)\) and \(J_T=T+\theta(R-Tu)\).
For fixed \(F\) the resulting bound for \(J_y-1-m_s-\mu F\) is
\[
 B_y-D_y\xi-\mu_\infty F+\frac{\delta F\xi}{1-4\xi},\qquad \xi=1/n .
\]
Its second derivative \(8\delta F/(1-4\xi)^3\) is nonnegative
on \([0,1/n_0]\). Comparing the endpoints gives
\begin{equation}\label{shallow:cap}
 F<\min_{y=R,T}
 \max\left\{
  \frac{B_y}{\mu_\infty},
  \frac{B_y-D_y/n_0}{\mu_\infty-\delta/(n_0-4)}
 \right\}.
\end{equation}
For \(H=1\) only the second number in braces is used.
The lower bound \(\mu\ge1/6\) applies at \(X_0\) since its definition
ensures \(n_0,X_0,P\ge5,\ \chi\le\min(X_0,P)/2\) and \(C\le3\).

The function \hyperref[cert:full]{\texttt{shallow}} in Appendix~\ref{sec:cert} takes the
integers \(F\) between the strict bounds \eqref{shallow:low} and
\eqref{shallow:cap}. The program uses \texttt{M} for \(F\) and
\texttt{F} for \(l\). For \(E_0=f\theta_0 F,\ l=\lfloor E_0\rfloor\)
we have \(1\le l\le E\). Setting \(G=T(l+K)-2(N+F)\), the two
inequalities \eqref{shallow:two} are equivalent to
\[
                G>0,\qquad PG^2>(P-4)T^2(l-K)^2
\]
by taking the smaller left side. Failing this test, check
\(A\le i\le2A+1\) for
\[
 T\min\left\{\left\lfloor E_0+c(1-7/(5n_0))(i-A)\right\rfloor,K\right\}
 \ge Ri+F-H .
\]
This implies \eqref{shallow:integer}, since
\(z=c-u>c(1-7/(5n_0))\) by \(bu<7/5\), \(i-A\ge0\) and
\(\lfloor ui\rfloor\ge0\).
Among \(11131\) parameter choices there are \(3392\) values
of \(F\) counted with their parameters. The tests settle \(1711\)
and \(1669\), respectively. The remaining twelve are
\begin{equation}\label{shallow:left}
 \begin{gathered}
 f=A=1,\quad T=5,\quad H=0,\quad N=R=2c,\quad K=c,\\
 \begin{cases}
 c=1,\quad F\in\{6,8,9,10,11,12,13,14\},\\
 c=2,\quad F\in\{13,16,18,19\}.
 \end{cases}
 \end{gathered}
\end{equation}

\subsection{The remaining entry charts}

In \eqref{shallow:left}, \(F>N\). If the only downward block is
\eqref{shallow:block} and there are at least two upward variables,
delete one of smallest pole order \(l\le F/2\).
The remaining sum has larger \(r_T\), positive height and
\(r_R>2(F-l)-N>0\). Its member is ordinary by
Proposition~\ref{cost:line} if real and by induction if virtual.
On multiplying back, Lemma~\ref{join:side} gives both positive
weights at \(S_0\), so Lemma~\ref{single:recover} applies.
In either case of the proposition we are left with a single
upward outside variable beyond its first neighbour.

Now \(b=5g/2\), so \(g\) is even. Since \(X=2cg\ge5\), we get \(cg\ge4\).
The parameters of its possible entry charts satisfy
\[
 R_1=3c,\quad T_1=5,\quad R_2=15cg/2-5\ge25,\quad
 R_3=cR_2-3c\ge22c .
\]
By the recurrence for \eqref{shallow:low}, both parameters at
\(j\ge3\) are at least \(22\). A positive active denominator at
a parameter \(h\ge22\) forces \(F>h\nu_h>19\) by the axis bound
of Lemma~\ref{entry:den}, since the corresponding edge product is
at least \(h\). Thus \(j\le2\), and at \(j=2\) only the second active
denominator can be positive. The path then alternates between \(x\)
and the second colour by Lemma~\ref{entry:den}. As \(T_2=3c\)
and \(f_2=3g/2\), the successive pole orders are
\[
 1,\quad 3c,\quad 9cg/2-1,\quad 3c(9cg/2-2),\quad\ldots .
\]
Each parity has recurrence coefficient \(9cg/2-2\ge16\).
The fourth and later orders exceed \(19\). The third is \(17\) when
\(cg=4\) and at least \(26\) otherwise. None occurs in
\eqref{shallow:left} for the corresponding \(c\).

At \(j=1\) write the entry denominators as \((a,D_0,F)\).
Equation~\eqref{entry:eq11} gives \(p=a,\ d=F-D_0\).
Put \(W=ca+D_0,\ \kappa=2/(cg)\le1/2\).
On the full segment from \((0,0)\) to \((a,D_0)\) at fixed \(F\),
the positive component in Lemma~\ref{entry:den} gives
\[
\begin{aligned}
 0&<F^2-(3ca+5D_0)F+5D_0^2+5caD_0+(2c/g)a^2\\
  &=F^2-3FW+\kappa W^2+
      D_0[-2F+(5-2\kappa)W]+\kappa D_0^2 .
\end{aligned}
\]
At \(W=5F/14\) the last two terms sum to at most
\(D_0(-2F+5W)\le0\). The first three are at most \(-3F^2/392\).
Hence \(3W<15F/14\), which gives \(3W\le F\) for \(F\le14\)
by integrality. For \(F=16,18,19\), \(F+1\) is not divisible by three,
so the same bound holds. Take \(l=F-W=d-ca\le E\), so \(l\ge2F/3\).
The first excess in \eqref{shallow:two} is greater than
\(1.4F-2c>0\). The second is at least
\[
 (5\nu-2)c-(1-2/(3\nu))F>1.6c-.08F>0 .
\]
This proves \eqref{shallow:two} in all remaining cases and finishes
the proof of Proposition~\ref{shallow:main}.

\section{Ordinariness at a fully minimal chart}\label{sec:full}

\begin{theorem}\label{full:theorem}
Suppose \(C<4\) and the line minimum satisfies \(\chi\ge2\).
In any ordered product of outside variables \(Y_1,\ldots,Y_s\)
and one \(\gamma\in\Gamma\), every virtual member occurring in the
\(T_\ell\)-expansion belongs to \(\mathcal A\).
Consequently every witnessed virtual member on this line is ordinary.
\end{theorem}

\begin{proof}
We induct lexicographically on
\begin{equation}\label{full:index}
 \left(\sum_{i=1}^s N_i,\quad
       \sum_{\{i\,:\,Y_i=O_{j_i}\}}j_i^2\right),
 \qquad N_i=-\nu_x(Y_i).
\end{equation}
Each factor carries the path specifying \(j_i\), and a replacement
carries the path supplied by its construction. By
Lemma~\ref{cost:support} and Proposition~\ref{cost:line} we may
group all line factors and frozen units and expand in \(\Gamma\).
Thus the product assertion implies the last statement, and the
same grouping applies after each replacement. At total pole order zero only \(\gamma\) remains.
Products of first neighbours with \(\gamma\) are covered by
Theorem~\ref{stars:theorem}.

\subsection*{Reduction to one sum label}
By \eqref{cost:block} and \eqref{cost:gains} all margins and gains
are nonnegative. A choice containing a block of margin at least
\(J-1\) contributes no virtual output outside \(\Gamma\)
by Lemma~\ref{cost:bound}. This leaves only \(E_{Y_i}\) for a
noncentral variable beyond a first neighbour by
Proposition~\ref{entry:other}. For \(O_j,\ j>0\), its inner block
occurs up to frozen translation in
\(O_{j-1}W_{j-1}^{q_{j+1}-q_{j-1}}\) by \eqref{stars:exchange}.
The replacement keeps the total pole order and decreases the second
index by \(2j-1\). Apply induction and reflect for \(j<0\).

The remaining noncentral blocks have nonnegative active labels.
Proposition~\ref{deep:list} verifies the central list for
Proposition~\ref{cost:corrections}, including \((1,1-c,0)\) and
its mirror. Thus all nonzero virtual corrections lie in \(\Gamma\),
using the original \(\gamma\). For sum labels
Proposition~\ref{deep:list} leaves only pure and shallow ends
and the two blocks of \(O_0\).
If a central variable beyond \(O_0\) occurs, Proposition~\ref{deep:compete}
and induction leave at most one choice of central ends, all in one
direction. If the central factors consist of one or more copies of \(O_0\), choose a
noncentral variable beyond a first neighbour. Lemma~\ref{join:separate}
eliminates the same end of every copy by membership in \(\Gamma\)
or smaller total pole order.

It remains to treat a single virtual sum label with member \(E\)
of margin \(0<m(E)<J-1\). Each selected block has a unique complete
lift with unit coefficient by Propositions~\ref{entry:faces}
and \ref{deep:list} and the first-neighbour exchange.
Thus two positive minimum weights at any \(S_j\) suffice by
Lemma~\ref{single:recover}.

\subsection*{Deletion}
If deleting \(Y_i\) leaves an effective sum label, its member \(H\)
is ordinary by Proposition~\ref{cost:line} if real and by induction
if virtual, since the first index drops by \(N_i>0\).
We have \(m(H)\ge0\) by additivity. Apply Lemma~\ref{join:side}
for noncentral \(Y_i\), or Proposition~\ref{single:result} and
its mirror for central \(Y_i\). Either \(E\in\Gamma\) or \(Y_iH\)
has both weights positive in one chart, so Lemma~\ref{single:recover}
applies.

Suppose central blocks occur and all are pure, counting the blocks
of \(O_0\) as pure. Orient them upward, with sum \((-S,0,-N)\),
and let \(H_0\) be the sum of the noncentral labels and that of
\(\gamma\). If \(r_R(H_0)<0\), Proposition~\ref{join:pure} applies,
giving membership in \(\Gamma\), smaller pole order or both weights
positive at \(S_{-1}\). Otherwise delete any central variable.
Each remaining central block has \(r_R>0\), and both the height and
\(r_T\) increase from their positive values on \(E\) by the deleted
pole order.

\subsection*{The remaining cases}
If a shallow end occurs, orient all central blocks downward.
With \(D,F\) the respective downward and upward pole sums as in
Section~\ref{sec:shallow}, choose \(D\ge F\) if there is no central
variable. Each downward block has \(r_R=-N_i,\ r_T>2N_i\) and each
upward block has \(r_T=-N_i,\ r_R>2N_i\) by \eqref{entry:eq18},
its mirror and Proposition~\ref{single:result} (first paragraph of
the proof). Every height is at least \(-N_i\), and noncentral
heights exceed \(2N_i\) since their active labels are nonnegative.

Suppose the side with the larger total (downward in a tie)
has at least two blocks. Delete a block of least pole order on that
side, restricting the choice to central blocks if that side has
at least two central blocks. Its pole order \(l\) is at most half that side's total.
For \(D\ge F\), \(r_R\) increases by \(l\) and
\(r_T>2(D-l)-F\ge0\). Deleting a central block increases the
second label from its positive value on \(E\), so the height
\(r_T+Td\) for the remaining second label \(d\) is positive. On deleting a noncentral block, the only
possible remaining central block is shallow, so all remaining
heights are nonnegative. For \(F>D\), \(r_T\) increases by \(l\)
and both \(r_R\) and the height exceed \(2(F-l)-D\ge0\), since
all upward blocks are noncentral. Either way the remaining sum is
effective.

Deleting a sole outside variable leaves \(\gamma\).
Otherwise, without central variables the remaining case has a single
downward block and \(D\ge F>0\). Proposition~\ref{join:opposed} gives
the two positive weights for Lemma~\ref{single:recover}.
With a shallow end we have either one downward block and \(F>0\),
or one upward block with \(F>D\). Apply Proposition~\ref{shallow:main}
using induction on \eqref{full:index} and the reduction to one sum
label.
\end{proof}

\section{Noncentral variables when \texorpdfstring{\(1<\chi<2\)}{1 < chi < 2}}\label{sec:remote}

Let \(C_0\) be a line minimum with \(1<\chi<2\). The function
\[
 \mathcal C(r)=P+X+PX(1-r)/r^2
\]
has derivative \(PX(r-2)/r^3\). Hence
\(\mathcal C(2)<\mathcal C(\chi)=C\le3\), or \((P-4)(X-4)>4\).
For \(\min(P,X)=5,6\) or at least \(7\), this gives \(PX\ge42\).
The reduced denominator of \(\chi=gT/b=fR/c\) is at least two
and divides both \(b,c\). Hence \(n=bc=XP/\chi^2>42/4\) is composite,
so \(n\ge12\). The denominator is at most \(\sqrt n\), giving
\(\chi\le2-1/\sqrt n\). In particular
\[
 \rho>9,\qquad n-\max(P,X)\ge n-(2\sqrt n-1)^2/5>4,
 \qquad \max(P,X)<\rho ,
\]
since \(\rho=n-2-1/\rho>n-3\) and then \(n-\rho<19/9\).

\subsection{The two weights and the retained block}

For \(\sigma=(z,1,f)\) and \(\tau=(u,1,ug)\) as in \eqref{entry:eq16}, put
\[
 \kappa_\sigma=f\beta-1,\qquad \kappa_\tau=(g\alpha-1)/\rho .
\]
As \(1/2\le\beta/T,\alpha/R<1\), we have
\(0<\kappa_\sigma<P<\rho\) and \(0<\kappa_\tau<X/\rho<1\).

Hence \eqref{stars:general} gives, on effective real members and
virtual members of margin \(m\ge0\),
\begin{equation}\label{remote:eq2}
 \sigma\ge\kappa_\sigma L,\qquad \tau\ge\kappa_\tau M .
\end{equation}

For each noncentral \(Y\), put \(N=-\nu_x(Y)\) and retain the block
\(E_Y\) of \eqref{entry:eq10} or its mirror. It has unit coefficient.
All other blocks have margin at least \(J-1\) by
Proposition~\ref{entry:other}, also for first neighbours since \(n\ge12\).
At an entry \(C_i\) with \(i>0\), the retained label \((a,d,Td-N)\)
satisfies \(a,d\ge0\) and, by \eqref{entry:eq14},
\begin{equation}\label{remote:eq4}
 d-za>\rho_P N,\qquad \rho_P=f\beta/T,\qquad m>\mu N .
\end{equation}
Use the mirror inequalities for \(i<0\).

\begin{lemma}\label{remote:attain}
With \(L,M,m\) evaluated on \(E_Y\),
\begin{equation}\label{remote:eq3}
 \sigma(Y)=\sigma(E_Y)=\kappa_\sigma L+fm,\qquad
 \tau(Y)=\tau(E_Y)=\kappa_\tau M+ugm .
\end{equation}
\end{lemma}
\begin{proof}
For a positive entry put \(h=d-za=-M\), so \(m=wh-N\).
In \eqref{line:rectangle} the increments in \(p,q\) are
\((bz-P,c-fR)\) for \(\sigma\) and \((u(b-gT),c-uX)\) for \(\tau\).
Their signs are \((+,-),(-,+)\) since \(bz=c/u=\rho+1\)
and \(gT=b\chi,\ fR=c\chi\). The full axes give
\[
 \begin{aligned}
 \sigma(E_Y)&=-za-d+f(Td-N)+(c-fR)a=\kappa_\sigma L+fm,\\
 \tau(E_Y)&=-ua-d+ug(Td-N)+u(b-gT)d=h/\rho-ugN
           =\kappa_\tau M+ugm .
 \end{aligned}
\]
By \eqref{entry:eq16} the latter equals \(\tau(Y)\). The first
candidate for \(\sigma(Y)\) there exceeds the second by
\[
 (bz-f\beta)L-fw h-(zg-f)N
 \ge(bz-P)L-(zg-f)N>0.
\]
Indeed \(h\le L,\ L>f\nu_P N,\ zg/f=bz\chi/P\), and
\(bz-P>5-10/9\) by the integral bound on \(n-P\). Hence
\begin{equation}\label{remote:eq5}
 (bz-P)(\nu_P-\chi/P)>(5-10/9)(\nu_5-2/5)>1>\chi-1.
\end{equation}
For a negative entry use \(\sigma=z\tau',\ \tau=u\sigma'\)
and \(L'=M/z,\ M'=L/u\).
\end{proof}

For a general minimum weight \(\lambda\) vanishing on the original
frozen variables, consider an entry \(C_i\), \(i\ge1\), and put
\(s_i=\lambda(W_i),\ v_x=\lambda(x)\),
\[
 D'_i=R_i v_x-c_i s_i,\qquad
 E'_i=T_i v_x-b_i s_{i-1},\qquad Z'_i=g_i s_{i-1}-f_i s_i .
\]
If the entry denominators are \(A_i,D_i,N_i\), the weights of the
four vertices \eqref{entry:eq9} relative to the first one are
\[
 0,\quad A_i D'_i,\quad N_i Z'_i,\quad N_i Z'_i+D_i E'_i.
\]
The retained block contains the first two vertices, so it attains
the minimum if \(Z'_i\ge0\) and \(Z'_i+f_i\epsilon_{P_i}E'_i\ge0\).
Indeed \(0\le D_i<f_i\epsilon_{P_i}N_i\) by \eqref{entry:eq4},
where \(P_i=f_iT_i\), making both remaining values nonnegative.
The entry recurrences and
\(s_{i+1}=c_i s_i+\min(0,D'_i)-s_{i-1}\) give
\begin{equation}\label{remote:transport}
 D'_{i+1}=b_i[D'_i]_+-E'_i,\qquad
 E'_{i+1}=D'_i,\qquad Z'_{i+1}=Z'_i+g_i[-D'_i]_+ .
\end{equation}

\subsection{Multiplication by noncentral variables}

\begin{proposition}\label{remote:restore}
Let \(F\) be an ordered product of noncentral outside variables
(at least one) and ordinary local members, each effective real
or virtual with nonnegative margin. If every virtual output from the
retained blocks with a nonzero correction is ordinary, then every
virtual output of \(F\) is ordinary. This holds in particular when
all local factors belong to \(\Gamma\).
\end{proposition}

\begin{proof}
By \eqref{cost:block} and \eqref{cost:gains}, all virtual outputs
have positive margin, hence positive spectator order. Any choice
using an omitted block gives margin at least \(J-1\), so its
virtual outputs lie in \(\Gamma\) by Lemma~\ref{cost:bound}.
The hypothesis handles nonzero corrections of the retained blocks.
It remains to treat the sum label \(E\) of all retained blocks and
local factors when it is virtual and no preceding case gives the
same full label. Its coefficient is a unit by the corner product.

By \eqref{remote:eq2} and \eqref{remote:eq3}, additivity gives
\[
 \sigma(F)\ge\kappa_\sigma L(E)+f\sum_Y m(E_Y)>0,\qquad
 \tau(F)\ge\kappa_\tau M(E)+ug\sum_Y m(E_Y)>0
\]
with multiplicities, since \(L(E),M(E)>0\).
These are the two weights of Lemma~\ref{stars:remove} at \(S_0\).
Its row subtractions use products \(O_0^j D\) with \(D\) primitive.
Their virtual outputs have positive order by \eqref{cost:block}
and are ordinary by Theorem~\ref{stars:theorem}. The second assertion
of the lemma therefore extracts \(E\).

For factors in \(\Gamma\), Proposition~\ref{cost:corrections}
gives the hypothesis. It also applies along a recorded path in such
a product, since shifts add by Lemma~\ref{cost:support}.
\end{proof}

\subsection{An inequality for the central endpoint}

For a central variable with denominators \((A,D,M)\), the right
endpoint in Proposition~\ref{entry:faces} has label
\((A,-H,RA-M)\) with
\[
 H=fM-cA-D,\qquad h=TH-M .
\]
Set \(\Delta_P=f\nu_P-\rho_P\).

\begin{lemma}\label{remote:polar}
Every such endpoint satisfies
\begin{equation}\label{remote:eq6}
 f\nu_P h-H>\Delta_P(RA+h),\qquad H<\rho_P h .
\end{equation}
\end{lemma}
\begin{proof}
Put
\[
 a_X=1/\nu_X,\quad e=\epsilon_P,\quad s=w/T,\quad q=1-s,\quad
 y=u/c,\quad J_*=1/P,\quad \xi=\chi/P .
\]
Then
\[
 \xi=s+(1-2s)y,\qquad J_*=e(1-e),\qquad
 sq=B_*J_*,\qquad \Delta_P=f(s-e).
\]
Indeed \(R/T=zs+u(1-s)\) gives the first equality after division
by \(c\). As \(s\le1/2,\ sq>J_*\) and \(\xi<2/P<1/2\), we obtain
\(e<s<\xi<2J_*\), hence \(\Delta_P>0\).

Substitution of \(X=a_X^2/(a_X-1)\), \(P=1/(e\nu_P)\) gives
\(\mathcal C(a_X/\nu_P)=a_X+1/\nu_P+1>3\).
As \(a_X/\nu_P\le1/\nu_5^2<2\), monotonicity gives
\(\chi>a_X/\nu_P\). For \(x_1=RA/M,\ x_2=TD/M\), we claim
\begin{equation}\label{remote:tangent}
 x_1+\frac{1-a_X/\chi}{1-2a_X/X}x_2<a_X,\qquad
 \frac{1-a_X/\chi}{1-2a_X/X}>\chi/P.
\end{equation}
The first inequality is \eqref{entry:tangent}. To see the second,
use \(a_X^2=X(a_X-1)\), \(C=\mathcal C(\chi)\) to write
\[
 \frac{PX}{\chi}(1-a_X/\chi)-X+2a_X
 =P-C+2a_X-P(a_X/\chi)^2>0,
\]
since \(P(a_X/\chi)^2<P\nu_P^2=P-1-1/\nu_P\) and \(C\le3\).
By \(h/M=P-1-(P/\chi)x_1-x_2\), it follows that
\[
 RA<a_XM,\qquad h>(P-1-Pa_X/\chi)M .
\]

Using \(TH=h+M\), the first inequality of \eqref{remote:eq6} becomes
\((Pq-1)h>M+P(s-e)RA\). Since \(Pq>1\), it suffices that
\[
 (Pq-1)(P-1-Pa_X/\chi)>1+P(s-e)a_X .
\]
The difference divided by \(P^2\) is \(U_*-(a_X/\chi)V_*\), where
\[
 U_*=q-J_*(1+q),\qquad V_*=q-J_*+\xi(s-e).
\]
Here \(0<U_*<V_*\) by \(q>1/2,\ J_*\le1/5\).
Since \(a_X\) is the smaller root of \(r-1-r^2/X\), it suffices
to show that this polynomial at \(r=\chi U_*/V_*\) is positive.
Multiplying by \(J_*V_*^2\) and using \(X=P\xi^2/(y(1-y))\) gives
\begin{equation}\label{remote:eq7}
 Q_*=\xi U_*V_*-J_*V_*^2-y(1-y)U_*^2>0.
\end{equation}

Since \(y(1-y)=1/n\),
\[
 \begin{aligned}
 C_*&=(sq-J_*)(1-2y)^2-J_*y(1-y)\\
    &=J_*(3-C)y(1-y)\ge0,\\
 W_*&=Q_*-\big((1-e)^4-(s-e)/2\big)C_* .
 \end{aligned}
\]
The multiplier of \(C_*\) is positive, as \(e<7/25\) and
\(0<s-e<e(1-2e)\le1/8\).
Write \(2W_*=(s-e)(P_0+yP_1)+y^2P_2\), with \(P_i\)
independent of \(y\). Set \(s=e+t_0e(1-2e)\), \(0<t_0<1\).
For \(0<e<7/25\) and \(0<t_0<1\), the interval substitutions of
Appendix~\ref{sec:cert} give the following bidegrees, counts and
minima of the nonzero coefficients (\hyperref[cert:polar_coeff]{\texttt{polar\_coeff}}).
The factors clearing denominators are
\((25(1+L_0))^d(1+K_0)^l\) in the new variables \(L_0,K_0\).
\[
 \begin{array}{c|rr|rr}
       &d&l&\text{count}&\text{minimum}\\ \hline
 P_0&7&3&28&131106906\\
 P_1&7&3&32&2038734126\\
 P_2&9&4&50&19981823598
 \end{array}
\]
Thus \(W_*>0\), proving \eqref{remote:eq7} and the first part of
\eqref{remote:eq6}. Subtract \(\Delta_P h\) and use
\(\Delta_P RA\ge0\) for the second.
\end{proof}

\section{Central variables when \texorpdfstring{\(1<\chi<2\)}{1 < chi < 2}}\label{sec:poly}

For a central variable \(Y\) of denominator \((A,D,N)\), put
\[
 G=gN-bD,\qquad F=fN-cA,\qquad S=G-A,\qquad H=F-D.
\]
In particular \(S>A,\ H>D\) by \eqref{entry:eq3}.

\begin{proposition}\label{poly:main}
The two endpoint blocks of \(Y\) have labels
\begin{equation}\label{poly:retained}
 (-S,D,TD-N),\qquad (A,-H,RA-N),
\end{equation}
each with a unique lift to the original frozen coordinates and a unit
coefficient. Every other block has margin at least \(J-1\).
If \(AD>0\), the mean of the two endpoint margins exceeds \(J-1\).
\end{proposition}

Call the endpoints left and right, respectively.
Proposition~\ref{entry:faces} gives their lifts and coefficients.
Every other block has corner exponent \((i,j,k)\) with \(i>-A,\ j>-D\).
Its margin \(\theta=\alpha i+\beta j+k\) is the minimum of the
same weight on the block by \eqref{cost:gains}.

\subsection{The two endpoint margins}
Write
\[
 \xi=RA,\quad \eta=TD,\quad \Delta=4-C,\quad
 d_1=R/g,\quad d_2=T/f,\quad d_*=\min(1,d_1,d_2).
\]
Thus
\[
 Q=N^2-(\xi+\eta)N+\xi^2/X+\eta^2/P+\xi\eta/\chi
 \in\{1,d_1,d_2\},\qquad 2N>\xi+\eta
\]
by Lemma~\ref{entry:den}. The endpoint margins are
\[
 \ell_1=\alpha S-\beta D+\eta-N,\qquad
 \ell_2=\beta H-\alpha A+\xi-N .
\]
Put
\[
 h_0=2\nu_n-1,\quad p=\frac{\chi}{X\nu_n},\quad
 q=\frac{\chi}{P\nu_n},\quad a_0=\alpha/R,\quad b_0=\beta/T.
\]
Since \(n=XP/\chi^2\), \(pq=1/\rho=\epsilon_n/\nu_n\). The equations
for \(R,T\) give
\begin{align}
 a_0&=\frac{\nu_n-\chi/X}{h_0}=\frac{1-p}{1-pq},&
 b_0&=\frac{\nu_n-\chi/P}{h_0}=\frac{1-q}{1-pq},\label{poly:ab}\\
 a_0+p b_0&=b_0+q a_0=1,&
 Xa_0(1-a_0)&=P b_0(1-b_0)=B_*.\notag
\end{align}
Here \(B_*=1+\mu,\ \mu=\Delta/(n-4)\).
In particular \(1-\chi/X<a_0<\nu_X\), since
\(a_0-(1-\chi/X)=\epsilon_n(1-2\chi/X)/h_0>0\)
and \(Xa_0(1-a_0)>1\). Similarly
\(1-\chi/P<b_0<\nu_P\).
Since \(b\alpha/T=Xa_0/\chi\) and \(X/\chi-q=1/p\),
\[
 \ell_1-\mu N=a_0(Xa_0 N-\xi-\eta/p),\qquad
 \ell_2-\mu N=b_0(Pb_0 N-\eta-\xi/q).
\]
Multiplication using \(a_0b_0X/q=a_0b_0P/p=\rho B_*\) gives
\begin{equation}\label{poly:product}
 (\ell_1-\mu N)(\ell_2-\mu N)=\rho B_*(Q+\mu N^2).
\end{equation}
Both factors are positive by \eqref{cost:block}. Thus
\[
 \ell_1\ell_2>(n-4)Q+\Delta N^2
\]
since \(\rho>n-4\). Also
\(N>\nu_X\xi,\ N>\nu_P\eta\) by \eqref{entry:tangent}.

The formulas for \(J_R,J_T\) in Lemma~\ref{cost:bound} give
\begin{equation}\label{poly:J}
 J=R+T-\max(R,T)\frac{\chi/X+\chi/P-1+h_0}{h_0}.
\end{equation}
Indeed \(1-a_0=(\chi/X-\epsilon_n)/h_0\) and
\(1-b_0=(\chi/P-\epsilon_n)/h_0\), and
\(J_R=R+T(a_0+b_0-1),\ J_T=T+R(a_0+b_0-1)\).
The subtracted term is positive.

\subsection{Between the endpoints}

Assume \(AD>0\), so \(G,F\ge3\) by \eqref{entry:eq3}. Write
\((i,j)=(S-d,-D+e)\). For corners with \(0<d<G,\ 0<e<F\),
\eqref{entry:eq7} says \(d/G\le e/F\). We treat the set
\begin{equation}\label{poly:inner}
 \{(d,e)\in\mathbb Z^2:0<d<G,\ 0<e<F,\ d/G\le e/F\}
 \ \cup\ \{(G/2,F/2)\}.
\end{equation}
On the polygon plane,
\[
 \theta=\ell_1-(\alpha-\chi/g)d+(\beta-\chi/f)e .
\]
At \((G,F)\) this is \(\ell_2\), since \(\chi(G/g-F/f)=\xi-\eta\).
Thus the midpoint gives the mean of the margins.
Both parenthesized coefficients are positive by \eqref{poly:ab}.
Increasing \(d\) to \(Ge/F\) or decreasing \(e\) to \(Fd/G\)
bounds \(\theta\) below by the interpolation of \(\ell_1,\ell_2\)
at \(e/F\) or \(d/G\), respectively. Since these parameters lie
in \([1/F,1-1/F]\) and \([1/G,1-1/G]\), respectively,
\begin{equation}\label{poly:chord}
 \theta\ge\min(\ell_1,\ell_2)+
 \frac{|\ell_1-\ell_2|}{\min(F,G)} .
\end{equation}

At a minimum of the sum of squared lengths, order their squares
as \(a\le b'\le c'\). By Lemma~\ref{line:numeric},
\begin{equation}\label{poly:core}
 c'\le ab'/4,\qquad C\le a+(2-\sqrt a)b'\le a(3-\sqrt a).
\end{equation}
The ratio of any two symmetrizer entries is a ratio of positive
integers with product at most \(c'\). This bound persists under mutation.

\begin{lemma}\label{poly:tail}
If \(P\ge10X\) and \(T\ge4XR\), every point of
\eqref{poly:inner} satisfies \(\theta>J-1\).
\end{lemma}
\begin{proof}
Set \(H_*=1-1/(2X)\) and \(Z=\min\{1,(X-3.5)/10\}\ge3/20\).
By \eqref{poly:ab} and \(\beta>T/2\),
\[
 J/\beta\le J_R/\beta=R/\beta+a_0(1-u/z)=R/\beta+1-p<H_* .
\]
Also \(Z+2\sqrt{1-H_*^2}>1\). For \(Z<1\) this follows by
applying AM--GM to \(X/10\) and two copies of \(\sqrt{0.95/X}\),
since \(3(0.095)^{1/3}-0.35>1\).

Write \(m_2=\ell_2/\beta,\ v_0=N/\beta\) and
\(t_0=F-m_2=D+v_0-uA\).
We have \(v_0>D\) and \(1<t_0<2v_0\), as
\(N>\nu_P\eta>\beta D\) and
\(u\beta A=(1-a_0)\xi<\nu_X\xi<N\).
We claim
\[
 \ell_1\ell_2/\beta^2>W:=v_0^2+Z\ge(1+Z)v_0.
\]
The last inequality is \((v_0-1)(v_0-Z)\ge0\).
For \(\Delta\ge2\) use \eqref{poly:product} and \(v_0>1\).
For \(\Delta=1\), \eqref{poly:core} with \(C=3\) gives
\(a=5,6\), \(b'\le8,6\), respectively, hence \(c'\le10\)
and \(Q/d_2\ge1/10\). With \(s=1/\chi>1/2\) we have
\(Xs(1-s)=1+(X-3)/P\le1.1\), whence
\(Xs^2=X-X(1-s)-Xs(1-s)>X-3.3\). Thus
\[
 (n-4)Q/\beta^2>(Xs^2-4/P)/10>(X-3.5)/10 .
\]

If \(\ell_1\le\ell_2\), interpolation at \(1/F\) gives
\begin{align*}
 F(\theta/\beta-H_*)
 &\ge (1-H_*)m_2+W-H_*t_0+(t_0-1)W/m_2\\
 &\ge W-H_*t_0+2\sqrt{(1-H_*)(t_0-1)W}.
\end{align*}
The last expression is concave in \(t_0\), positive at \(1\),
and at \(2v_0\) it is at least
\[
 v_0\big(1+Z-2H_*+2\sqrt{(1-H_*)(1+Z)}\big)>0.
\]
Indeed the positive root in \(\sqrt{1+Z}\) of the quadratic in
parentheses is \(\sqrt{1+H_*}-\sqrt{1-H_*}\).

If \(\ell_2\le\ell_1\), put \(y_0=m_2+v_0\ge F-D\ge(F+1)/2\).
Interpolation at \(1-1/F\) and \(Z>1/12\) give
\[
 F\theta/\beta\ge (F-1)m_2+(v_0^2+1/12)/m_2
 \ge2\sqrt{F(y_0^2+1/12)}-2y_0\ge F .
\]
For the last step, \(F(y_0^2+1/12)-(y_0+F/2)^2\) increases on
this range and at its left endpoint equals
\((F-3)(3F^2+3F+1)/12\ge0\).
\end{proof}

\begin{lemma}\label{poly:inside}
Every point of \eqref{poly:inner} satisfies \(\theta>J-1\).
\end{lemma}
\begin{proof}
Reflection interchanges the endpoints and maps \((G,F;d,e)\)
to \((F,G;F-e,G-d)\), preserving the set. Assume \(X\le P\).
Put \(l=\min(\ell_1,\ell_2)\), \(l'=\max(\ell_1,\ell_2)\).
Then
\[
 (\alpha+\beta)\min(G,F)\le G\alpha+F\beta
 =l+l'+2N+(2a_0-1)\xi+(2b_0-1)\eta<l+l'+4N.
\]
If \(\theta\le J-1<\alpha+\beta\), \eqref{poly:chord} implies
\((l'-l)(\alpha+\beta)<(\alpha+\beta-l)(l+l'+4N)\).
Since \(\alpha+\beta<R+T<2N\) by \(AD>0\),
\[
 (n-4)Q+\Delta N^2<ll'
 <4N(\alpha+\beta)+l(2\alpha+2\beta-l-4N)<4N(R+T).
\]
In particular \(\Delta<8\), and the discriminant in \(N\) is positive.
Thus
\begin{equation}\label{poly:cut}
 1\le\Delta\le7,\quad N<4(R+T)/\Delta,\quad
 (n-4)d_*\Delta<4(R+T)^2 .
\end{equation}
With \(D_*=\max(1,d_1,d_2)/d_*\) this gives \(X<96D_*/\Delta\),
since \(n-4>XP/6\) and \((R+T)^2\le4P\max(d_1,d_2)\).

The verification \hyperref[cert:poly_reach]{\texttt{poly\_reach}} in Appendix~\ref{sec:cert}
starts from all minima. Since \(C\ge-3\), \eqref{poly:core} gives
\(5\le a\le10,\ a\le b'\le34,\ b'\le c'\le ab'/4\).
Substitution of the six possible values of \(a\) into
\(b'\le(a+3)/(\sqrt a-2)\) gives \(c'\le42\).
Require \((a+b'+c'-C)^2=ab'c'\) and initially take
\(X=a,\ P=b',\ n=c'\). For \(m_0=a+b'+c'-C\), choose
\(R\mid a,\ T\mid b'\) and keep the integral solutions
\[
 g=a/R,\qquad f=b'/T,\qquad b=m_0/(fR),\qquad c=m_0/(gT).
\]
Pair each squared length with the symmetrizer of the opposite vertex,
\[
 (X,gT),\quad (P,Rf),\quad(n,gf),
\]
dividing the second coordinates by their common gcd, and sort the
pairs. Their second coordinates have largest-to-smallest ratio
\(D_*\le42\).

At a sorted triple of lengths squared \(a_i\) set \(m_0=\sum_i a_i-C\).
For \(2a_i<m_0\), mutation replaces \(a_i\) by
\(a_ja_k+a_i-2m_0\) and retains its paired entry.
Since \(m_0^2=a_i a_j a_k\), the new value is greater than
\(a_j a_k/4\), hence greater than both other entries and \(a_i\).
The sorted values are therefore nondecreasing with strictly increasing
maximum. These moves reverse all strict descents to minima.
An equality move fixes the data. At the chart of interest the
ordered values are \(X,P,n\), since \(n=XP/\chi^2>P\).
For \(X=P\) reflection allows either order of the two paired entries.

Let \(K\) be the largest integer strictly below \(96D_*/\Delta\).
Discard a whole branch if its smallest value exceeds \(K\).
Also discard it if its second value is at least both \(10K\)
and \(16K^3D_*\). Indeed in every descendant of interest with \(X\le K\)
we then have \(P\ge10X\) and \(T^2=Pd_2\ge16X^3d_1\).
Lemma~\ref{poly:tail} applies. This search is finite since the two
smaller squared lengths are bounded and the largest is smaller than
their product, by positivity of the length after mutation.
At each individual node use \(n<m_0<2n\), \eqref{poly:cut} and
Lemma~\ref{poly:tail}. If \(d'_1,d'_2,d'_3\) are the paired entries
in sorted order, then \(d_1=d'_2/d'_3,\ d_2=d'_1/d'_3\), and
\(R^2=Xd_1,\ T^2=Pd_2\) recover the parameters.

For each remaining tuple start just after mutation of \(x\)
with denominator columns \(-e_1,-e_2,e_3\).
At a reduced step from latest colour \(l_0\) to \(i\),
use \(\mathbf v'_i=|B_{l_0i}|\mathbf v_{l_0}-\mathbf v_i\)
and mutate the matrix, by Lemmas~\ref{glue:gram} and~\ref{entry:den}.
The latest pole order divided by the square root of its symmetrizer
entry dominates the other normalized pole orders and increases by
a factor at least \(\sqrt5-1\) at each step. Thus discard the variable
and all descendants as soon as
\[
 (N/\sqrt{d_{l_0}})\sqrt{d_*}\ge 4(R+T)/\Delta,\qquad d_3=1 .
\]
For each remaining variable with \(AD>0\) test
\((n-4)d_{l_0}+\Delta N^2<4N(R+T)\), and then \eqref{poly:chord}.

All comparisons are exact. By \eqref{poly:ab} and \eqref{poly:J},
each \(\ell_i-J+1\) is of the form \(r+s/h_0\) with \(r,s\in\mathbb Q\).
For \(k=\min(F,G)\) the right side of \eqref{poly:chord} exceeds
\(J-1\) precisely when both weighted sums with multipliers
\((1,k-1)\) and \((k-1,1)\) are positive. For opposite signs
of \(r,s\), compare \((n-4)r^2\) with \(ns^2\).

The 10012 nodes left by the branch bounds give 850 tuples and 18968
denominator nodes of depth at most 13. Of 1212 tests of
\eqref{poly:chord}, the only exception is
\[
 (b,c,g,f,R,T)=(13,26,1,3,10,15),\qquad (A,D,N)=(2,1,19).
\]
Here \(G=6,\ F=5\), and substitution gives
\[
 \frac{\ell_1+\ell_2}{2}-J+1=\frac{23}4+\frac{85\sqrt{167}}{668}>0 .
\]
For integer points \(1\le e\le4\) forces
\(d\le\lfloor6e/5\rfloor=e\). Since
\(\beta-\chi/f>\alpha-\chi/g\) by \eqref{poly:ab} with this tuple,
the minimum occurs at \(d=e=1\), where
\(\theta-J+1=36/13-35\sqrt{167}/334>0\).
\end{proof}

\subsection{Beyond the endpoints}

For \(AD>0\), the remaining nonendpoint corners have, up to
reflection, \((i,j)=(S+d,-D+e)\) with \(d\ge0,\ e\ge1\),
since \(i>-A,\ j>-D\). Homogeneity gives the positive integer
\begin{equation}\label{poly:integer}
 k_1=TD-N-k=\chi(d/g+e/f)>0,\qquad
 \theta=\ell_1+\alpha d+\beta e-k_1.
\end{equation}

We need a lower bound on \(\ell_1\). Write \(u_0=(\chi-1)/\chi^2\),
so \(\Delta=4-X-P+XPu_0\). Then
\begin{equation}\label{poly:dual}
 \ell_1>\frac{3\Delta\xi}{P-4}
 \ge\frac{3R(u_0X-1)}{1+X(1-4u_0)}.
\end{equation}
To see this, let \(E\) be the symmetric matrix of \(Q\) in
\((\xi,\eta,N)\), and \(\ell=(-a_0,-a_0/p,Xa_0-1)^t\) the
coefficient vector of \(\ell_1\). Direct multiplication gives
\[
 E=\begin{pmatrix}1/X&1/(2\chi)&-1/2\\
 1/(2\chi)&1/P&-1/2\\-1/2&-1/2&1\end{pmatrix},\qquad
 E^{-1}\ell=\begin{pmatrix}-(2-p)X/(1-pq)\\pX/(1-pq)\\-1\end{pmatrix}.
\]
Using \eqref{poly:ab} gives
\(\ell^t E^{-1}\ell=-\mu\), and the first cofactor gives
\((E^{-1})_{11}=-X(P-4)/\Delta\).
Thus \(\ell-(3\Delta/(P-4))e_1\) has dual square
\[
 -\mu+\frac{\Delta X}{P-4}
 \left(\frac{6(2-p)}{1-pq}-9\right)>0 .
\]
Indeed \(p<4/9\) by \(X\ge5,\ \nu_n>9/10\), so the parenthesis
exceeds \(1/3\), and \(X(n-4)>X^2 P/6>3(P-4)\).
On \(e_3\) the covector takes the value \(Xa_0-1>0\).
In coordinates \((2N-\xi-\eta,\xi,\eta)\) write it as \((a,b^t)\).
By \eqref{entry:binary}, positive dual square means
\(a^2>b^t\mathcal D^{-1}b\), writing \(\mathcal D\) also for its
matrix. Since \(a>0\) and \(2N-\xi-\eta>\sqrt{\mathcal D(\xi,\eta)}\),
Cauchy--Schwarz gives the strict bound. For the second use
\[
 \frac{\Delta}{P-4}=u_0X-1-\frac{X(1-4u_0)}{P-4},
 \qquad P\ge\frac{X-3}{u_0X-1},
\]
where \(u_0X-1=(X-C)/P>0\). The last expression in
\eqref{poly:dual} increases in \(R,X,u_0\) separately.

\begin{lemma}\label{poly:wings}
Every corner satisfying \eqref{poly:integer} with \(d\ge0,\ e\ge1\)
has \(\theta>J-1\).
\end{lemma}
\begin{proof}
Put \(D_J=\alpha+\beta-J\ge0\). If \(T\ge R\) then
\(D_J=(T-R)(1-a_0)\) by \eqref{poly:J}.
For \(d,e\ge1\) we need
\begin{equation}\label{poly:plus}
 \ell_1+D_J+\alpha(d-1)+\beta(e-1)>k_1-1 .
\end{equation}
For \(k_1=1\) this follows at once. Suppose \(d+e\ge3\).

For \(f,g\ge2\) and \(R,T\ge2\), use \(k_1\le d+e-1\)
and \(\alpha,\beta>1\). If \(R=1\), then \(g\ge5,\ f>c\ge2\), so
\(\chi/g+\chi/f-1<1/15\). By \eqref{poly:ab},
\(\alpha-\chi/g,\ \beta-\chi/f>1/5\), using \(f\ge5\) if \(T=1\).
Thus one increment of either coordinate from \((1,1)\) suffices.
The case \(T=1\) follows by exchanging the coefficients and increments.

For \(g=1,\ f\ge2\) we have \(R\ge5,\ T=b\chi>2\), hence
\(\alpha>3,\ \beta>2\) and
\(k_1-1\le2d+e-2\le3(d-1)+2(e-1)\). Interchange coefficients and
increments for \(f=1,\ g\ge2\). If \(f=g=1\), both coefficients
exceed 3 and \(k_1\le2(d+e)-1\). Only \(d+e=3,\ k_1=5\) needs
a further bound. Then \(\chi=5/3\), and \eqref{poly:dual} with
\(X=R\ge5,\ u_0=6/25\) gives \(\ell_1>5/2\).

Let \(d=e=1,\ k_1\ge2\). For \(f=g=1\) we have \(k_1=3,\ \chi=3/2\)
and \(3\mid R=X\), so \eqref{poly:dual} gives \(\ell_1>18/5\).
Otherwise one of \(f,g\) is 1 and the other is \(r\ge2\).
Thus \(k_1=2,\ \chi=2r/(r+1)\). For \(f=1\) the reduced numerator
of \(\chi\) divides \(R=c\chi\), so \(R\ge r\) and \(4\mid R\)
if \(r=2\). The bounds from \eqref{poly:dual} are
\[
\begin{array}{c|ccc|c}
 &R&X&u_0&\ell_1\\ \hline
 g=1,\ r\ge3&\ge5&\ge5&\ge2/9&>15/14\\
 g=1,\ r=2,\ X\ge7&\ge7&\ge7&3/16&>105/44\\
 f=1,\ r\ge3&\ge3&\ge9&\ge2/9&>9/2\\
 f=1,\ r=2&\ge4&\ge8&3/16&>2
\end{array}
\]
For \(g=1,\ r=2\), \(u_0 X>1\) forces \(X\ge6\).
At \(X=6\), \(C\le3\) implies \(P\ge24,\ T\ge12,\ n\ge81\).
Then \(\epsilon_n=1/(n\nu_n)<10/729\), so
\(D_J>6(2/9-10/729)>1\).

For \(d=0\) write \(\chi=a/d_0\) in lowest terms,
\(2\le d_0<a<2d_0\). Since \(a\mid fk_1,\ a\mid gT\), one has
\(a^2\mid gk_1P\). Using \(Pu_0-1=(P-C)/X\) gives
\[
 j_0=gk_1(Pu_0-1)\in\mathbb Z_{>0},\qquad
 R/k_1=(P-C)/j_0,\qquad T/k_1\le P/a .
\]
By \eqref{poly:ab},
\[
 \theta-\ell_1=\frac{\nu_n k_1}{h_0}(P/\chi-2)
 >k_1(P/\chi-2)\ge T-1.
\]
For \(k_1=1\) use \(f\ge a\), so \(P/\chi\ge Td_0\).
For \(k_1,f\ge2\) use \(P-4\ge T-1\) since \(T(f-1)\ge3\).
For \(f=1\), \(e\ge d_0\ge2\) and \(k_1\le2e-1\) give
\(Pe-2k_1\ge2P-6\ge T-1\).
For \(P\le7\), \eqref{poly:dual} gives \(\ell_1>R\), as desired.

Suppose \(P\ge8\). From \eqref{poly:dual},
\[
 \frac{(R-\ell_1)j_0}{k_1}
 <\left(1-\frac{3\Delta}{P-4}\right)(P-4+\Delta)
 \le P-6-\frac3{P-4}.
\]
The middle expression decreases for \(\Delta\ge1\).
Since \(T/k_1\le P/a\), it suffices to show
\begin{equation}\label{poly:div}
 j_0\left(\frac{P(d_0-1)}{a}-2\right)\ge P-6-\frac3{P-4},
\end{equation}
which implies \(\theta>R+T\). This holds for \(j_0\ge3\)
since \((d_0-1)/a\ge1/3\). Set
\(E_0=Pd_0(a-d_0)-a^2>0\). Then \(E_0\mid j_0a^2\).

If \(j_0=2\), only \(a=2d_0-1\) needs checking.
Then \(Pu_0\le3\) and \(u_0\ge2/9\) give \(P\le13\).
The desired inequality reduces to
\(P/a\le2+3/(P-4)\), which can fail only for \(a=3,5\).
For \(a=5\) a failure needs \(P=12,13\), but the resulting
values 47 and 53 of \(6P-25\) do not divide 50.
For \(a=3\), \(2P-9\mid18\) leaves \(P=9\).

If \(j_0=1\), put \(r=a-d_0\). Then \(E_0\mid a^2\) and
\(\gcd(E_0,d_0r)=1\), so \(E_0\mid P\), whence
\(P\le a^2/(d_0r-1)\). We need \(P(r+1)/a\le4+3/(P-4)\).
For \(r\ge2\) the left side is at most
\((2r+1)(r+1)/(r^2+r-1)\le3\), since
\((d_0+r)/(d_0r-1)\) decreases for \(d_0\ge r+1\).
For \(r=1,\ a\ge4\) it is at most \(2a/(a-2)\le4\).
Again \(a=3,\ 2P-9\mid9\) leaves only \(P=9\).

In both exceptions \(a=3,\ d_0=2,\ P=9,\ j_0=gk_1\),
\(X=9-C\ge6\) and \(n=4X\).
Since \(\nu_n>9/10,\ \epsilon_n=1/(4X\nu_n)\),
\[
 R+T-J>R(\chi/X+\chi/P-2\epsilon_n)
 >\frac{17/18+X/6}{g}\ge \frac{35}{18g}.
\]
Thus in comparing \(\theta\) to \(J\) we may subtract
\(35j_0/(18gk_1)=35/18\) from the right side of
\eqref{poly:div}, exceeding the largest deficit \(7/5\).
\end{proof}

This proves Proposition~\ref{poly:main} for \(AD>0\).
When \(A=D=0\), the exchange for \(O_0\) gives exactly the two endpoints.

\subsection{Variables on one transverse line}

By reflection it remains to treat \(A=0,\ D>0\).
Only \(x,V\) occur in the mutation word. Here and in
Sections~\ref{sec:horizontal}--\ref{sec:flip} put
\begin{equation}\label{poly:scalars}
\begin{gathered}
 s=1/\chi,\quad r_0=1-s,\quad I=1/P,\quad J_x=1/X,\quad
 \lambda=\nu_X,\quad \varepsilon=1-\lambda,\\
 \nu=\nu_P,\quad e=1-\nu,\quad \delta=1-2e,\quad r=\nu-s,\\
 j=s\nu_n=z/(fR),\quad l=J_x/j=Tu/R,\quad q=I/j=R/(Tz).
\end{gathered}
\end{equation}
The bound \(C\le3\) gives
\[
 sr_0\ge I+J_x-3IJ_x>\max(I,J_x),\quad
 \tfrac12<s<\min(\nu,\lambda),\quad D_0:=r(s-e)\ge J_x(1-3I).
\]
Since \(1<gT/b<2\), we have \(b\ge2\).
For \(b\ge3\), \(u=1/(b\nu_n)<1/2\) and \(fR\le2c-1\) give
\(z=c-u>fR/2\), so \(j>1/2\). For \(b=2\) use \(gT=3,\ s=2/3\).
Thus \(l,q<2/5\). Since \(j(s-j)=IJ_x\), we have
\(s-j=Il\) and \(l(s-Il)=J_x\).
The function \(y(s-Iy)\) increases on \([0,1/2]\), and its value at
\(r_0\) exceeds \(J_x\) by at least \(I(1-3J_x-r_0^2)>0\).
Thus \(l<r_0\), and by symmetry \(q<r_0\).

For \(0\le D\le feN\) put \(S=gN-bD,\ H=fN-D\). Then
\begin{equation}\label{poly:onegap}
 (R-Tu)S>N,\qquad zS>H .
\end{equation}
Indeed \(\nu j-(s-e)=e(r_0-\nu^2l)>0\), whence
\((1-3I)l\le r(s-e)/j<\nu r\). Thus
\begin{align}
 (1-l)(1-3I)-\nu(s-e)&=e^2+\nu r-(1-3I)l>0,\label{poly:strict}\\
 (1-3I)j-\nu^2(s-e)&=e(I+\delta r)-(1-3I)Il
 >eI-e^3r>0.\notag
\end{align}
At \(D=feN\), \(S=gNr/\nu,\ H=f\nu N\), so both claims follow
from \(Xr\ge(1-3I)/(s-e)\). As \(D\) decreases both differences
increase since \(bz>1\).

By the denominator recurrence in Lemma~\ref{entry:den}, the pairs
\(v_i=(N_i,D_i)\) on the alternating path satisfy
\begin{equation}\label{poly:alternate}
 v_0=(0,-1),\quad v_1=(1,0),\quad
 v_{i+1}=m_i v_i-v_{i-1},\qquad
 m_i=\begin{cases}T&i\text{ odd},\\ f&i\text{ even}.\end{cases}
\end{equation}
Consecutive determinants are one. The ratios \(D_i/N_i\) increase
to \(1/(T\nu)=fe\) by the same two-step recurrence as in
Lemma~\ref{line:fan}. Indeed the odd pairs start at
\((1,0),(P-1,f)\), have trace \(P-2\) and dominant root \(\nu/e\),
giving limiting ratio \(f/(P-1-e/\nu)\). The even ratios interlace.
Also \(N_{i+1}/N_i>m_i\nu\) for \(i\ge1\) by induction, using
\(m_im_{i-1}=P,\ 1-1/(P\nu)=\nu\).

Only \(V,x\) mutate, so by Proposition~\ref{entry:columns}
the exponent differences lie in \(\mathbb Z E_V+\mathbb Z E_x\).
Independence of the columns sets \(p=0\) in \eqref{entry:eq5}.
Taking \(k_0=N-s'\), \(L_0=q'\) for the other two indices \(s',q'\)
there, write a projected exponent as
\begin{equation}\label{poly:oneexp}
 (h_1,h_2,-p_0)=(g(N-k_0)-bL_0,fk_0-D,TL_0-N),\qquad
 k_0,L_0\in\mathbb N,\quad k_0/N+L_0/D\le1.
\end{equation}
The last inequality is \eqref{entry:eq7} after substitution.
It gives \(h_1\ge S(1-k_0/N)\ge0\). The case \(h_1=0\) requires
\(k_0=N,L_0=0\), the right endpoint. The row \(k_0=0\)
comes from the left endpoint. We need only consider a block with
\(h_1,k_0\ge1\) at its corner. Its margin is
\(m=\alpha h_1+\beta h_2-p_0\).

\subsection{Nonpositive second exponent}

Suppose \(h_2\le0\). Then \(k_0\le D/f<eN\) and
\(y=D-L_0\) satisfies \(y/k_0\ge D/N\).
In fact \(y>fe k_0\). Otherwise, as \(fe\) is irrational,
\((k_0,y)\) lies between consecutive rays of \eqref{poly:alternate}
at or beyond \((N,D)\). Their determinant one makes it a nonzero
nonnegative integral combination of the two generators.
Each has first coordinate greater than \(N/2\), since one step
multiplies by more than \(m_i\nu>1/2\), and two steps by more than
\(P\nu^2>1\). This contradicts \(k_0<eN\).

Put \(G_0=g\alpha,\ A_0=1/G_0,\ V_0=\nu^2-es-\delta A_0\) and
\(E_0'=b\alpha-T\ge0\) by \eqref{cost:gains}. Then
\begin{align}
 m&=(G_0-1)N-(b\alpha-w)D+(f\beta-G_0)k_0+E_0'y\notag\\
  &>PG_0\nu r k_0+E_0'(y-fe k_0),\label{poly:normbase}\\
 PG_0\nu r+f\delta E_0'&=PG_0 V_0 .\notag
\end{align}
Indeed \(b\alpha-w=E_0'+\beta>0\). Replacing \(D\) by \(feN\)
decreases the first two terms to
\(\alpha S+wD-N>0\) at this limit by \eqref{poly:onegap}
and \(\alpha\ge R-Tu\). This is linear in \(N\), so we may
then decrease \(N\) to \(k_0/e\). The resulting coefficient of
\(k_0\), including \(feE_0'\), is
\[
 (G_0-1)/e-f(b\alpha-w)+f\beta-G_0+fe E_0'
 =PG_0\nu(\nu-s)
\]
by \(b=gTs,\ e\nu=1/P,\ w+\beta=T\).
Also \(E_0'=T(sG_0-1)\), giving the last equality.

For positive integers \(t_0,y\) consider
\[
 \Phi(t_0,y)=Pt_0y-ft_0^2-Ty^2
            =T(y-fe t_0)(f\nu t_0-y).
\]
Whenever \(\Phi>0\),
\begin{equation}\label{poly:kappa}
 \Phi\ge\kappa=
 \begin{cases}
 P-f-T& f,T\ge2,\\
 P-4&\min(f,T)=1
 \end{cases}
 \qquad\text{and}\qquad \kappa\ge(P-4)/2 .
\end{equation}
If \(2t_0>Ty\) or \(2y>ft_0\), reflect \(t_0\mapsto Ty-t_0\)
or \(y\mapsto ft_0-y\), respectively. The norm is unchanged,
the new coordinate is positive by \(\Phi>0\), and the sum strictly
decreases. In the final cone \(2t_0\le Ty,\ 2y\le ft_0\) the two
partial derivatives are nonnegative. Its least positive integral
point in coordinate order is \((1,1)\) for \(f,T\ge2\), \((2,1)\)
for \(f=1\), and \((1,2)\) for \(T=1\). Along the segment from
that point the norm increases weakly. This gives the stated bound,
using \((f-2)(T-2)\ge0\) when \(f,T\ge2\).

If \(y>f\nu k_0\), then \(m>PG_0 V_0\) by \eqref{poly:normbase}.
Otherwise \(fe k_0<y<f\nu k_0\) by irrationality. Set
\(a_1=y-fe k_0,\ a_2=f\nu k_0-y\). Using
\(k_0=(a_1+a_2)/(f\delta)\), we obtain
\begin{align*}
 m &>\frac{PG_0}{f\delta}(V_0a_1+\nu r a_2)\\
   &\ge2PG_0\sqrt{\frac{\kappa\nu r V_0}{f(P-4)}},
\end{align*}
by \(Ta_1a_2\ge\kappa\), \(P\delta^2=P-4\) and \(V_0>0\)
from \eqref{poly:normbase}.
Now
\[
 \frac{\alpha+\beta-1}{PG_0}=I/g+(b_0/f-I)A_0,\qquad
 \sqrt f\,I/g\le\sqrt{D_0/\kappa},
\]
the second inequality following from
\(\Phi(b,g)=g^2PTD_0\ge\kappa\).
Thus \(m>\alpha+\beta-1\) in both cases follows from
\begin{equation}\label{poly:twotests}
 \begin{aligned}
 V_0&>I+(b_0-I)A_0,\\
 2\sqrt{\nu V_0}
 &>h_*\sqrt{I(s-e)}/\delta+(b_0-h_*I)A_0/\sqrt r ,
 \end{aligned}
\end{equation}
where \(h_*=1\) for \(P=5\) and \(h_*=2\) for \(P\ge6\).
Indeed the first test covers \(y>f\nu k_0\). For the second, divide by
\(PG_0\) and multiply by \(\sqrt{f(P-4)/(\kappa r)}\).
The \(I/g\) term contributes at most
\(\sqrt{(P-4)(s-e)}/\kappa\le h_*\sqrt{I(s-e)}/\delta\),
since \(\kappa\ge(P-4)/h_*\) by \eqref{poly:kappa}.
The coefficient of \(A_0/\sqrt r\) becomes
\((b_0-fI)\sqrt{(P-4)/(f\kappa)}\).
Its upper bound \(b_0-h_*I\) is positive since \(b_0>1-2I\).
For \(f\ge h_*\) this follows from \(f\kappa\ge P-4\)
by \eqref{poly:kappa}, discarding the term if \(b_0-fI\le0\).
For \(f=1,\ P\ge6\), the same calculation gives the test with 1
in place of 2. The test with 2 implies it because
\[
 D_0\ge(1-3I)J_x>I\delta^2 A_0^2
\]
by \(A_0=J_x/a_0,\ a_0>3/5,\ I,J_x\le1/5\).

\subsection{Polynomial verification of the two inequalities}

Set \(t_0=s-e,\ r=\delta-t_0,\ D_0=rt_0\).
We have \(0<e<7/25,\ \delta/2<t_0<\delta\), and
\[
 J_x\le D_0/(1-3I)\le1/4 ,
\]
using \(D_0=s(1-s)-I\le1/4-I\). By \eqref{poly:ab},
\[
 A_0<\frac{J_x}{1-J_x/s}\le\frac{\mathcal V}{\mathcal L},
 \qquad b_0<\nu,\qquad
 V_0=\delta(1-A_0)-et_0>\frac{\mathcal W}{\mathcal L}
\]
where
\[
 \mathcal V=sD_0,\qquad \mathcal L=(1-3I)s-D_0>0,\qquad
 \mathcal W=\delta(\mathcal L-\mathcal V)-et_0\mathcal L .
\]
Use \(t_0=\delta(1+y_0)/2,\ 0<y_0<1\). Define
\[
 \begin{aligned}
 A_1&=h_*^2 I(1+y_0)\mathcal L^2/2,\qquad
 B_1=(\nu-h_* I)^2s^2t_0^2r\delta,\\
 H_1&=\mathcal W-I\mathcal L-(\nu-I)\mathcal V,\\
 H_2&=4\nu\mathcal W\mathcal L\delta-A_1-B_1,\qquad
 H_3=H_2^2-4A_1B_1 .
 \end{aligned}
\]
Positivity of \(H_1\) gives the first test using the bounds on
\(A_0,b_0,V_0\). Multiplying the second by \(\mathcal L\sqrt\delta\)
and squaring reduces it to \(H_2>2\sqrt{A_1B_1}\), hence to
\(H_2,H_3>0\).

Use the three boxes \(0<e<E,\ y_1\le y_0\le y_2\) with
\[
 (h_*,E,y_1,y_2)=(1,7/25,0,1),\quad
 (2,26/123,0,11/20),\quad (2,26/123,11/20,1).
\]
For \(P\ge6\), \(26(123-26)/123^2>1/6\) gives the stated bound
on \(e\). The interval substitutions in Appendix~\ref{sec:cert}
(\hyperref[cert:norm]{\texttt{norm}}) give bidegrees \((5,3),(10,5),(20,10)\)
for \(H_1,H_2,H_3\) and positive coefficient counts
\[
 (23,66,231),\qquad(23,66,231),\qquad(24,66,231)
\]
in the three boxes. Only the constant term of \(H_1\) in the first
two boxes vanishes. In particular the lower and upper faces in
the second variable give positive values at the common endpoint
\(y_0=11/20\) since \(e>0\). This proves \eqref{poly:twotests}.

\subsection{Positive second exponent}

Suppose \(h_2\ge1\) in \eqref{poly:oneexp}. By
\(a'=D/(fN)<e<1/2\) and \(k_0>D/f\) we get \(p_0\ge1\), since
\[
 TL_0/N\le (TD/N)(1-k_0/N)<P a'(1-a')<Pe(1-e)=1 .
\]
Using \(D<feN\) gives
\[
 h_1/g+h_2/f=N-D/f-sTL_0>\nu p_0+(\nu-s)TL_0.
\]
Suppose \(m<\alpha+\beta-1\). Then
\(p_0>1+\alpha(h_1-1)+\beta(h_2-1)\).
Since \(1/\nu<7/5\) and \(g\alpha>X-2,\ f\beta>P-2\), we get
\begin{equation}\label{poly:small}
 (X-3.4)(h_1-1)/g+(P-3.4)(h_2-1)/f
 <1.4/g+1.4/f-1.
\end{equation}
If both exponents are at least two, the left side is at least
\(1.6/g+1.6/f\), a contradiction.
If \(h_1\ge2,\ h_2=1\), then
\(X<4.8+(1.4/f-1)g\), forcing \(f=1\).
Now \(R=c\chi\ge3\) gives \(3g\le X<4.8+.4g\), so
\(g=1,\ X=5,\ P\ge9\). Thus \(1/\nu<1.15\), and replacing
\(1.4,3.4\) by \(1.15,3.15\) in \eqref{poly:small} contradicts
\(X=5\). For \(h_1=1,\ h_2\ge2\) the same initial bound gives
\(g=f=1,\ P=5\) using \(T=b\chi\ge3\), and then \(h_2=2\).
This gives \(4<1+\beta<p_0<3/\nu<4.2\), impossible for an integer.

Finally \(h_1=h_2=1\) gives \(1<p_0<2.8\), so \(p_0=2\).
Reducing \eqref{poly:alternate} modulo \(T\) gives
\(T\mid N_{2h}\) and \(N_{2h+1}\equiv(-1)^h\pmod T\).
Modulo \(f\) it gives \(f\mid D_{2h+1}\).
For even \(i\), \(T\mid p_0\) gives \(T\le2,\ f\ge3\),
contradicting \(2\nu<1/g+1/f\le4/3\).
For odd \(i\), \(fk_0-D=1\) gives \(f=1,\ T=P\ge5\),
contradicting \(p_0\equiv\pm1\pmod T\).
Hence \(m\ge\alpha+\beta-1\ge J-1\).
Together with the mirrored case this proves
Proposition~\ref{poly:main}.

\section{Products on a transverse line}\label{sec:horizontal}

Use \eqref{poly:scalars} and write
\[
 O=O_0,\quad O_\pm=O_{\pm1},\quad k=j-I,\quad
 \theta=f-ug=f(1-q),\quad b_0=\beta/T=(1-q)/(1-lq).
\]
The exchanges at \(C_0\) and \(C_{-1}\) give
\[
 UU'\doteq V^c+x^R,\quad VV'\doteq U^b+x^T,\quad
 xO\doteq U^g+V^f,\quad xO_-\doteq(U')^g+V^{cg-f}.
\]
\begin{lemma}\label{horizontal:parameters}
One has
\begin{align}
 &0<l,q<2/5,\quad lq<1/9,\quad r_0>\max(l,q),\quad
 j\le j_m:=\frac{(1-l)(1-q)}{1-lq+l^2q^2},\label{horizontal:max}\\
 &1-2I<b_0<\nu,\qquad gu\beta=b_0/j>1,\label{horizontal:beta}\\
 &\lambda(1-q)>j,\qquad 1-q>(1+l-lq)j,\label{horizontal:theta}\\
 &g(Tu-R\varepsilon)=1/j-1/\lambda>q/j>(T-\beta)/\beta .
 \label{horizontal:gradient}
\end{align}
\end{lemma}
\begin{proof}
By \eqref{poly:scalars} and the bounds following it,
\(l,q<\min(2/5,r_0)\) and \(s=j(1+lq)\), so \(lq=1/\nu_n-1<1/9\).
Substituting \(I=qj,J_x=lj\) into \(sr_0\ge I+J_x-3IJ_x\)
gives \(j\le j_m\). By \eqref{poly:ab},
\(1-2I<b_0<\nu\) and \(b_0>1-q>s>j\).
Since \(j/(1-q)>1/2\), the first inequality of
\eqref{horizontal:theta} is equivalent to
\(j(1-q-j)>J_x(1-q)^2\), or \(j<(1-q)(1-l+lq)\).
At \(j=j_m\) the differences
\((1-q)(1-l+lq)-j,\ 1-q-(1+l-lq)j\), multiplied by
\((1-lq+l^2q^2)/(1-q)\), are respectively
\(l^2q(1-lq+lq^2),\ l^2(1-q+q^2)>0\).
This proves \eqref{horizontal:theta}. It gives \(1/j-1/\lambda>q/j\),
and \(j<1-q\) gives \(q/j>q(1-l)/(1-q)=(T-\beta)/\beta\).
\end{proof}

\subsection{Transverse products}
Freeze \(V\) and alternate mutations at \(x,U\), starting at \(x\).
Write \(Q_0=U,Q_1=O,Q_2,\ldots\) for the successive variables on
this horizontal line. A primitive lower real CM has label
\((a_*,d_*,Ra_*)\) with \(a_*\ge0,\ d_*\le ua_*\).

\begin{proposition}\label{horizontal:product}
Let \(Q\) be any product of \(Q_i\) with \(i\ge1\), and \(D_*\) a
primitive lower real CM. For \(m_-,t\in\mathbb N\), every virtual member
occurring in
\begin{equation}\label{horizontal:word}
 Q O_-^{m_-}D_*x^t
\end{equation}
is ordinary, in any order and up to original frozen translation.
The mirror assertion holds as well.
\end{proposition}
\begin{proof}
By Lemma~\ref{cost:support} we may choose the order. The factor
\(x^t\) translates local members up to units and preserves
ordinariness, so take \(t=0\).

The denominators \((M_i,A_i)\) of \(Q_i\) in the order \(x,U\)
follow \eqref{poly:alternate} with \((T,f)\) replaced by \((R,g)\).
Consecutive determinants are one and \(A_i/M_i\) increases from zero
to \(1/(R\lambda)\) for \(i\ge1\). In particular
\(fM_i-cA_i>0\), since \(c/(fR)=s<\lambda\).

Write \((h,H,-p_0)\) for the mutable exponents in \(C_0\).
For \(Q_i\), setting \((M,A)=(M_i,A_i)\) in \eqref{entry:eq9}
gives the triangle
\[
 (gM-A,0,-M),\quad (-A,fM,-M),\quad (-A,fM-cA,RA-M).
\]
Its only point with \(H=0\) is the first vertex. By
Proposition~\ref{entry:faces} the corresponding block is
\(U^{gM-A}x^{-M}\) up to frozen translation and a unit. Throughout the triangle
\begin{equation}\label{horizontal:plane}
 H\ge0,\qquad h/g+H/f>\lambda p_0 .
\end{equation}
Indeed \(M-A/g>\lambda M\) at the first two vertices, and the third
subtracts \(sRA\) on the left and \(\lambda RA\) on the right.
For \(O_-\) apply these bounds only at the corners of its two
blocks, namely \((-g,0,X-1),(0,cg-f,-1)\). The same bounds hold since
\(\lambda(X-1)>1\) and \((cg-f)/f=Xs-1>3/2\).

Without outside factors use Proposition~\ref{cost:line}.
Otherwise Proposition~\ref{cost:corrections} puts every virtual
nonzero correction in \(\Gamma\). Let \((F,H,-M')\) sum the
chosen outside corner exponents. A virtual sum label
\((a_*-F,d_*-H,Ra_*-M')\) requires \(uF>H\), since \(d_*\le ua_*\).
If \(H\ge1\), the pair \((a_*-F,\lceil uF-H\rceil)\) satisfies
the two fan inequalities in \eqref{cost:witness}. Summing
\eqref{horizontal:plane} gives \(\lambda M'<F/g+H/f\), so the excess
\(RF-M'-T\lceil uF-H\rceil\) over the witness cost is greater than
\[
 (R\lambda-Tu)F+(T-1/(f\lambda))H-T
 > T\big[(\lambda/l-I/\lambda)H-1\big]>0 .
\]
Here \(R-1/(g\lambda)=R\lambda\), and the coefficient of \(F\)
is positive, so we can use \(F>H/u\). The last sign follows from
\(\lambda/l-I/\lambda>(18/25)/(2/5)-(1/5)/(18/25)>1\).

Now let \(H=0\). Put \(M=\sum M_i,\ A=\sum A_i\) over the factors
of \(Q\), counted with multiplicity. For \(m_-=0\) we have
\(F=gM-A,\ M'=M\), and virtuality gives \(za_*-d_*>zF\).
Transport the minimum weights \(\sigma=(z,1,0),\ \tau=(u,1,0)\)
from \((U',V,O_-)\) to \(C_0\). They become
\[
 (u,1,C_g),\qquad ((X-1)u,1,ug),\qquad C_g=cg-f .
\]
Indeed \(ug<f<zg\) gives the two \(x\)-weights via \(xO_-\),
and \(UU'\) gives the \(U\)-weights since
\(RC_g/c=X-\chi>1\) and \(Xu/c=(X/n)/\nu_n<1\)
by \(X/n=1/(Ps^2)<4/5,\ \nu_n>9/10\).
On the triangle of \(Q_i\), the \(\sigma\)-minimum is at the first
vertex, as the second adds \(fM_i-ugM_i>0\) and the third adds a
further \((RC_g-c)A_i\). Its value is
\[
 (f-zg)M_i-uA_i>-z(gM_i-A_i)
\]
by \(fM_i-cA_i>0\). The \(\tau\)-value at the first vertex is
positive since \((X-1)\lambda>1\). At the other two vertices the
smaller value is \(\theta M_i-zA_i>0\) by \eqref{horizontal:theta}.

At \(C_{-1}=(U',V,x)\), reverse the orientation as in
Section~\ref{sec:notation}. Then \(R'=R,\ T'=bR-T,\ f'=C_g\), and
\(\beta'=(zT'-R')/(z-u)=\rho w\). Hence
\(f'\beta'>3\rho/2>1+\rho\) since \(C_g/f>3/2,\ fw=B_*T/\beta>1\)
and \(\rho>9\). Each lower variable other than \(V\) is now a
\(W_j\) with label pair \((bd-a,d)\) for old pair \((a,d)\).
The pairs \((1,0),(b,1)\) become \((-1,0),(0,1)\), respectively,
and the formula propagates by the alternating
recurrence of Lemma~\ref{line:fan}. Thus \eqref{stars:W} gives
\(\sigma=\rho[d-u(bd-a)]=za-d\), also true on \(V\).
By additivity and Lemma~\ref{stars:real},
\(\sigma(D_*)=za_*-d_*,\ \tau(D_*)\ge0\).

Both weights are therefore positive on \(QD_*\).
Lemma~\ref{stars:remove} at \(C_{-1}\) removes its negative
\(x\)-rows using products covered by Theorem~\ref{stars:theorem}.
All virtual terms have positive order by \eqref{cost:block}
and \eqref{cost:gains}. Any virtual output still to be treated
comes only from the unique \(H=0\) corners with zero correction,
so its coefficient is a unit. Lemma~\ref{stars:remove} now gives
ordinariness.

For \(m_->0\), summing the \(H=0\) corners gives
\(F=gM-A-gm_->0,\ M'=M-(X-1)m_-\), with \(F>g\lambda M'\)
by \eqref{horizontal:plane}. For \(M'\le0\) take the sum label
of \(U^Fx^{-M'}D_*\) in \(\Gamma\). For \(M'>0\) put \(A'=gM'-F\).
If \(A'\le0\), use \(O^{M'}U^{-A'}D_*\), taking the \(U^g/x\)
term in each \(O\). Expand the line factors in \(\Gamma\) and
apply Theorem~\ref{stars:theorem}.
Otherwise \(0<A'/M'<g(1-\lambda)=1/(R\lambda)\). Consecutive pairs
\((M_i,A_i)\) bracket this slope and have determinant one, so their
nonnegative integral span contains \((M',A')\). The corresponding
horizontal CM times \(D_*\) has the required sum label at its pure
\(U\)-end. This is the case \(m_-=0\) just proved. In each realization
one can translate by the difference of the original frozen exponents.
\end{proof}

\section{Changing the extreme block of one central variable}\label{sec:flip}

Keep the parameters of Section~\ref{sec:horizontal}.
Let \(Y\) be a central variable of denominator \((A,D,N)\). Put
\[
 S=gN-bD-A>A,\qquad K=RS-N,\qquad \xi=RA/N,\qquad \zeta=TD/N.
\]
The inequality is \eqref{entry:eq3}. The left block has label
\((-S,D,TD-N)\) by Proposition~\ref{entry:faces}.

\begin{proposition}\label{flip:change}
Suppose \(H\) is an ordinary local member of label \((a,d,Ra+t_0)\),
where
\begin{equation}\label{flip:input}
 t_0\ge0,\qquad Ra+t_0-Td>N,\qquad G:=ua-d\ge-t_0/\beta .
\end{equation}
Let \(E\) be the virtual member at the complete sum label of the left
block and \(H\), with mutable label
\[
 (a-S,d+D,Ra+t_0+TD-N).
\]
Then \(E\) is ordinary or \(YH\) has nonnegative \(x\)-order
after subtracting an \(R_0\)-linear combination of ordinary elements
whose virtual terms are ordinary of positive \(x\)-order. In particular,
if \(E\) has unit coefficient and every other virtual member of \(YH\)
is ordinary, then \(E\) is ordinary. Reflection gives the right block assertion.
\end{proposition}

We realize labels up to original frozen translation.
For \(i,d'>0\) integral, a virtual member labelled
\((i,d',k')\) is ordinary if
\begin{equation}\label{flip:discount}
 k'\ge R\lambda i+Td'\quad\text{or}\quad k'\ge Ri+T\nu d'.
\end{equation}
By symmetry take the first inequality. Set \(p=\lfloor R\varepsilon i\rfloor\).
Then \(i>g\lambda p\) by \(gR\lambda\varepsilon=1\) and irrationality.
For \(p>0\) realize \((i,0,Ri-p)\) by the mirror of
Corollary~\ref{trans:discount}, with entries at \(C_{-1}\).
For \(p=0\) take \((U')^i\). Multiply by \((V')^{d'}x^{k'-Ri+p-Td'}\),
whose \(x\)-exponent is nonnegative by integrality. The sum label
occurs by positivity. Use Proposition~\ref{remote:restore} for \(p>0\)
and Proposition~\ref{cost:line} otherwise.

\subsection{The denominator cone}
In the coordinates \((\xi,\zeta)\), \eqref{entry:eq2} reads
\begin{equation}\label{flip:cone}
 H_0:=1-\xi-\zeta+J_x\xi^2+I\zeta^2+s\xi\zeta>0,\qquad
 \xi+\zeta<2 .
\end{equation}
The tangent bound \eqref{remote:tangent} and its mirror give
\begin{equation}\label{flip:axes}
 1>\lambda\xi+\frac{r_0-\varepsilon}{1-2\varepsilon}\zeta,\qquad
 1>\nu\zeta+\frac r\delta \xi .
\end{equation}

\begin{lemma}\label{flip:polar}
Set
\[
 \kappa=\frac{RA-TD}{S+A},\qquad Q=R\lambda,\qquad
 \Omega_0=r_0 N-A/g-D/f,\qquad N_*=N-(R-\kappa)A .
\]
Then
\begin{align}
 K/N&>Xr/\nu-1+\bigl(Xsr/(\nu\delta)-1\bigr)\xi,\qquad
 (R-Tu)S>N, \label{flip:K}\\
 \Omega_0&>0,\qquad
 (S+A)N_*=gN^2H_0+gTD\Omega_0>0,\label{flip:polar2}\\
 \lambda(R\varepsilon-\kappa)(S+A)&=N-QA+(r_0-\varepsilon)TD>0 .
 \label{flip:kappa}
\end{align}
\end{lemma}
\begin{proof}
Insert the second bound of \eqref{flip:axes} into
\(K/N=X(1-s\zeta)-1-\xi\).
From \(sr_0-I=r(s-e)\) we have
\(Xr\ge(1-3I)/(s-e)\). The coefficient of \(\xi\) is positive
since \(1-3I-\nu\delta=e^2\).
Thus \((1-l)RS/N>(1-l)Xr/\nu>1\) by \eqref{poly:strict}.

Let \(B\) represent \(H_0\) on \((\xi,\zeta,1)\). It has signature
\((1,2)\) by \eqref{entry:binary} and \(B(1,1,s)^t=(J_x,I,-r_0)^t\).
For \(C\ge0\), the vector \((1,1,s)\) has square \(C/(PX)\ge0\)
and pairs negatively with \((0,0,1)\). Cauchy--Schwarz in diagonal
coordinates gives negative pairing throughout \eqref{flip:cone},
i.e. \(\Omega_0>0\). For \(C<0\),
\(1/4\ge sr_0>I+J_x=\lambda\varepsilon+\nu e>(\varepsilon+e)/2\).
Since \((\varepsilon+e)(1-\varepsilon-e)=I+J_x-2\varepsilon e\),
we get \(r_0>\varepsilon+e>J_x\xi+I\zeta\) by \eqref{flip:axes}.
Expanding gives \eqref{flip:polar2} and \eqref{flip:kappa}, with
the last sign by \eqref{flip:axes}.
\end{proof}

\subsection{Elimination in two charts}
Assume \(E\notin\Gamma\). Virtuality gives \(i_0:=a-S>0\), and
\(Td>K+t_0>0\) by \eqref{flip:K}, since otherwise
\((i_0,d+D)\) would satisfy \eqref{cost:witness}.
The real fan and the virtual triangle give
\(\nu_x(H)=\min(t_0,Ra+t_0-Td)\).
Its margin \(t_0+\beta G\) is nonnegative, so all virtual outputs
of \(YH\) have positive order by \eqref{cost:block} and \eqref{cost:gains}.
If \(t_0\ge N\) then \(\nu_x(YH)\ge0\). Take \(0\le t_0<N\).
Now \(Td<Ra\), so \(H\) is lower real or virtual of order \(t_0\).
For \(Y=O\) this gives \(t_0=0,\ d\le ua\), and
Theorem~\ref{stars:theorem} applies. Otherwise
\(\max(RA,TD)\ge N\) by the observation after Proposition~\ref{entry:faces}.

Write a complete monomial in \((U',V,x)\) with mutable exponents
\((h,L,-p_1)\), and put
\begin{equation}\label{flip:rows}
\begin{gathered}
 h_0=a+A,\quad j_0=N-t_0,\quad t=h_0-h,\quad d_1=j_0-p_1,\quad
 s_1=ch+L-fp_1,\quad Z_1=zh-s_1,\\
 B=A-t,\quad D_t=D+ft/g-fr_0d_1,\quad G_*=G+ft_0\ge\theta t_0,\quad
 Z_{10}=zA+D-G_* .
\end{gathered}
\end{equation}
The last bound uses \(gu\beta>1\).
For each monomial of \(YH\) one has
\begin{equation}\label{flip:control}
 t,d_1\ge0,\qquad
 Z_1=Z_{10}-(z-f/g)t-fr_0d_1 .
\end{equation}
In fact \(Z_1=zB+D_t-G_*\). The maximum \(U'\)-power is
\(A+a\) by Lemma~\ref{line:row}, while \(\nu_x(YH)=-N+t_0\)
on the whole line. Multiply the grading by \(c/R\). It changes
from \((f/g,1,fs)\) to \((c-f/g,1,fs)\).
Equating the degree of a term with that of the sum of the two
old corners gives
\[
 (z-f/g)h-Z_1+fr_0p_1=(z-f/g)h_0-Z_{10}+fr_0j_0 ,
\]
which yields \eqref{flip:control}.

The initial product \(YH\) also satisfies
\begin{equation}\label{flip:omega}
 \Omega:=(R-\kappa)t-d_1\ge0 .
\end{equation}
Indeed take the old minimum weight
\(\omega=(-\kappa,0,-1)\), equal to \((\kappa-R,0,-1)\)
in the new chart. On \(Y\) the two outer vertices
\((-A,fN-cA-D,RA-N)\), \((S,-D,TD-N)\) tie for the
minimum. Indeed the other vertices add \(RA\) and
\((T-b\kappa)D\), respectively. Here \(\kappa<R\varepsilon<T/b\)
by \eqref{flip:kappa} and \(b=gTs\) with \(s<\lambda\).
The column increments on \(H\) are \(T-b\kappa,R>0\).
Thus \(\omega(YH)=j_0-(R-\kappa)h_0\), and a term has weight
\(p_1-(R-\kappa)h=j_0-(R-\kappa)h_0+\Omega\).

The weight \(\omega_b=(1,b,g)\) becomes \((1,b,0)\) in \((U,V,O)\).
On \(Y\) its minimum \(-A-bD\) occurs at \((gN-A,-D,-N)\).
The vertices \(P_4,P_1,P_2\) in \eqref{entry:eq9} add
\((gT-b)D,\ (bf-g)N,\ (bf-g)N-(n-X)A\), respectively.
All increments are nonnegative since \(RA<N/\lambda\) and
\(R\lambda(bf-g)=\lambda(n\chi-X)>n-X\) by \(s<\lambda\).
On \(H\) the increments \(b-gT<0,\ n-X>0\) select the far end of
the complete horizontal axis. Thus
\[
 \omega_b(YH)=gB_0-i_0,\qquad B_0=Ra+t_0-Td-N .
\]
To prove positivity use \eqref{flip:input}, which gives
\begin{equation}\label{flip:b0}
 B_0\ge (R-Tu)i_0+(R-Tu)S-N-(T/\beta-1)t_0 .
\end{equation}
For \(D>0\), failure of the witness \((0,\lceil zi_0\rceil)\) gives
\((Tz-R)i_0>K+t_0+TD-T\).
If \(gB_0\le i_0\), then by \eqref{flip:K} and \eqref{flip:b0}
\[
 [g(R-Tu)-1]i_0<g(T/\beta-1)t_0 .
\]
Multiply by \(Tz-R\) and use
\((Tz-R)(T/\beta-1)=R-Tu\) to obtain
\([g(R-Tu)-1]K<t_0\).
But \(K>lN/(1-l)\) and \(Xl(1-l)>1\) since
\(\varepsilon<l<1/2\). This forces \(t_0>N\).
For \(D=0\), \(RS/N>X-1/\lambda>3.6\) and
\((1-l)RS>2N\), while \(T/\beta-1<1\), giving the assertion
directly from \eqref{flip:b0}.

Finally each term satisfies
\begin{equation}\label{flip:positive}
 s_1>(f/g)h .
\end{equation}
Indeed the difference equals
\((z-f/g)a-D-fA/g+G_*+fr_0d_1\) by \eqref{flip:control}.
Using \eqref{flip:K} gives
\[
 (z-f/g)S>fN(j-J_x)/(1-l)=fNj
 >fN(I\zeta+J_x\xi)=D+fA/g
\]
since \(j>1/2,\ I,J_x\le1/5\) and \(\xi+\zeta<2\).

\begin{lemma}\label{flip:eliminate}
Let an ordinary homogeneous element have \(\omega_b\ge0\) and
satisfy \eqref{flip:control} in \((U',V,x)\) with fixed integers
\(h_0,j_0\) and \(Z_{10}<(z-f/g)h_0\), so \eqref{flip:positive} holds.
For each possible row with \(h,p_1,Z_1>0\), suppose there exist integers
\begin{equation}\label{flip:integers}
 m,p\ge0,\qquad Rp+m\le p_1,\qquad p+gm\le h,\qquad
 zp+\theta m\ge Z_1 .
\end{equation}
Alternatively one may use an ordinary homogeneous source of the
given degree with \(\omega_b\ge0\) and \eqref{flip:control}, whose
virtual members are ordinary of positive \(x\)-order and whose
unique top \(U'\)-term matches the prescribed term up to a unit.
Then the subtraction of Proposition~\ref{flip:change} is possible.
In the first step one may impose any further row restriction that
holds initially and is preserved by the chosen subtractions.
\end{lemma}

\begin{proof}
We have \(UQ_2\doteq V^{fR-c}+O^R\).
Given \eqref{flip:integers}, put
\[
 M=p_1-m,\quad e_*=h-p-gm,\quad d_*=c(h-p)-fm-s_1,\quad
 W=O^{M-Rp}Q_2^p O_-^m D_* .
\]
Then \(e_*\ge0\) and \(d_*-ue_*=Z_1-zp-\theta m\le0\).
Take \(D_*\) primitive lower real with label
\((e_*,d_*,Re_*)\). This includes \(V^{-d_*}\) for \(e_*=0\).
All virtual members of \(W\) are ordinary by
Proposition~\ref{horizontal:product}, and of positive order by
\eqref{cost:block} and \eqref{cost:gains}.

In \((U',V,x)\) the respective unique top \(U'\)-terms of
\(O,Q_2,O_-,D_*\) have mutable exponents
\[
 (0,f,-1),\qquad (1,fR-c,-R),\qquad (g,0,-1),\qquad (e_*,-d_*,0).
\]
Indeed the old \(U^{-1}\)-row of \(Q_2\) is \(U'V^{fR-c}x^{-R}\)
up to a frozen unit and a phase by Proposition~\ref{entry:faces}
with \((A,D,N)=(1,0,R)\). The \(U^{-e_*}\)-row of \(D_*\) has
exchange quotient \(V^{-d_*}\) by the complete axis. Together with
the exchanges for \(O,O_-\), Lemma~\ref{line:row} gives a single
full term with unit coefficient in each top row. Their sum is
\[
 (p+gm+e_*,\,f(M-Rp)+(fR-c)p-d_*,\,-M-m)=(h,L,-p_1).
\]
Translate by the original frozen difference and remove the phase,
then subtract the resulting word times the current coefficient.
All new terms have smaller \(h\). The four maximal pole orders
\(1,R,1,0\) give pole order \(p_1\) for \(W\). Hence \(t,d_1\ge0\)
persist, and homogeneity preserves the equality in \eqref{flip:control}.

To check \(\omega_b\), note that \(\omega_b(O)=0,\ \omega_b(Q_2)=-1\),
and \(\omega_b(O_-)=g(X-2)\). For the last equality we use
\(n-Ps>X-1\). If \(X\ge6\), then
\(n-Ps=P(X-\chi)/\chi^2>5(X-2)/4\ge X-1\).
If \(X=5\), use \(n(1-\chi/X)>7\).
By \eqref{flip:positive} and the definition of \(d_*\),
\[
 p<(Xs-1)e_*+g(Xs-2)m-(g/f)d_* .
\]
It follows from the complete horizontal axis of \(D_*\) that
\begin{align*}
 \omega_b(W)&=-p+g(X-2)m+(X-1)e_*-bd_*-(gT-b)[d_*]_+\\
 &> Xr_0(e_*+gm)+(g/f-b)d_*-(gT-b)[d_*]_+\ge0 .
\end{align*}
For \(d_*\le0\) use \(bf/g=Ps>1\). Otherwise use
\(d_*\le ue_*\) and \(gTu=Xl<Xr_0\).

Process the following three sets in order, descending in the last column.
\[
 \begin{array}{c|c|c}
 \text{chart}&\text{terms to remove}&\text{exponent}\\\hline
 (U',V,x)& h,p_1,Z_1>0&h\\
 (U',V,x)& h,p_1>0,\ Z_1\le0&h\\
 (U,V,O)& O^p,\ p>0&p
 \end{array}
\]
The first step terminates by finite support at each level and strict descent.
In the second step take \(p=m=0\) in \eqref{flip:integers}.
The grading and upper bound on \(p_1\) still give
\eqref{flip:positive}, and \(\omega_b\ge0\) persists.
In \((U',V,x)\) the weight
\((u,1,f)\) takes value \(-Z_1\) on the matched term. It is
\((z,1,f)\) in the old chart, with value zero on \(O\).
The increments on \(D_*\) are \(bz-P>0,\ c-fR<0\), so the
minimum is attained at the end of the complete vertical axis,
equivalently the indicated highest \(U'\)-term. Thus the second
step introduces no term with \(Z_1>0\).

Now the old negative \(x\)-rows have only nonnegative powers of \(U\).
Indeed a positive \(U'\)-power expands without decreasing the \(x\)-exponent,
while nonpositive \(U'\)-powers correspond to nonnegative \(U\)-degrees.
By Lemma~\ref{line:row} the old \(x^{-p}\)-row, \(p>0\), equals
the coefficient of \(O^p\) times \(O^p\). Since \(O\) has minimum
\(U\)-degree zero and minima add even for signed polynomials,
this coefficient also has no negative \(U\)-powers.
For \(U^{a'}V^{-d'}O^p\) with \(d'>0\), the bound
\(\omega_b\ge0\) gives \(a'\ge bd'\). Subtract the matched multiple of
\[
 U^{a'-bd'}(V')^{d'}O^p .
\]
The all-\(U^b\) choice is the unique top \(O\)-term, with unit
coefficient. Each \(x^T\) choice lowers the \(O\)-exponent by \(T\)
and gives no negative \(U\)-power by \(xO\doteq U^g+V^f\) and
\(a'-bd'\ge0\). It changes the minimum weight contribution from
\(b\) to \(gT>b\), so \(\omega_b\ge0\) persists. When \(d'\le0\)
subtract the matched CM in this chart. These sources are covered
by Theorem~\ref{stars:theorem}. The third step terminates with
\(\nu_x\ge0\) by Lemma~\ref{line:row}.
\end{proof}

\subsection{Rows of large initial height}

\begin{lemma}\label{flip:large}
Let an ordinary homogeneous element satisfy \(\omega_b\ge0\),
\eqref{flip:control} and \(Z_{10}<(z-f/g)h_0\) as in
Lemma~\ref{flip:eliminate}. Suppose
\begin{equation}\label{flip:largeineq}
 h_0\ge gj_0,\qquad W_*:=\theta j_0-Z_{10}>0,\qquad
 W_*+z-f/g+z\mathbf1_{\{R=1\}}\ge\theta .
\end{equation}
Suppose also that the weight \(\psi=(u,1,ug)\) in \((U',V,x)\)
is strictly positive on each term with \(h,p_1,Z_1>0\). Then the subtraction in
Proposition~\ref{flip:change} is possible.
\end{lemma}
\begin{proof}
For \(h,p_1,Z_1>0\) we have
\(0<uh+L-ugp_1=\theta p_1-Z_1\).
Put \(E_0=t-gd_1\). If \(E_0\le0\), use \(m=p_1,p=0\),
since \(h-gp_1=h_0-gj_0-E_0\ge0\). Otherwise put
\[
 M=\lceil E_0/g\rceil,\qquad m=p_1-M,\qquad
 p=\mathbf1_{\{R=1,\ g\nmid E_0\}} .
\]
Write \(b'=z-f/g\), so \(gb'>\theta\) by \(Xj>5/2\).
From \(0<Z_1\le\theta j_0-W_*-b't\) we get \(t<gj_0\),
hence \(M\le p_1\). Also \(Rp\le M\) and
\(p\le gM-E_0\le h_0-gj_0+gM-E_0=h-gm\).
Finally
\[
 \theta p_1-Z_1=W_*+b'E_0+(gb'+fr_0-\theta)d_1
 \ge W_*+b'E_0\ge\theta M-zp .
\]
For the last inequality, \(g\mid E_0\) gives \(b'E_0>\theta M\).
Otherwise \(E_0\ge g(M-1)+1\) and
\(W_*+b'+zp\ge\theta\) by \eqref{flip:largeineq}.

The weight \(\psi\) is the weight \(\tau\) used for \(m_-=0\) in
Proposition~\ref{horizontal:product}. Thus \(\psi(O),\psi(Q_2)>0\),
\(\psi(O_-)=0\), and \(\psi(D_*)\ge0\), strictly unless \(D_*\)
is a frozen monomial by Lemma~\ref{stars:real} at \(C_{-1}\).
Equality for \(W\) would leave only \(O_-^m\) up to frozen factors.
Its top \(U'\)-term has weight zero and cannot match the prescribed
positive term. Thus strict positivity persists in the first step
of Lemma~\ref{flip:eliminate}.
\end{proof}

\subsection{Interpolation of the row bounds}
For rows with \(p_1>0\) satisfying \eqref{flip:control} and \eqref{flip:omega},
and \(fr_0<c_*\le\theta\), we have
\begin{equation}\label{flip:interp}
 zA+D<c_*N\quad\Longrightarrow\quad
 zB+D_t<c_*(N-d_1),\qquad Z_1<c_* p_1.
\end{equation}
Indeed \(N-d_1=p_1+t_0>0\), and
\(D_t=f[r_0(N-d_1)-B/g-\Omega_0]\). For \(B\le0\), use
\(z>f/g\) and \(\Omega_0>0\). For \(0\le t\le A\) the difference
\(zB+D_t-c_*(N-d_1)\) increases in \(d_1\), so take
\(d_1=(R-\kappa)t\) by \eqref{flip:omega}. The resulting affine
function of \(t\) is negative at zero by hypothesis, and at \(A\)
by the case \(B=0\), since \(N-d_1=N_*>0\) there.
Subtracting \(G_*\ge\theta t_0\) gives the bound on \(Z_1\).

\subsection{The case \texorpdfstring{\(RA\ge N\)}{RA at least N}}
We first show
\begin{equation}\label{flip:tangent}
 (1-l)(X-\xi)>1+\lambda Xs\zeta .
\end{equation}
Put
\[
 I_m=\frac{sr_0-J_x}{1-3J_x},\qquad
 l_+=\frac{J_x}s\left(1+\frac{13I_mJ_x}{10s^2}\right),\qquad
 Y_*=\frac{(1-J_x)(1-l_+)-J_x}{\lambda s}.
\]
Here \(I_m\ge I,\ l_+\ge l\), since
\(1/\nu_n-1=1/(n\nu_n^2)\) and \(\nu_n>9/10\).
We use the two rational inequalities
\begin{equation}\label{flip:tangentpolys}
 J_x-r_0Y_*+I_mY_*^2<0,\qquad
 1-2J_x-sY_*-\varepsilon(1-J_x/s)r_0/s>0.
\end{equation}
In \hyperref[cert:axis_tangent]{\texttt{axis\_tangent}} of Appendix~\ref{sec:cert} set
\(J_x=\varepsilon(1-\varepsilon)\) and negate the first expression.
The reduced positive denominators are
\[
 100s^8(1-\varepsilon)^2(3\varepsilon^2-3\varepsilon+1)^3,\qquad
 10s^3(1-\varepsilon)(3\varepsilon^2-3\varepsilon+1).
\]
In the numerators substitute successively
\[
 s=\frac{1+(2-2\varepsilon)y}{2+2y},\qquad
 \varepsilon=\frac{7x_1}{25+25x_1}.
\]
For \(x_1,y>0\) this covers \(0<\varepsilon<7/25,\ 1/2<s<1-\varepsilon\).
Clearing denominators to the current degree at each step gives
respectively \(144,21\) nonzero coefficients, all positive.

The smaller root \(y_0\) of \(J_x-r_0 y+Iy^2=0\) satisfies
\(0<y_0<Y_*\) by the first test. Also \(y_0<1\), since
\[
 PXr_0^2=(gT-b)(fR-c)\ge5>C ,
\]
where the product is the edge product after mutation of \(x\).
In particular \(J_x+I-r_0<0\). The supporting line to
\eqref{flip:cone} at \((1,y_0)\), with \(\xi\ge1\), gives
\[
 \zeta<y_0-\frac{1-2J_x-sy_0}{r_0-2Iy_0}(\xi-1)
 <Y_*-\frac{\varepsilon(1-l)}s(\xi-1).
\]
Indeed the denominator in the middle is positive and less than
\(r_0\), and the second test bounds the numerator from below using
\(l>J_x/s\). Substitute \(Y_*\), use \(l_+\ge l\) and
\(\lambda\varepsilon=J_x\) to get \eqref{flip:tangent}.

If \(a+A<g(N-t_0)\), then
\begin{align*}
 &Ra+t_0+TD-N-Q(a-S)-T(d+D)\\
 &\quad\ge QS-N-(Tu-R\varepsilon)a-(T/\beta-1)t_0\\
 &\quad\ge QS-N-(Tu-R\varepsilon)(gN-A)>0 .
\end{align*}
The second bound uses \eqref{horizontal:gradient}. Dividing the
last expression by \(N\) gives \((1-l)(X-\xi)-1-\lambda Xs\zeta>0\)
by \eqref{flip:tangent}. Apply \eqref{flip:discount}.

Assume \(h_0\ge gj_0\). On the initial product \(YH\) apply
\eqref{flip:interp} with
\(c_*=z/Q=fj/\lambda\), which lies in \((fr_0,\theta)\) by
\(j>1/2\) and \eqref{horizontal:theta}. Indeed
\[
 \frac{(1-2\varepsilon)I}{r_0-\varepsilon}<\frac j\lambda ,
\]
since \((r_0-\varepsilon)(s-\varepsilon)\ge I(1-3J_x)\),
\(s-j=Il=IJ_x/j<\varepsilon\) and
\(1-3J_x-\lambda(1-2\varepsilon)=\varepsilon^2\).
Combining this with \eqref{flip:axes} gives
\(zA+D<(z/Q)N\). Hence \(Z_1<\theta p_1\) on the required rows,
the strict weight bound of Lemma~\ref{flip:large}.
Using \(N>QA,\ A\ge1,\ G_*\ge\theta t_0\), we obtain
\[
 W_*=\theta(N-t_0)-zA-D+G_*>(\theta Q-z)A>0 .
\]
For \(R\ge2\) it suffices that \(g(Q-1)\ge f/\theta\).
Indeed \(g(Q-1)=X\lambda-g\ge X(\lambda-1/2)=\sqrt{X(X-4)}/2\).
If \(X\ge6\) this exceeds \(5/3>f/\theta\).
If \(X=5\), then \(g=1\) and \(5\lambda-1>5/3\).
For \(R=1\) we need \(z-f/g\ge\varepsilon\theta\), which follows
from \(z/f=j>1/2,\ 1/g\le1/5,\ \varepsilon<7/25\).
This gives \eqref{flip:largeineq}.

\subsection{The case \texorpdfstring{\(TD\ge N\)}{TD at least N}}
Here \(\xi<1\), so \(\kappa<0\). The top \(U'\)-terms of
\(O,Q_2,O_-,D_*\) attain the respective minima of \(\omega\),
\[
 1,\qquad \kappa,\qquad 1-g(R-\kappa),\qquad (\kappa-R)e_* .
\]
For the first three use their exchanges in Lemma~\ref{flip:eliminate},
and for \(D_*\) use the positive column increments \(T-b\kappa,R\).
Thus the first elimination step preserves \eqref{flip:omega}.

Write
\[
 \bar H=\frac N{TD},\quad x_1=\frac{RA}{TD},\quad
 \Delta=\frac K{TD}=\frac{\bar H-s}{J_x}-\bar H-x_1,\quad K_0=N-RA .
\]
The cone and the second bound of \eqref{flip:axes} give
\begin{equation}\label{flip:othercone}
 \begin{gathered}
 \bar H^2-(1+x_1)\bar H+I+J_x x_1^2+sx_1>0,\quad 2\bar H>1+x_1,\\
 \bar H>\nu+(r/\delta)x_1,\qquad K_0>TDq .
 \end{gathered}
\end{equation}
For the last inequality let \(y=1-\bar H\ge0\). The quadratic is
\[
 I+J_x x_1^2+y^2-y+x_1y-r_0x_1 .
\]
On the segment \(x_1+y=1-q\) in the first quadrant it is convex,
with endpoint values \(I-q(1-q)<0\) and
\(I-(1-j-J_x)(1-q)<0\), by \eqref{horizontal:theta}.
The open convex component in \eqref{flip:othercone} contains
\((x_1,y)=(0,0)\). Hence \(x_1+y<1-q\).

We also have
\begin{equation}\label{flip:Delta}
 \begin{aligned}
 \Delta&>\frac{e^2+\nu r+(I+r^2)x_1/\delta}{s-e},\\
 k\Delta&>(1-I)\big(e^2+\nu r+(I+r^2)x_1/\delta\big).
 \end{aligned}
\end{equation}
Indeed substitute the lower bound for \(\bar H\) and
\(Xr\ge(1-3I)/(s-e)\). The constant term uses
\(1-3I-\nu(s-e)=e^2+\nu r\) and the slope uses
\(1-3I-(r+\delta)(s-e)=I+r^2\).
For the second line use \(l<r_0=e+r\), so that
\(k-(s-e)=e^2-Il>-Ir\), and \(s-e>r\).

Now \(K_0>TDq\) means \(zA+D<(z/R)N\), and
\(fr_0<z/R=fj<\theta\). Hence \eqref{flip:interp} gives
\begin{equation}\label{flip:smaller}
 Z_1<(z/R)p_1<\theta p_1 \qquad(p_1>0).
\end{equation}

\subsubsection{Zero first denominator and zero shift}
For \(A=t_0=0\), \(H\) is primitive lower real and \(Y\) lies
on the alternating \(x,V\) line by Lemma~\ref{entry:den}.

If \(D\ge P-2\), let
\[
 j_1=d+D-\lfloor ui_0\rfloor>0,\qquad m_1=\lfloor j_1/f\rfloor .
\]
Multiply \(O_+^{m_1}(V')^{j_1-fm_1}\) by the primitive lower real
CM of label \((i_0,\lfloor ui_0\rfloor,Ri_0)\).
Use the \((V')^f/x\) end of \(O_+\). To realize \(E\) we need
an extra \(x\)-power \(K+TD-Tj_1+m_1\).
As \(d\le ua\) we have \(j_1\le J_1:=D+\lceil uS\rceil\).
The function \(Tj'-\lfloor j'/f\rfloor\) is nondecreasing on
integers, and \(J_1\ge P-1\) gives
\(\lfloor J_1/f\rfloor\ge T-1\). Thus the extra power is at least
\(K-T\lceil uS\rceil+T-1>-1\) by \eqref{flip:K}, hence
nonnegative. The first-neighbour theorem applies.

For \(D<P-2\), only \((T,1),(P-1,f)\) in \eqref{poly:alternate}
remain, since \(D>0\), the next two second coordinates are
\(P-1,f(P-2)\), and both parity subsequences increase by the
trace \(P-2\) recurrence. Substitution gives
\[
 \begin{array}{ll}
 (T,1)& fK=X-C+XP r_0^2\ge7,\\
 (P-1,f)& K=1-C+XP r_0^2\ge3 .
 \end{array}
\]
Here \(a/g=jT(d+G)\ge j(K+1)>1\), with \(a/g>2\) for
\((P-1,f)\) and also for \((T,1)\) if \(f=1\).

For a row with \(h,p_1,Z_1>0\), choose
\(p=0,\ m=\lceil Z_1/\theta\rceil\).
By \eqref{flip:smaller}, \(m\le p_1\). Also
\[
 Z_1\le D-(z-f/g)t,\qquad (z-f/g)/f=Rj-1/g>3R/10,\qquad
 \theta>3f/5 .
\]
Thus \(m\le2\), with \(m\le1\) for \((T,1)\) if \(f\ge2\).
For \(t=0,1\), integrality and \(a>gm\) give \(gm\le a-t=h\).
For \(t\ge2\), positivity forces \(R=1,\ t\le3\). Now \(g\ge5\)
and \(f>c\ge2\). This excludes \((T,1)\) since \(2(z-f/g)>1\).
For \((P-1,f)\) we get \(Z_1<2f/5<\theta\), so \(m=1\),
and \(a>2g\) gives \(gm\le h\).

\subsubsection{Zero first denominator and positive shift}
Let \(A=0,\ t_0>0\). If \(K+t_0+eTD\ge\nu Td\), then the
second inequality in \eqref{flip:discount} holds. Otherwise
\(Td>(K+t_0+eTD)/\nu\). Use \(a/g=jT(d+G)\) and
\(G\ge-t_0/\beta\). Since \(t_0<TD\) and \(b_0<\nu\),
\[
 \frac a{gTD}>j\left[\frac{\Delta+e}{\nu}
             +\frac1\nu-\frac1{b_0}\right],\qquad
 \frac ag>\frac D\theta .
\]
For the second comparison multiply the first lower bound by
\((1-q)\nu\) and subtract \(I\nu\). Using \(k/b_0=2j-s\)
gives
\(k\Delta+(1-3e)(s-j)-2er>0\)
by \eqref{flip:Delta} and \((1-I)\nu>0.8\cdot0.72>2e\).
Take again \(p=0,\ m=\lceil Z_1/\theta\rceil\le p_1\).
Since \(B=-t\) and \(G_*\ge\theta\),
\[
 m<D/\theta+(z-f/g)B/\theta\le(a+B)/g=h/g .
\]

\subsubsection{Positive first denominator}
Let \(A\ge1\) and consider a row with \(h,p_1,Z_1>0\).
Set
\begin{equation}\label{flip:floor}
 p=\lfloor p_1/R\rfloor,\qquad i=p-B,\qquad
 m=\max(0,\lceil(Z_1-zp)/\theta\rceil).
\end{equation}
If \(p\ge h\), use \(p=h,m=0\) instead, since \(s_1>0\).
Otherwise \eqref{flip:smaller} implies \(m\le p_1-Rp\).
When \(m>0\) the only remaining condition is \(gm\le a-i\).
Put
\[
 \sigma=s-J_x,\qquad \tau=\min(r_0,\sigma),\qquad V_0=k+s-j/b_0 .
\]
A sufficient condition is
\begin{equation}\label{flip:capacity}
\begin{aligned}
 &kK-D/f+\tau(K_0-R)+(\tau-J_x)Rt+(r_0-\tau)d_1\\
 &\hspace{32mm}+(\sigma-\tau)Ri+(V_0+r_0-\tau)t_0\ge0 .
\end{aligned}
\end{equation}
Since \(m-1<(Z_1-zp)/\theta\), it suffices for \(gm<a-i+1\) that
\[
 (1-q)\left((a-i)/g-1+1/g\right)
 \ge D/f+t/g-r_0d_1-G/f-t_0-zi/f .
\]
The difference is
\[
 kTd+jTG-D/f-t/g+r_0d_1+t_0+R\sigma i
 -(1-q)(1-1/g),
\]
using \((1-q)/g=kTu,\ z/f-(1-q)/g=R\sigma\).
Substitute
\[
 d_1=K_0-t_0+R(t-i)-(p_1-Rp)
\]
in the fraction \(\tau d_1\) of \(r_0d_1\), and use
\(Td\ge K+t_0+1,\ G\ge-t_0/\beta,\ p_1-Rp\le R-1\).
The lower bound is the left side of \eqref{flip:capacity} plus
\[
 k+\tau-(1-q)(1-1/g)>0.
\]
If \(\tau=r_0\), this is greater than \(q(1-j-J_x)>0\)
by \(s-j=qJ_x\) and \eqref{horizontal:theta}.
If \(\tau=\sigma<r_0\), use \(1/g\ge J_x\) to bound it below
by \(2s-1+q(1-j-2J_x)>0\), since
\(s<(1+J_x)/2\le1-2J_x\).

There is an alternative when \(i<0\). Take \(p'=p+1\le B\),
\(M=Rp'\) and
\begin{equation}\label{flip:ceiling}
 W'=x^{M-p_1}Q_2^{p'}D_*,\qquad e_*=h-p'\ge a,\qquad
 d_*=ce_*-s_1+f(M-p_1).
\end{equation}
If \(d_*\le ue_*\), choose the primitive lower real CM with these
first two labels. The unique highest \(U'\)-term has exponents
\((h,p'(fR-c)-d_*,-p_1)=(h,L,-p_1)\), and the maximal pole is
\(p_1\). Since \(\kappa<0\), its \(\omega\)-value
\(p_1-(R-\kappa)h\) is the minimum. Also
\[
 \omega_b(W')\ge-p'+(X-1-gTu)e_*+g(M-p_1)>0
\]
by \(e_*\ge a>S>A\ge p'\), \(X(1-l)>3\) and \(M>p_1\).
Thus all the row bounds hold and
Proposition~\ref{horizontal:product} applies, including the
nonnegative \(x\)-power.

Suppose this alternative fails. Define
\[
 T_*=\beta(fK_0-D),\qquad K_c=K_0+Rt-d_1=p_1+t_0-RB .
\]
Then
\begin{equation}\label{flip:failed}
 0<d_*-ue_*=D_t-G-fK_c-(fR-z)(B-p'),\qquad
 t_0>(B/A)T_*,\qquad T_*<N .
\end{equation}
Indeed \(G\ge-t_0/\beta\) gives \(t_0>\beta(fK_c-D_t)\).
This last expression and its difference with \(K_c\) both decrease
with \(d_1\), since \(f\beta s>1\). At \(d_1=(R-\kappa)t\), its
upper bound by \eqref{flip:omega}, they are affine in \(t\).
At \(t=A\), \(K_c=N_*>0,\ D_t=f(r_0N_*-\Omega_0)\) make both
positive. At zero they equal \(T_*,T_*-K_0\). Interpolating gives
\(t_0>(B/A)T_*\) and \(RB\ge t_0-K_c>(B/A)(T_*-K_0)\).
Since \(B\ge1\), this gives \(T_*<K_0+RA=N\).

\subsection{The height bound when \texorpdfstring{\(X\le P\)}{X at most P}}
Here \(P\ge7\), since \(I,J_x\ge1/6\) would give
\(sr_0\ge I+J_x-3IJ_x\ge1/4\). Thus \(e<0.173\), and
\(PXr_0^2\ge5\) gives \(r_0\ge\sqrt5/P\).
The first zero on the \(x_1\)-axis of the quadratic in
\((x_1,y)\) following \eqref{flip:othercone} gives
\[
 x_1<\frac{2}{P r_0(1+\sqrt{1-4/(PXr_0^2)})}<0.62 .
\]
Indeed the fraction is at most \(2/(\sqrt5+1)\), and both
partial derivatives at this boundary point are negative. Its
tangent bounds \(x_1\) from above for \(y\ge0\).

As \(r_0\ge\sqrt5e(1-e)\),
\[
 r/\delta\ge e\big(\sqrt5-1+(\sqrt5-2)e/\delta\big)
 >e(1.236+0.236e).
\]
Thus \(y<e-rx_1/\delta,\ e<0.173\) give
\(x_1+y<0.62+0.234e-0.146e^2<0.657\),
where the quadratic increases up to \(0.173\).
Since \(0.657<23/35\le1-I(1+1/(1-2I))\) and \(b_0>1-2I\),
\[
 T_*/(TD)=P b_0(1-x_1-y)-b_0>1 .
\]
Thus for \(i<0\) the alternative must work by \eqref{flip:failed}.

For \(i\ge0\), both \(r_0,\sigma\) exceed \(J_x\), and
\[
 V_0=s-I-\frac{j(I+j-s)}{j-I}>s-I-\frac{I}{1-q}>0 ,
\]
since \(P\ge7\). By \(A\ge1\) it suffices for
\eqref{flip:capacity} to show
\[
 k\Delta-I+\tau(\bar H-2x_1)>0 .
\]
By \eqref{flip:othercone} and \eqref{flip:Delta} the left side
is greater than
\[
 \mathcal L=\eta(e+r)(\nu+r x_1/\delta-2x_1)-I
       +(1-I)(e^2+\nu r+(I+r^2)x_1/\delta),
 \qquad \eta=\tau/r_0\in[3/5,1].
\]
The interval follows from \(s>1/2,\ J_x\le1/5\).
Here \(e<0.173,\ \nu>0.827,\ r>0.84e\), the last by
\(r_0\ge\sqrt5 e\nu\). With \(e,x_1,\eta\) fixed,
\(\partial\mathcal L/\partial r\) is at least
\(0.827-1.24+6\cdot0.827/7>0\).
At \(r=0.84e\) the function is affine in \(x_1\). At zero
\[
 \mathcal L/e>(3/5)\cdot1.84\cdot0.827-1
                    +(6/7)\cdot0.827\cdot0.84>0 .
\]
At \(x_1=0.62\) the coefficient of \(\eta\) is negative, since
\(1+0.84\cdot0.173\cdot0.62/(1-2\cdot0.173)<1.24\).
With \(\eta=1\) expansion gives
\[
 \frac{\delta\mathcal L}e=\frac{23}{1250}-\frac{5033}{31250}e+
 \frac{141329}{31250}e^2-\frac{21602}{15625}e^3-\frac8{25}e^4
 >0.018-0.162e+4e^2>0 .
\]
This proves the bound throughout the required interval.

\subsection{The height bound when \texorpdfstring{\(X>P\)}{X greater than P}}
Here
\[
 XP(2s-1)^2=(2b-gT)(2c-fR)\ge1,\qquad J_x<I .
\]
Consequently \(\sigma>r_0>J_x\), so \(\tau=r_0\).
Write
\[
 F=k\Delta-I+r_0(\bar H-2x_1),\qquad
 F_1=kK-D/f+r_0 K_0=TD(F+r_0x_1).
\]
We shall prove four inequalities.
\begin{equation}\label{flip:dual}
 \begin{array}{lll}
 \mathrm{D1}& r_0\le1/5 & F+(r_0-J_x)x_1>0,\\
 \mathrm{D2}& r_0\le1/5 & F+r_0(\bar H-2x_1)>0,\\
 \mathrm{D3}& r_0\ge1/5 & F>0,\\
 \mathrm{D4}& \text{all parameters} & F_1+V_0T_*-\sigma RA>0 .
 \end{array}
\end{equation}
In particular \(F_1>0\).

We first deduce the height bound. Since \(q<2/5\), one has
\(V_0>s-8I/3\). If \(V_0<0\), necessarily
\(P=5,\ s<8/15,\ X>45\), the last from \(XP(2s-1)^2\ge1\).
In this case
\[
 K/N=X(1-s\zeta)-1-\xi>45(1-(8/15)/0.72)-2>9 ,
 \qquad k>3/10,\quad V_0>-1/30.
\]
Hence \(F_1-\sigma RA+V_0t_0>0\), using
\(D/f<eN,\ RA<N,\ t_0<N\). This suffices for
\eqref{flip:capacity}, since \(A\ge1\) and \(i\ge-A\).

Let \(V_0\ge0\). For \(i<0\) suppose \eqref{flip:failed} holds.
Using \(i\ge-B,\ B\ge1\), the left side of
\eqref{flip:capacity} is at least
\[
 F_1+(B/A)(V_0T_*-\sigma RA)>0 ,
\]
by D4 and \(0<B/A\le1\). For \(i\ge0,\ r_0\ge1/5\), D3
suffices since \(K_0-R\ge N-2RA\). Let \(i\ge0,\ r_0\le1/5\).
When \(t+i\ge1\), use \(\sigma-r_0\ge r_0-J_x\) to obtain
\[
 r_0R(A-1)+(r_0-J_x)Rt+(\sigma-r_0)Ri\ge(r_0-J_x)RA .
\]
This gives the result by D1. If \(t=i=0\), then \(0\le d_1\le(R-\kappa)t\) gives
\(d_1=0,\ p=A,\ N-t_0<R(A+1)\le2RA\).
Here \(V_0>1-r_0-8I/3\ge r_0\), as \(I<r_0\).
Thus \(V_0t_0\ge r_0(N-2RA)\) and D2 applies.

\subsubsection{Proof of the four inequalities}
Divide D4 by \(TD\). The four left sides have the form
\[
 k\Delta+\mu'\bar H-\gamma x_1-\eta'
   =a_*\bar H-b_*x_1-c_*,
 \quad
 a_*=k(1/J_x-1)+\mu',\quad
 b_*=k+\gamma,\quad c_*=ks/J_x+\eta' .
\]
The successive triples \((\mu',\gamma,\eta')\) are
\[
 \begin{gathered}
 (r_0,r_0+J_x,I),\qquad(2r_0,4r_0,I),\qquad(r_0,2r_0,I),\\
 (r_0+V_0b_0/I,\ r_0+\sigma+V_0b_0/I,\ I+V_0b_0).
 \end{gathered}
\]
In each case \(a_*>0\), using \(P=5,\ X>45,\ V_0>-1/30\)
in D4 if \(V_0<0\). Let
\[
 M=\begin{pmatrix}1-4J_x&1-2s\\1-2s&1-4I\end{pmatrix},\quad
 w_*=(x_1,1)^t,\quad y_*=(2b_*-a_*,2c_*-a_*)^t.
\]
By \eqref{entry:binary} and \eqref{flip:othercone}, \(M\) is positive
definite and \(2\bar H-1-x_1>\sqrt{w_*^tMw_*}\). It suffices to check
\[
 4\mathcal D:=a_*^2\det M-y_*^t\operatorname{adj}(M)y_*>0 .
\]
Indeed Cauchy--Schwarz gives
\[
 y_*^tw_*\le\sqrt{y_*^tM^{-1}y_*}\sqrt{w_*^tMw_*}
 <a_*(2\bar H-1-x_1),
\]
which is exactly \(a_*\bar H>b_*x_1+c_*\).
Expanding the adjugate gives
\[
 \begin{aligned}
 \mathcal D={}&(4IJ_x-s^2)a_*^2+(2s-4I)a_*b_*+(2s-4J_x)a_*c_*\\
 &+(4I-1)b_*^2+(2-4s)b_*c_*+(4J_x-1)c_*^2 .
 \end{aligned}
\]

To test \(\mathcal D>0\), \hyperref[cert:dual]{\texttt{dual}} in Appendix~\ref{sec:cert}
uses \(I=qj,\ J_x=lj,\ s=j(1+lq),\ b_0=(1-q)/(1-lq)\).
Multiply \(\mathcal D\) by \(l\) for D1--D3 and by
\(lq^2(1-lq)^2\) for D4. This gives integral polynomials of
degree four in \(j\). For an upper bound \(u_1/v_1\) on \(j\),
make the substitution
\[
 j=\frac{v_1+2u_1 t'}{2v_1(1+t')}
\]
and multiply by \((2v_1(1+t'))^4\).
For \(j_m\) use \(u_1=(1-l)(1-q),\
v_1=1-lq+l^2q^2\). For \(4/5\) use \(u_1=4,v_1=5\).
For \(l/q\), substitute \(l=qy\) and transform \(y\) first.
Otherwise transform \(l\) first. Transform \(q\) last.
Using the interval substitutions in Appendix~\ref{sec:cert},
clearing denominators to the current degree at each step, gives the
following counts of nonzero coefficients, all positive.
\[
\begin{array}{c|c|c|c|c|r}
 &j\text{ bound}&\text{first variable}&\text{interval}
 &q\text{ interval}&\#\\ \hline
 \mathrm{D1}&j_m&l/q &[0,1]&[0,1/5]&1740\\
 \mathrm{D2}&j_m&l/q &[0,1]&[0,1/5]&1740\\
 \mathrm{D3}&4/5&l/q &[0,1]&[0,1/10]&300\\
 \mathrm{D3}&j_m&l/q &[0,1]&[1/10,1/3]&1794\\
 \mathrm{D3}&j_m&l &[0,1/3]&[1/3,2/5]&897\\
 \mathrm{D4}&j_m&l/q &[0,1]&[0,1/3]&2418\\
 \mathrm{D4}&j_m&l &[0,1/3]&[1/3,2/5]&1343
\end{array}
\]
Indeed \(0<l<q<2/5,\ l^2<lq<1/9,\ q<r_0\), and
\(j<s\le4/5\) in D3. Since \(\nu_n\) is irrational and \(s,I\)
are rational, \(q=I/(s\nu_n)\) misses the subdivision points.
In each row at least one fourth-degree coefficient in \(t'\) is
nonzero, so division by \((2v_1(1+t'))^4\) and passage to
\(t'\to\infty\) preserves strict positivity at \(j=j_m\).

\begin{proof}[Conclusion of the proof of Proposition~\ref{flip:change}]
Either the sum label occurs in a product with ordinary virtual
members, or Lemma~\ref{flip:eliminate} yields a remainder of
nonnegative \(x\)-order. In the latter case the unit-coefficient
assertion follows from Lemma~\ref{stars:remove}.
Apply Section~\ref{sec:notation} for the reflected assertion.
\end{proof}

\section{Replacing central endpoint blocks}\label{sec:reduce}

Suppose \(1<\chi<2\), and put
\[
 \nu=\nu_P,\qquad \lambda=\nu_X,\qquad
 \rho_P=f\beta/T,\qquad \rho_X=g\alpha/R,\qquad
 \Delta_P=f\nu-\rho_P>0 .
\]
To replace blocks we give a word with the same sum label. Include
each variable or CM supplying a chosen block and count the central
pole orders inside CMs. The product of corners realizes the sum by
Lemma~\ref{line:sum}, and an original frozen unit matches the
full label by Lemma~\ref{setup:clear}.

\subsection{Grouping the noncentral variables}

Group the positive entries at \(C_1\) and at \(C_j,\ j\ge2\).
Write the sums of their retained labels as
\[
 (a_1,d_1,Td_1-p_1),\qquad (a_2,d_2,Td_2-p_2),
\]
where \(p_i\) is the total pole order in group \(i\). Empty sums
are zero. At \(C_1=(U,V',x)\) the parameters \(g,R,X,\chi\) become
\[
 g_1=bf-g,\qquad R_1=cT-R,\qquad X_1=g_1R_1,\qquad P-\chi .
\]

\begin{lemma}\label{reduce:groups}
The two groups satisfy
\begin{equation}\label{reduce:bounds}
 \begin{gathered}
 d_1-ca_1\ge\rho_P p_1,\qquad d_2-za_2\ge\rho_P p_2,\\
 a_2>g_1\nu_{X_1}p_2\quad(p_2>0),\qquad ug_1<f\nu .
 \end{gathered}
\end{equation}
The first two inequalities are strict for nonempty groups.
\end{lemma}

\begin{proof}
Put \(y=\epsilon_n,\ \xi=\chi/P,\ \omega=w/T=(\xi-y)/(1-2y)\).
Then \(R_1=cT(1-\xi)\), \(g_1=bf(1-\xi)\) and
\(X_1=nP(1-\xi)^2\). For an entry at \(C_1\) with denominators
\((A,D,p)\), the retained pair is \((A,fp-D)\)
by \eqref{entry:eq11}. With \(a_*=1/\nu_{X_1}\),
\eqref{entry:tangent} at \(C_1\) reads
\begin{equation}\label{reduce:tangent}
 R_1 A+\frac{1-a_* /(P-\chi)}{1-2a_*/X_1}\,TD<a_*p .
\end{equation}
The coefficient of \(TD\) exceeds \(1-\xi\). Clearing its positive
denominator and using \(a_*/X_1=1-\nu_{X_1}\) reduces this to
\[
 \chi(1-\xi)+2P(1-\xi)^2(1-\nu_{X_1})>a_* .
\]
Here \(\chi(1-\xi)=1+(P-C)/n>1\),
\(2P(1-\xi)^2>18/5>a_*\), and \(a_*-1=a_*(1-\nu_{X_1})\).
Thus \(T(1-\xi)(cA+D)<a_*p\).
Put \(L_0=P\omega(1-\xi)\). Using
\(P\omega(1-\omega)=1+\mu\), \(1/n=y(1-y)\), we get
\[
 L_0-1-L_0^2/X_1
 =\mu-(1+\mu)y+P\omega^2y^2>0 .
\]
In fact \(\mu\ge y(1-y)/(1-2y)^2>y/(1-y)\).
Thus \(L_0\) exceeds the smaller root \(a_*\). Summing over \(C_1\),
and writing \(\varepsilon=\nu_{X_1}\), yields for \(p_1>0\)
\begin{equation}\label{reduce:groupcost}
 R_1a_1\le T(1-\xi)(fp_1-d_1+ca_1)<p_1/\varepsilon,\qquad
 \frac{1}{(P-\chi)\varepsilon}<\omega<\xi .
\end{equation}
Here \(\omega<\xi\) since \(2\xi<1\). Thus
\(d_1-ca_1>f(1-\omega)p_1=\rho_Pp_1\).

For an entry beyond \(C_1\) with retained label \((a,d,Td-p)\),
\eqref{remote:eq4} gives \(d-za>\rho_P p\). At \(C_1\), ordered
as \((V',U,x)\), the denominators are \((ca-d,a,p)\)
by \eqref{entry:eq15}. The smaller slope is \(1/z\), so
\(a\ge a-(ca-d)/z>g_1\nu_{X_1}p\) by \eqref{entry:eq14}. Sum over the group.
Finally put \(v_*=ug_1/f=(1-\xi)/(1-y)\). Substitution of
\(\chi(1-\xi)=1+(P-C)y(1-y)\) and \(\chi-1=(P+X-C)y(1-y)\) gives
\[
 (1-y)^2\{Pv_*(1-v_*)-1\}
 =y\{3-C+y[X-1-(P+X-C)y]\}>0
\]
since \(C\le3,\ X\ge5\) and \((P+X-C)y=(\chi-1)/(1-y)<10/9\).
Thus \(v_*<\nu\).
\end{proof}

For the retained negative entries and any primitive lower real
labels, write \((e,d_-,Re-q')\) for their sum, with \(q'\) the
actual pole order of the negative entries. The reflected
\eqref{remote:eq4} and the real fan give \(e\ge0,\ d_-\le ue\)
and \(m\ge\mu q'\), even for \(d_-<0\). Put
\(W=Re-Td_--q'=m+w(ze-d_-)\ge0\). Since \(w\rho_P=1+\mu\),
\begin{equation}\label{reduce:combine}
 \begin{aligned}
 d_--ce+\rho_P W
 &=\frac{m+\mu W}{w}-ue\\
 &\ge\frac{\mu}{w}(Re-Td_-)-ue
 \ge\{\mu(z-u)-u\}e\ge0 .
 \end{aligned}
\end{equation}
Here \(R-Tu=w(z-u)\) and
\(\mu\ge y(1-y)/(1-2y)^2>y/(1-2y)=u/(z-u)\), with \(y=\epsilon_n\).
Hence we may include these factors in the first group. Replacing
\((a_1,d_1,p_1)\) by \((a_1+e,d_1+d_-,p_1-W)\) preserves
\eqref{reduce:bounds} and \(a_1\ge0\). The new \(p_1\) may be negative.

\subsection{Replacing right endpoints}

\begin{lemma}\label{reduce:replace}
Let the right endpoints of a nonempty collection of central variables
sum to \((A,-H,RA-M)\), where \(M\) is their total pole order.
Put \(h=TH-M\), and let \(p'=p_1+p_2\) for the groups just described,
after any additions in \eqref{reduce:combine}. If
\begin{equation}\label{reduce:test}
 p'\ge h,\qquad f\nu h-H>\Delta_P p',
\end{equation}
the sum of these endpoints and the two groups occurs in a product
of noncentral variables and members of \(\Gamma\).
In particular this holds whenever \(h\le p'\le RA+h\).
The analogous assertion for left endpoints follows by reflection.
\end{lemma}

\begin{proof}
Summing \eqref{remote:eq6} gives
\(f\nu h-H>\Delta_P(RA+h)\), so the indicated interval suffices.
For every \(t\le p'\), \eqref{reduce:test} gives
\[
 \rho_P t-H=f\nu(t-h)+f\nu h-H-\Delta_Pt>f\nu(t-h).
\]
If \(p_1\ge h\), keep group two. We have
\(d'=d_1-ca_1-H\ge\rho_P p_1-H>f\nu(p_1-h)\).
Realize \((0,d',Td'-(p_1-h))\) by
Corollary~\ref{trans:discount} at \(C_0\), or by \((V')^{d'}\)
for \(p_1=h\). Add the upper real label \((a_1,ca_1,Tca_1)\)
and the label of \((U')^A\). The resulting height is
\(Td_1-TH-p_1+h+RA=Td_1-p_1+RA-M\), as required.

If \(p_1<h\), put \(r=p'-h\), so \(0\le r<p_2\) and
\[
 d_1-ca_1+d_2-za_2-H\ge\rho_Pp'-H>f\nu r .
\]
Set \(a'=\min(g_1r,a_2)\). For \(r>0\), \eqref{reduce:bounds} gives
\(a'>g_1\nu_{X_1}r\). Apply Corollary~\ref{trans:discount} at
\((V',U,x)\), mutating \(U\) to \(W_2\). The outside variables
enter at \(C_2\), and the selected block \(W_2^{a'}x^{-r}\) has
label \((a',ca',Tca'-r)\) at \(C_0\). Use the unit for \(r=0\). Put
\[
 a''=a_1+a_2-a',\qquad d''=d_1+d_2-H-ca'.
\]
We have \(a''\ge0\), and \(ua'\le ug_1r\le f\nu r\) gives
\[
 d''-za''=d_1-ca_1+d_2-za_2-H+u(a_1-a')>0 .
\]
Add this primitive upper real label and that of \((U')^A\).
The height is \(T(d_1+d_2-H)-r+RA=T(d_1+d_2)-p'+RA-M\).
\end{proof}

\subsection{Opposite choices on a transverse line}

\begin{lemma}\label{reduce:exclude}
Consider a product of outside variables and members of \(\Gamma\).
Select one block of each outside variable other than a specified
central variable \(Y\) on the \(x,U\) transverse line, including the
possibility \(Y=O_0\). Suppose the selection includes the retained
blocks of a nonempty group of negative entries of total pole order
\(q>0\). If the two choices of endpoint of \(Y\) both give virtual
sum labels, at least one of the two members belongs to \(\Gamma\)
or occurs in a product with strictly smaller total central pole
order. The same conclusion holds for \(x,V\) and a nonempty group
of positive entries.
\end{lemma}

\begin{proof}
Write \((A,0,N)\) for the denominators of \(Y\). Its endpoints are
\[
 (-S,0,-N),\qquad (A,-H,RA-N),\qquad
 S=gN-A,\qquad H=fN-cA .
\]
Put \(s=RS-N\). Reflecting \eqref{entry:eq4}
and \eqref{poly:onegap} (larger slope \(1/u\)) gives
\begin{equation}\label{reduce:trans}
 A<g(1-\lambda)N,\qquad S>g\lambda N,\qquad H>uS .
\end{equation}
Thus \(s>0\) since \(X\lambda>3\). For \(Y\ne O_0\) we have
\(N\ge R-1\). Indeed the orders on the \(x,U\) line begin
\(0,1,R,X-1\) and increase on each parity by
\(N_{i+2}=(X-2)N_i-N_{i-2}\), with \(X\ge R\).

Denote the sum from the specified negative entries by
\((e,d_-,Re-q)\). By the mirror of \eqref{remote:eq4},
\[
 d_-\ge0,\qquad e-d_-/u>\rho_X q,\qquad m>\mu q .
\]
Put \(\gamma=\alpha/R\), \(y=\epsilon_n\).
By \eqref{poly:ab} and the bounds following it,
\(1>\gamma>1-\chi/X>3/5\).
Suppose both sums are outside \(\Gamma\). Their margins are below
\(J-1\le\alpha+\beta-1\) by Lemma~\ref{cost:bound}.
Each remaining block has nonnegative margin.

\smallskip
\noindent\emph{The case \(q\ge s\).}
We apply Lemma~\ref{reduce:replace} after reflection to the left
endpoint and just these negative entries. The test is
\begin{equation}\label{reduce:mirror}
 g\lambda s-S>(g\lambda-\rho_X)q .
\end{equation}
Since \(X\gamma(1-\gamma)=guzw\beta/R=fw\beta/T=1+\mu\)
and \(X\lambda(1-\lambda)=1\),
\[
 g\lambda-\rho_X=\frac{\mu}{R(\gamma+\lambda-1)} .
\]
The right endpoint has margin \(\beta(H+uA)-N\ge\beta-N\),
as \(H\) is a positive integer. Its sum label therefore gives
\(\mu q<\alpha+N-1\).

For \(Y\ne O_0\), use \(N\ge R-1\) and \(S>g\lambda N\) to get
\[
 \mu q<(1+\gamma)N,\qquad
 R(g\lambda s-S)=(X\lambda-1)RS-X\lambda N>X\lambda(X\lambda-2)N .
\]
For \(Y=O_0\) we have \(N=1,\ S=g,\ s=X-1\), whence
\(\mu q<\alpha\le X\gamma\) and
\(R(g\lambda s-S)=X(\lambda(X-1)-1)\).
For \eqref{reduce:mirror} it suffices to check, respectively,
\[
 \frac{X\lambda(X\lambda-2)(\gamma+\lambda-1)}{1+\gamma}>1,\qquad
 \frac{(\lambda(X-1)-1)(\gamma+\lambda-1)}{\gamma}>1 .
\]
Both ratios increase in \(X,\lambda,\gamma\), as \(\lambda<1\).
At the lower bounds \(5,18/25,3/5\) they equal \(144/125\) and \(376/375\),
respectively. The replacement removes \(Y\).

\smallskip
\noindent\emph{The case \(0<q<s\).}
Put \(i=\lfloor e-d_-/u\rfloor\). For \(gq\ge2\) we have
\(i\ge\lfloor gq/2\rfloor\ge gq/3\), since \(\rho_X>g/2\).
Hence \(R\lambda i>q\) by \(X\lambda>3\). This also holds for
\(g=q=1,\ i\ge1\).
When \(R\lambda i>q\), split off the primitive lower label \((e-i,d_-,R(e-i))\),
using \(e-i\ge d_-/u\ge0\). With the left endpoint the remainder
is \((i-S,0,Ri-N-q)\).
If \(i\ge S\), use \((U')^{i-S}x^{s-q}\). Otherwise put
\(F=S-i,\ M'=N+q-Ri<N\). For \(M'\le0\) use \(U^Fx^{-M'}\).
For \(M'>0\), \(X\lambda-1=X\lambda^2\) gives
\begin{equation}\label{reduce:pure}
 F-g\lambda M'=S-g\lambda N+g\lambda(R\lambda i-q)>0 .
\end{equation}
Hence \(R(1-\lambda)F>M'\). The reflected
Lemma~\ref{trans:fan} at \((F,-M')\) realizes \((-F,0,-M')\)
at cost \(M'\) by \eqref{trans:price}, decreasing the central pole order.

\smallskip
\noindent\emph{The exceptional rounding \(g=q=1,\ i=0\).}
Since \(0<e-d_-/u<1\), integrality gives \(d_-\ge1\).
As \(1<\chi=T/b<2\) and \(R=X\ge5\), we have \(b\ge2,\ c=fR/\chi\ge3\),
so \(1/u=b-1/z>b-1\) gives \(e\ge b\).
With the right endpoint the sum is
\[
 (e+A,d_--H,R(e+A)-N-1),\qquad
 e+A-N=e-S>(d_--H)/u
\]
by \eqref{reduce:trans}. If \(Y=O_0\), then \(A=0,\ N=1,\ H=f\).
As \(bf=P/\chi>5/2,\ y<1/10\), we have \(f/u=bf(1-y)>2\).
Thus \(e-2\ge0\) and \(e-2>(d_--f)/u\). Split off the primitive
lower label \((e-2,d_--f,R(e-2))\) and use the mirrored
Corollary~\ref{trans:discount} for \((2,0,2R-2)\), since \(2>2\lambda\).

Finally assume \(Y\ne O_0\). We claim \(e\ge S\). Otherwise
\(S\ge b+1\ge3\) and \(H>uS>ue>d_-\ge1\), so \(H\ge2\).
Here \(R=X,\ \chi=T/b\le2-1/b\) and
\(\alpha=X\gamma>X-\chi\ge3+1/b\). The margin bounds for the
left and right sum labels imply respectively
\[
 \alpha(S-1)-N+1<\beta<\alpha+S-1.
\]
Indeed the left endpoint contributes \(\alpha S-N\).
The right contributes \(\beta H+u\beta A-N\ge2\beta-S\),
using \(u\beta>1\) by \eqref{horizontal:beta} and \(S=N-A\).
Consequently \((\alpha-1)(S-2)<N<S/\lambda\).
Thus \(2(S-2)<7S/5\), giving \(S<20/3\) and
\(A=N-S<2S/5<8/3\), so \(A\le2\). Now \(S\ge b+1\) yields
\[
 \beta>\alpha(S-1)-N+1
 >(3+1/b)(S-1)-(S+2)+1\ge 2S-3\ge2b-1\ge T ,
\]
contradicting \(\beta<T\).

Now \(N\ge X-1>X\lambda-1=\lambda/(1-\lambda)\), so
\(N>\lambda(N+1)\). The mirrored Corollary~\ref{trans:discount}
realizes \((N,0,RN-N-1)\) without a central variable. The remaining
label \((e-S,d_--H,R(e-S))\) is primitive lower real.
This removes \(Y\). Reflection proves the other case.
\end{proof}

\section{The first positive entry}\label{sec:near}

Keep \(1<\chi<2\) and one central variable. Use
\[
 s=1/\chi,\quad r=1-s,\quad I=1/P,\quad q=1/X,\quad
 y=\epsilon_n,\quad j=s(1-y)=z/(fR),\quad \omega=w/T,\quad a_P=1/\nu .
\]
Then \(C=P+X-PXsr\), \(1/2<j<s<\min(\nu,\lambda)\) and
\(n=PXs^2\ge12\) by Sections~\ref{sec:remote} and~\ref{sec:horizontal}.
For the right block of the central variable
with denominator \((A,D,M)\), write
\[
 (A,-H,RA-M),\quad H=fM-cA-D,\qquad h=TH-M,\quad G=h-RH/c .
\]
By \eqref{entry:eq4}, \eqref{remote:tangent} and the mirror
\((T-R/z)H>M\) of \eqref{flip:K},
\begin{equation}\label{near:basic}
 RA<M/\lambda,\qquad D<f(1-\nu)M,\qquad
 0<H<fjh,\quad G>yh,\quad h>M/(Pj-1).
\end{equation}
Indeed \(h>(R/z)H=H/(fj)\), so \(RH/c<(1-y)h\) and \(h+M<Pjh\).

For a nonempty group entering at \(C_1\), write \((a,d,Td-p)\)
for the sum of the retained labels and \(p>0\) for the actual total
pole order. Put \(D_+=d-ca,\ D_1=Ps-1,\ \varepsilon=\nu_{X_1}\).
As \(R_1=RD_1,\ X_1=XD_1^2=nP(1-\chi/P)^2>108/5\), we have
\(\varepsilon>19/20\). By \eqref{reduce:groupcost},
\begin{equation}\label{near:tangent}
 p>RD_1\varepsilon a,\qquad
 D_+>fp\left(1-\frac{1}{(P-\chi)\varepsilon}\right)
 >f(1-\omega)p>f(1-\chi/P)p.
\end{equation}
If \(a=0\), each entry at \(C_1\) has denominators
\((0,D_i,p_i)\) with \(D_i<f(1-\nu)p_i\) by \eqref{entry:eq4}.
Thus \(d=\sum_i(fp_i-D_i)>f\nu p\).

By Corollary~\ref{trans:discount}, words with no central variable
realize the two axes
\begin{equation}\label{near:axes}
 \begin{aligned}
 (i,0,Ri-l_-),&\qquad 0\le l_-\le\lfloor i/(g\lambda)\rfloor,\\
 (0,d',Td'-l_+),&\qquad 0\le l_+\le\lfloor d'/(f\nu)\rfloor .
 \end{aligned}
\end{equation}
Here \(i,d'\) and the savings \(l_\pm\) are nonnegative integers.
The strict bounds of the corollary hold for positive savings by
irrationality of \(\lambda,\nu\). Zero savings use \((U')^i,(V')^{d'}\).
We may include primitive real labels and nonnegative powers of \(x\).
If the sum is virtual it is ordinary by Proposition~\ref{remote:restore}
or, in the absence of outside variables, Proposition~\ref{cost:line}.

For \(A,t\in\mathbb N,\ Y\in\mathbb Z_{>0},\ a'\in\mathbb Z\)
consider \((A+a',Y,RA+TY+t)\). Choose \(\sigma\in\{c,z\}\) and put
\[
 i=\lfloor Y/\sigma\rfloor,\quad B=a'-i,\quad
 d_*=Y-\lceil\sigma i\rceil,\quad L=RB-t .
\]
If \(B\le0\) then \(Y\ge za'\), so take the upper real label
\((a',Y,TY)\) and \((U')^Ax^t\). For \(B>0\) take the upper label
\((i,\lceil\sigma i\rceil,T\lceil\sigma i\rceil)\)
and axes of lengths \(A+B,d_*\), where \(0\le d_*<\sigma\).
The excess height is \(R(A+B)+TY-(RA+TY+t)=L\).
For \(L\le0\) multiply by \(x^{-L}\). For \(L>0\) it suffices that
\begin{equation}\label{near:split}
 \left\lfloor (A+B)/(g\lambda)\right\rfloor + d_* /(f\nu)\ge L .
\end{equation}
Indeed one may round down the second term since \(L\) is integral,
then split the saving \(L=l_-+l_+\) within \eqref{near:axes}.

\subsection{Pole order below \texorpdfstring{\(h\)}{h}}\label{near:short}
Suppose \(0<p<h\). Add a primitive upper label \((a_0,d_0,Td_0)\),
\(d_0\ge\max(za_0,0)\), possibly the unit. Suppose the sum
\[
 (A+a+a_0,Y',RA+TY'+t_0),\qquad
 Y'=d+d_0-H,\qquad t_0=h-p,
\]
is virtual.

If \(a_0\ge0\) and \(Td_0-Ra_0\ge M\), delete the positive entries.
The remaining faces are \(Td_0-Ra_0-M\ge0,\ RA+h>0\), the height
is at least \(R(A+a_0)\), and the margin exceeds \(\mu M\).
This reduces the problem to a central variable and an upper factor.
The predecessor is ordinary by effectivity if real, and by the
purely central case in Section~\ref{thin:pure} if virtual. That case
uses only endpoint changes and transverse products. On restoration,
nonzero corrections stay nonzero by Lemma~\ref{cost:support}, so
Propositions~\ref{cost:corrections} and~\ref{remote:restore} apply.

Otherwise set \(a_c=[a_0]_+\), \(\eta=H+ua_c\).
Using \(Tz-R=R(Pj-1)\) and \(d_0\ge\max(za_0,0)\) gives
\[
 Ra_c<M/(Pj-1)<h,\quad
 G_*:=h-R\eta/c>y(h-Ra_c)>0,\quad
 Y'\ge c(a+a_0)+D_+-\eta .
\]
For \(a=0\) use axes of lengths \(A+a_0,Y'\), positive by
virtuality. The required saving is \(l=Ra_0+p-h\).
If \(l\le0\) add \(x^{-l}\). Otherwise
\[
 Y'>f\nu p+za_0-fjh=f\nu p-fj(h-Ra_0)>f\nu l ,
\]
since \(j<s<\nu\), and \eqref{near:axes} suffices.

For \(a\ge1\) apply \eqref{near:split} with
\((a',Y,t,\sigma)=(a+a_0,Y',t_0,c)\). Assume \(B,L>0\).
Then \(Rd_*/c-L\ge G_*+RD_+/c-p\). As \(d_*<c\) and \(s<\nu\),
\[
 d_* /(f\nu)-L>RD_+/c-p-(c/f)(\chi-a_P).
\]
By \eqref{near:tangent}, \(p>(c/f)(P-\chi)\varepsilon\) and
\(RD_+/c-p>(\chi-1-\chi/((P-\chi)\varepsilon))p\).
As \(\chi>a_P\), this exceeds \((c/f)(\chi-a_P)\) provided
\((P-\chi)\varepsilon(\chi-1)>2\chi-a_P\).
Using \(a_P-a_P^2/P=1\) gives
\((\chi-a_P)(P-\chi-a_P)=P(P-C)/n\).
Also \(1-\varepsilon=P/(n(P-\chi)^2\varepsilon)\), whence
\[
 (P-\chi)\varepsilon(\chi-1)-2\chi+a_P
 =\frac{P}{n}\left[(P-C)\left(1-\frac1{P-\chi-a_P}\right)
                   -\frac{\chi-1}{(P-\chi)\varepsilon}\right].
\]
The bracket exceeds \(3/4-20/57>0\) since \(P-C\ge2\),
\(P-\chi>3,\ a_P<7/5,\ \varepsilon>19/20\). Thus \(l_+=L\) works.

\subsection{Pole order above \texorpdfstring{\(RA+h\)}{RA+h}}\label{near:long}
Suppose \(p>RA+h\). Include any retained negative entries and one
primitive factor from the lower or upper real fan, possibly the unit.
Assume the full sum is virtual. Set aside an upper factor, or include
a lower factor in the negative group. Write \((e,v_0,Re-Q)\) for the
resulting negative group, where \(Q\) counts only outside pole orders.
Define
\[
 W=Re-Tv_0-Q,\quad p_*=p-W,\quad t_0=h-p_*,\quad
 Y'=d+v_0-H .
\]
Assume \(0\le p_*<h\). Here \(p_*\) is the net order, while \(p\)
counts the positive entries alone. Since \(sr>I\), we have
\(1-\chi/P>s>j\), so \eqref{near:tangent} gives \(d>fjp>H\).
Thus \(Y'>0\) by \(v_0\ge0\) if the upper factor was set aside,
and by virtuality otherwise.
For \(a=0\), \(d-H>f\nu(p-h)\). Use the upper axis of length \(d-H\)
with saving \(p-h\), multiply by \((U')^A\), and keep the original
negative entries and real factor.

For \(a\ge1\) put
\[
 \delta=\max\left(\frac1{g\alpha-1},\frac{(T-R/c)u}{R-Tu}\right),
 \qquad K=\chi\left(1-\frac1{(P-\chi)\varepsilon}\right)-1-\delta .
\]
We claim
\begin{equation}\label{near:neg}
 Q+(T-R/c)v_0\le\delta W,\qquad K>0 .
\end{equation}
We check the first inequality termwise. For a summand with \(v_0<0\) the first inequality follows from
\(Q=0,\ W\ge0\). Otherwise \(0\le v_0\le ue\) and
\(Q\le(e-v_0/u)R/(g\alpha)\) by the reflected \eqref{remote:eq4}
or the lower fan. For \(e=0\) all terms vanish. For \(e>0\) raise
\(Q\) to this bound, increasing the left side and decreasing \(W\).
The difference is affine in \(v_0\). At \(v_0=0,ue\) we have \(W>0\)
and the two ratios to \(W\) are exactly those defining \(\delta\).
Moreover \(m=\beta(ue-v_0)-Q=\mu Q\) at both endpoints since
\(gu\alpha\beta/R=1+\mu\). By \eqref{reduce:combine},
\(v_0-ce+\rho_PW\ge[\mu(z-u)-u]e>0\). Multiplying by \(R/c\) gives
\[
 Q+(T-R/c)v_0<[\chi(1-\omega)-1]W .
\]
Thus \(\delta<\chi(1-\omega)-1\), giving \(K>0\) by \eqref{near:tangent}.

Before restoring the upper factor the label is
\((A+a+e,Y',RA+TY'+t_0)\). Apply \eqref{near:split} with
\((a',Y,t,\sigma)=(a+e,Y',t_0,c)\). For \(B,L>0\), \eqref{near:neg} gives
\[
 Rd_*/c-L=G+RD_+/c-p-Q-(T-R/c)v_0>G+Kp+\delta p_*>0.
\]
Thus \(L<R\). Either of the following inequalities will suffice,
\begin{align}
 gG+g\lfloor(A+B)/(g\lambda)\rfloor
    &\ge X(1-s/\nu-KD_1\varepsilon),\label{near:first}\\
 gG+g\delta p_*&\ge g(\nu/s-1)L.\label{near:second}
\end{align}
Indeed, \eqref{near:first} gives \eqref{near:split} by
\(p>RD_1\varepsilon\) and \((R/c-1/(f\nu))d_*<R(1-s/\nu)\).
Under \eqref{near:second}, \(Rd_*/c>(\nu/s)L\), so the upper
axis suffices. Restore any upper factor before taking the full sum.

\subsection{A uniform estimate}
We prove
\begin{equation}\label{near:uniform}
 X(1-s/\nu-KD_1\varepsilon)<b_0:=1+2r<2 .
\end{equation}
Since \(sr-I=q(1-CI)\) and \(C\le3\), we have
\(0<q\le q_0:=(sr-I)/(1-3I)<1/4\).
For fixed \(P,s\) vary \(q\) over \([0,q_0]\).
The bound \(s>1/2\) gives \(Z=Iq/s^2\le I(1-4I)/(1-3I)\le1/9\)
by \((1-6I)^2\ge0\). Write \(j=s(1+\sqrt{1-4Z})/2\).
From \(\alpha/R=(j-q)/(2j-s)\) and \(Tu/R=q/j\),
\[
 \delta\le\max(D_a,D_b),\quad
 D_a=\frac{sq}{s-q(1+s)},\quad
 D_b=\frac{(1-I/s)q}{s(1-Z-Z^2-3Z^3)-q}.
\]
Indeed the first entry is \((2j-s)q/[j-q-(2j-s)q]\),
nondecreasing in \(j\) since \(s>2q\). Take \(j=s\).
For the second, \((1-I/s)q/(j-q)\), put \(w_0=Z+Z^2+3Z^3\).
Then \(w_0<1/4\) and \(w_0(1-w_0)-Z=Z^3(1-7Z-6Z^2-9Z^3)\ge0\),
so \(j\ge s(1-w_0)\). Both displayed denominators are positive
since \(s>1/2,\ q<1/4\).

At the given parameters, \(D_1=s(P-\chi)\) gives
\(KD_1\varepsilon=D_1\varepsilon(1/s-1-\delta)-1\).
Since \(2-s/\nu-b_0q>0\) and
\(\varepsilon^{-1}=1+q/(D_1^2\varepsilon^2)\le1+6q/(5D_1^2)\),
it suffices to prove, for \(D_\bullet=D_a,D_b\),
\[
 U(q)=D_1(1/s-1-D_\bullet)-(2-s/\nu-b_0q)(1+6q/(5D_1^2))>0 .
\]
Expanding the reciprocals in \(D_a,D_b\) as geometric series gives nonnegative
coefficients. The \(q^2\) coefficients give \(D_a''\ge2(1+s)/s\)
and \(D_b''\ge2(s-I)/s^3>8/5\), since \((s-I)/s^3\) decreases up
to \(s=1\). Thus \(D_1>3/2,\ b_0<2\) give
\(U''\le-8D_1/5+12b_0/(5D_1^2)<0\).
At zero we have \(U(0)=(\nu-s)(\nu s+\nu-1)/(sI)>0\),
since \(\nu>s>1/2\) and \(3\nu/2>1\).
At \(q_0\) the two positive coefficient tests below give \(U(q_0)/q_0>0\).
This proves \eqref{near:uniform}.

If \(A=0\), then \(G>((P-\chi)\nu-1)M>1\).
For \(g=1\) there is also at least one unit of saving on the lower
axis. Hence \eqref{near:first} holds. If \(A\ge1\) and
\(A+1\ge g\lambda\), the lower axis gives
\(g\lfloor(A+B)/(g\lambda)\rfloor\ge2\), including when \(g=1\).
It remains to consider
\[
 A\ge1,\qquad A+1<g\lambda,\qquad g\ge3 .
\]
Then \(M>R\lambda A>RA-1\) by \(Rg\lambda(1-\lambda)=1\).
Thus \(M\ge RA\).

After \(x,U\), the newest denominator is \((1,0,R)\). The three
column values of \(RA-M\) are \(0,0,-1\), with \(-1\) on \(x\).
They persist until the next mutation of \(x\), which makes its value
positive. After normalizing each column as in Lemma~\ref{entry:den},
the new value stays positive and largest, since each update takes
more than twice the latest value minus the old one. This contradicts
\(M\ge RA\). Hence this path alternates in \(V,U\) after \(x,U\),
with \(M=RA\). Starting with \(x,V\) instead gives \(TD\ge M\).

\subsection{The case \texorpdfstring{\(TD\ge M\)}{TD at least M}}
Put
\[
 \xi=RA/M,\quad \eta=TD/M,\quad Y=PXr^2,\quad
 D_v=(P-1/s)(1-I)-1,\quad J_v=\frac{I(D_1+2q_0)}{rD_v}.
\]
The coefficient comparisons at the end of this section give
\begin{equation}\label{near:root}
 D_v>0,\qquad J_v(1-J_v)>Iq_0/r^2 .
\end{equation}
Thus \(1/Y=Iq/r^2\le Iq_0/r^2<1/4\) and
\[
 \nu_Y=\frac{1+\sqrt{1-4Iq/r^2}}2>J_v
 \ \ge\ \frac{I(D_1+2q)}{rD_v}.
\]

By \eqref{entry:binary}, the point lies in the convex region
\(\xi+\eta+\sqrt{\mathcal D(\xi,\eta)}<2\), since the square root
is a norm. Its right boundary \(\xi=\varphi(\eta)\) is concave
and is the smaller root in \(\xi\) of
\[
 1-\xi-\eta+q\xi^2+s\xi\eta+I\eta^2=0 ,
\]
since the left side at \(\xi=2-\eta\) is \(-\mathcal D/4<0\).
By \eqref{remote:tangent}, \(\varphi(0)=1/\lambda\) and
\[
 \varphi'(0)=-\frac{1-s/\lambda}{\sqrt{1-4q}}<-\frac1{Ps}.
\]
At \(\eta=1\) the equation is \(q\xi^2-r\xi+I=0\), with smaller
root \(\xi_0=I/(r\nu_Y)\). Thus for \(\eta\ge1\),
\[
 \xi+\eta/(Ps)\le\xi_0+1/(Ps),\qquad \xi\le\xi_0 .
\]
Since \(TH/M=P-Ps\xi-\eta\), we obtain
\[
 G/M=(1-I/s)(P-Ps\xi-\eta)-1
 \ \ge\ D_v-D_1\xi_0>2q\xi_0 .
\]
As \(A\ge1\), \(gM=XA/\xi\ge X/\xi_0\), whence \(gG>2\).
This proves \eqref{near:first} by \eqref{near:uniform}.

\subsection{Alternating columns}
It remains to consider the path starting with \(x,U\) and continuing
alternately in \(V,U\). Here \(M=RA\). Write
\[
 \begin{gathered}
 d_1=gT,\quad m_1=d_1-b=d_1r,\quad m_2=fR-c=fRr,\qquad
 m_1m_2=Y,\\
 J_0=P-C,\quad F=J_0/s,\quad J_*=(s-I)/(sr).
 \end{gathered}
\]
In particular \(Y\ge5\) by integrality and \eqref{near:root}.
Substituting \(H=m_2A-D\) gives
\begin{equation}\label{near:alt}
 gG=\bigl(XPr(1-I/s)-X\bigr)A-d_1(1-I/s)D=FA-J_*m_1D .
\end{equation}

Starting with the original \(V\) and the first mutation of \(U\),
the pairs \((A,D)\) are
\[
 Z_0=(0,-1),\quad Z_1=(1,0),\quad Z_2=(m_1,1),\quad
 Z_3=(Y-1,m_2),\quad Z_4=(m_1(Y-2),Y-1).
\]
Indeed Lemma~\ref{entry:den} gives \(Z_{i+1}+Z_{i-1}=m_1 Z_i\)
for odd \(i\) and \(m_2 Z_i\) for even \(i\), as the two active
entries have absolute values \(m_1,m_2\) after mutation of \(x\).
Hence \(Z_{i+4}=(Y-2)Z_{i+2}-Z_i\). Since \(Y\ge5\), the first coordinates increase
on each parity class, so \(A\ge Y-2\) for \(i\ge3\).

At \(Z_1\), \(gG=F\ge2/s>2\). For \(i\ge3\), take \(\xi=1\)
in \eqref{entry:binary}. Then \(\eta<1\) and \(I\eta^2-r\eta+q>0\).
At \(\eta=1\) the polynomial is negative by positive definiteness
of \(\mathcal D\). Thus \(\eta<q/(r\nu_Y)\), or
\(m_1D/A=Xr\eta<1/\nu_Y\).
Using \(X=(P-C)/(Psr-1)\) and \(Y\nu_Y(1-\nu_Y)=1\), we obtain
\begin{align*}
 s(F-J_*/\nu_Y)(Y\nu_YJ_*/F-1)
 &=s\frac{YJ_*(F-J_*)-F^2}{F}\\
 &=1+\frac{I(r-I)+(3-C)Is}{sr-I}>1+I,\\
 \frac{F}{J_*}-1
 &\ge\frac{sr-I+(r-I)^2}{I(s-I)}>sr-I .
\end{align*}
The second line uses \(r>sr>I\). In the third line the discarded
term in the numerator is \((3-C)Ir\ge0\). Since \(J_*/\nu_Y<Y\nu_YJ_*\),
both factors in the first product are positive. Also
\(Y\nu_YJ_*/F-1<(Y-2)J_*/F\) by \(F>J_*\) and
\(Y(1-\nu_Y)>1\). Consequently
\[
 s gG>sA(F-J_*/\nu_Y)>
 \frac{A(1+I)F}{(Y-2)J_*}\ge(1+I)F/J_*>
 1+sr>s b_0 ,
\]
since \(s b_0=1+sr-r^2\). This proves \eqref{near:first} for every \(i\ge3\).

\subsection{The second alternating column}
For \((A,D,M)=(m_1,1,Rm_1)\), set
\(\kappa=(P-1)m_1-d_1\). Then \(H=Y-1\), and
\(Y-PXr+X=C-P=-J_0\) gives
\[
 h=T(Y-1)-Rm_1=R\kappa-(J_0+1)T .
\]
By \eqref{near:alt},
\[
 gG=d_1(J_0r/s-1+I/s)
 =\frac{(P-1)\kappa+((3-C)P-1)m_1}{Ps}.
\]
The integer \(L\) satisfies
\[
 0<L=R(B-\kappa)+(J_0+1)T+p_*<R .
\]
Thus \(1\le B\le\kappa\), since \(p_*\ge0\), and
\(p_*\ge L-(J_0+1)T\). If \(C\le2\), then
\(gG\ge2(1-I)/s>b_0\) since \(s(3-2s)\le9/8\).
This proves \eqref{near:first} in that case.

Suppose \(C=3\), so \(J_0=P-3\) and \(q=q_0\). Put
\[
 H_*=\frac{1-I/s}{s-q},\qquad
 \Pi=\frac{J_0I}{s(s+\nu-1)}-H_* .
\]
The second term in the maximum defining \(\delta\) and
\(Tu/R=q/j\) give
\[
 X\delta\ge\frac{1-I/s}{j-q}>H_*,\qquad
 X(\nu/s-1)=\frac{J_0I}{s(s+\nu-1)} .
\]
The equality uses \(sr-I=(\nu-s)(s+\nu-1)\).
Keeping the \(p_*\) term of \eqref{near:second}, we obtain
\[
 \begin{aligned}
 gG+g\delta p_*-g(\nu/s-1)L
 &\ge gG+gqH_*(L-(J_0+1)T)-gq(H_*+\Pi)L\\
 &=d_1[J_0r/s-1+I/s-H_*(J_0+1)q]-gLq\Pi .
 \end{aligned}
\]
We verify \(\Pi>0\) below. As \(L\le R-1\) and \(g\ge3\), we have
\(gLq\le1-3q\). The bounds \(m_1,\kappa\ge1\) imply
\[
 1/d_1\le D_*:=\min\{r,(P-1)r-1\}.
\]
After division by \(d_1\) it thus suffices to show
\begin{equation}\label{near:congr}
 J_0r/s-1+I/s-H_*(J_0+1)q-D_*\Pi(1-3q)>0.
\end{equation}
Put \(s_0=1-1/(P-2)\). For \(s\le s_0\) take \(D_*=r\), and
for \(s\ge s_0\) take \(D_*=(P-1)r-1\). We have \(1/2<s_0<\nu\)
since \(P\ge5\) and \((P-2)(1-\nu)<1\), the latter equivalent to
\(2\nu>1\) using \(I=\nu(1-\nu)\).

\subsection{Coefficient comparisons}
In the seven tests take \(q=q_0,\ C=3,\ I=\nu(1-\nu)\)
and \(P=1/I\). For \(a'<s<b'\) use
\[
 s=\frac{a'+b'k}{1+k},\qquad
 \nu=\frac{1809+2500l}{2500(1+l)},\qquad k,l>0 .
\]
Here \(\nu\ge\nu_5>1809/2500\). Use \((a',b')=(1/2,\nu)\)
except for \eqref{near:congr}, where we split at
\(s_0=(1-3I)/(1-2I)\). Reduce each function to coprime polynomials
in \(s,\nu\). Up to a positive constant, clear denominators in each polynomial by \((h_c(1+k))^{\deg_s}\),
with \(h_c=1-2I>0\) at the split and \(h_c=1\) otherwise, then
by \((2500(1+l))^{\deg_\nu}\) using the new degree in \(\nu\).
The table records nonzero coefficient counts and the sign common
to numerator and denominator (\hyperref[cert:positive]{\texttt{positive}}, Appendix~\ref{sec:cert}).
\[
\begin{array}{lrrc}
 \text{Function} & \text{Numerator}&\text{Denominator}&\text{Sign}\\ \hline
 \Pi &9&30&+\\
 \text{Left side of \eqref{near:congr}, left interval}&66&60&+\\
 \text{Left side of \eqref{near:congr}, right interval}&65&75&+\\
 D_v&10&6&-\\
 J_v(1-J_v)-Iq_0/r^2&78&72&+\\
 U(q_0)/q_0\ \text{with }D_a&125&104&+\\
 U(q_0)/q_0\ \text{with }D_b&297&264&+
\end{array}
\]
At \(s=s_0\) take \(k=0\) on the right interval. The numerator
and denominator have bidegrees \((4,12)\) and \((4,14)\), with all
\(65\) and \(75\) coefficients positive, including the \(k^0\) rows.

\section{Entries at distance at least two}\label{sec:far}

Keep the central variable of denominator \((A,D,M)\) and the parameters
of Sections~\ref{sec:reduce}--\ref{sec:near}. We use
\[
 J_x=1/X,\quad e=1-\lambda,\quad U_0=1-\omega=\beta/T,\qquad
 W=j(Ps-1)\varepsilon-\omega J_x .
\]
Since \(C=P+X-PXsr\le3\) and \(j=s\nu_n\), we have
\[
 sr\ge I+J_x-3IJ_x,\quad j(s-j)=IJ_x,\quad
 \tfrac12<j<s<\min(\lambda,\nu),\quad
 \omega=\frac{I-s+j}{2j-s}<I/s
\]
by Lemma~\ref{horizontal:parameters} and \eqref{near:tangent}.
Thus \(W>(1/2)(3/2)(19/20)-2/25>0\).

We shall use a bound in both orientations. With \(l=J_x/j,\ q=I/j\)
as in \eqref{horizontal:max}, put
\(\Delta_\lambda=\lambda(1-q)-j\). Then
\begin{equation}\label{far:gap}
 \frac{\Delta_\lambda}{qj}>\frac{l^2}{2\lambda-1}.
\end{equation}
Indeed \(t=j/(1-q)\) lies in \((1/2,\lambda)\) by
\eqref{horizontal:theta}. Factoring
\(t(1-t)-J_x=(\lambda-t)(\lambda+t-1)\) and using \(j\le j_m\) gives
\[
 \frac{\Delta_\lambda}{qj}
 =\frac{(1-q)(1-l+lq)-j}{q(1-q)(\lambda+t-1)}
 \ge\frac{l^2(1-lq+lq^2)}{(1-lq+l^2q^2)(\lambda+t-1)} .
\]
This gives \eqref{far:gap} since \(lq^2>l^2q^2\)
and \(\lambda+t-1<2\lambda-1\).

Write the right endpoint as \((A,-H,RA-M)\) with
\(H=fM-cA-D<fjh\), \(h=TH-M\), by \eqref{near:basic}.
For any entry at \(C_i,\ i\ge2\), Lemma~\ref{reduce:groups} gives
the retained label \((a_Y,d_Y,Td_Y-p_Y)\) with
\begin{equation}\label{far:entry}
 a_Y>g_1\varepsilon p_Y,\qquad d_Y-za_Y>\rho_P p_Y .
\end{equation}
\subsection{Two transverse fans}
\begin{lemma}\label{far:large}
Suppose \(a,d,p\) are integers satisfying
\[
 0\le p<h,\qquad d-za\ge fU_0 p,\qquad M\ge XW+1/f .
\]
If the sum of \((a,d,Td-p)\) and the right endpoint is virtual,
it is realized by a word with no central variable.
\end{lemma}
\begin{proof}
Set
\[
 H_0=P(1-s/\lambda)-1,\quad G_0=jH_0-I(H_0+1),\qquad G=jh-H/f .
\]
The two bounds we need are
\begin{equation}\label{far:two}
 G_0>0,\qquad U_0-j>\nu J_x/\lambda .
\end{equation}
Substitute \(s=j+qJ_x,\ I=qj,\ J_x=\lambda e\) and
\(U_0=(j-I)/(2j-s)\). Then
\[
 IG_0=(1-qe)j\Delta_\lambda/\lambda,\qquad
 (2j-s)(U_0-j-e)=j\Delta_\lambda+qe^2(\lambda-j).
\]
Both are positive by \eqref{far:gap}. Thus
\(H_0>I/(j-I)\) and \(U_0-j>e>\nu J_x/\lambda\).

Put \(\xi=RA/M,\ \eta=TD/M\). By \eqref{remote:tangent},
\(\xi+(1-s/\lambda)\eta/(2\lambda-1)<1/\lambda\).
Substituting the resulting upper bound on \(\eta\) into
\(h/M=P(1-s\xi-I\eta)-1\) and
\(G/M=(Pj-1)(1-s\xi-I\eta)-j\) gives
\begin{equation}\label{far:slack}
 \begin{aligned}
 h&>MH_0,\qquad G>MG_0+k_0(M/\lambda-RA),\\
 k_0&=(j-I)\left(Ps-\frac{\lambda(2\lambda-1)}{\lambda-s}\right)>e .
 \end{aligned}
\end{equation}
Indeed \((\lambda-s)(s-e)=sr-J_x\ge I(1-3J_x)\) and
\(1-3J_x=\lambda(2\lambda-1)+e^2\). Hence
\(s-I\lambda(2\lambda-1)/(\lambda-s)
\ge e+(s-e)e^2/(1-3J_x)>e\), and \(Pj-1>1\).

Use \eqref{near:split} with \(a'=a,\ Y=d-H>0,\ t=h-p>0,\ \sigma=z\).
For \(B=a-i>0,\ L=RB-t>0\), we have
\[
 z>Y-zi=d-za-H+zB\ge f[jL+G+(U_0-j)p]
\]
since \(z=fRj\). Thus \(L\le R-1\) and \(d_*>Y-zi-1\).
As \(j<\nu\), \eqref{near:split} follows from
\begin{equation}\label{far:floor}
 G+\nu\left\lfloor\frac{A+B}{g\lambda}\right\rfloor+(U_0-j)p
 \ge (R-1)(\nu-j)+1/f .
\end{equation}
Use \(\lfloor x\rfloor>x-1\), \(RB=h-p+L\) and
\eqref{far:slack}. The left side of \eqref{far:floor} exceeds
\[
 \begin{aligned}
 &G+\nu A/(g\lambda)+\nu J_x(MH_0-p)/\lambda-\nu+(U_0-j)p\\
 &\quad\ge (M/X)\big[XG_0+(\nu/\lambda)(1/\lambda+H_0)\big]-\nu ,
 \end{aligned}
\]
since the discarded terms are
\((k_0-\nu e)(M/\lambda-RA)\) and \((U_0-j-\nu e)p\), both
nonnegative. As \(M/X>W\), it suffices to check
\begin{equation}\label{far:scalar}
 W\big[XG_0+(\nu/\lambda)(1/\lambda+H_0)\big]
 \ge X(\nu-j)/g+j+1/f .
\end{equation}
We use \eqref{far:floor} directly for eight exceptional tuples.

In \hyperref[cert:scalar_proof]{\texttt{scalar\_proof}} of Appendix~\ref{sec:cert} put
\[
 a_c=j-I/\nu,\qquad
 C_1=((1-I)j-I)/\lambda+I-I^2/j,\qquad W_c=IW .
\]
Since \(s=j+IJ_x/j,\ \nu(1-\nu)=I,\ \lambda e=J_x\),
\[
 \begin{aligned}
 a_c(\nu-j)-I\lambda G_0
 &=j-j^2-I-(j-I)(\lambda-s)+I\lambda j\\
 &=e[(1-I)j-I]+IJ_x-I^2J_x/j=J_xC_1 .
 \end{aligned}
\]
Thus \eqref{far:scalar} multiplied by \(I\) becomes
\begin{equation}\label{far:box}
 \left(W_c-\frac{I^2\lambda}{ga_c}\right)\frac{G_0}{J_x}
 +W_c\frac{\nu}{\lambda}(1/\lambda+H_0)
 \ge I\left(j+1/f+\frac{C_1}{ga_c}\right).
\end{equation}
Here \(a_c,C_1>0\) since \(j>1/2,\ \nu>18/25,\ I\le1/5\).
The left side increases with \(g\) and the right side decreases
with \(g,f\). We test \eqref{far:box} and nonnegativity of the
coefficient of \(G_0/J_x\) at \(f=1\) and the least indicated \(g\).
\[
\begin{array}{c|c|c|r|r}
 I & J_x &g\ \mathrm{at\ least}& \mathrm{verified}&\mathrm{excluded}\\ \hline
 [0,1/7]&[0,1/5]&1&102&22\\
 1/6 &[0,1/7]&1&964&474\\
 1/5 &[0,1/10]&10&629&254
\end{array}
\]
The range of \(s\) is \([1/2,1]\), shortened
to \([1/2,4/5]\) in the last two rows by \(s<\nu\). The upper bounds
on \(J_x\) follow from \((P-4)(X-4)>4\) and \(X\ge g\).
Exclude boxes violating
\[
 sr\ge I+J_x-3IJ_x,\qquad (2s-1)^2\ge IJ_x,\qquad s^2\ge12IJ_x .
\]
For the middle bound, \(PX(2s-1)^2=(2b-gT)(2c-fR)\) is a positive
integer. On the remaining boxes use
\(2j=s+\sqrt{s^2-4IJ_x}\), \(9s/10<j\le s\).
Enclose radicals as in Appendix~\ref{sec:cert} with scale \(10^{15}\),
clamping negative lower radicand bounds to zero.
Use \(\omega<2I\) and its quotient formula when \(2j-s\) has
positive lower bound. Bound \(W_c\) below by
\[
 W_c=j(s-I)\varepsilon-I\omega J_x,\quad
 1/X_1=I^2J_x/(s-I)^2,\qquad\varepsilon>19/20.
\]
For \(G_0/J_x\) use the nonnegative part of the lower bound for
\(IG_0=(j-I)(1-s/\lambda)-Ij\), divided by the upper bound for
\(IJ_x\). For \(H_0\) take the better lower bound from
\((1-s/\lambda)/I-1\) and \(I/(j-I)\), discarding the former when
the numerator bound is negative. All divisors have strictly positive
lower bounds or are positive upper endpoints. Bisect undecided boxes
along the longest side in coordinates \(3I,2J_x,s\).
The greatest depths of verified boxes are \(16,21,18\) in the three rows.

Only \(P=5,\ g<10\) remains. Enumerate \(1\le g\le9,\ f\in\{1,5\}\),
\(T=5/f\), and integers \(gT/2<b<gT\) with
\(s=b/(gT),\ sr>1/5\).
For each of the 56 triples the same test proves \eqref{far:box}
on \(0\le J_x\le1/500\). For \(9\le X=gR\le500\) retain \(fRs\)
integral. Of the 776 choices, 768 are excluded or satisfy
\eqref{far:box} directly.
The remaining \((X,g,f,b,R)\) are
\[
\begin{array}{rrrrr@{\qquad}rrrrr}
10&1&1&3&10&15&1&1&3&15\\
20&1&1&3&20&10&2&1&6&5\\
40&2&1&7&20&18&3&1&10&6\\
40&4&1&14&10&250&5&1&18&50 .
\end{array}
\]
Let \(D_*=(R-1)(\nu-j)+1/f\). If
\(A+B\ge g\lambda\lceil D_*/\nu\rceil\), the floor term alone
suffices in \eqref{far:floor}. For all remaining \(A\ge0,B\ge1\)
we have
\[
 M\ge\max(\lceil XW+1/f\rceil,\lceil R\lambda A\rceil),\qquad
 p\ge\max(0,H_0M+1-RB)
\]
by \(L\ge1\) and \eqref{far:slack}. Substitute these bounds for
\(p,M\) in \eqref{far:floor}, using the nonnegative part of the lower
bound on \(M/\lambda-RA\) in \eqref{far:slack}. This suffices since
\(G_0,k_0,U_0-j>0\). In all eight cases the lower bound on \(\lambda\)
exceeds \(s\). Rounding the cutoff on \(A+B\) outwards gives
\(149\) pairs, all with strict excess in \eqref{far:floor}.
\end{proof}

Suppose \(0<p<h\) and add an upper real CM \((a_0,d_0,Td_0)\)
to the positive entries, giving totals \(a,d\).
Then \(d-za>\rho_Pp\) by \eqref{remote:eq4}. For a single
entry \(Y\) at distance at least two, \(d+D<f(M+p)\) implies
\begin{equation}\label{far:small}
 M\ge d/f+D/f-p+1/f>XWp+1/f\ge XW+1/f .
\end{equation}
Indeed \(d\ge d_Y>zg_1\varepsilon p+fU_0p\) by \eqref{far:entry}
and \(g_1=g(Ps-1)\). For a list containing such an entry put
\begin{equation}\label{far:many}
 \mathfrak B=(Tz-R)g_1\varepsilon=X(Pj-1)(Ps-1)\varepsilon .
\end{equation}
Then \(\mathfrak B>XW+1/f\) since
\(X((P-1)j-1)(Ps-1)\varepsilon>1\).
If \(M<\mathfrak B\), keeping just the indicated entry and the
real CM with the central endpoint gives an effective sum. Indeed
\[
 Td_Y-p_Y-Ra_Y>(Tz-R)a_Y+(f\beta-1)p_Y>\mathfrak B>M .
\]
The other face is \(RA+h-p_Y>0\) and the height is positive.

\subsection{An opposite group of variables}

Suppose there is a single positive entry of distance at least two
with label \((a,d,Td-p)\). Combine all negative entries and a
possible primitive lower real CM into the sum of labels
\((a_-,d_-,Ra_--q_-)\), where \(q_-\) is the sum of their pole
orders, counting the CM as zero. Put
\[
 W_-=Ra_--Td_--q_-,\qquad p_*=p-W_-,\qquad
 Y=d+d_--H .
\]
An upper real CM, if present, is set aside.

\begin{proposition}\label{far:long}
Suppose
\[
 p>RA+h,\qquad 0\le p_*<h,\qquad Y>0 .
\]
Then \((A+a+a_-,Y,RA+TY+h-p_*)\) occurs as a sum label in a
word with no central variable. The upper real CM can be included
in this word.
\end{proposition}

For this subsection set
\[
 \begin{gathered}
 y=u/c,\quad \xi=\chi/P=\omega(1-2y)+y,\quad
 v_1=1/j=\chi/(1-y),\quad v_0=1/U_0,\quad \kappa=Pr,\\
 F=ug_1=f(1-\xi)/(1-y),\quad
 D_{\rm cost}=X(1-z/(RF)),\quad E=X\mu(z-u)/z,\quad E'=Ev_0/v_1 .
 \end{gathered}
\]
Then \(0<y<1/10,\ 0<\omega<2/5,\ \xi<2/5\).
We have \(\kappa-\chi=(P-C)\chi/X>0\), and
\(F>\rho_P>z/R\) since \(F/f-U_0=y\omega/(1-y)\) and
\(U_0>j\). Put
\[
 A_\zeta=X[(P-\zeta)r-1]-(P-\zeta)/\kappa,\qquad
 B_\zeta=(P-\zeta)(1-1/\kappa)-1\quad(\zeta\in\mathbb R).
\]

\begin{lemma}\label{far:fourteen}
The following bounds hold, with \(K\) taking each of the two
values \(2E,E+1\).
\begin{align}
 D_{\rm cost}-E&<\chi,\qquad
 D_{\rm cost}<2X(v_1/v_0-1),\qquad
 D_{\rm cost}<Xv_1(1/v_0-1/P),\label{far:d}\\
 A_{v_1},B_{v_1},B_{v_0}&>0,\qquad
 A_{v_0}+E'/(\kappa-1)>D_{\rm cost},\label{far:b}\\
 A_{v_1}+E&>v_1r(D_{\rm cost}-K),\qquad
 B_{v_1}>(v_1/X)(D_{\rm cost}-K).\label{far:k}
\end{align}
Also, if \(RA\le M\), then
\begin{equation}\label{far:dual}
 g[(P-v_1)H/f-M]>\chi[(gT-b)D-A-g(M-RA)] .
\end{equation}
\end{lemma}
\begin{proof}
Write
\[
 n=\frac1{y(1-y)},\quad P=\chi/\xi,\quad X=n\chi\xi,\qquad
 \chi_0=\frac{\xi(1-3y+3y^2)}{(1-2y)^2\omega(1-\omega)} .
\]
At fixed \(y,\omega\), \(C=n+\chi(1/\xi+n\xi-n)\).
As \(\xi(1-\xi)-y(1-y)=(1-2y)^2\omega(1-\omega)>0\),
the slope is negative. Solving \(C\le3\) gives \(\chi\ge\chi_0\).
Furthermore
\[
 \chi_0(1-\xi)-1=
 \frac{y(1-y)[1-3\xi(1-\xi)]}{(1-2y)^2\omega(1-\omega)}>0.
\]
Thus \(\chi=\chi_0+\tau\) with \(0\le\tau<1\), since
\(1<\chi_0\le\chi<2\), and \(\kappa=(\chi-1)/\xi>1\).

Set \(x_1=RA/M,\ x_2=TD/M\). By \eqref{entry:eq2},
\[
 \mathcal Q(x_1,x_2)=1-x_1-x_2+x_1^2/X+x_2^2/P+x_1x_2/\chi>0,
 \qquad x_1+x_2<2 .
\]
Dividing the difference in \eqref{far:dual} by \(gM\) gives
\(c_1-a_1x_1-b_1x_2\), where
\[
 a_1=(P-v_1)/\chi+\chi-\chi/X,\quad
 b_1=\chi-v_1/P,\quad c_1=P-v_1+\chi-1 .
\]
After a further division by \(\chi\) the expression is affine in
\(1/\chi\) with coefficient
\[
 -1-\left(\frac1\xi-\frac1{1-y}-\frac1{n\xi}\right)x_1
      +\frac{\xi x_2}{1-y}<0 .
\]
Indeed \(n\ge12,\ \xi<2/5,\ y<1/10,\ 0\le x_2<2\).
Decreasing \(\chi\) to \(\chi_0\) decreases the quotient and
weakly increases \(\mathcal Q(x_1,x_2)\). Evaluate at \(\chi_0\).
Then \(P=\chi_0/\xi>1/(\xi(1-\xi))\ge4\), and
\[
 -4\mathcal Q(x,2-x)
 =(1-4/X)x^2+2(1-2/\chi_0)x(2-x)+(1-4/P)(2-x)^2>0
\]
since the matrix has determinant \(4/(XP)>0\) by \(C=3\).
Thus \(x_2<2-x_1\) lies to the left of the smaller root of
\(\mathcal Q(x_1,\cdot)\). Since \(b_1=\chi_0-\xi/(1-y)>0\) and
\(0\le x_1\le1\) by hypothesis, it suffices to show
\(\mathcal F(x)=b_1^2\mathcal Q(x,(c_1-a_1x)/b_1)<0\) on \([0,1]\).
We test positivity of
\begin{equation}\label{far:bern}
 -\mathcal F(0),\quad -\mathcal F(1),\quad
 -2\mathcal F(1/2)+(\mathcal F(0)+\mathcal F(1))/2 .
\end{equation}
These are the coefficients of \(-\mathcal F\) on
\((1-x)^2,x^2,2x(1-x)\), proving \eqref{far:dual}.

The check \hyperref[cert:negfold_exact]{\texttt{negfold\_exact}} in Appendix~\ref{sec:cert} uses
\(\mu=P\omega(1-\omega)-1\) and \(z/(RF)=(1-y)^2/((1-\xi)\chi)\).
Form the eleven differences in \eqref{far:d}--\eqref{far:k} in
the direction of positivity and the three coefficients in
\eqref{far:bern}, the latter at \(\tau=0\). Reduce each to a quotient
of integer polynomials in \(y,\omega,\tau\) and apply the box substitution
with lower endpoints zero and upper endpoints \(1/10,2/5,1\).
In the program \texttt{w,t,q,F,D} denote
\(\omega,\tau,\kappa,F/f,D_{\rm cost}\), respectively.
For each quotient all nonzero coefficients of the transformed
numerator and denominator have the same sign. Both have a nonzero
term independent of the third variable, so the test includes \(\tau=0\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{far:long}]
Write
\[
 t=h-p_*,\quad \delta=d+d_--z(a+a_-),\quad
 D_-=d_--za_-+\rho_P W_-,\quad D_*=XD_-/z .
\]
Then \(W_->RA+t\), and by \eqref{far:entry},
\(\delta>\rho_Pp_*+D_-\).
Applying \eqref{reduce:combine} before subtracting \(ua_-\) gives
\[
 D_-=\frac{m_-+\mu W_-}{w}\ge\mu(z-u)a_-,
 \qquad m_-=\beta(ua_--d_-)-q_-\ge\mu q_- .
\]
If the lower CM has second coordinate \(-k<0\), split its label
as \((a_0,0,Ra_0)+(0,-k,0)\). Thus
\begin{equation}\label{far:dminus}
 D_*\ge Ea_-+(X/z)(T\rho_P-1)k
\end{equation}
with \(k=0\) in all other cases.

Put \(B=a+a_--\lfloor Y/z\rfloor=\lceil(H-\delta)/z\rceil\).
For \(B\le0\) take the upper real CM with first two coordinates
\(a+a_-,Y\), and \((U')^Ax^t\). For \(B>0\), the inequalities
\(H<fjh,\ \delta>\rho_Pp_*+D_-\) and \(\rho_P>fj\) imply
\(B<1+t/R\), hence \(B\le t\). Set
\[
 m=\left\lfloor\frac{A+B}{g\lambda}\right\rfloor,\qquad
 L=RB-t-m<R .
\]
Realize \((A+B,0,R(A+B)-m)\) by \eqref{near:axes}. If \(L\le0\)
take also the upper real CM with first two coordinates
\(a+a_--B,Y\) and \(x^{-L}\). These coordinates are suitable
since \(a+a_--B=\lfloor Y/z\rfloor\ge0\).

We now assume \(0<L<R\), so \(R\ge2\). We prove
\begin{equation}\label{far:gain}
 \delta-H+zB>FL .
\end{equation}
Define \(G=h-RH/z=(P-v_1)H/f-M>0\).
Since \(FR>z\), substitution of \(B<1+(H-\delta)/z\) gives
\[
 \begin{aligned}
 \frac{g}{F}(\delta-H+zB-FL)
 &>g(t+m)+\frac{X}{z}(\delta-H)-D_{\rm cost}\\
 &>gG+gm+D_*+g(R\rho_P/z-1)p_*-D_{\rm cost} .
 \end{aligned}
\]
Since \(R\rho_P>z\) and \(p_*\ge0\), a sufficient condition is
\begin{equation}\label{far:suff}
 gG+gm+D_*\ge D_{\rm cost} .
\end{equation}

If \(a_-=0\), the mirror of \eqref{remote:eq4} excludes negative
entries. Thus \(q_-=0\) and \(W_-=-Td_->RA+t\). For \(A\ge1\),
\(D_*>(T\rho_P-1)XR/(Tz)=Xv_1(U_0-I)>D_{\rm cost}\)
by \eqref{far:d}. For \(A=0\) we have
\(H>f\nu M\) by \eqref{entry:eq4}, and
\[
 \delta>(\rho_P-1/T)p>f(U_0-I)(P\nu-1)M>fM\ge H ,
\]
using \(W_-\le p,\ U_0>3/5,\ \nu>18/25\). This contradicts \(B>0\).

Let \(a_-\ge1\). Then \(D_*\ge E\), so \(g(G+m)\ge2\) suffices
by \eqref{far:d} and \(\chi<2\). If \(A=0\),
\(G\ge[(P-v_1)\nu-1]M>1\) since \(v_1<2,\ P\ge5\).
For \(g=1\) we have \(m\ge A+B\), giving \(G+m>2\) whether
\(A=0\) or \(A\ge1\). For \(g\ge2\), either \(A=0\) or
\(m\ge1\) suffices. Thus take \(A\ge1,\ m=0\). Then \(A+B<g\lambda\), so
\(M>R\lambda A=RA-A/(g\lambda)>RA-1\) gives \(M\ge RA\).
Set
\[
 Z=g(M-RA),\qquad \Delta=(gT-b)D-A-Z .
\]
If \(\Delta\ge1\), \eqref{far:dual} gives \(gG>\chi\), which
suffices. For \(\Delta\le0\) we use the identities
\[
 \frac{gD}{f}=\frac{\Delta+A+Z}{\kappa},\qquad
 g[(P-\zeta)H/f-M]=A_\zeta A+B_\zeta Z-(P-\zeta)\Delta/\kappa .
\]

For \(B\ge2\), \(H>\delta+z(B-1)>z\) while
\(H=fRrA+fZ/g-D\). Thus \(1<v_1rA+v_1Z/X\).
If \(a_-\ge A+B\), then \(D_*\ge EA+2E\).
Otherwise \(W_->RA+t>R(A+B-1)\) forces \(k>0\) and
\(a_-+(T/R)k>A+B-1\), since the negative entries have nonnegative
second coordinates. We have
\[
 \begin{aligned}
 (X/z)(T\rho_P-1)-ET/R
 &= (X/z)\big[(Tz/R-1)+(Tu/R)(T\rho_P-1)\big]\\
 &>gT(1-v_1/P)>1 .
 \end{aligned}
\]
Indeed \(\mu(z-u)=R\rho_P-z+u(1-T\rho_P)\), and \(gT\ge3\).
Thus \eqref{far:dminus} gives \(D_*>EA+E+1\).
In either case \(D_*\ge EA+K\) for one of the two choices in
\eqref{far:k}. When \(D_{\rm cost}>K\), use
\[
 gG+D_*\ge(A_{v_1}+E)A+B_{v_1}Z+K
 >(v_1rA+v_1Z/X)(D_{\rm cost}-K)+K>D_{\rm cost} .
\]
When \(D_{\rm cost}\le K\) use \(D_*\) alone.

Finally let \(B=1\). Then \(\delta<H\), so
\(p_*<(H-D_-)/\rho_P\). By \(F>\rho_P\),
\[
 \delta-H+Ft>D_--H+Fh-(F-\rho_P)p_*
 >F(h-H/\rho_P+D_-/\rho_P).
\]
Since \(g(FR-z)/F=D_{\rm cost}\) and
\(gD_-/\rho_P=(v_0/v_1)D_*\), \eqref{far:gain} follows if
\[
 g[(P-v_0)H/f-M]+E'a_-\ge D_{\rm cost} .
\]
By \eqref{far:b} and the identity with \(\zeta=v_0\), it suffices to
have \(a_-\ge1/(\kappa-1)\). Indeed
\(A_{v_0}-A_{v_1}=(v_1-v_0)(Xr-1/\kappa)>0\) since
\(Xr\kappa=XP r^2\ge5\), the edge product after mutation of \(x\).
If there is an actual negative entry, its first coordinate alone
is greater than
\(\rho_X=g\alpha/R=g-gu\beta/R>g-1\)
by \eqref{remote:eq4} in the opposite orientation and
\(gu\beta=U_0/j<2\). Thus \(a_-\ge g\) and
\(g(\kappa-1)=f(gT-b)-g\) is a positive integer. If only the lower CM
occurs and \(d_->0\), then \(a_-\ge\lceil1/u\rceil=b\)
since \(1/u=b-1/z\), and \(b(\kappa-1)>b(\chi-1)\ge1\).
For just a lower CM with \(d_-\le0\) we return to \eqref{far:suff}.
If \(a_-\ge2\), then \(D_*\ge2X(v_1/v_0-1)>D_{\rm cost}\).
If \(a_-=1\), then \(W_->RA+t\) forces \(d_-<0\).
Now \((X/z)(T\rho_P-1)=gT v_1(U_0-I)>\chi\) by
\(gT\ge3,\ U_0-I>2/5,\ v_1>\chi\).
Use \eqref{far:dminus} and \eqref{far:d} to conclude.
This proves \eqref{far:gain} in all cases.

Take \(a'=\lfloor g_1\varepsilon L\rfloor+1\le g_1L\).
At \(C_1\) the transverse construction of Section~\ref{sec:trans}
realizes \(W_2^{a'}x^{-L}\) with label
\((a',ca',Tca'-L)\) by variables entering at \(C_2\) and line
variables. For the remaining upper real label we have
\[
 Y-ca'-z(a+a_--B-a')=\delta-H+zB-ua'>0 .
\]
It remains to show \(a+a_--B-a'\ge0\). Since \(a>g_1\varepsilon p\)
and \(g_1\varepsilon=g(Ps-1)\varepsilon>1\), the condition \(p-L\ge B\)
implies \(a\ge\lfloor g_1\varepsilon L\rfloor+1+B=a'+B\).
For \(A\ge1\) we have \(p>R+t\), so \(p-L>t\ge B\).
For \(B\ge2\), \(p>t>(B-1)R\) gives \(p-L\ge(B-2)R+3\ge B\).

Thus \(A=0,\ B=1\) remains, with \(a_-\ge1\).
By the mirror of \eqref{remote:eq4},
\(ua_--d_-\ge u\rho_X q_-\). As \(Tu\rho_X=f\alpha/z>1\)
by the reflected \eqref{horizontal:beta},
\(W_-\ge(R-Tu)a_->3Ra_-/5\), enough if \(a_-\ge2\).
If \(a_-=1\), then \(d_-\le0\) since \(u<1\), and
\(q_-\le1\) since the actual entries alone contribute more than
\(\rho_Xq_->3gq_-/5\) to \(a_-\) when \(q_->0\).
In both cases \(p\ge W_-\ge R-1\ge L\), giving \(a\ge a'\).
The heights sum to \(RA+TY+t\) since \(m+L=RB-t\).
The corner rule restores any upper CM.
\end{proof}

\subsection{An actual word with negative shift}

For \(d+D\ge f(M+p)\), complementary to \eqref{far:small}, apply the mirror of
Section~\ref{sec:notation}. Use the same notation in the new
orientation, in particular \eqref{far:gap} with the new parameters.
Write
\[
 \begin{gathered}
 l=Tu/R=J_x/j,\qquad q=R/(Tz)=I/j,\qquad v_1=ugT=1/j,\qquad
 B_x=\alpha/R=(1-l)/(1-lq),\\
 Q=R\lambda,\qquad \theta=f-ug=f(1-q),\qquad \beta_0=z-f/g .
 \end{gathered}
\]
Here \(v_1B_x=Tu\rho_X>1\) by the same reflected
\eqref{horizontal:beta}. Let \(Y\) be a central variable of denominator
\((A,D,N)\), with \(S=gN-bD-A>A,\ H=fN-cA-D>D\).
Its left endpoint is \((-S,D,TD-N)\).
Let \(Z\) be a word of negative noncentral variables with a
primitive lower real CM, possibly the unit. Write
\((a,d,Ra-p)\) for the sum of its retained labels including the CM.
Here \(p\) is the sum of the actual pole orders.

\begin{proposition}\label{far:negative}
Suppose \(a+A\ge g(N+p)\) and \(1\le p<RS-N\). If
\begin{equation}\label{far:target}
 (a-S,d+D,Ra-p+TD-N)
\end{equation}
is virtual, its member is ordinary.
\end{proposition}

\begin{proof}
By the mirror of \eqref{remote:eq4},
\(G=ua-d>ug B_xp\), so \(TG>p\). Virtuality gives \(a>S\).
Assume the member lies outside \(\Gamma\). For \(G\ge uS\),
\((a-S,D)\) would satisfy \eqref{cost:witness} since \(RS-N>p\).
Thus \(G<uS\). The pair \((a-S,D+\lceil uS-G\rceil)\) satisfies
both fan inequalities and must violate the cost bound. Using
\(\lceil uS-G\rceil<uS-G+1\) gives
\begin{equation}\label{far:rowgap}
 p<S/(gB_x),\qquad G<uS,\qquad (R-Tu)S-N+TG-p<T .
\end{equation}
We also have \((R-Tu)S>N\) by \eqref{flip:K}.

\smallskip
\noindent\emph{The pure endpoint.}
If \(D=0,\ gp\ge2\), apply the calculation of \eqref{reduce:pure}
with \((e,d_-,q)=(a,d,p)\). Here \(S=gN-A>g\lambda N\)
by \eqref{reduce:trans}, \(d>0\) by virtuality,
\(G/u>gB_xp>gp/2\) and \(G/u<S\).
Thus \(i=\lfloor G/u\rfloor\ge\lfloor gp/2\rfloor\ge gp/3\),
so \(R\lambda i>p\) by \(X\lambda>3\). Split \eqref{far:target} as
\[
 (a-i,d,R(a-i))+(-F,0,-M'),\qquad F=S-i,\quad M'=N+p-Ri .
\]
The first label is primitive lower real. For \(M'\le0\) use
\(U^Fx^{-M'}\) and this CM. For \(F>gM'>0\) select \(U^gx^{-1}\)
in each \(O\) of \(O^{M'}U^{F-gM'}\), grouping \(U^{F-gM'}\)
with the lower CM in \(\Gamma\). Theorem~\ref{stars:theorem} applies.
Otherwise \(g\lambda M'<F\le gM'\) by \eqref{reduce:pure}.
Then \((F,-M')\) lies between \((g,-1)\) and the limiting ray,
including \((g,-1)\). The reflected Lemma~\ref{trans:fan} realizes
\(U^Fx^{-M'}\) using only \(Q_i,\ i\ge1\).
Apply Proposition~\ref{horizontal:product}.

\smallskip
\noindent\emph{The integral row bound.}
In the remaining cases define
\[
 W_*=\theta N-zA-D+G-ugp .
\]
We prove
\begin{equation}\label{far:room}
 W_*>0,\qquad W_*+\beta_0+z\mathbf1_{\{R=1\}}\ge\theta .
\end{equation}
First suppose \(D\ge1\), and put
\(\xi=RA/N,\ \eta=TD/N,\ \Sigma=RS/N\).
By \eqref{far:rowgap}, \(TG>p\), \(T/N\le\eta\), and
\(\xi<1/\lambda\),
\[
 (1-l)\Sigma<1+\eta,\qquad
 \Sigma=X-Xs\eta-\xi>X\lambda-Xs\eta .
\]
Substituting \(1<(\Sigma+Xs\eta)/(X\lambda)\) in the first bound gives
\[
 \Sigma/\eta<\frac{X(\lambda+s)}{(1-l)X\lambda-1} ,
\]
with positive denominator by \(l<2/5,\ X\ge5,\ \lambda>18/25\).
Using \eqref{remote:tangent} and
\(G-ugp>-u(B_x^{-1}-1)S\) gives
\[
 \begin{aligned}
 \frac TN[W_*-(\theta Q-z)A]
 &= (P-v_1)(1-\lambda\xi)-\eta+T(G-ugp)/N\\
 &>\left[(P-v_1)\frac{\lambda-s}{2\lambda-1}-1\right]\eta
     -l(B_x^{-1}-1)\Sigma .
 \end{aligned}
\]
Here \(l(B_x^{-1}-1)=l^2(1-q)/(1-l)\). Substitute the upper
bound for \(\Sigma/\eta\) and divide by \(1-q\).
For positivity it suffices to show
\begin{equation}\label{far:rat}
 \frac{\lambda-s}{I(2\lambda-1)}>
 \frac j{j-I}+
 \frac{J_x^2(\lambda+s)}{(j-J_x)((j-J_x)\lambda-J_xj)} .
\end{equation}

Put \(\sigma=2\lambda-1\). Since
\(\lambda-s=\Delta_\lambda+q\lambda^2\), \eqref{far:gap} gives
\[
 \sigma\left(\frac{\lambda-s}{I\sigma}-\frac j{j-I}\right)
 =\frac{\Delta_\lambda}{qj}+l+
   \frac{\sigma\Delta_\lambda}{j(1-q)}>l+\frac{l^2}{\sigma}.
\]
The last term in \eqref{far:rat} equals
\(l^2(\lambda+s)/[(1-l)\lambda(\lambda-l)]<2l^2/[(1-l)(\lambda-l)]\).
Thus it suffices that
\[
 (\sigma/l+1)(1-l)(\lambda-l)>2\sigma^2 .
\]
The left side decreases in \(l\), and \(j>1/2\) gives
\(l<2J_x=2\lambda e<\lambda\).
At \(l=2\lambda e\) the difference is
\[
 \frac{\sigma}{2e}(1-4e+2e^2)(1-2e-2e^2)>0,
\]
since the two factors decrease on \([0,7/25]\) to \(23/625,177/625\),
respectively, and \(e\le\epsilon_5<7/25\).

Consequently \(W_*>(\theta Q-z)A\), with \(\theta Q>z\) by
\eqref{horizontal:theta}. For \(A\ge1,\ R\ge2\) it suffices that
\((Q-1)\theta\ge f/g\). Indeed \(\theta/f>3/5\) and
\(g(Q-1)=X\lambda-g\ge\sqrt{X(X-4)}/2\ge\sqrt3\)
for \(X\ge6\), while \(X=5\) forces \(g=1\), \(5\lambda-1>5/2\).
For \(A\ge1,\ R=1\) use \(\beta_0/f=j-J_x>3/10>e\).
If \(A=0\), then \(D<f(1-\nu)N\) by \eqref{entry:eq4},
and \(p<N/B_x\) by \eqref{far:rowgap}. Therefore
\[
 W_* /(fN)>\theta/f-(1-\nu)-q(B_x^{-1}-1)>\theta/f-12/25>0 .
\]
Here \(q(B_x^{-1}-1)=lq(1-q)/(1-l)<1/5\) by
\(lq<1/9,\ l<2/5\). Moreover
\((\beta_0+z\mathbf1_{\{R=1\}})/f\ge2(j-J_x)>3/5\).
This proves \eqref{far:room} for \(D\ge1\).

It remains to prove \eqref{far:room} for \(D=0,\ gp=1\).
Then \(g=p=1,\ R=X\ge5\). From \eqref{far:rowgap} and
\(S>g\lambda N\) we have \(T/N>(1-l)X\lambda-1>1\), whence
\[
 N\le T-1\le P-1<4n/5-1<z/u-1
\]
by Section~\ref{sec:remote}. The positive integer
\(N^2-RAN+RA^2=(N-QA)(N-ReA)\) gives
\[
 N-QA\ge 1/N>u/(z-u)=u(1-B_x)/\theta .
\]
The last equality uses \(g=1\) and \(zTu/R=f/g\).
Thus \(W_*=\theta(N-QA)+(\theta Q-z)A+G-u>0\) by
\(G>uB_x\). Since \(\beta_0/f=R(j-J_x)>1\), the second
bound of \eqref{far:room} follows as well.

\smallskip
\noindent\emph{Minima on the entire product.}
Use the two minimum weights in the old chart
\[
 \omega_b=(1,b,g),\qquad \psi=((X-1)u,1,ug).
\]
Their first coordinates in \((U',V,x)\) are \(X-1,u\),
respectively, since \(n>X,\ c>Xu\).

To locate the four minima on each negative entry apply
\eqref{remote:transport} from \(W_0=V,\ W_1=U'\), with
\((b_1,c_1,g_1,f_1,R_1,T_1)=(c,b,cg-f,g,bR-T,R)\). We get
\[
 \begin{array}{c|ccc}
     &D'_1&E'_1&Z'_1\\ \hline
 \psi&bu(X-1-\chi)&Xu-c&g(z-f/g)\\
 \omega_b&b(1-\chi)&X-n&g(n+1-X-P/\chi)\\
 \nu_U&b&0&g\\
 \nu_x&bR-T&R&0
 \end{array}
\]
For instance \(\psi\) has \(s_0=1,s_1=u\), giving
\(D'_1=(bR-T)ug-bu,\ E'_1=Rug-c,\ Z'_1=cg-f-gu\).
The last two rows satisfy \(D'_1>E'_1\ge0,\ Z'_1\ge0\)
since \(T/(bR)=1/(Xs)<2/5\) and \(b\ge2\).
These inequalities propagate by \eqref{remote:transport} as \(b_i\ge2\).
For the first two rows \(E'_1<0,\ Z'_1+ge E'_1>0\),
where \(ge=f_1\epsilon_{P_1}\) since \(P_1=f_1T_1=X\).
For \(\psi\) use
\(z/c>9/10,\ f/(cg)=\chi/X<2/5,\ e<7/25\).
For \(\omega_b\) divide by \(g\) to obtain
\[
 (n-X)(\lambda-\chi/X)-(\chi-1)>0
\]
from the mirror of \eqref{remote:eq5}, replacing the factor
\(c/u<n\) by \(n\). Thus \eqref{entry:eq4} gives attainment
at the first entry. For \(\psi\), \(D'_1>0\), so
\(D'_i>E'_i\ge0,\ Z'_i>0\) thereafter. For \(\omega_b\),
\(D'_1<0,\ D'_2=-E'_1>0,\ E'_2=D'_1<0\) and
\[
 Z'_2+f_2\epsilon_{P_2}E'_2=Z'_1-g_1\nu_{P_2}D'_1>0 ,
\]
since \(f_2=g_1\). After this step the same positive signs hold.
This proves the assertion by the four-vertex test preceding
\eqref{remote:transport}.

Let \(d_{\rm n}\) be the sum of the second labels of the
noncentral entries and \(d_{\rm c}\) that of the lower CM.
The column increments for \(\psi\) are
\(bu(X-1-\chi),c-Xu\), both positive.
For \(\omega_b\) the increments are \(b-gT<0,\ n-X>0\).
Therefore the corner and the complete horizontal axis give
\begin{align*}
 \psi(Z)&=G-ugp,\qquad
 \nu_U(Z)=-a,\quad \nu_x(Z)=-p,\\
 \omega_b(Z)&=(X-1)a-gT(d_{\rm n}+[d_{\rm c}]_+)
                         +b[-d_{\rm c}]_+-gp .
\end{align*}
We have \(\omega_b(Y)=-A-bD=S-gN\) by the calculation
following \eqref{flip:omega}.
Since \(d_{\rm n}+[d_{\rm c}]_+\le ua-ugB_xp\), we have
\[
 \omega_b(YZ)\ge(X-1-v_1)a+S-gN+g(v_1B_x-1)p>0 .
\]
Indeed \(a>S,\ X-1-v_1>0,\ (X-v_1)S=g(R-Tu)S>gN\).

At the outer vertices \((-A,H,RA-N),(S,-D,TD-N)\) of \(Y\),
adding \(\psi(Z)\) to the \(\psi\)-values gives respectively \(W_*>0\)
and
\[
 (X-1)uS+(v_1-1)D-ugN+G-ugp
 >u[(X-1/B_x)S-gN]>0 .
\]
Indeed \(G-ugp>-ug(1-B_x)p>-u(B_x^{-1}-1)S\)
by \eqref{far:rowgap}, and \(X-B_x^{-1}>X-v_1=g(R-Tu)\)
with \((R-Tu)S>N\). The inner vertices add
\((c-Xu)A,\ bu(X-1-\chi)D\ge0\) by \eqref{entry:eq9}.
Thus \(\psi(YZ)>0\).

\smallskip
\noindent\emph{Elimination.}
In the chart \((U',V,x)\), for mutable exponents \((h,L,-p_1)\)
use
\[
 \begin{gathered}
 h_0=a+A,\quad j_0=N+p,\quad t=h_0-h,\quad d_1=j_0-p_1,\\
 s_1=ch+L-fp_1,\quad Z_1=zh-s_1,\quad Z_{10}=zA+D-G+fp .
 \end{gathered}
\]
Lemma~\ref{line:row} gives \(h\le h_0\) from the least \(U\)-power.
The \(x\)-order is unchanged along the line, so \(p_1\le j_0\).
Thus \(t,d_1\ge0\) and by homogeneity
\[
 Z_1=Z_{10}-\beta_0t-frd_1 .
\]
The grading \((c-f/g,1,fs)\) in the new chart has value
\(\beta_0 h-Z_1+frp_1\). In the old chart, evaluation on the
right endpoint and the retained corners gives
\(\beta_0 h_0-Z_{10}+frj_0\).
Moreover \(\psi=\theta p_1-Z_1>0\).
Since \(W_*=\theta j_0-Z_{10}\), \eqref{far:room} and
\(h_0\ge gj_0\) give \eqref{flip:largeineq}. We also have
\(\beta_0 h_0\ge g\beta_0 j_0>\theta j_0>Z_{10}\), since
\(g\beta_0/f=Xj-1>1\) and \(\theta<f\).

By Lemma~\ref{flip:large} there is an ordinary \(Z'\) whose virtual
members are ordinary of positive order and \(\nu_x(YZ-Z')\ge0\).
All virtual members of \(YZ\) have positive order by
\eqref{cost:block} and \eqref{cost:gains}. Those coming from nonzero
corrections belong to \(\Gamma\) by Proposition~\ref{cost:corrections},
as do those from omitted blocks by Propositions~\ref{entry:other}
and~\ref{poly:main} and Lemma~\ref{cost:bound}. The right sum is
real since \(d-H<u(a+A)\). Unless \eqref{far:target} has already
occurred among these ordinary members, only the left endpoint and
the retained blocks contribute to it, with zero shift.
Their complete corners are unique with unit coefficients. Thus the
coefficient is a unit, and Lemma~\ref{stars:remove} applies to
\(YZ,Z'\).
\end{proof}

\section{Ordinariness when \texorpdfstring{\(1<\chi<2\)}{1 < chi < 2}}\label{sec:thin}

\begin{theorem}\label{thin:theorem}
Suppose \(1<\chi<2\) at the minimum chart of \(\ell\). In any
ordered product of outside variables and members of \(\Gamma\), every
virtual member occurring in the expansion in \(T_\ell\) belongs to
\(\mathcal A\). In particular \textup{(E)} holds on \(\ell\).
\end{theorem}

For this section put
\[
 \lambda=\nu_X,\quad \nu=\nu_P,\quad
 l=Tu/R,\quad r=R/(Tz),\quad j=z/(fR),\qquad
 \rho_X=g\alpha/R,\quad \rho_P=f\beta/T .
\]
The mirror exchanges \(l\) and \(r\). We use the bounds
\begin{equation}\label{thin:numerical}
 \begin{gathered}
 1/2<j<1/\chi<\min(\lambda,\nu),\qquad
 l,r<2/5,\quad gTu=1/j,\quad fR/z=1/j,\\
 g\alpha>X-\chi,\qquad f\beta>P-\chi,\qquad
 Tu\rho_X>1,\quad w\rho_P=B_* .
 \end{gathered}
\end{equation}
These follow from Section~\ref{sec:notation}, \eqref{poly:ab}
and Lemma~\ref{horizontal:parameters} in both orientations.
In particular \(gu\beta>1\) becomes \(f\alpha/z=Tu\rho_X>1\).

\subsection{The induction and the sum labels}

We induct in lexicographic order on
\begin{equation}\label{thin:order}
 \left(\sum_{Y\ \mathrm{central}}N_Y,\quad
       \#\{Y\ \mathrm{noncentral}\}\right),
 \qquad N_Y=-\nu_x(Y),
\end{equation}
over occurrences of outside variables. Each carries its chosen path,
and replacements carry the paths given by their construction.
Allow arbitrarily many factors in \(\Gamma\). For zero central order
apply Proposition~\ref{remote:restore} if there are outside variables
and Proposition~\ref{cost:line} otherwise.

Fix a pair with positive central order. For entries at \(C_i\),
\(i>0\) and \(i<0\), retain the blocks of \eqref{remote:eq4} and its mirror,
\begin{equation}\label{thin:remote}
 \begin{aligned}
 &(a,d,Td-p),\qquad a,d\ge0,\qquad d-za>\rho_P p ,\\
 &(e,d_-,Re-q),\qquad e,d_-\ge0,\qquad e-d_-/u>\rho_X q ,
 \end{aligned}
\end{equation}
where \(p,q\) are the actual pole orders. For a central variable of
denominator \((A,D,N)\) retain its left and right endpoints
\begin{equation}\label{thin:endpoints}
 \begin{aligned}
 &(-S,D,TD-N),& S&=gN-bD-A>A,& (R-Tu)S&>N,\\
 &(A,-H,RA-N),& H&=fN-cA-D>D,& (T-R/z)H&>N.
 \end{aligned}
\end{equation}
The inequalities follow from \eqref{entry:eq3}, \eqref{flip:K} and
reflection. By \eqref{entry:eq10} and Proposition~\ref{poly:main}
each retained block has a unique full lift with unit coefficient.
Since \(n\ge12\), Propositions~\ref{entry:other} and~\ref{poly:main}
give margin at least \(J-1\) on omitted blocks and, for \(AD>0\),
on at least one endpoint.

Call a choice of retained blocks \emph{exceptional} if its full sum
with the line factors is virtual and its member is not ordinary.
By Proposition~\ref{cost:corrections} it suffices to exclude these
choices. Indeed \eqref{cost:block} and \eqref{cost:gains} give
margin greater than \(\mu N_Y\) on each outside block and nonnegative
margin on line factors and shifts. Thus Lemma~\ref{cost:bound}
covers all virtual outputs involving an omitted block.
Every virtual sum has positive faces
\(r_R=m+\beta(d-ua)\), \(r_T=m+w(za-d)\).

We use the following operations.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item A sum realized in a word of smaller index \eqref{thin:order}
is ordinary if virtual. Take whole variables for the chosen blocks
and match original frozen coordinates as in Section~\ref{sec:reduce}.
Lemma~\ref{line:sum} gives occurrence, and Lemma~\ref{cost:support}
allows reordering.
\item Delete a nonempty group of noncentral variables leaving an
effective sum. Its member \(F\) is ordinary by Proposition~\ref{cost:line}
if real and by induction on the second index if virtual. Its margin
is nonnegative. On multiplying \(F\) by the deleted variables,
nonzero shifts persist along the original choices by
Lemma~\ref{cost:support}. Proposition~\ref{cost:corrections} thus
supplies the hypothesis of Proposition~\ref{remote:restore},
which gives ordinariness of the virtual sum.
\item After deleting line factors, suppose the effective predecessor
is already ordinary. Multiply it by the deleted factors. Every
virtual output except the sum belongs to \(\Gamma\) by the same
addition of shifts and Proposition~\ref{cost:corrections}.
All inputs have nonnegative \(x\)-order, so positivity makes all
real outputs effective. Subtract all outputs except the sum with
their coefficients and divide by the unit at the sum given by
Lemma~\ref{line:sum}.
\end{enumerate}

\subsection{Reduction of the line factors}

At the fixed pair \eqref{thin:order}, consider the assertion of
Theorem~\ref{thin:theorem} with just one primitive real CM in either
fan, allowing the unit,
\begin{equation}\label{thin:line}
 (a_0,d_0,Ra_0),\quad a_0\ge0,\ d_0\le ua_0,\qquad
 (a_0,d_0,Td_0),\quad d_0\ge0,\ d_0\ge za_0 .
\end{equation}
We first deduce the general assertion at this pair from this special
case. We then prove the special case independently. A power \(x^t\),
\(t\ge0\), placed last translates each output up to a unit.

On every retained block \(r_R+r_T>0\). For positive entries the
sum exceeds \((Tz-R)a+(f\beta-2)p>0\) by \eqref{thin:remote}.
For a left endpoint we need \(RS+TD>2N\). As a quadratic in its
first argument, \(Q\) in \eqref{entry:eq1} has equal positive values
at \(A\) and \(S=gN-bD-A>A\). At \((2N-TD)/R>A\) it is negative by
\eqref{entry:eq2} and \eqref{entry:binary}. Convexity therefore puts
this point between \(A\) and \(S\).
Reflection gives both remaining cases.

Group the line factors and expand by Proposition~\ref{cost:line}.
Each resulting label \((a,d,k)\) has a nonnegative witness \((i,j')\)
by \eqref{cost:witness} and the table for real members in that proof.
It is the sum of
\[
 (i,d-j',Ri),\qquad (a-i,j',Tj'),\qquad (0,0,k-Ri-Tj')
\]
up to original frozen translation. The last factor is a power of \(x\). Since
\(d-j'\le ui\) and \(j'\ge z(a-i)\), the two CMs lie in the
respective fans of \eqref{thin:line}.
By Lemmas~\ref{line:sum} and~\ref{cost:support} every original output
persists in some such product. Write the two CM labels in coordinates
\((Ra,Td,k)\) as
\[
 (x_0,B_0,x_0),\qquad (A_0,y_0,y_0),\qquad
 x_0,y_0\ge0,\quad B_0\le l x_0,\quad A_0\le r y_0 .
\]
The sum of the chosen outside labels and the extra power of \(x\)
has height \(-w_0\) and faces \(L_0,M_0\), with \(L_0+M_0>0\).
Let \(E=(a_E,d_E,k_E)\) be the virtual sum including the two
primitive labels. Then
\[
 k_E=x_0+y_0-w_0,\qquad
 r_R(E)=L_0+y_0-A_0>0,\qquad r_T(E)=M_0+x_0-B_0>0 .
\]
If \(M_0\ge0,\ y_0\ge w_0\), deleting the lower CM leaves height
\(y_0-w_0\), second face \(M_0\) and unchanged first face. This
effective predecessor is ordinary by Proposition~\ref{cost:line}
if real and the special case, followed by the \(x\)-translation,
if virtual. Apply (iii). Reflection covers \(L_0\ge0,\ x_0\ge w_0\).

If \(L_0,M_0\ge0\) and \(x_0,y_0<w_0\), then
\(A_0+B_0<w_0\) since \(l+r<1\). Thus
\[
 k_E-Ra_E-Td_E=w_0+L_0+M_0-A_0-B_0>0
\]
and \((a_E,d_E)\) is a witness. In the remaining case we may
suppose \(M_0\ge0>L_0,\ y_0<w_0\). The faces are integers, so
\(M_0\ge2\). Set \(\Delta=w_0-y_0\ge1\). Then
\[
 Td_E=B_0-\Delta-M_0\le l x_0-\Delta-M_0,\qquad
 k_E=x_0-\Delta .
\]
Since \(d_E>ua_E\), the pair \((\lceil d_E/u\rceil,0)\) satisfies
both slopes in \eqref{cost:witness}. Its cost is
\[
 R\lceil d_E/u\rceil<Td_E/l+R
 \le x_0-(\Delta+M_0)/l+R<x_0-\Delta ,
\]
as \((1-l)\Delta+M_0>2>Rl=1/(gj)\) by \eqref{thin:numerical}.
The mirror uses \(Tr=1/(fj)<2\).

\subsection{Changing an endpoint}

We now prove the assertion for one CM of \eqref{thin:line}.
In an exceptional choice delete a left endpoint of a central
variable \(Y\) with denominator \((A,D,N)\), leaving \((a,d,Ra+t_0)\).
Suppose \(t_0\ge0\). Virtuality gives \(a>S\), and positivity of the
second face gives \(Ra+t_0-Td>N\). The pair \((a-S,d+D)\)
satisfies both slopes of \eqref{cost:witness}, so failure of the
cost bound gives \(Td>RS-N+t_0>0\). Thus the predecessor is
effective. Its member \(F\) is ordinary by Proposition~\ref{cost:line}
if real or by induction on the first index if virtual.
Its margin \(t_0+\beta(ua-d)\ge0\) verifies the last condition
of \eqref{flip:input}.

In \(YF\) nonzero shifts persist on the original choices by
Lemma~\ref{cost:support}, and omitted blocks have margin at least
\(J-1\). All their virtual outputs are ordinary. The endpoint sums
differ in their first coordinate, so the exceptional sum receives
only the left endpoint unit times the unit of Lemma~\ref{line:sum}.
Proposition~\ref{flip:change} now forces the right sum to be
exceptional too.

Thus a left endpoint may switch when the first face after deletion
is nonnegative, and a right endpoint when the second is nonnegative.
For \(AD>0\) the margin bound on one endpoint precludes a switch.
By Lemma~\ref{entry:den}, \(D=0\) characterizes the alternating
line \(x,U\), and \(A=0\) its mirror \(x,V\). They meet at \(O=O_0\).

\subsection{Which changes are possible}

Let \(p,q\) be the sums of actual pole orders over the positive
and negative entries, respectively. Write \((a,d,k)\) for the
sum from these two groups and the line factor, and put
\[
 g_L=k-Ra,\qquad g_R=k-Td,\qquad I_0=Ra+Td-k,\qquad D_0=d-za .
\]
Sum the central labels separately over the left and right choices,
writing
\[
 (-S,D_c,TD_c-N),\qquad (A,-H,RA-M),\qquad
 s_0=RS-N,\qquad h=TH-M .
\]
Here \(N,M\) are the respective pole totals, zero for empty groups.
A subscript \(i\) denotes an individual factor, of order \(N_i\)
on either side.

The sum \(E\) has coordinates and faces
\[
 \begin{aligned}
 (a_E,d_E,k_E)&=(a-S+A,d+D_c-H,k+TD_c-N+RA-M),\\
 r_R(E)&=g_L+s_0+TD_c-M,\\
 r_T(E)&=g_R+h+RA-N .
 \end{aligned}
\]
For an exceptional choice we have
\begin{equation}\label{thin:alternative}
 I_0>s_0+h\qquad\text{and}\qquad
 \bigl(g_L>M\ \text{or}\ g_R>N\bigr).
\end{equation}
Indeed the sum satisfies
\(Ra_E+Td_E-k_E=I_0-s_0-h>0\) by failure of the witness
\((a_E,d_E)\). On putting \(x_1=r/(1-r),\ y_1=l/(1-l)\), we have
\[
 I_0=x_1g_L+y_1g_R-(1+x_1+y_1)m(a,d,k),\qquad
 s_0+h\ge y_1 N+x_1 M.
\]
The identity follows by substituting
\(\alpha/R=(1-l)/(1-lr)\), \(\beta/T=(1-r)/(1-lr)\).
The inequality follows by summing \eqref{thin:endpoints}.
Since \(m(a,d,k)\ge0\), simultaneous bounds \(g_L\le M,\ g_R\le N\)
would force \(I_0\le x_1M+y_1N\le s_0+h\).
If \(g_L>M\), any left choice can be changed, since after deleting
it the first face equals
\[
 g_L-M+\sum_{\text{remaining left }i}(RS_i-N_i+TD_i)>0 .
\]
Likewise \(g_R>N\) permits changing any right choice.

For a nonempty left group entirely on the \(x,U\) line away from
\(O\), we have \(D_c=0\), \(S_i>A_i\ge1\) and \(S>g\lambda N\)
by \eqref{reduce:trans}. As \(g\alpha>X-\chi>3\) and
\(\lambda>18/25\), this gives
\begin{equation}\label{thin:leftmargin}
 \alpha(S-1)\ge\alpha S/2>g\alpha\lambda N/2>N .
\end{equation}

\begin{lemma}\label{thin:oneway}
In an exceptional choice with \(g_R\le N\), no such left group occurs.
\end{lemma}
\begin{proof}
Try \(i=\lceil a_E-d_E/z\rceil,\ j'=d_E\) in \eqref{cost:witness}.
Both slopes hold by construction and \(i>0\). Since
\(h\ge RH/z\) by \eqref{thin:endpoints} and
\[
 g_R+(R/z)D_0=(R/\alpha)m(a,d,k)-(u\beta/\alpha)g_R ,
\]
we obtain
\begin{align*}
 k_E-Ri-Tj'&>g_R+(R/z)D_0+RS-N+h-RH/z-R\\
 &\ge R(S-1)-(1+u\beta/\alpha)N
 =R(S-1-N/\alpha)>0
\end{align*}
by \eqref{thin:leftmargin}, a contradiction.
\end{proof}

\subsection{Products with central variables only}\label{thin:pure}

Let \(p=q=0\) and take the upper fan by symmetry. Then \(g_R=0\),
so at each step \eqref{thin:alternative} allows one left choice
to switch, decreasing the number of left choices by one. When all choices are right,
the reflected Proposition~\ref{horizontal:product} with \(m_-=t=0\)
applies if all variables lie on the \(x,V\) line.
Otherwise take \(A_i>0\). Deletion leaves second face
\(\sum_{k\ne i}(RA_k+TH_k-N_k)\ge0\), so this endpoint may switch.
Hence \(D_i=0\). The sole new left choice lies on the \(x,U\) line
away from \(O\), contradicting Lemma~\ref{thin:oneway}.

\subsection{Reduction to right endpoints}

Now \(p+q>0\). For \(q>0\) a switch on the \(x,U\) line would
give two exceptional choices. By Lemma~\ref{reduce:exclude} at
least one sum belongs to \(\Gamma\) or occurs at strictly smaller
central order, contradicting induction on the first index.
Similarly \(p>0\) precludes a switch on the \(x,V\) line.
Both restrictions include \(O\).

In particular
\begin{equation}\label{thin:allright}
 p>0,\quad g_R\le N\qquad\Longrightarrow\qquad
 \text{all choices are right and }g_R\le0 .
\end{equation}
Indeed \(g_L>M\) by \eqref{thin:alternative}, so each left choice
could be changed. This leaves only the \(x,U\) line with \(O\)
excluded, and Lemma~\ref{thin:oneway} forces the group to be empty.
If \(p,q>0\), no change is possible. By
\eqref{thin:alternative}, either the left or the right group must
be empty. In the former case \(g_R\le0\) since otherwise a right
choice could be changed, and the latter case is the mirror.

If exactly one group of noncentral variables occurs, assume \(p>0\).
As long as \(g_R>N\) and some choice is right, change a right
choice to the left. Each step reduces the number of right choices.
If \(g_R\le N\) at any stage, apply \eqref{thin:allright}.
It remains to exclude an entirely left choice with \(g_R>N\).

In that case the line factor must be lower real, with
\(Ra_0-Td_0>p+N\), since the positive labels contribute \(-p\)
to \(g_R\). Also \(g_L>0=M\), since each positive label has
\(Td_i-Ra_i-p_i>(f\beta-1)p_i>0\).
Thus every left choice could be changed, and all central variables
lie on the \(x,U\) line and differ from \(O\). In particular
\(D_c=0\). Deleting all positive entries leaves the faces
\(s_0>0,\ Ra_0-Td_0-N>p\) and height \(Ra_0-N\).
If the height is nonnegative, use the central case just proved
and (ii). Otherwise \(Td_0<Ra_0-N-p<0\), so \(d_0\le-1\).
By \eqref{thin:leftmargin} the left group has margin
\(\alpha S-N>\alpha\), and the line factor contributes
\(\beta(ua_0-d_0)\ge\beta\). This exceeds the threshold of
Lemma~\ref{cost:bound}. We may therefore take \(p>0\), all choices
right and \(g_R\le0\), up to reflection.

\subsection{Reduction to one central variable}

Write the positive, negative and line labels as
\[
 (a_+,d_+,Td_+-p),\qquad (e,d_-,Re-q),\qquad (a_0,d_0,k_0).
\]
Define
\begin{equation}\label{thin:net}
 G=Re-Td_--q,\qquad G_0=k_0-Td_0,\qquad p_*=-g_R=p-G-G_0 .
\end{equation}
Here \(G_0\ge0\) and \(Td_+-Ra_+-p>(Tz-R)a_++(f\beta-1)p\)
by \eqref{thin:remote}.
If \(q>0\) then
\begin{equation}\label{thin:negative}
 G>\max\{Td_-,(g\alpha-1)q\},\qquad
 G\ge (R-Tu)e+(Tu\rho_X-1)q .
\end{equation}
Indeed \(e>d_-/u+\rho_X q\) implies
\(G>(R/u-T)d_-+(g\alpha-1)q\), with \(R/u>2T\).
The second bound follows by writing \(d_-\le u(e-\rho_X q)\).
It remains valid when the negative group is empty, or when we
include a lower real label in this group since \(d_0\le ua_0\).
In particular \(0\le p_*\le p\).

Since \(wD_0-p_*=m(a,d,k)\ge\mu p\),
\(wD_0\ge(1+\mu)p_*=w\rho_Pp_*\). Positivity of the second face
gives \(p_*<RA+h\). For \(p_*\ge h\), add the negative group and any
lower CM to the first group of Lemma~\ref{reduce:groups} by
\eqref{reduce:combine}. An upper CM stays separate and has \(G_0=0\).
The new total is \(p'=p-G-G_0=p_*\), so Lemma~\ref{reduce:replace}
removes all central variables. Apply (i).

Thus \(p_*<h\). If \(D_0\ge H\), then \(d-H=d_E>0\)
and \(d-H\ge za\). The upper label \((a,d-H,T(d-H))\) and
\((U')^Ax^{h-p_*}\) have sum label \(E\) since \(k=Td-p_*\).
This puts \(E\) in \(\Gamma\) by Proposition~\ref{cost:line}.
Hence \(\rho_Pp_*\le D_0<H\).
For each right endpoint put \(\Delta_i=RA_i+TH_i-N_i\).
Using \(H_i=fN_i-cA_i-D_i\), \(P(1-\nu)=1/\nu\), we obtain
\begin{equation}\label{thin:delta}
 \Delta_i-T\nu H_i
 =\left(1-\frac1{\chi\nu}\right)RA_i
   +(1/\nu-1)N_i-T(1-\nu)D_i>0 .
\end{equation}
Indeed \(\chi\nu>1\) and \(D_i<f(1-\nu)N_i\) by \eqref{entry:eq4},
so the subtracted term is less than
\(P(1-\nu)^2N_i=(1/\nu-1)N_i\). As \(f\beta\nu>(P-\chi)\nu>2\),
\[
 2p_*<2H/\rho_P<T\nu H<\sum_i\Delta_i .
\]
With at least two endpoints, deleting one of least \(\Delta_i\)
leaves second face
\(\sum_{j'\ne i}\Delta_{j'}-p_*\ge\tfrac12\sum_j\Delta_j-p_*>0\).
With one endpoint and \(p_*=0\) the remaining face is zero.
In either case we may switch, contradicting \eqref{thin:allright}
since \(g_R=-p_*\le0\) is unchanged.

We are left with one central variable of denominator \((A,D,M)\)
and right endpoint \((A,-H,RA-M)\), where
\begin{equation}\label{thin:last}
 H=fM-cA-D,\qquad h=TH-M,\qquad 0<p_*<H/\rho_P<h .
\end{equation}
The final inequality is \eqref{remote:eq6}. We divide the remaining
cases by the actual positive pole order \(p\).

\subsection{The interval \texorpdfstring{\(h\le p\le RA+h\)}{h to RA+h}}

Use only the positive entries in Lemma~\ref{reduce:replace},
leaving the negative group and the CM separate. Then \(p'=p\).
Both endpoints are included since
\(f\nu h-H>\Delta_P(RA+h)\ge\Delta_P p\) by \eqref{remote:eq6}.
The resulting word has zero central order, so (i) applies.

\subsection{The case \texorpdfstring{\(p>RA+h\)}{p greater than RA+h}}

If there are at least two positive entries, delete one of least
order. The remaining positive order \(p'\) is at least \(p/2\).
The second face increases, and the first exceeds
\((f\beta-1)p/2-q-M\) by \eqref{thin:remote}.

By \eqref{thin:delta} and \eqref{thin:endpoints},
\[
 p>RA+h>T\nu H>\frac{\nu M}{1-r},\qquad
 r=\frac1{Pj}>\frac{\chi}P>1-\nu .
\]
Consequently \(M/p<(1-\chi/P)/\nu\). Also
\(q/p\le1/(g\alpha-1)\le1/(X-3)\) by
\eqref{thin:net}--\eqref{thin:negative}. In view of
\(f\beta>P-\chi\), it suffices to prove
\begin{equation}\label{thin:delete}
 P-\chi-1-\frac{2(1-\chi/P)}{\nu}>\frac2{X-3}.
\end{equation}
Since \(1/P=\nu(1-\nu)\), the left side is
\[
 (P-\chi)(2\nu-1)-1>(P-2)\sqrt{1-4/P}-1 .
\]
For \(P\ge6\) this exceeds \(1\ge2/(X-3)\).
For \(P=5\) we have \(X\ge9\) by \((P-4)(X-4)>4\), and
\(3/\sqrt5-1>1/3\ge2/(X-3)\).
Thus the first face is positive. The height is at least
\(Td'_+-p'-M>(f\beta-1)p/2-M>0\), where \(d'_+\) is the remaining
positive second coordinate, since \(Re-q\ge0\) by \eqref{thin:negative}.
Apply (ii).

For one positive entry, set aside any upper CM and include any
lower CM in the negative group. Denote the resulting first two
coordinates by \(e',d_-'\). Then
\[
 Re'-Td_-'-q=G+G_0=p-p_*,\qquad Y'=d_++d_-'-H .
\]
With a lower CM, \(Y'=d_E>0\). With an upper CM, \(d_-'\ge0\) and
\(d_+>\rho_Pp>\rho_Ph>H\) by \eqref{thin:last}. Before restoring
the upper CM the sum is
\[
 (A+a_++e',Y',RA+TY'+h-p_*) ,
\]
since \(Td_+-p+Re'-q=T(Y'+H)-p_*\).
For entry at \(C_1\) apply Subsection~\ref{near:long} with
\(W=p-p_*\). For entry at \(C_i,\ i\ge2\), apply \eqref{far:entry}
and Proposition~\ref{far:long} with \(W_-=p-p_*\). Both use
\(0<p_*<h\) from \eqref{thin:last} and realize the sum with zero
central order. Include any upper CM in that word and apply (i).

\subsection{The case \texorpdfstring{\(0<p<h\)}{p less than h}}

Use again the separate groups in \eqref{thin:net}. If \(q>0\),
delete the entire negative group. The first face increases by \(q\).
The second becomes \(RA+h-p+G_0>0\).
Suppose the remaining height is negative. Put \(W'=M-RA\).
Then
\[
 W'>Td_+-p+k_0>(f\beta-1)p>2p .
\]
Since \(Td_0\le k_0\) and \(Td_-<G\le p\), we get
\[
 T(d_++d_0+d_-)<W'+2p<2W' .
\]
On the other hand \(D<f(1-\nu)M\) and \(1/\chi<\nu\) give
\[
 TH=P M-(P/\chi)RA-TD>P(\nu M-RA/\chi)
 \ge P\nu W'>3W' .
\]
This contradicts \(d_E=d_++d_0+d_--H>0\). The predecessor
is effective, so we conclude by (ii).

Let \(q=0\). First take an upper CM, possibly the unit.
We use only \(0<p<h\) for the pole order in this case.
If all entries are at \(C_1\), apply Subsection~\ref{near:short}
with \(Y'=d_++d_0-H>0\). Its deletion step uses the central case
already proved and (ii).

Otherwise fix an entry \(Y_1\) at distance at least two.
Then \(a=a_++a_0,\ d=d_++d_0\) satisfy
\(d-za>\rho_Pp=fU_0p\) by \eqref{thin:remote}.
For \(M\ge\mathfrak B\), the estimate after \eqref{far:many}
gives \(M>XW+1/f\), so Lemma~\ref{far:large} applies.
For \(M<\mathfrak B\) and at least two entries, keep only \(Y_1\)
with the central variable and upper factor. The estimate following
\eqref{far:many} gives effectivity, so (ii) applies.
For a single entry with \(d+D<f(M+p)\), \eqref{far:small}
gives \(M>XW+1/f\) and we again use Lemma~\ref{far:large}.

For a single such entry with \(d+D\ge f(M+p)\), reflect.
The new parameters satisfy
\[
 (A',D',N')=(D,A,M),\qquad S'=H,\qquad R'=T,\qquad g'=f .
\]
The entry becomes negative and the CM lower. Their sum is
\((a',d',R'a'-p)=(d,a,Td-p)\), with actual order \(p\), so
\[
 a'+A'=d+D\ge g'(N'+p),\qquad
 1\le p<h=R'S'-N' .
\]
Proposition~\ref{far:negative} gives ordinariness of
\eqref{far:target}, the reflection of \(E\).

For a lower CM, deletion preserves the positive first face.
The second becomes \(RA+h-p>0\), and the height is at least
\(R(A+a_+)\ge0\). This effective predecessor is ordinary if real.
If virtual, it has the same \(0<p<h\) and is covered by the unit
case just proved. Restore the CM by (iii).

\begin{proof}[Conclusion of the proof of Theorem~\ref{thin:theorem}]
The three intervals exhaust \(p>0\). This proves the assertion for
one CM of \eqref{thin:line}. The reduction of line factors now
completes induction on \eqref{thin:order}. Since the generators
on \(\ell\) and the original frozen units belong to \(\Gamma\), and
all other generators are outside variables, \textup{(E)} follows.
\end{proof}

\section{Proof of the main theorem}\label{sec:conclusion}
\begin{proof}[Proof of Theorem~\ref{main}]
For a pattern with an acyclic chart apply Theorem~\ref{acy:theorem}.
Otherwise choose the line bases of Section~\ref{sec:line} and form
\(\mathcal B\) by \eqref{glue:set}. Proposition~\ref{glue:algebra}
reduces the assertion to \textup{(E)}. By Lemma~\ref{line:numeric},
\(C\le4\). Section~\ref{sec:critical} proves \textup{(E)} for \(C=4\).

For \(C<4\) fix a line and a minimizing chart. Then \(\chi>1\)
by Section~\ref{sec:notation}. In a witnessing word group the line
factors by Lemma~\ref{cost:support}. Their positive expansion in
\(\Gamma\) by Proposition~\ref{cost:line} retains the witnessed
coordinate for at least one term, taking the unit for an empty
product. Apply Theorem~\ref{full:theorem} for \(\chi\ge2\)
and Theorem~\ref{thin:theorem} for \(1<\chi<2\).
Thus \(\mathcal H=\mathcal A\), proving all four assertions.
\end{proof}

\begin{corollary}\label{con:laurent}
Under the hypotheses of Theorem~\ref{main}, every based cluster
monomial has Laurent coefficients in \(\mathbb N[v^{\pm1}]\)
in every chart.
\end{corollary}
\begin{proof}
Every such monomial belongs to the strongly positive basis of
Theorem~\ref{main}. Apply Lemma~\ref{setup:clear} in the chosen chart.
\end{proof}

\appendix
\section{Arithmetic checks}\label{sec:cert}

The programs are included in the \TeX\ source.
With Python 3.10 or later, SymPy and assertions enabled, the command
\texttt{python3 checks/verify.py} runs all tests. It ends with
\texttt{All checks passed}. The computations use integer and rational
arithmetic.
Square roots used for inequalities are enclosed using
\(\lfloor D\sqrt{a/b}\rfloor=\lfloor\sqrt{\lfloor D^2a/b\rfloor}\rfloor\)
for nonnegative integers \(a,D\) and positive \(b\).
For a product of intervals the smallest and largest of the four
endpoint products are rounded down and up respectively. For a
reciprocal the denominator interval must have positive lower endpoint.
A strict comparison of two intervals requires strict separation.
In particular an undecided comparison cannot discard a candidate.
For an inclusive upper cutoff we take the floor of the upper endpoint.

We use the following coefficient test.
To check positivity of \(f\) of degree \(d\) on \(l<x<h\), expand
\((1+z)^d f((l+hz)/(1+z))\). Nonnegative coefficients with one
positive coefficient suffice since \(z>0\). For several variables
use the degree in each variable separately. A face at \(l\) uses
the constant coefficient, and a face at \(h\) uses the coefficient
of \(z^d\). With rational endpoints depending on a second variable
we first clear their common denominator to degree \(d\).
The sign of a rational expression is determined by the signs of
its numerator and denominator on the specified domain.
For example, if \(f=\sum_i a_i x^i\), the coefficient tested at \(z^k\) is
\[
 \sum_{i=0}^d a_i\!
 \sum_{\max(0,k-d+i)\le r\le\min(i,k)}
 \binom ir\binom{d-i}{k-r}l^{i-r}h^r .
\]
This formula can be applied successively in the different coordinates.

\ifdefined\ReadingCopy
\subsection{Finite ranges and tests}
\label{cert:full}\label{cert:poly_reach}\label{cert:polar_coeff}\label{cert:norm}\label{cert:axis_tangent}\label{cert:dual}\label{cert:positive}\label{cert:scalar_proof}\label{cert:negfold_exact}
The first three checks use the parameters \(n,X,P\) of
Section~\ref{sec:line}. Each enumeration starts after the analytic
bounds in the indicated proof.
\[
\begin{array}{lll}
\text{Proof}&\text{Range or test}&\text{Count}\\ \hline
\text{Sec.~\ref{sec:single}}& X<40,\ P<16,\ X<n\le XP/4
 &5748\text{ orientations, }40\text{ integers}\\
\text{Sec.~\ref{join:finite}}& n\le17,\ X,P\le255& 2422\text{ tuples, }995\text{ after the second cut}\\
\text{Sec.~\ref{sec:shallow}}& P\le9,\ N\le39 &3392\text{ tests, }12\text{ residual pairs}\\
\text{Lemma~\ref{poly:inside}}&-3\le C\le3&850\text{ tuples, }1212\text{ chord tests}\\
\text{Lemma~\ref{far:large}}&\eqref{far:box},\ \eqref{far:floor}
 &8\text{ exceptional tuples, }149\text{ pairs}
\end{array}
\]
For the chord tests one can also compare signs in a quadratic
field. For \(r,s\in\mathbb Q\) of opposite signs, the sign of
\(r+s\sqrt{n/(n-4)}\) is the sign of \(r\) if
\((n-4)r^2>ns^2\), and that of \(s\) if the inequality is reversed.

The coefficient tests use the intervals in the proofs of
Lemma~\ref{remote:polar}, Proposition~\ref{poly:main},
\eqref{flip:tangentpolys}, \eqref{flip:dual},
Section~\ref{sec:near} and Lemma~\ref{far:fourteen}.
For the last of these, each numerator and denominator must have the
same sign, including on the face \(\tau=0\). After orienting each
pair together, the counts of nonzero terms before the box substitution
are as follows, in program order.
\[
\begin{array}{c|rrrrrrrrrrrrrr}
 &1&2&3&4&5&6&7&8&9&10&11&12&13&14\\ \hline
\text{Numerator}&77&108&127&162&73&79&520&424&231&426&231&50&55&62\\
\text{Denominator}&21&24&24&57&39&53&268&135&110&135&110&16&33&26
\end{array}
\]
\else
\lstset{language=Python,basicstyle=\ttfamily\fontsize{8.3}{9.8}\selectfont,
columns=fullflexible,keepspaces=true,showstringspaces=false,
keywordstyle=\color{inkblue},commentstyle=\itshape,
breaklines=true,breakatwhitespace=false,breakindent=16pt,
numbers=left,numberstyle=\tiny\color{gray},numbersep=5pt,xleftmargin=16pt,
aboveskip=5pt,belowskip=5pt}
\subsection{Driver and coefficient checks}
Save the driver and the coefficient test in the directory \texttt{checks}
as \texttt{verify.py} and \texttt{coefficients.py}. The latter tests
signs over the rationals, with an additional polynomial ring check when SageMath is available.
The next subsection gives \texttt{full\_certificates.py} in the source
directory. Each later heading names a file in \texttt{checks} with
extension \texttt{.py}.
\begin{lstlisting}
"""Run with python3 checks/verify.py from the source directory."""
import sys, runpy
from pathlib import Path
if not __debug__:
    raise RuntimeError('Enable assertions')
here = Path(__file__).resolve().parent
sys.path.insert(0,str(here))
names = ('poly_reach','polar_coeff','norm',
         'dual','positive','axis_tangent','scalar_proof',
         'negfold_exact')
for f in [here.parent/'full_certificates.py']+[here/(s+'.py') for s in names]:
    print('Checking',f.name,flush=True)
    runpy.run_path(str(f),run_name='__main__')
print('All checks passed')
\end{lstlisting}
\begin{lstlisting}
"""Compare coefficients over QQ in Sage, or via exact integers."""
from fractions import Fraction
try:
    from sage.all import QQ, PolynomialRing
except ImportError:
    QQ = None

def check_sign(poly, sign=1, face=None):
    terms = {tuple(map(int,a)):sign*Fraction(int(c.p),int(c.q))
             for a,c in poly.terms() if c}
    if face is not None:
        i,d = face
        terms = {a:c for a,c in terms.items() if a[i]==d}
    assert terms and min(terms.values())>0
    if QQ is not None:
        names = tuple('z'+str(i) for i in range(len(poly.gens)))
        ring = PolynomialRing(QQ, names=names)
        f = ring({a:QQ(c.numerator)/c.denominator for a,c in terms.items()})
        assert len(f.dict())==len(terms)
        assert min(f.coefficients())>0
\end{lstlisting}

\subsection{The three bounds at a fully minimal chart}
\label{cert:full}
The three functions \texttt{single}, \texttt{opposing} and
\texttt{shallow} implement the checks of
Sections~\ref{sec:single}, \ref{sec:join} and \ref{sec:shallow}.
\begin{lstlisting}
"""Three bounded checks for a fully minimal seed.

Run with 'python3 full_certificates.py'. The SageMath and standard Python
backends use the same rational operations. The functions
single(), opposing(), shallow() use b,c,g,f,R,T and n=bc,X=gR,P=fT.
The denominator M of a cluster variable is an integer.  The radius bounds
use outward rounding with a fixed denominator. Never run with -O.
"""
from math import gcd, isqrt
from collections import Counter
try:
    from sage.all import QQ, ZZ
    def ceil(x):
        return int(QQ(x).ceil())
    def floor(x):
        return int(QQ(x).floor())
    def rat(n, d=1):
        return QQ(n)/QQ(d)
    def divisors(n):
        return map(int, ZZ(n).divisors())
except ImportError:
    from math import ceil, floor
    from fractions import Fraction
    def rat(n, d=1):
        return Fraction(n)/Fraction(d)
    def divisors(n):
        return (i for i in range(1,n+1) if n%i == 0)
if not __debug__:
    raise RuntimeError("Assertions must be enabled")
Q = 10**24

def into(x):
    if isinstance(x,Ball):
        return x
    assert isinstance(x,int)
    return Ball(x*Q,x*Q)
class Ball:
    """[a/Q,b/Q]. Arguments in mixed arithmetic are Python integers."""
    def __init__(self,a,b):
        assert a<=b and isinstance(a,int) and isinstance(b,int)
        self.a,self.b = a,b
    def __add__(x,y):
        y=into(y)
        return Ball(x.a+y.a,x.b+y.b)
    __radd__=__add__
    def __neg__(x):
        return Ball(-x.b,-x.a)
    def __sub__(x,y):
        return x+(-into(y))
    def __rsub__(x,y):
        return into(y)+(-x)
    def __mul__(x,y):
        y=into(y)
        p=(x.a*y.a,x.a*y.b,x.b*y.a,x.b*y.b)
        return Ball(min(p)//Q,-((-max(p))//Q))
    __rmul__=__mul__
    def __truediv__(x,y):
        y=into(y)
        assert y.a>0
        return x*Ball(Q**2//y.b,-((-Q**2)//y.a))
    def __rtruediv__(x,y):
        return into(y)/x
    def __ge__(x,y):
        return x.a>=into(y).b
    def __gt__(x,y):
        return x.a>into(y).b
    def __le__(x,y):
        return x.b<=into(y).a
    def __lt__(x,y):
        return x.b<into(y).a
    def ub(x):
        return x.b//Q
def lower_envelope(x,y):
    return Ball(min(x.a,y.a),min(x.b,y.b))
def nu(n):
    k=isqrt((n-4)*Q**2//n)
    assert k*k*n<=(n-4)*Q**2<(k+1)**2*n
    return (1+Ball(k,k+1))/2

def split(n,X,P,D):
    for g in divisors(X):
        for T in divisors(P):
            R,f=X//g,P//T
            if D%(g*T) or D%(f*R):
                continue
            c,b=D//(g*T),D//(f*R)
            assert b*c==n and c*g*T==b*f*R==D
            yield b,c,g,f,R,T

def single():
    cnt=Counter()
    for X in range(5,40):
        for P in range(5,16):
            for n in range(X+1,X*P//4+1):
                D=isqrt(n*X*P)
                if D**2!=n*X*P or D<2*max(n,X,P) or n+X+P-D>3:
                    continue
                v=nu(n)
                h=2*v-1
                chi=into(D)/n
                I=(v*X-chi)/h
                for H in (0,1):
                    cnt["pairs"]+=1
                    xi=into(X)/(X-H)
                    cap=(xi*v*I/(I-1)+chi-(1-v)*X)/h
                    for b,c,g,f,R,T in split(n,X,P,D):
                        cnt["oriented"]+=1
                        A,N=(g,X-1) if H else (1,R)
                        K=f*N-c*A
                        cash=T*K+H
                        z,u=c*v,c*(1-v)
                        w=(R-T*u)/(z-u)
                        for m in range(cash//R+1,(cap*N/R).ub()+1):
                            cnt["integers"]+=1
                            d=(u*m+f*N-u*g*N-K).ub()
                            saved=T*((u*m).a//Q)
                            extra=max(0,-(-w*(z*(m-A)-K-d)).ub())
                            assert R*m<=cash+saved+extra
    assert cnt==Counter(pairs=590,oriented=5748,integers=40)
    print("single",dict(cnt))

def frame_check(cnt,b,c,g,f,R,T):
    n,X,P,D=b*c,g*R,f*T,b*f*R
    mu=into(4-n-X-P+D)/(n-4)
    price=min(R,T)
    if (4-n-X-P+D)*(18*price+25)>=25*(n-4)*(R+T-1):
        return
    cnt["frames"]+=1
    v,x,p=nu(n),nu(X),nu(P)
    u,z=c*(1-v),c*v
    rho=z/u
    w=(R-T*u)/(z-u)
    be,al=T-w,z*w
    t=be/w
    J=price+w*be*(z-u)/price
    if mu*(1+into(18)*price/25)>=J-1:
        return
    cnt["weak"]+=1
    T1,f1=b*R-T,c*g-f
    P1=T1*f1
    p1=nu(P1)
    cap=rho*p1-z*g/f1
    hs=into(b)/(g*T1*p1)
    assert hs*2<1
    assert 1-v*hs-1/(u*g*be)>(hs-1+x)/(X*x*x-1)
    r=z*g/f
    tau=lower_envelope(rho*x-f/(u*g),(g*al-1)*x+mu)
    # M is the heavier negative side, L the opposing side.
    for M in range(18*price//25+1,((J-1)/mu).ub()+1):
        for L in range(1,M+1):
            if mu*(M+L)>=J-1:
                break
            cnt["opposed"]+=1
            assert cap*M>=L and M*tau>L*rho/(rho+t)
            p0=into(1) if 25*L<=18*price else p
            if (rho-t)*p0>=r:
                continue
            for a in range((M/(T1*p1)).ub()+1):
                for d in range((M/(R*x)).ub()+1):
                    if a+d==0 and M!=1:
                        continue
                    if u*d+a>=M/(T1*p1):
                        continue
                    xx,yy=R*d,T1*a
                    if xx+yy>=2*M:
                        continue
                    # Quadratic form at the adjacent entrance with denominators (d,a,M).
                    norm=M*(M-xx-yy)+rat(xx*xx,X)+rat(yy*yy,P1)+rat(c*xx*yy,f1*R)
                    if norm<=0:
                        continue
                    q=u*(g*M-d)-a
                    margin=be*q-M
                    if margin<=mu*M or margin+mu*L>=J-1:
                        continue
                    cnt["near"]+=1
                    assert (q-f*M+f*L*lower_envelope(rho*p0-r,(f*be-1)*p0+mu)>0
                            or (1+t)*q-f*M+f*L*((rho-t)*p0-r)>=0)
    def weight(y):
        return lower_envelope(z*g*y-f1,u*g*((X-1)*y-1))
    for N in range(1,((J-1-mu)/(g*al*x-1)).ub()+1):
        for A in range((N/(R*x)).ub()+1):
            S=g*N-A
            margin=al*S-N
            if margin+mu>=J-1:
                continue
            theta=(N-R*x*A)*weight(into(1))+R*x*A*weight(x)
            for M in range(1,((J-1-margin)/mu).ub()+1):
                if A==0 and 25*M<=18*price:
                    continue
                for L in range((M+1)//2):
                    if margin+mu*(M+L)>=J-1:
                        break
                    cnt["pure"]+=1
                    if theta>=t*u*S/rho and cap*M+u*S/f1>=N+L:
                        continue
                    cnt["distance"]+=1
                    assert M==1 and L==0 and 18*price>=25
                    assert b*f1<=S and P1>=N+1
                    assert rho*p1*(rho+1)/2-z*g/f1>=N
                    assert theta>=t*u*S/rho or theta>u*g

def opposing():
    cnt=Counter()
    for n in range(5,18):
        for X in range(5,256):
            for D in range(2*max(n,X),isqrt(255*n*X)+1):
                P,rem=divmod(D*D,n*X)
                if rem or P<5 or 2*P>D or n+X+P-D>3:
                    continue
                for args in split(n,X,P,D):
                    frame_check(cnt,*args)
    assert cnt==Counter(frames=2422,weak=995,opposed=20055,near=533,pure=8278,distance=9)
    print("opposing",dict(cnt))

def shallow():
    cnt=Counter()
    left=set()
    for P in range(5,10):
        for T in divisors(P):
            f=P//T
            for H in (0,1):
                for N in range(1,40):
                    for A in (divisors(N+1) if H else (1,)):
                        R=(N+H)//A
                        for c in range((2*R+T-1)//T,f*R//2+1):
                            K=f*N-c*A
                            chi=rat(f*R,c)
                            t=1-chi/P
                            mu=chi*t-1
                            step=R*f*R//gcd(f*R,c*T)
                            lb=max(5,2*chi,5*chi**2/P,(P-3)*chi**2/(P*mu))
                            X0=step*int(ceil(rat(lb,step)))
                            if H:
                                if A*R<X0 or A*R%step:
                                    continue
                                X0=A*R
                            n0=rat(P*X0,chi**2)
                            m0=mu-(P-2*chi)**2/(P*(n0-4))
                            assert n0>=5 and m0>=rat(1,6) and T*K>=R and K>=1
                            cnt["frames"]+=1
                            def cap(B,E):
                                y=(B-E/n0)/m0
                                return y if H else max(y,B/mu)
                            top=min(cap(T-1+N+t*(R-T*K),T*t*c*(1+A)),
                                    cap(R-1+N+t*T*(1-K),T*t*c*(rat(T,R)+A)))
                            z=c*(1-rat(7,5*n0))
                            for M in range(18*min(c*T-R,T)//25+1,int(ceil(top))):
                                cnt["rows"]+=1
                                E=f*t*M
                                F=int(floor(E))
                                gap=T*(F+K)-2*(N+M)
                                assert F>0
                                if gap>0 and P*gap**2>(P-4)*T**2*(F-K)**2:
                                    cnt["horizontal"]+=1
                                    continue
                                if any(T*min(int(floor(E+z*(i-A))),K)>=R*i+M-H
                                       for i in range(A,2*A+2)):
                                    cnt["witness"]+=1
                                    continue
                                cnt["residual"]+=1
                                assert f==A==1 and T==5 and H==0 and N==R==2*c and K==c
                                left.add((c,M))
    assert left=={(1,m) for m in (6,8,9,10,11,12,13,14)}|{(2,m) for m in (13,16,18,19)}
    assert cnt==Counter(frames=11131,rows=3392,horizontal=1711,witness=1669,residual=12)
    print("shallow",dict(cnt))
    print("residual",sorted(left))

if __name__=="__main__":
    single()
    opposing()
    shallow()
\end{lstlisting}

\subsection{Two positive denominator coordinates}
\par\medskip\noindent\texttt{poly\_reach}\quad(\hyperref[poly:inside]{Lemma~\ref*{poly:inside}})\par\nopagebreak
\phantomsection\label{cert:poly_reach}
\begin{lstlisting}
"""Markov triples and denominator vectors for the two positive coordinates."""
from math import gcd,isqrt
from collections import Counter
from fractions import Fraction as Q

def factors(a):
    return (i for i in range(1,a+1) if a%i==0)

def core_states(C):
    for a in range(5,11):
        for b in range(a,35):
            for c in range(b,a*b//4+1):
                m=a+b+c-C
                if m*m!=a*b*c:continue
                for R in factors(a):
                    g=a//R
                    for T in factors(b):
                        f=b//T
                        if m%(f*R) or m%(g*T):continue
                        d=(g*T,R*f,g*f)
                        w=gcd(*d)
                        yield tuple(sorted(zip((a,b,c),[k//w for k in d])))

def reachable_frames(C,count):
    delta=4-C; stack=list(core_states(C)); seen=set()
    while stack:
        q=stack.pop()
        if q in seen:continue
        seen.add(q)
        xs,ds=map(tuple,zip(*q))
        X,P,n=xs; m=X+P+n-C
        assert m*m==X*P*n and max(ds)<=42*min(ds)
        if X*delta*min(ds)>=96*max(ds):continue
        xmax=(96*max(ds)-1)//(delta*min(ds))
        if P>=10*xmax and P*min(ds)>=16*xmax**3*max(ds):continue
        count["admissible tree nodes"]+=1
        for i in range(3):
            if 2*xs[i]>=m:continue
            y=xs[(i+1)%3]*xs[(i+2)%3]+xs[i]-2*m
            assert y>n
            stack.append(q[:i]+q[i+1:]+((y,ds[i]),))
        if 2*n<=m:continue
        assert 2*n>m and n<m and n>=12
        V=Q(ds[0],ds[2]);U=Q(ds[1],ds[2])
        R=isqrt(X*U.numerator//U.denominator);T=isqrt(P*V.numerator//V.denominator)
        assert R*R==X*U and T*T==P*V and X%R==P%T==0
        g,f=X//R,P//T
        assert m%(f*R)==m%(g*T)==0
        b,c=m//(f*R),m//(g*T)
        assert b*c==n and b*R>=2*T and c*T>=2*R
        if (n-4)*min(ds)*delta>=4*(R+T)**2*ds[2]:continue
        if P>=10*X and T>=4*X*R:continue
        count['frames to test']+=1
        yield (b,c,g,f,R,T), (ds[1],ds[0],ds[2])

def update(B,k):
    return tuple(tuple(B[i][j] if i==j or i==k or j==k else B[i][k]*B[k][j]-B[i][j] for j in range(3)) for i in range(3))

def roots(frame,d,C,count):
    b,c,g,f,R,T=frame
    delta=4-C; n=b*c
    B=update(((0,b,g),(c,0,f),(R,T,0)),2)
    st=[(B,((-1,0,0),(0,-1,0),(0,0,1)),2,1)]
    while st:
        B,vec,l,depth=st.pop()
        count['denominator visits']+=1
        count['max depth']=max(count['max depth'],depth)
        A,D,N=vec[l]
        assert N>0
        if N*N*delta**2*min(d)>=16*(R+T)**2*d[l]:continue
        if A*D>0 and (4*N*(R+T)-delta*N*N)*d[2]>(n-4)*d[l]:
            yield (A,D,N)
        for k in range(3):
            if k==l:continue
            new=tuple(B[l][k]*v-w for v,w in zip(vec[l],vec[k]))
            assert new[2]**2*d[l]>N*N*d[k]
            st.append((update(B,k),vec[:k]+(new,)+vec[k+1:],k,depth+1))

def check(frame,d,C,count):
    b,c,g,f,R,T=frame
    X,P,n=g*R,f*T,b*c
    chi=Q(g*T,b)
    # Each comparison is the sign of r + s/sqrt((n-4)/n).
    def positive(r,s):
        if r*s>=0:
            return r+s>0
        gap=r*r*(n-4)-s*s*n
        return (r>0 and gap>0) or (r<0 and gap<0)
    a=R*(Q(1,2)-chi/X)
    t=T*(Q(1,2)-chi/P)
    K=max(R,T)*(1-chi/X-chi/P)
    for A,D,N in roots(frame,d,C,count):
        G,F=g*N-b*D,f*N-c*A
        assert G>2*A and F>2*D
        L=(Q(R*(G-A)+T*D,2)-N-min(R,T)+1,a*(G-A)-t*D-K)
        M=(Q(T*(F-D)+R*A,2)-N-min(R,T)+1,t*(F-D)-a*A-K)
        count['inner root tests']+=1
        k=min(F,G)-1
        if all(positive(x[0]+k*y[0],x[1]+k*y[1]) for x,y in ((L,M),(M,L))):
            continue
        count['individual chord tests']+=1
        assert frame==(13,26,1,3,10,15) and (A,D,N)==(2,1,19)
        print('chord',frame,(A,D,N))
        assert positive(L[0]+M[0],L[1]+M[1])
        for e in range(1,F):
            for u in range(1,G*e//F+1):
                c0=Q(e*T-u*R,2)+chi*(Q(u,g)-Q(e,f))
                assert positive(L[0]+c0,L[1]+e*t-u*a)

if __name__=='__main__':
    stats=Counter()
    for C in range(-3,4):
        for frame,d in reachable_frames(C,stats):
            check(frame,d,C,stats)
    assert stats==Counter({'admissible tree nodes':10012,
        'frames to test':850,'denominator visits':18968,
        'max depth':13,'inner root tests':1212,'individual chord tests':1})
    print(dict(stats))
\end{lstlisting}

\subsection{The polar inequality and the one-colour estimate}
\par\medskip\noindent\texttt{polar\_coeff}\quad(\hyperref[remote:polar]{Lemma~\ref*{remote:polar}})\par\nopagebreak
\phantomsection\label{cert:polar_coeff}
\begin{lstlisting}
from coefficients import check_sign
"""Polynomial certificate for all continuous parameters, independent of integrality."""
from sympy import Poly,symbols,cancel,Rational,expand
y,s,e,t,H,K=symbols('y s e t H K')
J=e*(1-e)
q=1-s
xi=s+(1-2*s)*y
U=q-J*(1+q)
V=q-J+xi*(s-e)
E=s*q-J
Q=xi*U*V-J*V**2-y*(1-y)*U**2
C=E*(1-2*y)**2-J*y*(1-y)
W=Q-((1-e)**4-Rational(1,2)*(s-e))*C
assert Poly(W,y).degree()==2
for i,term in enumerate(Poly(W,y).all_coeffs()[::-1]):
 f=cancel(2*term/(s-e)) if i<2 else 2*term
 p=Poly(expand(f.subs(s,e+t*e*(1-2*e))),e,t)
 xw,xh=p.degree(e),p.degree(t)
 l=Poly(sum(v*7**a*25**(xw-a)*H**a*K**b*(1+H)**(xw-a)*(1+K)**(xh-b) for (a,b),v in p.terms()),H,K)
 check_sign(l)
 assert min(l.coeffs())>0
 print(i,xw,xh,len(l.coeffs()),min(l.coeffs()),max(l.coeffs()))
\end{lstlisting}
\par\medskip\noindent\texttt{norm}\quad(\hyperref[poly:main]{Proposition~\ref*{poly:main}})\par\nopagebreak
\phantomsection\label{cert:norm}
\begin{lstlisting}
"""Exact coefficients for the one-colour estimate."""
from math import comb
from sympy import Poly, Rational, symbols
e, y = symbols("e y")
nu = 1-e
I = e*nu
delta = 1-2*e
t = delta*(1+y)/2
r = delta-t
s = e+t
D = r*t
L = (1-3*I)*s-D
U = s*D
V = delta*(L-U)-e*t*L

def polynomials(h):
    first = Poly(V-I*L-(nu-I)*U, e,y)
    A = Poly(h*h*I*(1+y)*L**2/2, e,y)
    B = Poly((nu-h*I)**2*s*s*t*t*r*delta, e,y)
    gap = Poly(4*nu*V*L*delta,e,y)-A-B
    return first,gap,gap**2-4*A*B

def check(p,emax,yl,yr):
    m,n=p.degree_list()
    d=[[0 for _ in range(n+1)] for _ in range(m+1)]
    # e -> emax*a/(1+a), y -> (yl+yr*b)/(1+b).
    for (i,j),a in p.terms():
        a *= emax**i
        for l in range(n+1):
            q=sum(comb(j,b)*yl**(j-b)*yr**b*comb(n-j,l-b)
                  for b in range(max(0,l-n+j),min(l,j)+1))
            for k in range(i,m+1):
                d[k][l]+=a*q*comb(m-i,k-i)
    flat=sum(d,[])
    print((m,n),'zero',flat.count(0),'negative',sum(1 for x in flat if x<0),
          'positive',sum(1 for x in flat if x>0))
    assert min(flat)>=0 and max(flat)>0
    assert all(x>0 for x in flat[1:])
    assert (flat[0]==0)==(m==5 and yl==0)
    assert sum(d[0])>0 and sum(d[-1])>0
    assert sum(row[0] for row in d)>0 and sum(row[-1] for row in d)>0
    assert d[-1][0]>0 and d[-1][-1]>0

for h,emax,yl,yr in [(1,Rational(7,25),0,1),
                     (2,Rational(26,123),0,Rational(11,20)),
                     (2,Rational(26,123),Rational(11,20),1)]:
    print('h,e_max,y_lo,y_hi',h,emax,yl,yr)
    for p in polynomials(h):
        check(p,emax,yl,yr)
\end{lstlisting}
\subsection{Row inequalities}
\par\medskip\noindent\texttt{axis\_tangent}\quad(\hyperref[flip:tangentpolys]{Equation~\ref*{flip:tangentpolys}})\par\nopagebreak
\phantomsection\label{cert:axis_tangent}
\begin{lstlisting}
from coefficients import check_sign
"""Full-domain coefficient proof of axis discount test. Python 3, SymPy."""
import sympy as sp
e,s=sp.symbols('e s')
lam=1-e
rho=1-s
c=e*lam
I=(rho*s-c)/(1-3*c)
J=c*I/s**2
L=c/s*(1+sp.Rational(13,10)*J)
Y=( (1-c)*(1-L)-c )/(lam*s)
F=c-rho*Y+I*Y**2
B=1-2*c-s*Y-e*(1-c/s)/s*rho
def coeffs(f,expected):
    n,d=sp.cancel(f).as_numer_denom()
    if d.subs({s:sp.Rational(3,4),e:sp.Rational(1,7)})<0:n,d=-n,-d
    assert sp.cancel(d/expected).is_positive
    a,b=sp.symbols('a b')
    pol=sp.Poly(n,s,e)
    D=pol.degree(s)
    v=sp.Poly(sum(c*(1+(2-2*e)*b)**j*(2+2*b)**(D-j)*e**k for (j,k),c in pol.terms()),e,b)
    E=v.degree(e)
    w=sp.Poly(sum(c*(7*a)**j*(25+25*a)**(E-j)*b**k for (j,k),c in v.terms()),a,b)
    print('denominator',sp.factor(d),'degrees',E,D,'nonzeros',len(w.terms()),'negative',len([k for k in w.coeffs() if k<0]),'min',min(w.coeffs()))
    check_sign(w)
    assert w and min(w.coeffs())>0
coeffs(-F,100*s**8*lam**2*(1-3*c)**3)
coeffs(B,10*s**3*lam*(1-3*c))
\end{lstlisting}
\par\medskip\noindent\texttt{dual}\quad(\hyperref[flip:dual]{Equation~\ref*{flip:dual}})\par\nopagebreak
\phantomsection\label{cert:dual}
\begin{lstlisting}
from coefficients import check_sign
"""Exact identities for (D1)-(D4). Run with Python 3, SymPy, assertions enabled.
All intervals are continuous parameter domains. No numerical sampling is used.
"""
import sympy as sp
from math import comb
l,q,j,y,t=sp.symbols("l q j y t")
I=q*j; J=l*j; s=j*(1+l*q); rho=1-s; k=j-I
b=(1-q)/(1-l*q); Vb=(k+s)*b-j; sigma=s-J
hi=(1-l)*(1-q); den=1-l*q+(l*q)**2
def trans(p,i,a,b,d):
    """Replace variable i by (a+b*u)/(d+d*u), clear to its degree."""
    m=p.degree(p.gens[i])
    cols=[]
    for e in range(m+1):
        cs=[0]*(m+1)
        for h in range(e+1):
            for w in range(m-e+1):
                cs[h+w]+=comb(e,h)*b**h*a**(e-h)*comb(m-e,w)*d**(m-e)
        cols.append(cs)
    out={}
    for e,c in p.terms():
        for p1,f in enumerate(cols[e[i]]):
            if f:
                v=e[:i]+(p1,)+e[i+1:]
                out[v]=out.get(v,0)+c*f
    return sp.Poly.from_dict(out,p.gens)
def check(tag,mu,lam,con,padded,domains):
    # Test k*Delta + mu*h - lam*xi - con, Delta=(h-s)/J-h-xi.
    A=k*(1/J-1)+mu
    B=k+lam
    C=k*s/J+con
    g=4*A*A*I*J-A*A*s*s-4*A*B*I+2*A*B*s-4*A*C*J+2*A*C*s+4*B*B*I-B*B-4*B*C*s+2*B*C+4*C*C*J-C*C
    pol=sp.cancel(g*l*(q*q*(1-l*q)**2 if padded else 1))
    assert sp.denom(pol)==1
    pj=sp.Poly(pol,j)
    d=pj.degree()
    for clipped,isratio,rg1,rg2 in domains:
        u,v=(4,5) if clipped else (hi,den)
        # j=(v+2*u*t)/(2*v*(1+t)).
        transformed=sum(c*(v+2*u*t)**e*(2*v*(1+t))**(d-e) for (e,),c in pj.terms())
        H=sp.Poly(transformed,l,q,t)
        if isratio:
            H=sp.Poly(H.as_expr().subs(l,q*y),y,q,t)
        for idx,rg in enumerate((rg1,rg2)):
            H=trans(H,idx,*rg)
        check_sign(H)
        check_sign(H,1,(2,d))
        assert H.degree(t)==d and min(H.coeffs())>0
        print(tag,'cap' if clipped else 'C3','l/q' if isratio else 'l',
              rg1,rg2, H.degree_list(),len(H.terms()),min(H.coeffs()))
full=(False,True,(0,1,1),(0,1,3))
high=(False,False,(0,1,3),(5,6,15))
low=(False,True,(0,1,1),(0,1,5))
mid=(False,True,(0,1,1),(3,10,30))
cap=(True,True,(0,1,1),(0,1,10))
check('D1',rho,rho+J,I,False,[low])
check('D2',2*rho,4*rho,I,False,[low])
check('D3',rho,2*rho,I,False,[cap,mid,high])
check('D4',rho+Vb/I,rho+sigma+Vb/I,I+Vb,True,[full,high])
\end{lstlisting}

\subsection{The nearest entry}
\par\medskip\noindent\texttt{positive}\quad(\hyperref[near:uniform]{Equation~\ref*{near:uniform}})\par\nopagebreak
\phantomsection\label{cert:positive}
\begin{lstlisting}
from coefficients import check_sign
"""Rational positivity certificates by clearing each variable independently."""
import sympy as sy
from sympy import Rational as Q
s,v=sy.symbols('s v')
base=Q(7236,10000)
def map_one(F,x,a,b):
    pre=sy.Poly(F,x)
    n=pre.degree()
    an,ad=sy.cancel(a).as_numer_denom()
    bn,bd=sy.cancel(b).as_numer_denom()
    h=sy.lcm(ad,bd)
    # h is constant or a multiple of 1-2*v*(1-v).
    if h.has(v): assert sy.cancel(h/(1-2*v*(1-v))).is_positive
    else: assert h>0
    low=sy.cancel(a*h)
    high=sy.cancel(b*h)
    res=sum(coef*(low+high*x)**i*(h*(1+x))**(n-i) for (i,),coef in pre.terms())
    return sy.Poly(res,s,v).as_expr()
def test(label,expr,a=Q(1,2),b=v,bv=base):
    numer,denom=sy.cancel(expr).as_numer_denom()
    for name,f in [('num',numer),('den',denom)]:
        F=map_one(map_one(f,s,a,b),v,bv,1)
        p=sy.Poly(F,s,v)
        data=p.coeffs()
        sign=1 if sum(data)>0 else -1
        if name=='num':sign0=sign
        assert sign0==sign
        check_sign(p,sign)
        if label=="right":check_sign(p,sign,(0,0))
        bad=sum(1 for x in data if x*sign<0)
        print(label,name,'orientation',sign,'deg',p.degree_list(),'terms',len(data),'bad',bad,flush=True)
        if bad:print('neg positions',[(ij,c) for ij,c in p.terms() if c*sign<0][:3])
        failures.append(bad)
failures=[]
I=v*(1-v);r=1-s;P=1/I; J=P-3;q=(s*r-I)/(1-3*I)
D1=P*s-1
h=(1-I/s)/(s-q)
penalty=J*I/(s*(s+v-1))-h
def congr(D):
    return J*r/s-1+I/s-h*(J+1)*q-D*penalty*(1-3*q)
u=1-1/(P-2)
test('penalty',penalty)
test('left',congr(r),b=u)
test('right',congr((P-1)*r-1),a=u)
den=(P-1/s)*(1-I)-1
jv=I*(D1+2*q)/(r*den)
test('XVden',den)
test('XVroot',jv*(1-jv)-I*q/r**2)
z=I*q/s**2
da=s*q/(s-q*(1+s))
db=(1-I/s)*q/(s*(1-z-z**2-3*z**3)-q)
def mix(d):
    return (D1*(1/s-1-d)-(2-s/v-(1+2*r)*q)*(1+Q(6,5)*q/D1**2))/q
test('mix-a',mix(da))
test('mix-b',mix(db))
assert not sum(failures)
\end{lstlisting}

\subsection{The distant entries}
\par\medskip\noindent\texttt{scalar\_proof}\quad(\hyperref[far:box]{Equation~\ref*{far:box}})\par\nopagebreak
\phantomsection\label{cert:scalar_proof}
\begin{lstlisting}
"""Entire continuous nonminimal region. Fractions and directed integer square roots only."""
from math import isqrt
from fractions import Fraction as F
from collections import Counter
from functools import lru_cache
scale=10**15; err=F(1,scale)
def sqrt(x):return F(isqrt(max(0,x.numerator*scale**2//x.denominator)),scale)
@lru_cache(None)
def top(x):return (1+sqrt(1-4*x))/2
def floor(x):return x.numerator//x.denominator
def ceil(x):return -floor(-x)

def cover(i,I,q,Q,s,S,g=1,f=1,depth=0,limit=32):
    if s*(1-s)<i+q-3*i*q or (2*S-1)**2<i*q or S*S<12*i*q:
        return Counter(out=1)
    l=top(Q);L=top(q)+err;v=top(I)
    j=max(F(9,20),9*s/10,(s+sqrt(s*s-4*I*Q))/2)
    J=min(S,(S+sqrt(S*S-4*i*q)+err)/2)
    if S<j or J<j:return Counter(out=1)
    om=2*I
    if 2*j>S:om=min(om,(I-s+J)/(2*j-S))
    eps=max(F(19,20),top(I**2*Q/(s-I)**2))
    W=j*(s-I)*eps-I*om*Q
    G=max(F(0),(j-I)*(1-S/l)-I*J)
    H=max(i/(J-i),(1-S/l)/I-1)
    C=((1-i)*J-i)/l+I-i*i/J
    a=j-I/v
    assert a>0
    diff=W-I**2*L/(g*a)
    if diff>=0 and diff*G/(I*Q)+W*v/L*(1/L+H)>I*(J+F(1,f)+C/(g*a)):
        return Counter(ok=1,**{'depth'+str(depth):1})
    if (q==Q and s==S and i==I) or depth>=limit:
        return Counter(open=1)
    low=[i,q,s]; high=[I,Q,S]
    t=max(range(3),key=lambda k:(high[k]-low[k])*[3,2,1][k])
    m=(low[t]+high[t])/2; lo=low.copy();hi=high.copy()
    hi[t]=m;lo[t]=m
    rec=lambda a,b:cover(a[0],b[0],a[1],b[1],a[2],b[2],g,f,depth+1,limit)
    return rec(low,hi)+rec(lo,high)
if __name__=='__main__':
 for v,expected in [
     ((F(0),F(1,7),F(1,5),1),(102,22)),
     ((F(1,6),F(1,6),F(1,7),1),(964,474)),
     ((F(1,5),F(1,5),F(1,10),10),(629,254))]:
    i,I,Q,g=v
    r=cover(i,I,F(0),Q,F(1,2),F(4,5) if i else F(1),g=g); print(v,r,flush=True);assert not r["open"]
    assert (r["ok"],r["out"])==expected

def small_axis():
 ans=Counter()
 for g in range(1,10):
  for f in (1,5):
   T=5//f
   for b in range(g*T//2+1,g*T):
    s=F(b,g*T); I=F(1,5)
    if s*(1-s)<=I: continue
    # continuous tail and small X
    r=cover(I,I,F(0),F(1,500),s,s,g,f)
    assert not r['open']
    ans['tails']+=1
    for R in range(1,500//g+1):
     X=g*R
     if X<9 or (f*R*s).denominator!=1:continue
     J=F(1,X);r=cover(I,I,J,J,s,s,g,f)
     if not r['open']:
        ans['small']+=1;continue
     v=top(I);V=v+err; l=top(J);L=l+err
     j=(s+sqrt(s*s-4*I*J))/2; jj=j+err
     om=(I-s+jj)/(2*j-s)
     eps=top(I**2*J/(s-I)**2)
     W=j*(5*s-1)*eps-om*J
     G=(5*j-1)*(1-s/l)-jj
     H=5*(1-s/l)-1
     assert l>s
     k=(j-I)*(5*s-L*(2*L-1)/(l-s))
     dst=1-om-jj
     inc=(R-1)*(V-j)+F(1,f)
     bound=ceil(g*L*ceil(inc/v))
     assert min(G,H,k,dst)>0
     print('integer grid',(X,g,f,b,R),bound)
     ans['grids']+=1
     for A in range(bound):
        M=max(ceil(X*W+F(1,f)),ceil(A*R*l))
        Gb=G*M+k*max(0,M/L-R*A)
        for B in range(1,bound-A):
            score=Gb+v*floor((A+B)/(g*L))+dst*max(0,H*M+1-R*B)-inc
            assert score>0, (X,g,s,A,B,M,score)
            ans['gridpairs']+=1
 assert ans==Counter(small=768,gridpairs=149,tails=56,grids=8)
 print(ans)
if __name__=='__main__':small_axis()
\end{lstlisting}
\par\medskip\noindent\texttt{negfold\_exact}\quad(\hyperref[far:fourteen]{Lemma~\ref*{far:fourteen}})\par\nopagebreak
\phantomsection\label{cert:negfold_exact}
\begin{lstlisting}
from sympy.polys.fields import field
from sympy import ZZ
from math import comb
from collections import defaultdict
K,y,w,t=field('y w t',ZZ)

# Send each interval (0,a/b) to x=(a/b)z/(1+z).
def verify(f):
  data=[]
  for poly in (f.numer,f.denom):
    d=poly.to_dict()
    for i,(a,b) in enumerate([(1,10),(2,5),(1,1)]):
      e=max(k[i] for k in d)
      dd=defaultdict(int)
      for k,c in d.items():
        h=k[i]
        for r in range(h,e+1):
          key=k[:i]+(r,)+k[i+1:]
          dd[key]+=c*a**h*b**(e-h)*comb(e-h,r-h)
      d={k:v for k,v in dd.items() if v}
    assert len(d) and any(k[-1]==0 for k in d)
    sign=1 if next(iter(d.values()))>0 else -1
    assert all(v*sign>0 for v in d.values())
    data.append(sign)
  assert data[0]==data[1]
  print("signs",*data,"terms",len(f.numer),len(f.denom))

# t is the displacement from chi0.  The face t=0 is included.
n=1/(y*(1-y));xi=w*(1-2*y)+y
chi0=(3-n)/(1/xi+n*xi-n)
chi=chi0+t
X=n*chi*xi
P=chi/xi
r=1-1/chi
j=(1-y)/chi
v1=1/j;v0=1/(1-w)
mu=(4-(n+X+P-n*chi))/(n-4)
F=(1-xi)/(1-y)
D=X*(1-j/F)
E=X*mu*(1-2*y)/(1-y)
q=P*r
A=lambda v:X*((P-v)*r-1)-(P-v)/q
B=lambda v:(P-v)*(1-1/q)-1
for u in [chi-D+E, 2*X*(v1/v0-1)-D, X*v1*(1/v0-1/P)-D, A(v1), B(v1), B(v0), A(v0)+E*v0/v1/(q-1)-D]:
 verify(u)
for u in [2*E,E+1]:
 verify(A(v1)+E-v1*r*(D-u))
 verify(B(v1)-v1/X*(D-u))

# Restriction to chi=chi0 for the three quadratic coefficients.
chi=chi0;P=chi/xi;X=n*chi*xi;v1=chi/(1-y)
u=(P-v1)/chi+chi-chi/X
v=chi-v1/P
c=P-v1+chi-1
def Q(x):
 z=(c-u*x)/v
 return v*v*(1-x-z+x**2/X+z**2/P+x*z/chi)
for a in [-Q(0),-Q(1), -2*Q(K(1)/2)+(Q(0)+Q(1))/2]:verify(a)
\end{lstlisting}

\fi

\end{document}